\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{alltt}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathop{}\!d}
\newcommand{\one}{\mathbf 1}
\newcommand{\NN}{\mathcal N}
\DeclareMathOperator{\sh}{sinh}
\DeclareMathOperator{\ch}{cosh}

\allowdisplaybreaks[1]

\title[Uniqueness of self-similar profiles]{Uniqueness of self-similar profiles for Smoluchowski's coagulation equation with kernels $x^\alpha y^\beta+x^\beta y^\alpha$}
\author{Sean Litsey}
\subjclass[2020]{Primary 45K05; Secondary 35C06, 44A10, 82C22}
\keywords{Smoluchowski's coagulation equation, self-similar profile, uniqueness, Laplace transform}

\begin{document}

\begin{abstract}
We consider Smoluchowski's coagulation equation with the kernel $K(x,y)=x^\alpha y^\beta+x^\beta y^\alpha$, where $-1<\alpha\le\beta<1$ and $\alpha+\beta<1$. We prove that there is at most one self-similar profile of each finite mass. Apart from the finite mass, no assumption is made on the moments of the profile, on its regularity or on its behavior at small sizes. The proof rests on an identity that writes the profile equation as a product of two transforms of the same profile, and on an explicit formula that recovers both factors from their product. For $\alpha\le0$ we compare two profiles directly. For $0<\alpha<\beta$ we use a continuation in $\beta$ that starts at the product kernel, where uniqueness was first proved by \texttt{soda-hyun} in Lean. The continuation requires that the linearized equation has no nontrivial solution of mass zero at any profile, and we prove this for all exponents. This part is long and proceeds by regions of exponents. The theorem has been verified in Lean.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The problem and the main result}

Smoluchowski's coagulation equation describes particles that merge in pairs. If $f(t,x)$ is the density of particles of size $x>0$ at time $t$, the equation reads
\begin{equation}\label{eq:smol}
 \partial_tf(t,x)=\frac12\int_0^xK(y,x-y)f(t,y)f(t,x-y)\dd y-f(t,x)\int_0^\infty K(x,y)f(t,y)\dd y .
\end{equation}
The coagulation kernel $K$ is symmetric and nonnegative. We consider the kernels
\begin{equation}\label{eq:kernel}
 K(x,y)=x^\alpha y^\beta+x^\beta y^\alpha,\qquad -1<\alpha\le\beta<1,\qquad\lambda:=\alpha+\beta<1 .
\end{equation}
They are homogeneous of degree $\lambda$. For such kernels one expects that the mass $\int xf(t,x)\dd x$ is conserved and that solutions approach a self-similar form for large times. Self-similar solutions with a finite and constant mass are of the form
\[
 f(t,x)=t^{-\frac2{1-\lambda}}\,\varphi\bigl(x\,t^{-\frac1{1-\lambda}}\bigr),
\]
where the profile $\varphi$ satisfies
\begin{equation}\label{eq:strong}
 x\varphi'(x)+2\varphi(x)+(1-\lambda)\Bigl[\frac12\int_0^xK(y,x-y)\varphi(y)\varphi(x-y)\dd y-\varphi(x)\int_0^\infty K(x,y)\varphi(y)\dd y\Bigr]=0 .
\end{equation}
Multiplying by $x$ and integrating over $(0,x)$ gives an equation without derivatives. It states that $x^2\varphi(x)$ balances the flux of mass across the size $x$. This is the form that we use.

\begin{definition}\label{def:profile}
Let $K$ be a kernel that is homogeneous of degree $\lambda<1$. A \emph{self-similar profile} of mass $\rho\in(0,\infty)$ for $K$ is a measurable function $\varphi\ge0$ on $(0,\infty)$ such that $\int_0^\infty x\varphi(x)\dd x=\rho$ and
\begin{equation}\label{eq:profile}
 x^2\varphi(x)=(1-\lambda)\iint_{0<y<x<y+z}y\,K(y,z)\,\varphi(y)\varphi(z)\dd y\dd z\qquad\text{for almost every }x>0 .
\end{equation}
\end{definition}

Apart from the finite mass, the definition makes no assumption on the regularity of $\varphi$, on its moments, or on its behavior at small or large sizes. Our result is the following.

\begin{theorem}\label{thm:main}
Let $-1<\alpha\le\beta<1$ and $\alpha+\beta<1$, and let $K(x,y)=x^\alpha y^\beta+x^\beta y^\alpha$. For every $\rho>0$ there is at most one self-similar profile of mass $\rho$.
\end{theorem}

As usual, functions that agree almost everywhere are identified. The case $\alpha=\beta>0$ is the product kernel $2(xy)^\alpha$ with $0<\alpha<\frac12$. Here uniqueness is due to \texttt{soda-hyun} \cite{SodaHyun}, who proved it in Lean. That proof builds on the work of \texttt{aleksmilivojevic} \cite{Aleks} for $\alpha\le\frac14$ and of \texttt{evnsnclr} \cite{Evnsnclr} for $\alpha=\frac14$. Our argument for $0<\alpha<\beta$ starts from this case. We include a short proof of it in Section~\ref{sec:product}.

The existence of profiles is known in most cases. For $-1<\alpha\le\beta<1$ and $-1<\lambda<1$ it was proved by Fournier and Lauren\c cot \cite{FournierLaurencot2005}. Escobedo, Mischler and Rodriguez Ricard \cite{EscobedoMischlerRicard} gave another proof for $\alpha\le0\le\beta$ and $0\le\lambda<1$. For $\alpha=\beta<0$ see Lauren\c cot \cite{Laurencot2018}. For these exponents there is therefore exactly one self-similar profile of each mass. In the remaining range $\alpha<\beta$, $\lambda\le-1$ we only claim that there is at most one.

Theorem~\ref{thm:main} has been verified in Lean, see Section~\ref{sec:lean}.

\subsection{Earlier results}

For the constant kernel $K=2$ the profile of mass $\rho$ is $\rho^{-1}e^{-x/\rho}$. Its uniqueness and the convergence of solutions to it were studied by Menon and Pego \cite{MenonPego}, together with the other solvable kernels $x+y$ and $xy$. The Laplace transform turns \eqref{eq:smol} into a differential equation in these cases. For the other kernels \eqref{eq:kernel} no explicit profiles are known. The formal theory of van Dongen and Ernst \cite{vanDongenErnst} predicts how profiles behave at small and at large sizes. Surveys are given by Leyvraz \cite{Leyvraz} and in the book of Banasiak, Lamb and Lauren\c cot \cite{BanasiakLambLaurencot}.

After the existence theorems, properties of profiles were established by Escobedo and Mischler \cite{EscobedoMischler}, by Fournier and Lauren\c cot \cite{FournierLaurencot2006} for $\alpha=0$, and by Ca\~nizo and Mischler \cite{CanizoMischler}. For the product kernel, bounds at small sizes are due to Niethammer and Vel\'azquez \cite{NiethammerVelazquez2011}, and McLeod, Niethammer and Vel\'azquez \cite{McLeodNiethammerVelazquez} described the oscillations of the profiles for small $\alpha=\beta$ by formal asymptotics.

The first results on uniqueness for general exponents are those of Ca\~nizo and Mischler \cite{CanizoMischler}. For $\alpha=0<\beta$ they showed that two profiles of the same mass agree if their moments of order $\lambda$ agree. For $\alpha<0$ they showed that two profiles agree if their moments of orders $\alpha$ and $\beta$ agree and if the profiles are asymptotic to each other at $x=0$. They stated as the natural conjecture that the mass alone determines the profile, and they pointed out the difficulty: the moments in question are global quantities that cannot be computed in advance.

Lauren\c cot \cite{Laurencot2018} proved uniqueness for $\alpha=\beta<0$. Theorem~\ref{thm:main} contains this case. Kernels of homogeneity $0$ that are close to the constant kernel were treated by Niethammer and Vel\'azquez \cite{NiethammerVelazquez2014}. A complete proof was given by Niethammer, Throm and Vel\'azquez \cite{NiethammerThromVelazquez}. Throm \cite{Throm2021} proved uniqueness under weaker assumptions on the perturbation. His theorem covers the kernels \eqref{eq:kernel} with $\alpha=-\beta$ if $\beta$ is sufficiently small. For bounded perturbations of the constant kernel Ca\~nizo and Throm \cite{CanizoThrom} proved in addition that solutions of \eqref{eq:smol} converge to the profile. For perturbations of the constant kernel Throm \cite{ThromMemoir} also treated profiles with fat tails, which have infinite mass.

Apart from these cases Theorem~\ref{thm:main} is new for all $\alpha<\beta$. It confirms the conjecture of Ca\~nizo and Mischler for the kernels \eqref{eq:kernel}.

The theorem does not apply to sums of kernels of the form \eqref{eq:kernel}. The most prominent example is the kernel
\[
 \bigl(x^{1/3}+y^{1/3}\bigr)\bigl(x^{-1/3}+y^{-1/3}\bigr)=2+\Bigl(\frac xy\Bigr)^{1/3}+\Bigl(\frac yx\Bigr)^{1/3}
\]
derived by Smoluchowski for Brownian particles. For this kernel uniqueness is open. We also do not study the convergence of solutions of \eqref{eq:smol} to the profile.

\subsection{What is needed beyond the known methods}

For the constant kernel the transform $\int(1-e^{-sx})\varphi(x)\dd x$ satisfies an ordinary differential equation, which can be solved. For the kernel \eqref{eq:kernel} three transforms occur,
\[
 (A,B,C)(s)=\int_0^\infty(1-e^{-sx})\,(x^\beta,x^\alpha,1)\,\varphi(x)\dd x .
\]
After the factor $1-\lambda$ has been absorbed into $\varphi$, the profile equation becomes
\begin{equation}\label{eq:intro-product}
 -\Bigl(\frac Cs\Bigr)'=p\,q,\qquad p=\frac As,\quad q=\frac Bs .
\end{equation}
The known perturbative arguments treat the difference to the constant kernel as an error. Here there is no small parameter, and one has to use the structure of \eqref{eq:intro-product} itself.

The sign of $\alpha$ makes a difference. For $\alpha\le0$ we compare two profiles directly, and one of the two exponents contributes with a favorable sign. For $\alpha>0$ both exponents contribute with the unfavorable sign, and two profiles of the same mass are not known to be close to each other. So a direct comparison fails. We argue by continuation in the exponents instead. This requires precise knowledge of the profiles at small sizes, where $\varphi$ is not integrable. It also requires a proof that the linearized equation has no nontrivial solution, for every profile and all exponents, although no profile is known explicitly.

\subsection{The ideas of the proof}

The main ideas are the following. The first two concern all exponents, the next two the case $\alpha\le0$, and the last three the case $\alpha>0$.

\begin{enumerate}
\item \emph{A product of two transforms.} Equation \eqref{eq:intro-product} is a product identity between two transforms of the same profile, and each of the two factors determines the profile. A dilation allows us to match one number for two given profiles, namely $p(0)$ or $q(0)$. It then suffices to show that one factor, or the product, is the same for both.

\item \emph{Recovery of the factors from the product.} In the variable $\log s$ there is an explicit linear formula that recovers $p$ and $q$ from $pq$. It consists of a primitive and of exponential averages over the past and the future. The coefficients of the averages for the factor with exponent $\mu\in\{\alpha,\beta\}$ all have the sign of $\mu$. For $\alpha=\beta>0$ this formula gives uniqueness almost at once.

\item \emph{Small gap, $\alpha\le0$ and $\beta-\alpha\le\frac12$.} Both $A$ and $C$ are fractional operators applied to $B$. So \eqref{eq:intro-product} is a quadratic equation for $B$ alone. We test the difference of the equations of two profiles against a power weight. One side of the resulting identity is nonpositive by a maximum principle for a fractional operator. The other side is positive unless the profiles agree, and for this we need no more than the concavity of $B$. The restriction to $\beta-\alpha\le\frac12$ comes from the function $t^{2(\beta-\alpha)}$, which is subadditive exactly in this range.

\item \emph{Large gap, $\alpha\le0$ and $\beta-\alpha>\frac12$.} We use the recovery formula in an energy estimate. The averages for the factor with the exponent $\alpha$ have a favorable sign. The estimate contains the weight $\sqrt{w_1w_2}$, where $w_i=q_i/p_i$. One term has no sign, and it is controlled by the variation of this weight. We show that $w$ is increasing in $s$ and that its slope in $\log s$ is bounded by an explicit function of $q$ alone. This reduces the theorem to an inequality between functions of $\beta$ and of the value $q(s)/q(0)$.

\item \emph{Continuation from the product kernel.} Let $0<\alpha<\beta$. We move from $(\alpha,\alpha)$ to $(\alpha,\beta)$ with $\alpha$ fixed. Uniqueness is preserved along this path as long as the linearized equation at every profile has no nontrivial solution of mass zero. The proof needs compactness of the set of profiles in a norm that controls small sizes. For this we show that $x^{1+\lambda}\varphi(x)$ converges to an explicit constant as $x\to0$. This is a rigidity statement for solutions on the whole line of a limiting equation, and we prove it with an entropy identity.

\item \emph{One average decides.} The recovery formula turns the linearized equation into an equation for one function of $\log s$. Most of its averages have a rate of at least $1-\delta$, where $\delta=\beta-\alpha$. They are almost diagonal in a weighted energy estimate and have a favorable sign. The only critical term is the future average with the small rate $\delta$. We give three sufficient conditions for the absence of nontrivial solutions, which differ in the treatment of this term. Each is an inequality at every $s$ between four functions of the profile, namely the heights $s^{1-\alpha}p$, $s^{1-\beta}q$ and the logarithmic slopes of $p$ and $q$.

\item \emph{Bounds without a formula for the profile.} Jensen's inequality, the product identity and its derivatives restrict these four functions. We show that the restrictions imply one of the three conditions for every pair of exponents. This step requires a division into regions, which is long and case-based. We keep it apart from the general theory and give it in the appendices.
\end{enumerate}

\subsection{Organization and notation}

Section~\ref{sec:profiles} contains the moment bounds, the product identity and the reduction by dilations. In Section~\ref{sec:expansion} we prove the recovery formula, and in Section~\ref{sec:product} we treat the product kernel. Sections~\ref{sec:small} to~\ref{sec:scalar} prove the theorem for $\alpha\le0$. Section~\ref{sec:small} treats the small gap. For the large gap, Section~\ref{sec:ratio} studies the ratio of the two factors, Section~\ref{sec:energy} contains the energy estimate, and Section~\ref{sec:scalar} proves the remaining scalar inequality. The case $0<\alpha<\beta$ occupies Sections~\ref{sec:continuation} to~\ref{sec:regions}. Section~\ref{sec:continuation} contains the continuation argument, Section~\ref{sec:bounds} the bounds for a single profile, and Section~\ref{sec:tests} the three conditions. Section~\ref{sec:regions} lists the regions of exponents and concludes the proof of Theorem~\ref{thm:main}. Section~\ref{sec:lean} describes the formal verification in Lean. Appendix~\ref{app:scalar} collects elementary estimates for the case $\alpha\le0$. The remaining appendices contain the estimates in the regions.

We write $M_\mu=\int_0^\infty x^\mu\varphi(x)\dd x$ for the moments of a profile and $\delta=\beta-\alpha$ for the gap. Subscripts $1,2$ on $A,B,C,p,q$ and related quantities refer to two profiles $\varphi_1,\varphi_2$. For a function $F$ of $s$, a prime denotes the derivative in $s$, and a dot denotes the derivative in $x=\log s$. Terminating decimals denote exact rational numbers. The notation for two positive exponents is introduced in Subsection~\ref{subsec:notation}.
\section{Profiles and the product identity}\label{sec:profiles}

This section collects what is needed about a single profile. We remove the constant $1-\lambda$, show that the relevant moments are finite, and derive the product identity on which the paper is built. We also explain why it is enough to compare two profiles after a dilation. The section covers the whole range of exponents.

\subsection{Normalization of the equation}

Let $-1<\alpha\le\beta<1$ and $\lambda=\alpha+\beta<1$. Put
\[
 K(y,z)=y^\alpha z^\beta+y^\beta z^\alpha .
\]
If $\varphi$ satisfies \eqref{eq:profile} with this kernel, then $\psi=(1-\lambda)\varphi$ satisfies
\begin{equation}\label{eq:flux}
 x^2\psi(x)=\iint_{0<y<x<y+z}yK(y,z)\psi(y)\psi(z)\dd y\dd z\qquad\text{for almost every }x>0 .
\end{equation}
The mass of $\psi$ is $1-\lambda$ times the mass of $\varphi$. Theorem~\ref{thm:main} is therefore equivalent to the uniqueness, for each mass, of solutions of \eqref{eq:flux}.

From now on a \emph{profile} is a measurable function $\varphi\ge0$ on $(0,\infty)$ that satisfies \eqref{eq:flux} and has $0<M_1<\infty$. Here and below
\[
 M_\mu=\int_0^\infty x^\mu\varphi(x)\dd x\in[0,\infty],\qquad \mu\in\R .
\]

\begin{lemma}\label{lem:weak}
Let $\varphi$ be a profile. For every measurable $h\ge0$ on $(0,\infty)$,
\begin{equation}\label{eq:weak}
 \int_0^\infty x^2h(x)\varphi(x)\dd x=\frac12\int_0^\infty\!\!\int_0^\infty K(y,z)\Bigl[y\int_y^{y+z}h(t)\dd t+z\int_z^{y+z}h(t)\dd t\Bigr]\varphi(y)\varphi(z)\dd y\dd z .
\end{equation}
Both sides may be infinite.
\end{lemma}

\begin{proof}
Multiply \eqref{eq:flux} by $h(x)$ and integrate. By Tonelli's theorem the right side becomes the integral of $yK(y,z)\varphi(y)\varphi(z)\int_y^{y+z}h$ over $(0,\infty)^2$. Exchanging $y$ and $z$ and taking the mean of the two expressions gives \eqref{eq:weak}, since $K$ is symmetric.
\end{proof}

\subsection{Moments}

\begin{lemma}\label{lem:moments}
Let $\varphi$ be a profile.
\begin{enumerate}
\item If $\alpha<0$, then $M_\mu<\infty$ for every $\mu\ge\alpha$. If $\alpha=0$, then $M_\mu<\infty$ for every $\mu\ge\beta$. If $\alpha>0$, then $M_\mu<\infty$ for every $\mu\ge1$.
\item We have
\begin{equation}\label{eq:M23}
 M_2=2M_{1+\alpha}M_{1+\beta},\qquad M_3=\tfrac32\bigl(M_{2+\beta}M_{1+\alpha}+M_{2+\alpha}M_{1+\beta}\bigr).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Low orders.} Suppose $\alpha\le0$. Put $\pi=\alpha$ if $\alpha<0$ and $\pi=\beta$ if $\alpha=0$. We show that $M_\pi<\infty$. For $\varepsilon>0$ let $N_\varepsilon=\int_\varepsilon^\infty x^\pi\varphi(x)\dd x$. This is finite, because $x^\pi\le\varepsilon^{\pi-1}x$ for $x\ge\varepsilon$. Use \eqref{eq:weak} with $h(t)=t^{\pi-2}\one_{t>\varepsilon}$. The left side is $N_\varepsilon$. The integrand on the right is symmetric, so the right side equals the integral of $K$ times the bracket over $y\ge z$. For $y\ge z>\varepsilon$ the bracket is at least
\[
 z\int_z^{2z}t^{\pi-2}\dd t=c_0z^\pi,\qquad c_0=\int_1^2u^{\pi-2}\dd u>0 .
\]

If $\alpha=0$, then $\pi=\beta$ and $K(y,z)\ge y^\beta$. Hence
\[
 N_\varepsilon\ge c_0\iint_{y\ge z>\varepsilon}y^\beta z^\beta\varphi(y)\varphi(z)\dd y\dd z=\frac{c_0}2N_\varepsilon^2 .
\]
So $N_\varepsilon\le2/c_0$ for all $\varepsilon$, and $M_\beta<\infty$.

If $\alpha<0$, choose a compact interval $[l,l']\subset(0,\infty)$ on which $\varphi$ has a positive integral, and put $c_1=c_0\int_l^{l'}y^\beta\varphi(y)\dd y>0$. We have $K(y,z)\ge y^\beta z^\alpha$. Restricting to $y\in[l,l']$ and $\varepsilon<z<l$ gives
\[
 N_\varepsilon\ge c_1\int_\varepsilon^lz^{2\alpha}\varphi(z)\dd z .
\]
Since $\alpha<0$ we can choose $\eta<l$ with $c_1\eta^\alpha\ge2$. For $\varepsilon<\eta$ the inequality $z^\alpha\ge\eta^\alpha$ on $(\varepsilon,\eta)$ yields
\[
 N_\varepsilon\ge c_1\eta^\alpha\int_\varepsilon^\eta z^\alpha\varphi(z)\dd z\ge2\Bigl(N_\varepsilon-\int_\eta^\infty z^\alpha\varphi(z)\dd z\Bigr).
\]
As $N_\varepsilon$ is finite, $N_\varepsilon\le2\int_\eta^\infty z^\alpha\varphi(z)\dd z$, which is finite and does not depend on $\varepsilon$. So $M_\alpha<\infty$.

The orders between $\pi$ and $1$ follow from $x^\mu\le x^\pi+x$.

\emph{High orders.} Let $j>1$ and take $h(t)=t^{j-2}$ in \eqref{eq:weak}. For $y\ge z$ we have $t^{j-2}\le\max(1,2^{j-2})y^{j-2}$ on $[y,2y]$ and $\int_z^{y+z}t^{j-2}\dd t\le\int_0^{2y}t^{j-2}\dd t=(2y)^{j-1}/(j-1)$. The bracket is therefore at most $C_jy^{j-1}z$ with $C_j$ depending only on $j$. Also $K(y,z)\le2y^\beta z^\alpha$ for $y\ge z$, because $y^\alpha z^\beta=y^\beta z^\alpha(z/y)^{\beta-\alpha}$. Hence
\[
 M_j\le2C_j\iint_{y\ge z}y^{j-1+\beta}z^{1+\alpha}\varphi(y)\varphi(z)\dd y\dd z,\qquad
 M_j\le\begin{cases}2C_jM_{1+\alpha}M_{j-1+\beta},&\alpha\le0,\\ 2C_jM_1M_{j-1+\beta+\alpha},&\alpha>0,\end{cases}
\]
where $z^\alpha\le y^\alpha$ was used in the second case. Put $\sigma=\max(\alpha,0)$ and $\theta=1-\beta-\sigma$. Then $\theta>0$: if $\alpha\le0$ this is $\beta<1$, and if $\alpha>0$ it is $\lambda<1$. The factor $M_{1+\alpha}$ is finite when $\alpha\le0$, by the first part. Suppose that $M_\mu<\infty$ for $1\le\mu\le J$, which holds for $J=1$. For $j=J+\theta$ the last moment on the right has order $j-1+\beta+\sigma=J$. So $M_{J+\theta}<\infty$, and $x^\mu\le x+x^{J+\theta}$ gives $M_\mu<\infty$ for $1\le\mu\le J+\theta$. Induction gives all orders $\mu\ge1$.

\emph{The two identities.} For $h=1$ the bracket in \eqref{eq:weak} is $2yz$. For $h(t)=t$ it is
\[
 \tfrac12y(2yz+z^2)+\tfrac12z(2yz+y^2)=\tfrac32\,yz(y+z).
\]
Inserting $K$ gives \eqref{eq:M23}.
\end{proof}

\subsection{The product identity}

For $u>0$ put
\begin{equation}\label{eq:kjD}
\begin{aligned}
 k(u)&=1-e^{-u},&\qquad j(u)&=k(u)-ue^{-u}=\int_0^ute^{-t}\dd t,\\
 k_0(u)&=\frac{k(u)}u=\int_0^1e^{-tu}\dd t,&\qquad D(u)&=\frac{j(u)}{k(u)} .
\end{aligned}
\end{equation}
The integral formula for $j$ gives $j(u)\le uk(u)$. Together with $j\le k$ this shows
\begin{equation}\label{eq:Dmin}
 0<D(u)\le\min(1,u).
\end{equation}
For a profile $\varphi$ and $s>0$ let
\begin{equation}\label{eq:ABC}
\begin{gathered}
 A(s)=\int_0^\infty k(sx)x^\beta\varphi(x)\dd x,\qquad B(s)=\int_0^\infty k(sx)x^\alpha\varphi(x)\dd x,\\
 C(s)=\int_0^\infty k(sx)\varphi(x)\dd x,
\end{gathered}
\end{equation}
and
\[
 p(s)=\frac{A(s)}s,\qquad q(s)=\frac{B(s)}s .
\]
Thus $A$ and $p$ carry the larger exponent and $B$ and $q$ the smaller one. The integrals converge because $k(sx)\le sx$ and the moments $M_{1+\beta}$, $M_{1+\alpha}$ and $M_1$ are finite. All derivatives in $s>0$ may be taken under the integral. The functions $p$ and $q$ extend continuously to $s=0$ with
\begin{equation}\label{eq:pq0}
 p(0)=M_{1+\beta},\qquad q(0)=M_{1+\alpha},
\end{equation}
by dominated convergence. They are positive and decreasing, since $k_0$ is.

\begin{proposition}\label{prop:product}
For every $s>0$,
\begin{equation}\label{eq:product}
 C(s)-sC'(s)=A(s)B(s),\qquad\text{that is,}\qquad -\Bigl(\frac{C(s)}s\Bigr)'=p(s)q(s).
\end{equation}
For $0\le\mu<1$ put $Z_\mu=\sup_{u>0}u^{-\mu}D(u)$. Then $Z_\mu\le1$. If $\beta\ge0$, then
\begin{equation}\label{eq:Zbound}
 s^{1-\beta}q(s)=s^{-\beta}B(s)\le Z_\beta ,
\end{equation}
and if $\alpha\ge0$, then also $s^{1-\alpha}p(s)=s^{-\alpha}A(s)\le Z_\alpha$.
\end{proposition}

\begin{proof}
Take $h(t)=j(st)/t^2$ in \eqref{eq:weak}. This is the derivative of $-k(st)/t$. So the bracket equals
\[
 k(sy)+k(sz)-k(s(y+z))=k(sy)k(sz).
\]
The right side of \eqref{eq:weak} is therefore $\frac12\iint K(y,z)k(sy)k(sz)\varphi(y)\varphi(z)\dd y\dd z=A(s)B(s)$. The left side is $\int j(sx)\varphi(x)\dd x=C(s)-sC'(s)$. Dividing by $s^2$ gives the second form.

By \eqref{eq:Dmin}, $u^{-\mu}D(u)\le u^{-\mu}\min(1,u)\le1$ for $0\le\mu<1$. The definition of $Z_\mu$ gives $j(sx)\le Z_\mu s^\mu x^\mu k(sx)$. We integrate against $\varphi$. For $\mu=\beta$ this yields $A(s)B(s)\le Z_\beta s^\beta A(s)$, and $A(s)>0$. For $\mu=\alpha$ it yields $A(s)B(s)\le Z_\alpha s^\alpha B(s)$, and $B(s)>0$.
\end{proof}

\subsection{Dilations and recovery of the profile}

\begin{lemma}\label{lem:dilation}
Let $\varphi$ be a profile and $\kappa>0$. Then $\varphi_\kappa(x)=\kappa^{1+\lambda}\varphi(\kappa x)$ is a profile, and its moments are $\kappa^{\lambda-\mu}M_\mu$.
\end{lemma}

\begin{proof}
The substitution $y\mapsto\kappa y$, $z\mapsto\kappa z$ shows that the right side of \eqref{eq:flux} for $\varphi_\kappa$ at $x$ is $\kappa^{2+2\lambda}\cdot\kappa^{-3-\lambda}$ times the right side for $\varphi$ at $\kappa x$. This equals $\kappa^{\lambda-1}(\kappa x)^2\varphi(\kappa x)=x^2\varphi_\kappa(x)$. The formula for the moments follows by the same substitution.
\end{proof}

\begin{lemma}\label{lem:reduction}
Suppose that one of the following two statements holds for the exponents $\alpha,\beta$.
\begin{enumerate}
\item Any two profiles with $q_1(0)=q_2(0)$ satisfy $B_1=B_2$ or $C_1=C_2$.
\item Any two profiles with $p_1(0)=p_2(0)$ satisfy $B_1=B_2$ or $C_1=C_2$.
\end{enumerate}
Then two profiles of the same mass are equal almost everywhere.
\end{lemma}

\begin{proof}
We first show that $B$ determines $\varphi$, and that $C$ does. The derivative
\[
 B'(s)=\int_0^\infty e^{-sx}x^{1+\alpha}\varphi(x)\dd x
\]
is the Laplace transform of the finite measure $x^{1+\alpha}\varphi(x)\dd x$. Suppose two such transforms agree for $s>0$. Letting $s\to0$, they agree at $s=0$ as well. Let $\nu_1,\nu_2$ be the images of the two measures under $x\mapsto e^{-x}$. The values at $s=0,1,2,\dots$ show that $\nu_1$ and $\nu_2$ give the same integral to every polynomial on $[0,1]$. By the Weierstrass theorem $\nu_1=\nu_2$, so the two measures agree. The same argument applies to $C'$ and the measure $x\varphi(x)\dd x$.

Now let $\varphi_1,\varphi_2$ be profiles of the same mass. By Lemma~\ref{lem:dilation} the dilation by $\kappa$ multiplies $q_2(0)=M_{1+\alpha}$ by $\kappa^{\beta-1}$ and $p_2(0)=M_{1+\beta}$ by $\kappa^{\alpha-1}$. Both exponents are negative, so we can choose $\kappa$ such that $\varphi_1$ and the dilated profile $\varphi_{2,\kappa}$ satisfy the normalization in (1) or in (2). By hypothesis and the first step, $\varphi_1=\varphi_{2,\kappa}$ almost everywhere. Comparing the masses gives $\kappa^{\lambda-1}=1$. Since $\lambda<1$, we get $\kappa=1$.
\end{proof}

We prove (2) for $\alpha=\beta>0$ in Section~\ref{sec:product}. For $\alpha\le0$ we prove (1) if $\beta-\alpha\le1/2$, in Section~\ref{sec:small}, and (2) if $\beta-\alpha>1/2$, in Sections~\ref{sec:ratio} to~\ref{sec:scalar}. For $0<\alpha<\beta$ we do not compare two profiles directly. There we use the continuation argument of Section~\ref{sec:continuation}.
\section{Recovery from the product}\label{sec:expansion}

The product identity gives the function $pq$ as a linear transform of the profile. We now recover $p$ and $q$ themselves from $pq$. In the variable $\log s$ this operation is a sum of a primitive and of exponential averages with explicit coefficients. The formula is linear. It holds for signed densities, and we use it in two ways. In Sections~\ref{sec:product} to~\ref{sec:scalar} it is applied to the difference of two profiles. For two positive exponents it is applied to a solution of the linearized equation.

\subsection{The formula}

We write $x=\log s$ and $\dd x=ds/s$. Functions of $s$ are evaluated at $s=e^x$, and a dot denotes $d/dx$. For $\rho\ge0$ define the averages over the past and over the future
\[
 L_\rho g(x)=\int_0^\infty e^{-\rho y}g(x-y)\dd y,\qquad R_\rho g(x)=\int_0^\infty e^{-\rho y}g(x+y)\dd y .
\]
For $-1<\mu<1$ and $j\ge0$ let
\begin{equation}\label{eq:hj}
 b_j(\mu)=\prod_{i=1}^j\frac{i-1+\mu}i,\qquad h_j(\mu)=(1-\mu)\Bigl(1+\frac\mu{j+1}\Bigr)b_j(\mu).
\end{equation}
So $b_0=1$. For $j\ge1$ the factor $i=1$ has the sign of $\mu$ and the others are positive. Hence $b_j(\mu)$ and $h_j(\mu)$ have the sign of $\mu$.

\begin{proposition}\label{prop:recovery}
Let $-1<\mu<1$, and let $\xi$ be a real measurable function on $(0,\infty)$ with $\int_0^\infty t^{1+\mu}|\xi(t)|\dd t<\infty$. Put
\[
 V(s)=\frac1{s^2}\int_0^\infty j(st)\xi(t)\dd t,\qquad E(s)=\frac1s\int_0^\infty k(st)t^\mu\xi(t)\dd t,\qquad U(s)=s^{1-\mu}V(s).
\]
Then $U$ is bounded and integrable in the variable $x$, and
\begin{equation}\label{eq:recovery}
 \Gamma(2-\mu)E=\mu L_1U+(1-\mu^2)R_0U+\sum_{j\ge1}h_j(\mu)R_jU .
\end{equation}
The series converges absolutely, and $\sum_{j\ge1}|h_j(\mu)|/j<\infty$. Moreover
\begin{equation}\label{eq:recovery-mass}
 \int_{-\infty}^\infty U\dd x=\frac{\Gamma(1-\mu)}{1+\mu}\int_0^\infty t^{1+\mu}\xi(t)\dd t .
\end{equation}
\end{proposition}

Every exponential average enters \eqref{eq:recovery} with a coefficient of the sign of $\mu$. The primitive $R_0$ has a constant kernel. It will be handled by integration by parts.

\begin{proof}
\emph{Step 1: a formula in $s$.} We have $U(s)=\int t^{1+\mu}\,(st)^{-1-\mu}j(st)\,\xi(t)\dd t$, and $u^{-1-\mu}j(u)$ is bounded. So $U$ is bounded. From \eqref{eq:kjD},
\[
 j(u)=u^2\int_0^1re^{-ur}\dd r,\qquad k(u)=u\int_0^1e^{-ur}\dd r .
\]
Let
\[
 I(s)=\frac1{\Gamma(1-\mu)}\int_s^\infty(\sigma-s)^{-\mu}V(\sigma)\dd\sigma .
\]
Since $\int_s^\infty(\sigma-s)^{-\mu}e^{-\sigma tr}\dd\sigma=\Gamma(1-\mu)(tr)^{\mu-1}e^{-str}$, Fubini's theorem gives
\[
 I(s)=\int_0^\infty t^{1+\mu}\xi(t)\int_0^1r^\mu e^{-str}\dd r\dd t,\qquad s\ge0 .
\]
The application of the theorem is justified by the same computation with $|\xi|$. For $s=0$ the left side is $\Gamma(1-\mu)^{-1}\int_0^\infty\sigma^{-\mu}V\dd\sigma=\Gamma(1-\mu)^{-1}\int U\dd x$. This proves \eqref{eq:recovery-mass} and the integrability of $U$. Next, $L_1I(s)=\int_0^1I(sy)\dd y$, and the substitution $r'=ry$ gives
\[
 \mu L_1I(s)=\int_0^\infty t^{1+\mu}\xi(t)\int_0^1e^{-str'}\Bigl(\mu\int_{r'}^1r^{\mu-1}\dd r\Bigr)\dd r'\dd t .
\]
The inner bracket is $1-r'^\mu$. Hence
\begin{equation}\label{eq:Iform}
 E=(1+\mu L_1)I .
\end{equation}

\emph{Step 2: exponential kernels.} In the definition of $I$ substitute $\sigma=se^y$. Then $\sigma-s=se^y(1-e^{-y})$ and $V(se^y)=(se^y)^{\mu-1}U(x+y)$. All powers of $se^y$ cancel, and
\[
 \Gamma(2-\mu)I=(1-\mu)\int_0^\infty(1-e^{-y})^{-\mu}U(x+y)\dd y .
\]
The binomial series is $(1-e^{-y})^{-\mu}=\sum_{j\ge0}b_j(\mu)e^{-jy}$. The terms with $j\ge1$ have one sign, and $(1-e^{-y})^{-\mu}-1$ is $O(1+y^{-\mu})$ at zero and $O(e^{-y})$ at infinity. Integration gives $\sum_{j\ge1}|b_j(\mu)|/j<\infty$, and therefore $\sum_{j\ge1}|h_j(\mu)|/j<\infty$. Since $U$ is bounded and integrable,
\[
 \Gamma(2-\mu)I=(1-\mu)\sum_{j\ge0}b_j(\mu)R_jU
\]
with absolute convergence.

\emph{Step 3: composition with $L_1$.} For $j\ge0$ we have
\begin{equation}\label{eq:LR}
 L_1R_j=\frac{L_1+R_j}{1+j}.
\end{equation}
Indeed $L_1R_jg(x)$ is the integral of $e^{-t-jy}g(x-t+y)$ over $t,y>0$. The coefficient of $g(x+z)$ is $\int_{\max(0,-z)}^\infty e^{-t-j(t+z)}\dd t$. This equals $e^{-jz}/(1+j)$ for $z\ge0$ and $e^z/(1+j)$ for $z<0$. We apply $1+\mu L_1$ to the series of Step 2. The coefficient of $R_j$ becomes $(1-\mu)b_j(\mu)(1+\frac\mu{j+1})$, which is $1-\mu^2$ for $j=0$ and $h_j(\mu)$ for $j\ge1$. The coefficient of $L_1$ is
\[
 \mu(1-\mu)\sum_{j\ge0}\frac{b_j(\mu)}{j+1}=\mu(1-\mu)\int_0^1(1-z)^{-\mu}\dd z=\mu .
\]
With \eqref{eq:Iform} this is \eqref{eq:recovery}.
\end{proof}

\subsection{Two profiles}\label{subsec:setting}

We apply the formula to the difference of two profiles. In this subsection one of the following holds:
\begin{equation}\label{eq:cases}
 \text{either}\quad \alpha=\beta=a\ \text{ with }0<a<\tfrac12,\qquad\text{or}\quad -1<\alpha\le0,\ \beta<1,\ \delta=\beta-\alpha>\tfrac12 .
\end{equation}
Let $\varphi_1,\varphi_2$ be two profiles with
\begin{equation}\label{eq:norm}
 p_1(0)=p_2(0)=1 .
\end{equation}
Put
\begin{equation}\label{eq:vef}
 v=p_1q_1-p_2q_2,\qquad e=p_1-p_2,\qquad f=q_1-q_2 .
\end{equation}
For $\mu\in\{\alpha,\beta\}$ let $E_\beta=e$, $E_\alpha=f$ and
\[
 U_\mu=s^{1-\mu}v,\qquad U=U_\beta,\qquad \mathcal P(x)=\int_{-\infty}^xU(y)\dd y .
\]

\begin{lemma}\label{lem:decay}
For $\mu\in\{\alpha,\beta\}$ the functions $U_\mu$ and $\dot U_\mu$ decay exponentially as $x\to\pm\infty$. As $s\to0$ they are $O(s^{1-\mu})$. As $s\to\infty$ they are $O(s^{-1-\mu})$ if $\alpha<0$, $O(s^{\beta-1-\mu})$ if $\alpha=0$, and $O(s^{a-1})$ if $\alpha=\beta=a$.
\end{lemma}

\begin{proof}
The functions $p_i$ and $q_i$ are bounded, which gives the bound for $U_\mu$ at zero. At infinity $p_iq_i=A_iB_i/s^2$. If $\alpha<0$, then $A_i$ and $B_i$ are bounded, because $M_\alpha$ and $M_\beta$ are finite. If $\alpha=0$, then $A_i$ is bounded and $B_i\le s^\beta$ by \eqref{eq:Zbound}. If $\alpha=\beta=a$, then $A_i=B_i\le s^a$. This gives the stated bounds for $U_\mu$, and the exponents are negative in each case. The inequality $ue^{-u}\le k(u)$ gives $0\le sA_i'\le A_i$ and $0\le sB_i'\le B_i$. So $|\dot p_i|\le p_i$ and $|\dot q_i|\le q_i$, and $\dot U_\mu$ satisfies the same bounds.
\end{proof}

\begin{corollary}\label{prop:expansion}
For $\mu\in\{\alpha,\beta\}$,
\begin{equation}\label{eq:expansion}
 \Gamma(2-\mu)E_\mu=\mu L_1U_\mu+(1-\mu^2)R_0U_\mu+\sum_{j\ge1}h_j(\mu)R_jU_\mu .
\end{equation}
Moreover $\int U\dd x=0$, so that $R_0U=-\mathcal P$, and $\mathcal P$ decays exponentially as $x\to\pm\infty$ with the bounds of Lemma~\ref{lem:decay} for $U$.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:recovery} to $\xi=\varphi_1-\varphi_2$. The moments of order $1+\mu$ are finite by Lemma~\ref{lem:moments}. By Proposition~\ref{prop:product} the function $V$ is $p_1q_1-p_2q_2=v$, and $E$ is $E_\mu$. This is \eqref{eq:expansion}. For $\mu=\beta$ the right side of \eqref{eq:recovery-mass} is a multiple of $p_1(0)-p_2(0)=0$.
\end{proof}

\subsection{The sum of the coefficients}

For $\beta\ge0$ we need the sum of the coefficients at $\mu=\beta$, weighted by the norms of the averages. Put
\[
 K_0(\beta)=\beta+\sum_{j\ge1}\frac{h_j(\beta)}j .
\]

\begin{lemma}\label{lem:K0}
For $0\le\beta<1$,
\begin{equation}\label{eq:K0}
 K_0(\beta)\le K_1(\beta):=2-(1-\beta)^2\,\frac{6+2\beta}{3-\beta}\le2-2(1-\beta)^2 .
\end{equation}
\end{lemma}

\begin{proof}
Write $n=1-\beta$ and $b_j=b_j(\beta)$. Since $\frac1{j(j+1)}=\frac1j-\frac1{j+1}$,
\[
 \frac{h_j(\beta)}j=n\,b_j\Bigl[\frac{1+\beta}j-\frac\beta{j+1}\Bigr].
\]
The two sums are
\[
 \sum_{j\ge1}\frac{b_j}{j+1}=\int_0^1\bigl[(1-z)^{-\beta}-1\bigr]\dd z=\frac1n-1=\frac\beta n
\]
and, with $t=1-z$,
\[
 \sum_{j\ge1}\frac{b_j}j=\int_0^1\frac{t^{-\beta}-1}{1-t}\dd t=\sum_{j\ge0}\Bigl(\frac1{j+n}-\frac1{j+1}\Bigr)=\frac1n-nS,\qquad S=\sum_{j\ge1}\frac1{j(j+n)} .
\]
Hence
\[
 K_0(\beta)=\beta+(1+\beta)(1-n^2S)-\beta^2=2-n^2\bigl(1+(1+\beta)S\bigr),
\]
where we used $1+2\beta-\beta^2=2-n^2$. To bound $S$ from below write
\[
 S=\sum_{j\ge1}\frac1{j(j+1)}\cdot\frac1{1-\beta/(j+1)} .
\]
The weights $1/(j(j+1))$ have sum $1$. By Jensen's inequality $S\ge1/(1-\beta S')$ with $S'=\sum_{j\ge1}1/(j(j+1)^2)$. The first four terms of $S'$ are $\frac14+\frac1{18}+\frac1{48}+\frac1{100}>\frac13$. So $S\ge3/(3-\beta)$, and $1+(1+\beta)S\ge(6+2\beta)/(3-\beta)\ge2$.
\end{proof}
\section{The product kernel}\label{sec:product}

In this section we treat the diagonal $\alpha=\beta$. The result is used twice. It is a part of Theorem~\ref{thm:main}, and it is the starting point of the continuation argument for $0<\alpha<\beta$.

\begin{proposition}\label{thm:product}
Let $0<a<\frac12$ and $\alpha=\beta=a$. Then two profiles of the same mass are equal almost everywhere.
\end{proposition}

\begin{proof}
We use the notation of Subsection~\ref{subsec:setting}. Here $p_i=q_i$. By Lemma~\ref{lem:reduction} it suffices to show that \eqref{eq:norm} implies $p_1=p_2$. Put $n=1-a$, $c=1-a^2$ and $\Gamma_a=\Gamma(2-a)$. We have $v=p_1^2-p_2^2$, so
\[
 U=s^n(p_1+p_2)e .
\]
All $h_j(a)$ are positive. Let
\[
 g(w)=\sum_{j\ge1}h_j(a)e^{-jw},\qquad w>0 .
\]
This function is positive and decreasing, and $\int_0^\infty g\dd w=K_0(a)-a$. From \eqref{eq:hj},
\[
 g(w)=(1-a)\bigl[(1-e^{-w})^{-a}-1\bigr]+(1-a)a\sum_{j\ge1}\frac{b_j(a)}{j+1}e^{-jw},
\]
and the last sum is bounded. So $g(w)=O(w^{-a})$ as $w\to0$, and $g(w)=O(e^{-w})$ as $w\to\infty$. With $Y=L_1U$ the expansion \eqref{eq:expansion} reads
\begin{equation}\label{eq:diagexp}
 \Gamma_ae(x)=aY(x)-c\,\mathcal P(x)+\int_0^\infty g(w)U(x+w)\dd w .
\end{equation}

We test this identity with $U$ in the combination $\dot e+\frac n2e$. On the one hand,
\[
 U\dot e+\frac n2Ue=\frac12\frac d{dx}\bigl[s^n(p_1+p_2)e^2\bigr]-\frac12s^n(\dot p_1+\dot p_2)e^2 .
\]
The function in the brackets tends to $0$ at both ends, because $n>0$ and $p_i=O(s^{a-1})$ at infinity. The functions $p_i$ are decreasing. Hence
\begin{equation}\label{eq:diagpos}
 \int U\Bigl(\dot e+\frac n2e\Bigr)\dd x=-\frac12\int s^n(\dot p_1+\dot p_2)e^2\dd x\ge0 .
\end{equation}

On the other hand we insert \eqref{eq:diagexp}. Since $U$ and $\dot U$ decay exponentially and $g$ is integrable, we may differentiate under the integral. We consider the three terms in turn.

\emph{The past.} We have $\dot Y=U-Y$. Hence $\int UY=\int(Y+\dot Y)Y=\int Y^2$ and $\int U\dot Y=\int U^2-\int Y^2$. The contribution is
\[
 a\int U^2-a\Bigl(1-\frac n2\Bigr)\int Y^2\le a\int U^2 .
\]

\emph{The primitive.} Since $\dot{\mathcal P}=U$ and $\int U\mathcal P=0$, the contribution is $-c\int U^2$.

\emph{The future.} Let $\mathcal C(w)=\int U(x)U(x+w)\dd x$. Then $\mathcal C(w)\le\mathcal C(0)=\int U^2$, and $\mathcal C$ has the bounded derivative $\mathcal C'(w)=\int U(x)\dot U(x+w)\dd x$. Integration by parts gives
\[
 \int_0^\infty g(w)\,\mathcal C'(w)\dd w=\int_0^\infty\bigl(\mathcal C(w)-\mathcal C(0)\bigr)\bigl(-g'(w)\bigr)\dd w\le0 .
\]
The boundary terms vanish: near $0$ we have $g(w)(\mathcal C(w)-\mathcal C(0))=O(w^{1-a})$, and at infinity $g\to0$. The undifferentiated part contributes
\[
 \frac n2\int_0^\infty g(w)\,\mathcal C(w)\dd w\le\frac n2\bigl(K_0(a)-a\bigr)\int U^2 .
\]

Together with \eqref{eq:diagpos} we obtain
\[
 0\le\Bigl[a-c+\frac n2\bigl(K_0(a)-a\bigr)\Bigr]\int U^2\dd x .
\]
By \eqref{eq:K0}, $K_0(a)\le2-2(1-a)^2=4a-2a^2$. The bracket is therefore at most
\[
 a-1+a^2+\tfrac12(1-a)(3a-2a^2)=-1+\tfrac52a-\tfrac32a^2+a^3 .
\]
This polynomial has the derivative $\frac52-3a+3a^2>0$ and vanishes at $a=\frac12$. So it is negative for $0<a<\frac12$. Hence $U=0$. Since $p_1+p_2>0$, we get $e=0$, that is, $p_1=p_2$ and $B_1=B_2$.
\end{proof}
\section{The case $\beta-\alpha\le 1/2$}\label{sec:small}

In this and the following three sections the smaller exponent is not positive. Throughout this section $-1<\alpha\le0$, $\alpha\le\beta<1$ and
\[
 \delta=\beta-\alpha\in[0,\tfrac12].
\]
We prove the following statement. By Lemma~\ref{lem:reduction} it gives uniqueness for these exponents.

\begin{proposition}\label{prop:small}
Let $\varphi_1,\varphi_2$ be profiles with $q_1(0)=q_2(0)$. Then $B_1=B_2$.
\end{proposition}

The idea is to write $A$ and $C$ as fractional operators applied to $B$. Then \eqref{eq:product} becomes a quadratic equation for the single function $B$. We subtract the equations of two profiles and test the difference against a power weight. One side of the resulting identity is nonpositive and the other is positive unless the two functions agree.

\subsection{Two fractional operators}

For $0<r<1$ let $c_r=r/\Gamma(1-r)$ and
\begin{equation}\label{eq:Tr}
 T_rF(s)=c_r\int_0^\infty\bigl[F(s)+F(t)-F(s+t)\bigr]t^{-1-r}\dd t .
\end{equation}
Let $T_0F=F$. For $F(s)=k(sx)$ the bracket equals $k(sx)k(tx)$. Integration by parts gives $\int_0^\infty k(u)u^{-1-r}\dd u=\Gamma(1-r)/r=1/c_r$. Hence $T_r$ maps $k(sx)$ to $x^rk(sx)$. By Tonelli's theorem,
\begin{equation}\label{eq:ACfromB}
 A=T_\delta B,\qquad C=T_{-\alpha}B .
\end{equation}
With $J=(1-s\frac{d}{ds})T_{-\alpha}$ the identity \eqref{eq:product} reads
\begin{equation}\label{eq:JB}
 JB=B\,T_\delta B .
\end{equation}

If $\alpha=0$, then $JF=F-sF'$. If $\alpha<0$, we use for $J$ the formula
\begin{equation}\label{eq:J}
 JF(s)=c_{-\alpha}\int_0^\infty\bigl[F(s)-sF'(s)+F(t)-F(s+t)+sF'(s+t)\bigr]t^{\alpha-1}\dd t .
\end{equation}
For $F=B$ it follows from \eqref{eq:Tr} by differentiation under the integral, because $B'$ and $B''$ are bounded. For $1\le m<2$ let $\mathcal G_m$ be the space of functions $F\in C^2(0,\infty)$ with $F(t)=O(t)$ as $t\to0$ and $F^{(i)}(t)=O(t^{m-i})$ as $t\to\infty$ for $i=0,1,2$. We take \eqref{eq:J} as the definition of $JF$ for $F\in\mathcal G_m$. The integral converges absolutely. Near $t=0$ the bracket equals
\[
 F(t)-\bigl[F(s+t)-F(s)\bigr]+s\bigl[F'(s+t)-F'(s)\bigr]=O(t),
\]
and $t^\alpha$ is integrable at $0$. As $t\to\infty$, Taylor's formula at the point $s+t$ gives $F(t)-F(s+t)+sF'(s+t)=O(t^{m-2})$. So the bracket is bounded, and $t^{\alpha-1}$ is integrable at infinity since $\alpha<0$.

\begin{lemma}\label{lem:zero}
Let $F\in\mathcal G_m$ with $1\le m<2$, $F\ge0$ and $F(s)=0$ for some $s>0$. Then $JF(s)\ge0$.
\end{lemma}

\begin{proof}
The function $F$ has a minimum at $s$, so $F'(s)=0$. If $\alpha=0$, then $JF(s)=0$. Let $\alpha<0$. For $R>s$ we integrate the last term of \eqref{eq:J} by parts on $(0,R)$. The boundary term at $0$ vanishes, because $F(s+t)=O(t^2)$. We obtain
\[
 \int_0^RsF'(s+t)t^{\alpha-1}\dd t=sF(s+R)R^{\alpha-1}+(1-\alpha)s\int_0^RF(s+t)t^{\alpha-2}\dd t .
\]
Shifting the variable in the terms with $F(s+t)$ gives
\begin{multline*}
 \int_0^R\bigl[F(t)-F(s+t)+sF'(s+t)\bigr]t^{\alpha-1}\dd t\\
 =\int_0^{R+s}F(t)\omega(t)\dd t+sF(s+R)R^{\alpha-1}-\int_R^{R+s}F(t)t^{\alpha-1}\dd t,
\end{multline*}
where
\[
 \omega(t)=t^{\alpha-1}+\one_{t>s}\bigl[(1-\alpha)s(t-s)^{\alpha-2}-(t-s)^{\alpha-1}\bigr].
\]
The function $x\mapsto x^{\alpha-1}$ is convex. Its value at $t$ is at least the value at $t$ of its tangent at $t-s$, which is $(t-s)^{\alpha-1}-(1-\alpha)s(t-s)^{\alpha-2}$. Hence $\omega\ge0$. On $[R,R+s]$ we have $F(t)-F(s+R)=O(R^{m-1})$ and $t^{\alpha-1}-R^{\alpha-1}=O(R^{\alpha-2})$. The last two terms therefore differ by $O(R^{m+\alpha-2})$, which tends to $0$ as $R\to\infty$. So $JF(s)\ge0$.
\end{proof}

We also need $T_r$ on the functions $m_u(s)=\min(s,u)$, $u>0$. For $0\le r<1$,
\begin{equation}\label{eq:Tmin}
 \Gamma(2-r)T_rm_u(s)=u^{1-r}-(u-s)_+^{1-r}.
\end{equation}
This is clear for $r=0$. For $r>0$ the bracket in \eqref{eq:Tr} equals $\int_0^s\one_{w<u<w+t}\dd w$. Integrating first in $t$ gives $c_r(u-w)^{-r}/r=(u-w)^{-r}/\Gamma(1-r)$ for $w<u$. Integration over $0<w<\min(s,u)$ gives \eqref{eq:Tmin}. The functions $m_u$ are relevant because
$k(sx)=\int_0^\infty m_u(s)\,x^2e^{-ux}\dd u$. Hence
\begin{equation}\label{eq:mixture}
 B(s)=\int_0^\infty m_u(s)\varrho(u)\dd u,\qquad \varrho(u)=\int_0^\infty x^{2+\alpha}e^{-ux}\varphi(x)\dd x>0 .
\end{equation}
In particular $B$ is concave with $B(0)=0$.

\subsection{The test}

Let $\varphi_1,\varphi_2$ be as in Proposition~\ref{prop:small}. Write
\[
 F=B_1-B_2=sU,\qquad \bar A=\tfrac12(A_1+A_2),\qquad\bar B=\tfrac12(B_1+B_2).
\]
Since $A_1-A_2=T_\delta F$, the difference of the equations \eqref{eq:JB} is
\begin{equation}\label{eq:difference}
 JF=\bar AF+\bar B\,T_\delta F .
\end{equation}
Put $x=\log s$ and $\dd x=ds/s$. We multiply \eqref{eq:difference} by $s^{-1-\delta}U$ and integrate:
\begin{equation}\label{eq:test}
 \int s^{-1-\delta}U\,JF\dd x=\int s^{-1-\delta}U\bigl(\bar AF+\bar B\,T_\delta F\bigr)\dd x .
\end{equation}
Here and below, integrals in $\dd x$ are over $\R$, and functions of $s$ are evaluated at $s=e^x$.

We record the size of $F$. For $i=0,1,2$,
\begin{equation}\label{eq:Fsize}
 s^iF^{(i)}(s)=O(s^2)\quad(s\to0),\qquad s^iF^{(i)}(s)=O(s^\delta)\quad(s\to\infty).
\end{equation}
At zero this follows from Taylor's formula, since $F'(0)=q_1(0)-q_2(0)=0$ and $F''$ is bounded. For large $s$ we use $u^ie^{-u}\le c_ik(u)$ for $i=1,2$ with constants $c_i$. This gives $|s^iB_\nu^{(i)}|\le c_iB_\nu$ for the two profiles $\nu=1,2$. If $\alpha<0$, then $B_\nu\le M_\alpha(\varphi_\nu)<\infty$. If $\alpha=0$, then $\delta=\beta$ and $B_\nu\le s^\delta$ by \eqref{eq:Zbound}. The functions $\bar A$ are bounded, because $M_\beta<\infty$, and $\bar B=O(s^\delta)$ at infinity in both cases. At zero $\bar A,\bar B,T_\delta F=O(s)$ and $U=O(s)$. At infinity $U=O(s^{\delta-1})$ and $T_\delta F=O(1)$. Hence both sides of \eqref{eq:test} converge absolutely.

\subsection{The left side is nonpositive}

Put
\[
 m=1+\frac{\delta-\alpha}2,\qquad H=s^{-m}F .
\]
Since $0\le\delta\le1/2$ and $0\le-\alpha<1$, we have $1\le m<7/4$. Moreover $m-\delta=1-\beta/2>0$. By \eqref{eq:Fsize}, $H$ and its first two derivatives in $x$ decay exponentially as $x\to\pm\infty$. The definition of $m$ gives
\[
 s^{-1-\delta}U=s^{-2-\delta}F=s^{-\alpha-m}H .
\]

\begin{lemma}\label{lem:left}
We have $\int s^{-\alpha-m}H\,JF\dd x\le0$.
\end{lemma}

\begin{proof}
A dot denotes $d/dx$. If $\alpha=0$, then $JF=F-sF'=s^m\bigl((1-m)H-\dot H\bigr)$. The integral equals $(1-m)\int H^2\dd x\le0$.

Let $\alpha<0$ and fix $s>0$. The function $t\mapsto t^m(H(t)-H(s))^2$ is nonnegative and vanishes at $t=s$. It is a combination of $t^mH(t)^2$, $t^mH(t)=F(t)$ and $t^m$, which all lie in $\mathcal G_m$. Lemma~\ref{lem:zero} and the linearity of $J$ give
\[
 2H(s)\,JF(s)\le J(t^mH^2)(s)+H(s)^2J(t^m)(s).
\]
We multiply by $s^{-\alpha-m}$ and integrate. We claim that both terms on the right give the same number, namely $\gamma_0\int H^2\dd x$ with
\begin{equation}\label{eq:chi}
 \gamma_0=c_{-\alpha}\int_0^\infty\chi(u)u^{\alpha-1}\dd u,\qquad \chi(u)=1-m+u^m-(1+u)^m+m(1+u)^{m-1}.
\end{equation}
For the second term, the substitution $t=su$ in \eqref{eq:J} gives $J(t^m)(s)=\gamma_0s^{m+\alpha}$. For the first term let $g(t)=t^mH(t)^2$. The same substitution gives
\[
 s^{-\alpha-m}Jg(s)=c_{-\alpha}\int_0^\infty s^{-m}\bigl[g(s)-sg'(s)+g(su)-g(s(1+u))+sg'(s(1+u))\bigr]u^{\alpha-1}\dd u .
\]
Here $s^{-m}g(sw)=w^mH(sw)^2$ and $s^{1-m}g'(sw)=w^{m-1}\bigl(mH^2+(H^2)^{\cdot}\bigr)(sw)$. For fixed $w$ their integrals in $\dd x$ are $w^m\int H^2\dd x$ and $mw^{m-1}\int H^2\dd x$. If the order of integration may be exchanged, we obtain $\gamma_0\int H^2\dd x$.

To justify the exchange we use that $\|s^{i-m}g^{(i)}(sw)\|_{L^1(dx)}=O(w^{m-i})$ for $i=0,1,2$. For $u\le1$ the bracket equals
\[
 g(su)-\bigl[g(s(1+u))-g(s)\bigr]+s\bigl[g'(s(1+u))-g'(s)\bigr].
\]
After multiplication by $s^{-m}$ its norm is $O(u^m+u)$. For $u\ge1$ we use
\[
 g(su)-g(s(1+u))+sg'(s(1+u))=\int_u^{1+u}(w-u)s^2g''(sw)\dd w,
\]
and the norm is $O(1+u^{m-2})=O(1)$. Since $-1<\alpha<0$, both bounds are integrable against $u^{\alpha-1}\dd u$ on their ranges.

It remains to see that $\gamma_0\le0$. We have $\chi(0)=0$ and
\[
 \chi'(u)=m\bigl[u^{m-1}-(1+u)^{m-1}+(m-1)(1+u)^{m-2}\bigr]\le0,
\]
because the function $x\mapsto x^{m-1}$ is concave and lies below its tangent at $1+u$. So $\chi\le0$ and $\gamma_0\le0$. Altogether $2\int s^{-\alpha-m}H\,JF\dd x\le2\gamma_0\int H^2\dd x\le0$.
\end{proof}

\subsection{The right side is positive}

If $\delta=0$, then $T_\delta F=F$ and $A_\nu=B_\nu$. The right side of \eqref{eq:test} is $\int(\bar A+\bar B)U^2\dd x$. By Lemma~\ref{lem:left} it is nonpositive, so $U=0$ and $B_1=B_2$. From now on $0<\delta\le1/2$. Put
\[
 N=s^{-2\delta}\bar B,\qquad \mathcal TU=s^{\delta-1}T_\delta(sU).
\]
Then the right side of \eqref{eq:test} equals
\begin{equation}\label{eq:rhs}
 \int\bigl(s^{-\delta}\bar A\,U^2+N\,U\,\mathcal TU\bigr)\dd x .
\end{equation}

\emph{A two-sided form of $\mathcal T$.} For $v>0$ write $U_\pm(s)=U(se^{\pm v})$, and similarly $N_\pm$. We claim that
\begin{equation}\label{eq:Tshift}
 \mathcal TU=c_\delta\int_0^\infty\bigl[P(v)(U_--U)-Q(v)(U_+-U)\bigr]\dd v,
\end{equation}
with the positive kernels
\[
 P(v)=e^{-(1-\delta)v},\qquad Q(v)=e^{(1-\delta)v}\bigl[(1-e^{-v})^{-1-\delta}-1\bigr].
\]
With $t=su$ in \eqref{eq:Tr},
\[
 \mathcal TU(s)=c_\delta\int_0^\infty\Bigl\{u\bigl[U(su)-U(s)\bigr]-(1+u)\bigl[U(s(1+u))-U(s)\bigr]\Bigr\}u^{-1-\delta}\dd u .
\]
Cut the integral at a large $R$ and replace $1+u$ by $u$ in the second term. The two terms are then integrated over $(0,R)$ and $(1,R+1)$. The contribution of $(R,R+1)$ is $O(R^{-\delta})$, since $U$ is bounded. Letting $R\to\infty$ gives
\[
 \frac{\mathcal TU(s)}{c_\delta}=\int_0^1u^{-\delta}\bigl[U(su)-U(s)\bigr]\dd u-\int_1^\infty u\bigl[(u-1)^{-1-\delta}-u^{-1-\delta}\bigr]\bigl[U(su)-U(s)\bigr]\dd u .
\]
The substitutions $u=e^{-v}$ and $u=e^v$ give \eqref{eq:Tshift}.

\emph{The adjoint acting on $N$.} We next prove
\begin{equation}\label{eq:adjoint}
\begin{gathered}
 2\int NU\,\mathcal TU\dd x\ge\int U^2\,\mathcal T^*N\dd x,\\
 \mathcal T^*N=c_\delta\int_0^\infty\bigl[P(v)(N_+-N)-Q(v)(N_--N)\bigr]\dd v .
\end{gathered}
\end{equation}
We use $2U(U_\pm-U)=U_\pm^2-U^2-(U_\pm-U)^2$ in \eqref{eq:Tshift} and shift the variable $x$ in each term. Then
\begin{align*}
 \int N(U_-^2-U^2)\dd x&=\int U^2(N_+-N)\dd x, & \int N(U_+^2-U^2)\dd x&=\int U^2(N_--N)\dd x,\\
 \int N(U_--U)^2\dd x&=\int N_+(U_+-U)^2\dd x .
\end{align*}
So the difference of the two sides of \eqref{eq:adjoint} is
\[
 c_\delta\int_0^\infty\!\!\int(NQ-N_+P)(U_+-U)^2\dd x\dd v .
\]
This is nonnegative. Indeed $\bar B$ is concave with $\bar B(0)=0$, so $\bar B(se^v)\le e^v\bar B(s)$ and $N_+/N\le e^{(1-2\delta)v}$. On the other hand $(1-z)^{-1-\delta}\ge1+(1+\delta)z$ with $z=e^{-v}$ gives
\[
 \frac{Q(v)}{P(v)}=e^{2(1-\delta)v}\bigl[(1-e^{-v})^{-1-\delta}-1\bigr]\ge(1+\delta)e^{(1-2\delta)v}.
\]

These manipulations are justified as follows. The function $N$ is bounded, because $N=O(s^{1-2\delta})$ at zero with $\delta\le1/2$ and $N=O(s^{-\delta})$ at infinity. Also $sN'=-2\delta N+s^{1-2\delta}\bar B'$ is bounded, since $0\le s\bar B'\le\bar B$. So $N_\pm-N=O(\min(v,1))$ uniformly in $s$. By \eqref{eq:Fsize}, $U$ and $\dot U$ lie in $L^2(dx)$. Hence $\|U_\pm-U\|_2$ and, by the Cauchy--Schwarz inequality, $\|U_\pm^2-U^2\|_1$ are $O(\min(v,1))$. The kernel $P$ is integrable, and $Q$ is $O(v^{-1-\delta})$ at zero and $O(e^{-\delta v})$ at infinity. So $\min(v,1)(P+Q)$ is integrable, and Fubini's theorem applies.

\emph{A lower bound for $\mathcal T^*N$.} For $u=e^{\pm v}$ write
\[
 N(su)-N(s)=N(s)\bigl(u^{1-2\delta}-1\bigr)+s^{-2\delta}u^{1-2\delta}\Bigl[\frac{\bar B(su)}u-\bar B(s)\Bigr].
\]
We insert this into $\mathcal T^*N$. The first term contributes $N(s)\Pi$ with
\[
 \Pi=c_\delta\int_0^\infty\bigl[P(v)(e^{(1-2\delta)v}-1)-Q(v)(e^{-(1-2\delta)v}-1)\bigr]\dd v .
\]
This is the right side of \eqref{eq:Tshift} at $s=1$ for the function $s^{2\delta-1}$ in place of $U$. The change of variables that led to \eqref{eq:Tshift} applies to this function too, since it is bounded at infinity and the integrals converge at $u=0$. Hence
\[
 \Pi=T_\delta(s^{2\delta})(1)=c_\delta\int_0^\infty\bigl[1+t^{2\delta}-(1+t)^{2\delta}\bigr]t^{-1-\delta}\dd t\ge0,
\]
because $t^{2\delta}$ is subadditive for $2\delta\le1$. The second term contributes $-s^{-2\delta}\mathcal L\bar B(s)$, where
\begin{equation}\label{eq:L}
 \frac{\mathcal LB(s)}{c_\delta}=\int_1^\infty\Bigl[B(s)-\frac{B(su)}u\Bigr]u^{-1-\delta}\dd u+\int_0^1\Bigl[\frac{B(su)}u-B(s)\Bigr]\bigl[(1-u)^{-1-\delta}-1\bigr]u^{-1-\delta}\dd u .
\end{equation}
The powers of $u$ arise from $P(v)e^{(1-2\delta)v}\dd v=u^{-1-\delta}\dd u$ for $u=e^v$ and from $Q(v)e^{-(1-2\delta)v}\dd v=[(1-u)^{-1-\delta}-1]u^{-1-\delta}\dd u$ for $u=e^{-v}$. So
\begin{equation}\label{eq:Tstar}
 \mathcal T^*N\ge-s^{-2\delta}\mathcal L\bar B .
\end{equation}

\begin{lemma}\label{lem:L}
For $0<\delta\le1/2$ and all $s>0$ we have $\mathcal L\bar B(s)<2s^\delta T_\delta\bar B(s)$.
\end{lemma}

\begin{proof}
For a concave function $B$ with $B(0)=0$ the quotient $B(su)/u$ is nonincreasing in $u$. So both integrands in \eqref{eq:L} are nonnegative. By \eqref{eq:mixture} the function $\bar B$ is a mixture of the functions $m_u$ with a positive density. By Tonelli's theorem it suffices to prove the inequality for each $m_u$. Since $m_u(s)=u\,m_1(s/u)$, both sides scale in the same way: $\mathcal Lm_u(s)=u\,\mathcal Lm_1(s/u)$ and $s^\delta T_\delta m_u(s)=u\,(s/u)^\delta T_\delta m_1(s/u)$. So we may take $B=m_1$. Put $G_\delta=\Gamma(2-\delta)$, so that $c_\delta G_\delta=\delta(1-\delta)$.

\emph{The case $s\le1$.} Only the range $u>1/s$ of the first integral contributes, and
\[
 G_\delta\mathcal Lm_1(s)=\delta(1-\delta)\int_{1/s}^\infty\Bigl(s-\frac1u\Bigr)u^{-1-\delta}\dd u=\frac{1-\delta}{1+\delta}\,s^{1+\delta}.
\]
By \eqref{eq:Tmin} and concavity, $G_\delta T_\delta m_1(s)=1-(1-s)^{1-\delta}\ge(1-\delta)s$. The inequality follows, since $1/(1+\delta)<2$.

\emph{The case $s\ge1$.} Now $G_\delta T_\delta m_1(s)=1$ by \eqref{eq:Tmin}. The first integral in \eqref{eq:L} is $\int_1^\infty(1-1/u)u^{-1-\delta}\dd u=1/(\delta(1+\delta))$. Hence
\[
 G_\delta\mathcal Lm_1(s)=\frac{1-\delta}{1+\delta}+\delta(1-\delta)\int_0^1\min\Bigl(s-1,\frac1u-1\Bigr)\bigl[(1-u)^{-1-\delta}-1\bigr]u^{-1-\delta}\dd u .
\]
The tangent of the convex function $(1-u)^{1+\delta}$ at $0$ gives $1-(1-u)^{1+\delta}\le(1+\delta)u$. So the bracket is at most $(1+\delta)u(1-u)^{-1-\delta}$. We write the minimum as $\int_1^s\one_{u<1/y}\dd y$. For $y>1$,
\[
 \int_0^{1/y}u^{-\delta}(1-u)^{-1-\delta}\dd u\le\int_0^{1/y}u^{-\delta}(1-u)^{\delta-2}\dd u=\frac{(y-1)^{\delta-1}}{1-\delta}.
\]
The inequality uses $-1-\delta\ge\delta-2$, which is $2\delta\le1$. The equality follows from the substitution $r=u/(1-u)$. Integrating over $1<y<s$ we get
\[
 G_\delta\mathcal Lm_1(s)\le\frac{1-\delta}{1+\delta}+(1+\delta)(s-1)^\delta\le\Bigl(\frac{1-\delta}{1+\delta}+1+\delta\Bigr)s^\delta<2s^\delta .
\]
The last step holds because $\frac{1-\delta}{1+\delta}+1+\delta=\frac{2+\delta+\delta^2}{1+\delta}$ and $\delta^2<\delta$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:small}]
The case $\delta=0$ was settled above. Let $\delta>0$. Recall $\bar A=T_\delta\bar B$. By \eqref{eq:adjoint} and \eqref{eq:Tstar} the expression \eqref{eq:rhs} is at least
\[
 \int s^{-2\delta}\Bigl[s^\delta T_\delta\bar B-\tfrac12\mathcal L\bar B\Bigr]U^2\dd x .
\]
The bracket is positive by Lemma~\ref{lem:L}. By \eqref{eq:test} and Lemma~\ref{lem:left} the integral is nonpositive. Since $U$ is continuous, $U=0$, and $B_1=B_2$.
\end{proof}
\section{The ratio of the two transforms}\label{sec:ratio}

For $\beta-\alpha>1/2$ the function $t^{2\delta}$ is no longer subadditive, and the argument of Section~\ref{sec:small} breaks down. We use the expansion of Section~\ref{sec:expansion} instead. In this and the next two sections $-1<\alpha\le0$, $\alpha<\beta<1$ and
\[
 \delta=\beta-\alpha>\tfrac12 .
\]
For two profiles with \eqref{eq:norm} the difference $v=p_1q_1-p_2q_2$ is a positive factor times $e+f/\sqrt{w_1w_2}$, where $w_i=q_i/p_i$. This is shown in Section~\ref{sec:energy}. We shall multiply the expansion of $e$ by $\sqrt{w_1w_2}\,U$ and that of $f$ by $U$. The term with the nonpositive exponent then carries no variable weight. For the other term we need to control how the weight $\sqrt{w_1w_2}$ varies. This section provides the bounds. They concern the logarithmic slope of $w$, the size of $q$, and the growth of $w$ from its value at $0$.

\subsection{Three random variables}

Let $\varphi$ be a profile with $p(0)=M_{1+\beta}=1$. Put
\begin{equation}\label{eq:HQw}
 H=q(0)=M_{1+\alpha},\qquad Q=\frac qH,\qquad w=\frac qp,\qquad \ell=\frac{\dot w}w .
\end{equation}
By \eqref{eq:M23}, $M_2=2H$. So we may let $X$, $Y$, $Z$ be random variables with the probability densities
\[
 \frac{x^2\varphi(x)}{2H},\qquad x^{1+\beta}\varphi(x),\qquad \frac{x^{1+\alpha}\varphi(x)}H .
\]
From \eqref{eq:ABC} and $k(sx)=sx\,k_0(sx)$,
\begin{equation}\label{eq:pQ}
 p(s)=\E k_0(sY),\qquad Q(s)=\E k_0(sZ),\qquad p_X(s):=\E k_0(sX)=\frac{M_1-C'(s)}{2Hs} .
\end{equation}
Let $D_X=-\dot p_X/p_X$, $D_Y=-\dot p/p$ and $D_Z=-\dot Q/Q$. Since $-uk_0'(u)=k_0(u)-e^{-u}=k_0(u)D(u)$, the number $D_X(s)$ is the mean of $D(sX)$ with the weight $k_0(sX)$. The same holds for $Y$ and $Z$.

\begin{lemma}\label{lem:order}
For every $s>0$,
\begin{equation}\label{eq:order}
 p_X\le p\le Q\le1,\qquad 1>D_X\ge D_Y\ge D_Z>0 .
\end{equation}
In particular $\ell=D_Y-D_Z\ge0$, and $w$ is nondecreasing with $w(0)=H$.
\end{lemma}

\begin{proof}
If $g_1$ is nondecreasing and $g_2$ is nonincreasing, then $\E[g_1(\xi)g_2(\xi)]\le\E g_1(\xi)\,\E g_2(\xi)$ for a random variable $\xi>0$. To see this, take the expectation of $(g_1(\xi)-g_1(\xi'))(g_2(\xi)-g_2(\xi'))\le0$ with an independent copy $\xi'$. The density of $Y$ is proportional to $x^\delta$ times that of $Z$, and the density of $X$ is proportional to $x^{1-\beta}$ times that of $Y$. Both powers are increasing. The function $k_0$ is decreasing, which gives $p_X\le p\le Q$. The function $D(u)=1-u/(e^u-1)$ is increasing. The same inequality with $-g_2$, applied to the measures weighted by $k_0(s\,\cdot)$, gives the order of $D_X,D_Y,D_Z$. The bounds by $0$ and $1$ follow from \eqref{eq:Dmin}. Finally $\ell=\dot q/q-\dot p/p=-D_Z+D_Y$.
\end{proof}

\subsection{The slope of the ratio}

Put
\[
 I(s)=\int_0^sp(t)Q(t)\dd t .
\]
Since $C(s)/s\to M_1$ as $s\to0$, \eqref{eq:product} gives $HI=M_1-C/s$. Also $HspQ=C/s-C'$. Adding these and using \eqref{eq:pQ},
\begin{equation}\label{eq:Isum}
 \frac{I(s)}s+p(s)Q(s)=\frac{M_1-C'(s)}{Hs}=2p_X(s) .
\end{equation}

\begin{lemma}\label{lem:I}
For every $s>0$,
\begin{align}
 \frac Is&\le p(2-Q),\label{eq:Iup}\\
 (1-D_Y)\frac Is&\ge pQ(1-D_Z),\label{eq:Ilow}\\
 D_Z&\ge\frac{1-Q}{2-Q}.\label{eq:DZlow}
\end{align}
\end{lemma}

\begin{proof}
The first bound is \eqref{eq:Isum} with $p_X\le p$. For the second we differentiate \eqref{eq:Isum} in $x=\log s$:
\[
 pQ-\frac Is-pQ(D_Y+D_Z)=-2p_XD_X=-\Bigl(\frac Is+pQ\Bigr)D_X\le-\Bigl(\frac Is+pQ\Bigr)D_Y .
\]
Rearranging gives \eqref{eq:Ilow}.

For the third let $m(s)=-Q'(s)/I'(s)$. By \eqref{eq:product},
\[
 -HQ'(s)=-\Bigl(\frac Bs\Bigr)'=\frac1{s^2}\int_0^\infty j(sx)x^\alpha\varphi(x)\dd x,\qquad HI'(s)=p(s)q(s)=\frac1{s^2}\int_0^\infty j(sx)\varphi(x)\dd x .
\]
So $m(s)$ is the mean of $x^\alpha$ with the weight $j(sx)\varphi(x)$. We claim that $m$ is nondecreasing. The function
\[
 \frac{uj'(u)}{j(u)}=\frac{u^2}{e^u-1-u}=\Bigl(\sum_{i\ge0}\frac{u^i}{(i+2)!}\Bigr)^{-1}
\]
is decreasing. So for $s<s'$ the ratio $j(s'x)/j(sx)$ is nonincreasing in $x$. Passing from $s$ to $s'$ therefore multiplies the weight by a nonincreasing function of $x$. The function $x^\alpha$ is nonincreasing too, so its mean does not decrease. This proves the claim. As $Q(0)=1$ and $I(0)=0$,
\[
 1-Q(s)=\int_0^sm(t)I'(t)\dd t\le m(s)I(s).
\]
On the other hand $D_Z=-sQ'/Q=smI'/Q=smp$. With \eqref{eq:Iup} we get $1-Q\le msp(2-Q)=D_Z(2-Q)$.
\end{proof}

\begin{proposition}\label{prop:slope}
Let $h=1-Q(s)\in(0,1)$, $\zeta=\E Z$ and $t=s\zeta$. Then
\begin{align}
 2h\le t&\le\frac{2h}{(1-h)^2},\label{eq:th}\\
 0\le\ell(s)&\le\frac{2h}{(1+h)^2}\le\min\Bigl(\frac12,\frac t{1+t}\Bigr).\label{eq:slope}
\end{align}
Moreover the function $s\mapsto(1-Q(s))/(sQ(s)^2)$ is nondecreasing.
\end{proposition}

\begin{proof}
The logarithmic derivative of $(1-Q)/(sQ^2)$ in $\log s$ is
\[
 \frac{QD_Z}{1-Q}-1+2D_Z=\frac{D_Z(2-Q)}{1-Q}-1\ge0
\]
by \eqref{eq:DZlow}. We have $0\le1-k_0(u)\le u/2$ and $(1-k_0(u))/u\to1/2$ as $u\to0$. Hence $(1-Q(s))/s\to\zeta/2$ as $s\to0$, and $1-Q(s)\le s\zeta/2$. The first statement gives the upper bound in \eqref{eq:th} and the second gives the lower bound.

By \eqref{eq:Ilow} and \eqref{eq:Iup},
\[
 1-D_Y\ge\frac{pQ(1-D_Z)}{I/s}\ge\frac Q{2-Q}(1-D_Z).
\]
Since $2-Q=1+h$, this gives
\[
 \ell=(1-D_Z)-(1-D_Y)\le(1-D_Z)\frac{2h}{1+h}\le\frac{2h}{(1+h)^2},
\]
where the last step uses $1-D_Z\le1/(1+h)$ from \eqref{eq:DZlow}. Now $4h\le(1+h)^2$ gives the bound $1/2$. Since $2h\le t$, we have $t/(1+t)\ge2h/(1+2h)\ge2h/(1+h)^2$.
\end{proof}

\subsection{Bounds for the moments}

\begin{lemma}\label{lem:Hbounds}
Put $L=2^{1/(1-\alpha)}$. Then
\begin{gather}
 \frac L{\sqrt3}\le\zeta\le L,\qquad L^{-\delta}\le H\le3^{1-\beta}L^{-\delta},\label{eq:zetaH}\\
 H\zeta^\delta\le1\quad\text{if }\delta\ge1,\label{eq:Hzeta}\\
 s^{1-\beta}q(s)\le\tfrac12(6h)^{1-\beta}(1-h)^{2\beta-1},\qquad h=1-Q(s).\label{eq:qsize}
\end{gather}
\end{lemma}

\begin{proof}
The normalization and \eqref{eq:M23} give
\[
 \E Z^{1-\alpha}=\frac{M_2}H=2,\qquad \E Z^\delta=\frac{M_{1+\beta}}H=\frac1H,\qquad \E X^{-(1-\beta)}=\frac{M_{1+\beta}}{2H}=\frac1{2H},
\]
and
\[
 \E X=\frac{M_3}{2H}=\frac34\Bigl(M_{2+\beta}+\frac{M_{2+\alpha}}H\Bigr)=\frac34(\E Y+\zeta) .
\]
As in Lemma~\ref{lem:order}, $\E Y\le\E X$. So $\E X\le3\zeta$.

Jensen's inequality gives $\zeta\le(\E Z^{1-\alpha})^{1/(1-\alpha)}=L$. For the lower bound we apply H\"older's inequality with the weights $1/(1-\alpha)$ and $-\alpha/(1-\alpha)$ to the orders $1$ and $2-\alpha$. Their weighted mean is $1-\alpha$. Since $\E Z^{2-\alpha}=M_3/H=2\E X\le6\zeta$,
\[
 2^{1-\alpha}=(\E Z^{1-\alpha})^{1-\alpha}\le\zeta\,(\E Z^{2-\alpha})^{-\alpha}\le6^{-\alpha}\zeta^{1-\alpha} .
\]
Hence $\zeta\ge2\cdot6^{\alpha/(1-\alpha)}=L\,3^{\alpha/(1-\alpha)}\ge L/\sqrt3$, because $-\alpha/(1-\alpha)\le1/2$.

Since $\delta=\beta-\alpha<1-\alpha$, Jensen's inequality gives $1/H=\E Z^\delta\le L^\delta$. In the other direction $1/(2H)=\E X^{-(1-\beta)}\ge(\E X)^{-(1-\beta)}$, so
\begin{equation}\label{eq:Hup}
 H\le\tfrac12(\E X)^{1-\beta}\le\tfrac12(3\zeta)^{1-\beta}\le\tfrac123^{1-\beta}L^{1-\beta}=3^{1-\beta}L^{-\delta}.
\end{equation}
The last equality holds because $L^{1-\alpha}=2$ and $1-\beta=(1-\alpha)-\delta$. If $\delta\ge1$, then $\zeta^\delta\le\E Z^\delta=1/H$ by Jensen's inequality, which is \eqref{eq:Hzeta}.

Finally $q=HQ=H(1-h)$. By \eqref{eq:Hup} and \eqref{eq:th},
\[
 s^{1-\beta}q(s)\le\tfrac12(3t)^{1-\beta}(1-h)\le\tfrac12\Bigl(\frac{6h}{(1-h)^2}\Bigr)^{1-\beta}(1-h),
\]
which is \eqref{eq:qsize}.
\end{proof}

\subsection{The growth of the ratio}

\begin{proposition}\label{prop:growth}
For every $s>0$,
\begin{equation}\label{eq:growth}
 (w-H)^2\le\Lambda_0\,s^\delta w,\qquad
 \Lambda_0=\begin{cases}
 \dfrac{\sqrt\pi}{4\,\Gamma(\delta+\frac12)},&\frac12<\delta<1,\\[2mm]
 \max\bigl\{\frac35,\,1-\frac85(1-\beta)\bigr\},&\delta\ge1 .
 \end{cases}
\end{equation}
\end{proposition}

\begin{proof}[Proof for $\delta\ge1$]
Let $F=w/H$ as a function of $t=s\zeta$. By \eqref{eq:slope} its logarithmic slope is at most $\min(\frac12,\frac t{1+t})$, and $F=1$ at $t=0$. Integrating the bound $t/(1+t)$ up to $t=1$ and the bound $1/2$ afterwards gives
\[
 1\le F\le1+t\quad(t\le1),\qquad 1\le F\le2\sqrt t\quad(t\ge1).
\]
By \eqref{eq:Hzeta},
\[
 \frac{(w-H)^2}{s^\delta w}=\frac{H\zeta^\delta}{t^\delta}\cdot\frac{(F-1)^2}F\le\frac{(F-1)^2}{t^\delta F},
\]
and $(F-1)^2/F$ is increasing for $F\ge1$. Put $n=1-\beta$. For $t\le1$ the right side is at most $t^{2-\delta}/(1+t)\le t^n/(1+t)$, because $2-\delta\ge n$ is the inequality $\alpha\ge-1$. For $t\ge1$ it is at most $(2\sqrt t-1)^2/(2t^{3/2})$. With $r=\sqrt t$ the maximum of $(2r-1)^2/(2r^3)$ is attained at $r=3/2$ and equals $16/27<3/5$.

It remains to bound $\mu(n)=\sup_{0<t\le1}t^n/(1+t)$. As a supremum of exponential functions of $n$ it is convex, and it is nonincreasing. We have $\mu(0)\le1$. For $n=1/4$ the maximum is attained at $t=1/3$, and $\mu(1/4)=3^{3/4}/4<3/5$. By convexity $\mu(n)\le1-\frac85n$ for $0\le n\le1/4$, and $\mu(n)\le3/5$ for $n\ge1/4$. This proves \eqref{eq:growth} for $\delta\ge1$.
\end{proof}

For $1/2<\delta<1$ we compare $Q$ with the transform of a Gamma distribution. The comparison uses the monotonicity statement of Proposition~\ref{prop:slope}.

\begin{proof}[Proof for $\frac12<\delta<1$]
Fix $s>0$ and put $\kappa=(1-Q(s))/(sQ(s)^2)>0$. Let
\[
 Q_c(u)=\frac2{1+\sqrt{1+4\kappa u}} .
\]
Then $1-Q_c=\kappa uQ_c^2$. The function $y\mapsto(1-y)/y^2$ is decreasing on $(0,1]$. So Proposition~\ref{prop:slope} gives
\begin{equation}\label{eq:Qc}
 Q(u)\ge Q_c(u)\ \ (u\le s),\qquad Q(s)=Q_c(s),\qquad Q(u)\le Q_c(u)\ \ (u\ge s).
\end{equation}
Let $Z_c$ have the density $e^{-z/(4\kappa)}/\sqrt{4\pi\kappa z}$ on $(0,\infty)$. Its Laplace transform is $\E e^{-uZ_c}=(1+4\kappa u)^{-1/2}$. Since $k_0(uz)=\int_0^1e^{-yuz}\dd y$, integration gives $\E k_0(uZ_c)=(\sqrt{1+4\kappa u}-1)/(2\kappa u)=Q_c(u)$.

\emph{Step 1: comparison of moments.} Put
\[
 V_0=\E Z^\delta,\qquad V_1=\E\bigl[Z^\delta k_0(sZ)\bigr],
\]
and define $V_0^c$, $V_1^c$ in the same way with $Z_c$. We claim that
\begin{equation}\label{eq:Vclaim}
 V_1-V_1^c\ge\max(0,V_0-V_0^c).
\end{equation}
Let $g(u)=u(Q(u)-Q_c(u))$. By \eqref{eq:Qc}, $g\ge0$ on $(0,s)$ and $g\le0$ on $(s,\infty)$. We have $uk_0(uZ)=k(uZ)/Z$. The operator $T_\delta$ of \eqref{eq:Tr} multiplies $k(uZ)$ by $Z^\delta$. Hence $T_\delta(uQ)(s)=sV_1$, and likewise for $Q_c$. So $s(V_1-V_1^c)=T_\delta g(s)$. As $g(s)=0$,
\[
 \frac{s(V_1-V_1^c)}{c_\delta}=\int_0^\infty\bigl[g(t)-g(s+t)\bigr]t^{-1-\delta}\dd t .
\]
Cut the integral at a large $R$ and shift the variable in the second term. The integral of $g(u)(u-s)^{-1-\delta}$ over $(R,R+s)$ is $O(R^{-\delta})$, because $g(u)=O(u)$. Near $u=s$ we have $g(u)=O(|u-s|)$. Letting $R\to\infty$,
\begin{equation}\label{eq:V1diff}
 \frac{s(V_1-V_1^c)}{c_\delta}=\int_0^sg(u)u^{-1-\delta}\dd u+\int_s^\infty\bigl(-g(u)\bigr)\bigl[(u-s)^{-1-\delta}-u^{-1-\delta}\bigr]\dd u .
\end{equation}
Both terms are nonnegative, so $V_1\ge V_1^c$. By convexity of $u^{-1-\delta}$ the bracket is at least $(1+\delta)s\,u^{-2-\delta}$.

Next, $1-k_0(uZ)=\int_0^1k(yuZ)\dd y$ and $\int_0^\infty k(yuZ)u^{-1-\delta}\dd u=(yZ)^\delta/c_\delta$. Integrating over $0<y<1$ gives $Z^\delta=(1+\delta)c_\delta\int_0^\infty(1-k_0(uZ))u^{-1-\delta}\dd u$. We take expectations for $Z$ and $Z_c$ and subtract:
\[
 V_0-V_0^c=-(1+\delta)c_\delta\int_0^\infty g(u)u^{-2-\delta}\dd u\le(1+\delta)c_\delta\int_s^\infty\bigl(-g(u)\bigr)u^{-2-\delta}\dd u\le V_1-V_1^c .
\]
This proves \eqref{eq:Vclaim}.

\emph{Step 2: bounds for $w$.} We have $V_1^c\le V_0^c$ because $k_0\le1$. We deduce
\begin{equation}\label{eq:Vratio}
 \frac{V_1}{V_0}\ge\frac{V_1^c}{V_0^c}.
\end{equation}
If $V_0\le V_0^c$ this follows from $V_1\ge V_1^c$. If $V_0>V_0^c$, then
\[
 \frac{V_1}{V_0}\ge1-\frac{V_0^c-V_1^c}{V_0}\ge1-\frac{V_0^c-V_1^c}{V_0^c}.
\]
The density of $Y$ is $H x^\delta$ times that of $Z$. So $p(s)=HV_1$, $1=HV_0$ and $w(s)=HQ(s)/p(s)=Q(s)/V_1$. Put $F_c=Q_c(s)V_0^c/V_1^c$. By \eqref{eq:Vclaim}, \eqref{eq:Vratio} and $Q(s)=Q_c(s)$,
\begin{equation}\label{eq:wFc}
 w(s)\le\frac{F_c}{V_0^c},\qquad 1\le\frac{w(s)}H=\frac{Q(s)V_0}{V_1}\le F_c .
\end{equation}

\emph{Step 3: computation of $F_c$.} Put
\[
 y=\kappa s,\qquad T=\log\sqrt{1+4y},\qquad z=\delta T,\qquad l=2\delta-1\in(0,1).
\]
The Gamma integral gives $V_0^c=(4\kappa)^\delta\Gamma(\delta+\frac12)/\sqrt\pi$. With the weight $Z_c^\delta$ the Laplace transform becomes $(1+4\kappa u)^{-\delta-1/2}$ after normalization, so
\[
 \frac{V_1^c}{V_0^c}=\int_0^1(1+4yu)^{-\delta-\frac12}\dd u=\frac{1-e^{-lT}}{2yl}.
\]
Since $Q_c(s)=2/(1+e^T)$ and $4y=e^{2T}-1$,
\[
 F_c=\frac{l(e^T-1)}{1-e^{-lT}}=e^{\delta T}\,\frac{\sh(T/2)}{T/2}\Big/\frac{\sh(lT/2)}{lT/2},
\]
where we used $(1+l)/2=\delta$. The function $\sh u/u$ is increasing and at least $1$, and $T/2\le\delta T=z$. Hence
\[
 F_c\le e^z\,\frac{\sh z}z=\frac{e^{2z}-1}{2z}=:\Psi .
\]
Moreover $e^{2z}=(1+4y)^\delta\le1+(4y)^\delta$, so $V_0^cs^\delta=(4y)^\delta\Gamma(\delta+\frac12)/\sqrt\pi\ge(e^{2z}-1)\Gamma(\delta+\frac12)/\sqrt\pi$.

\emph{Step 4: conclusion.} The expression $w(1-H/w)^2$ is increasing in $w$ and in $w/H\ge1$, and $\xi(1-1/\xi)^2$ is increasing for $\xi\ge1$. By \eqref{eq:wFc},
\[
 \frac{(w-H)^2}{s^\delta w}\le\frac{F_c(1-1/F_c)^2}{V_0^cs^\delta}\le\frac{\sqrt\pi}{\Gamma(\delta+\frac12)}\cdot\frac{\Psi(1-1/\Psi)^2}{e^{2z}-1}=\frac{\sqrt\pi}{\Gamma(\delta+\frac12)}\cdot\frac{D(2z)^2}{2z}.
\]
The last equality holds because $\Psi/(e^{2z}-1)=1/(2z)$ and $1-1/\Psi=1-2z/(e^{2z}-1)=D(2z)$. By Lemma~\ref{lem:D}, $D(2z)\le\frac12\sqrt{2z}$. This gives \eqref{eq:growth}.
\end{proof}

\subsection{Two profiles}

Let $\varphi_1,\varphi_2$ be profiles with \eqref{eq:norm}. We write $H_i$, $w_i$, $\ell_i$ for the quantities \eqref{eq:HQw} of $\varphi_i$ and put
\begin{equation}\label{eq:W}
 W=\sqrt{w_1w_2},\qquad W_0=\sqrt{H_1H_2},\qquad \ell=\frac{\dot W}W=\frac{\ell_1+\ell_2}2\in[0,\tfrac12].
\end{equation}

\begin{proposition}\label{prop:W}
Let $q_*(s)$ be any weighted mean of $q_1(s)$ and $q_2(s)$. Then for every $s>0$
\begin{align}
 (W-W_0)^2&\le\Lambda\,s^\delta W,\qquad \Lambda=\bigl(1+.08(1-\beta)^2\bigr)\Lambda_0,&&\text{if }\beta\ge0,\label{eq:Wpos}\\
 (W-W_0)^2&\le\frac{.548}{s^{1-\beta}q_*(s)}\,s^\delta W,&&\text{if }\beta<0.\label{eq:Wneg}
\end{align}
\end{proposition}

\begin{proof}
Let $u_i=\frac12\log(w_i/H_i)\ge0$. Since $(w_i-H_i)^2/w_i=4H_i\sh^2u_i$, Proposition~\ref{prop:growth} says that $2\sqrt{H_i}\,\sh u_i\le\sqrt{\Lambda_0s^\delta}$. The function $\sh$ is convex on $[0,\infty)$. Therefore
\begin{align}
 \frac{W-W_0}{\sqrt W}&=2\sqrt{W_0}\,\sh\frac{u_1+u_2}2\le\sqrt{W_0}\,(\sh u_1+\sh u_2)\notag\\
 &\le\sqrt{\Lambda_0s^\delta}\;\frac{\sqrt{W_0}}2\Bigl(\frac1{\sqrt{H_1}}+\frac1{\sqrt{H_2}}\Bigr)=\sqrt{\Lambda_0s^\delta}\;\ch\Bigl(\frac14\log\frac{H_1}{H_2}\Bigr).\label{eq:cosh}
\end{align}

\emph{The case $\beta\ge0$.} By \eqref{eq:zetaH}, $|\log(H_1/H_2)|\le n\log3$ with $n=1-\beta\in(0,1]$. Convexity of $\sh$ gives
\[
 \ch^2\bigl(\tfrac n4\log3\bigr)=1+\sh^2\bigl(\tfrac n4\log3\bigr)\le1+n^2\sh^2\bigl(\tfrac14\log3\bigr)=1+n^2\Bigl(\frac1{\sqrt3}-\frac12\Bigr)\le1+.08n^2 .
\]
This is \eqref{eq:Wpos}.

\emph{The case $\beta<0$.} Put $\gamma=-\beta$ and $n=1-\beta=1+\gamma$. Since $\delta>1/2$ and $\alpha>-1$,
\begin{equation}\label{eq:gammarange}
 0<\gamma<\tfrac12<\delta<1,\qquad \delta+\gamma=-\alpha<1 .
\end{equation}

We first bound a single profile. Let $A_\infty=M_\beta$ and $B_\infty=M_\alpha$ be the limits of $A$ and $B$ at infinity. Here $M_0<\infty$ and $0\le j\le1$. Letting $s\to\infty$ in \eqref{eq:product} gives $A_\infty B_\infty=M_0$. So $B_\infty=M_0/A_\infty$ is the mean of $x^\gamma$ under the probability density $x^\beta\varphi/A_\infty$, whose first moment is $M_{1+\beta}/A_\infty=1/A_\infty$. Jensen's inequality gives
\begin{equation}\label{eq:Binf}
 B_\infty\le A_\infty^{-\gamma}.
\end{equation}
Also $A_\infty=\E Y^{-1}$, $H=\E Y^{-\delta}$ and $\E Y^n=M_2=2H$. Hence $A_\infty\ge(\E Y^n)^{-1/n}=(2H)^{-1/n}$ and $H\le A_\infty^\delta$. The function $w$ increases to $B_\infty/A_\infty$. So $F=w/H$ satisfies
\begin{equation}\label{eq:Fbounds}
 1\le F\le\frac{B_\infty}{HA_\infty}\le\frac1{HA_\infty^n}\le2 .
\end{equation}
Inserting $A_\infty\ge H^{1/\delta}$ and $\delta+n=1-\alpha$ gives $F\le H^{-(1-\alpha)/\delta}$, that is,
\begin{equation}\label{eq:HF}
 H\le F^{-\delta/(1-\alpha)}\le1 .
\end{equation}
By \eqref{eq:zetaH}, $H\ge L^{-\delta}=2^{-\delta/(1-\alpha)}\ge2^{-1/2}$, because $1-\alpha=1+\gamma+\delta>2\delta$. Finally $B_\infty\le A_\infty^{-\gamma}\le(2H)^{\gamma/n}\le2^{\gamma/n}$, so
\begin{equation}\label{eq:qneg}
 s^nq(s)=s^\gamma B(s)\le2^{\gamma/n}s^\gamma .
\end{equation}

We return to two profiles and derive two bounds for $\Xi=(W-W_0)^2/(s^\delta W)$. First, $|\log(H_1/H_2)|\le\frac12\log2$, and $\ch^2(\frac18\log2)<1.01$. By Lemma~\ref{lem:gamma}, $\Gamma(\delta+\frac12)\ge.884$. So \eqref{eq:cosh} gives
\[
 \Xi\le1.01\cdot\frac{\sqrt\pi}{4\cdot.884}<.51 .
\]
Second, let $F_*=W/W_0=\sqrt{F_1F_2}\in[1,2]$ and $\epsilon=\delta/(1-\alpha)$. By \eqref{eq:HF}, $W_0\le F_*^{-\epsilon}$. Hence
\[
 s^\delta\,\Xi=W_0\frac{(F_*-1)^2}{F_*}\le\frac{(F_*-1)^2}{F_*^{1+\epsilon}}\le2^{-1-\epsilon},
\]
because $(F_*-1)^2F_*^{-1-\epsilon}$ is increasing in $F_*\ge1$. We take the geometric mean of the two bounds with the weights $1-\gamma/\delta$ and $\gamma/\delta$. Since $2^{-1}<.51$ and $\epsilon\gamma/\delta=\gamma/(1-\alpha)$,
\[
 \Xi\le.51\cdot2^{-\gamma/(1-\alpha)}s^{-\gamma}.
\]
By \eqref{eq:qneg}, $s^nq_*\le2^{\gamma/n}s^\gamma$. Therefore
\[
 s^nq_*\,\Xi\le.51\cdot2^{\gamma/n-\gamma/(1-\alpha)},\qquad \frac\gamma n-\frac\gamma{1-\alpha}=\frac{\gamma\delta}{(1+\gamma)(1+\gamma+\delta)} .
\]
The exponent is at most $1/10$. Indeed $(1+\gamma)(1+\gamma+\delta)-10\gamma\delta$ is affine in $\delta$. It is positive at $\delta=0$, and at $\delta=1-\gamma$ it equals $2-8\gamma+10\gamma^2>0$. As $.51\cdot2^{1/10}<.548$, this proves \eqref{eq:Wneg}.
\end{proof}
\section{The energy estimate for $\beta-\alpha>1/2$}\label{sec:energy}

We keep the setting of Section~\ref{sec:ratio}. Let $\varphi_1,\varphi_2$ be two profiles with $p_1(0)=p_2(0)=1$, and let $v,e,f,U,\mathcal P$ be as in Subsection~\ref{subsec:setting}, and $W,W_0,\ell$ as in \eqref{eq:W}. Our goal is $U=0$. This is achieved at the end of this section for $\beta<0$. For $\beta\ge0$ the section reduces the claim to a scalar inequality, which is proved in Section~\ref{sec:scalar}. We write
\[
 n=1-\beta,\qquad c=1-\beta^2,\qquad G=\Gamma(2-\beta).
\]

\subsection{The basic identity}

Let
\begin{equation}\label{eq:qstar}
 q_*=\frac{q_1/\sqrt{w_1}+q_2/\sqrt{w_2}}{1/\sqrt{w_1}+1/\sqrt{w_2}} .
\end{equation}
This is a weighted mean of $q_1$ and $q_2$. Since $q_i/\sqrt{w_i}=\sqrt{p_iq_i}$ and $p_i=\sqrt{p_iq_i}/\sqrt{w_i}$,
\[
 e+\frac fW=\bigl(\sqrt{p_1q_1}-\sqrt{p_2q_2}\bigr)\Bigl(\frac1{\sqrt{w_1}}+\frac1{\sqrt{w_2}}\Bigr),
 \qquad
 v=\bigl(\sqrt{p_1q_1}-\sqrt{p_2q_2}\bigr)\bigl(\sqrt{p_1q_1}+\sqrt{p_2q_2}\bigr).
\]
Hence $v=q_*(e+f/W)$. We multiply $U/(s^nq_*)=e+f/W$ by $G\,WU$ and integrate:
\begin{equation}\label{eq:basic}
 \int\frac G{s^nq_*}WU^2\dd x=\int WU\,Ge\dd x+G\int Uf\dd x .
\end{equation}
We shall estimate the two integrals on the right with the expansion \eqref{eq:expansion}. The estimates use the quantities
\[
 \NN^2=\int\frac{WU^2}{s^nq_*}\dd x,\qquad \NN_0^2=\int WU^2\dd x,\qquad \NN_1^2=\int s^\delta\mathcal P^2\dd x .
\]

\begin{lemma}\label{lem:finite}
The numbers $\NN$, $\NN_0$ and $\NN_1$ are finite. The integrals on the right side of \eqref{eq:basic} converge absolutely.
\end{lemma}

\begin{proof}
At zero $W$ and $q_*$ tend to positive limits, $U,\mathcal P=O(s^n)$, and $e,f$ are bounded. So all integrands decay exponentially as $x\to-\infty$. Consider $s\to\infty$. Let first $\alpha<0$. Then $W$ is bounded, because $w_i$ increases to $M_\alpha(\varphi_i)/M_\beta(\varphi_i)$. By Lemma~\ref{lem:decay} and Corollary~\ref{prop:expansion}, $U,\mathcal P=O(s^{-1-\beta})$, while $e,f=O(s^{-1})$. The integrand of $\NN_1^2$ is $O(s^{\delta-2-2\beta})$, and $\delta-2-2\beta=-2-\alpha-\beta<0$. The integrands of $\NN_0^2$, $WUe$ and $Uf$ clearly decay. Let now $\alpha=0$. Then $\delta=\beta$, $W=O(s^\beta)$ because $B_i\le s^\beta$ and $A_i$ is increasing, $U,\mathcal P=O(s^{-1})$, $e=O(s^{-1})$ and $f=O(s^{\beta-1})$. All integrands are $O(s^{\beta-2})$. Finally $\NN^2$ is finite because its integrand equals $WUe+Uf$.
\end{proof}

\subsection{The contribution of $e$}

\begin{lemma}\label{lem:WUY}
Let $Y=L_1U$ and $m=1-\ell/2$, or $Y=R_jU$ with $j\ge1$ and $m=j+\ell/2$. Then
\begin{equation}\label{eq:WUY}
 0\le\int WUY\dd x=\int WmY^2\dd x\le\int\frac{WU^2}m\dd x .
\end{equation}
\end{lemma}

\begin{proof}
For $Y=L_1U$ we have $U=Y+\dot Y$. Integrating by parts and using $\dot W=\ell W$,
\[
 \int WUY=\int WY^2+\frac12\int W\frac d{dx}Y^2=\int W\Bigl(1-\frac\ell2\Bigr)Y^2 .
\]
For $Y=R_jU$ we have $U=jY-\dot Y$, and in the same way $\int WUY=\int W(j+\frac\ell2)Y^2$. The boundary terms $WY^2$ vanish. For $\alpha<0$ the weight $W$ is bounded and $Y$ decays exponentially. For $\alpha=0$ we have $W=O(s^\beta)$, and $U=O(s^{-1})$ gives $Y=O((1+\log s)/s)$ at infinity. At zero $Y$ decays as well. Since $0\le\ell\le1/2$, we have $m>0$. By the Cauchy--Schwarz inequality
\[
 \Bigl(\int WUY\Bigr)^2\le\int WmY^2\int\frac{WU^2}m=\int WUY\int\frac{WU^2}m ,
\]
and the last bound follows.
\end{proof}

We insert \eqref{eq:expansion} with $\mu=\beta$:
\begin{equation}\label{eq:WUGe}
 \int WU\,Ge\dd x=\beta\int WU\,L_1U\dd x-c\int WU\mathcal P\dd x+\sum_{j\ge1}h_j(\beta)\int WU\,R_jU\dd x .
\end{equation}
The series may be integrated term by term. Indeed $W$ is nondecreasing, so
\[
 \bigl\|\sqrt W\,R_j|U|\bigr\|_2\le\int_0^\infty e^{-jy}\bigl\|(\sqrt W\,|U|)(\cdot+y)\bigr\|_2\dd y=\frac{\NN_0}j,
\]
and $\sum|h_j(\beta)|/j<\infty$. In the primitive term we use $\int U\mathcal P\dd x=0$ and get
\begin{equation}\label{eq:primitive}
 -c\int WU\mathcal P\dd x=-c\int(W-W_0)U\mathcal P\dd x .
\end{equation}
Proposition~\ref{prop:W} controls the factor $W-W_0$ in this term.

\begin{proposition}\label{prop:epart}
\begin{enumerate}
\item If $\beta<0$, then $\displaystyle\int WU\,Ge\dd x\le c\sqrt{.548}\;\NN\NN_1$.
\item If $\beta\ge0$, put
\begin{equation}\label{eq:Fbeta}
 \eta(z)=\frac z{2-z},\qquad F_\beta=\beta\Bigl[1-\frac35(1-\beta)\Bigl(1+\frac\beta2\Bigr)-\frac{1-\beta^2}{12}\Bigl(1+\frac\beta3\Bigr)\Bigr].
\end{equation}
Then $0\le F_\beta\le1$ and
\begin{equation}\label{eq:epart}
 \int WU\,Ge\dd x\le\int\bigl[K_1(\beta)+F_\beta\,\eta(\ell)\bigr]WU^2\dd x+c\sqrt\Lambda\;\NN_0\NN_1 .
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Here $\beta<0$ and $h_j(\beta)<0$. By Lemma~\ref{lem:WUY} the first term and the series in \eqref{eq:WUGe} are nonpositive. By \eqref{eq:Wneg} and the Cauchy--Schwarz inequality the primitive term \eqref{eq:primitive} is at most
\[
 c\sqrt{.548}\int\Bigl(\frac{s^\delta W}{s^nq_*}\Bigr)^{1/2}|U|\,|\mathcal P|\dd x\le c\sqrt{.548}\;\NN\NN_1 .
\]

(2) In the same way \eqref{eq:Wpos} bounds \eqref{eq:primitive} by $c\sqrt\Lambda\,\NN_0\NN_1$. The coefficients $\beta$ and $h_j(\beta)$ are nonnegative. By Lemma~\ref{lem:WUY} the remaining terms are at most the integral of $WU^2$ against
\[
 \frac\beta{1-\ell/2}+\sum_{j\ge1}\frac{h_j(\beta)}{j+\ell/2} .
\]
We have $\frac1{1-\ell/2}=1+\eta(\ell)$ and $\frac1{j+\ell/2}=\frac1j-\frac\ell{j(2j+\ell)}$. We keep the negative corrections only for $j=1,2$. The sum is at most
\[
 K_0(\beta)+\beta\eta(\ell)-h_1(\beta)\frac\ell{2+\ell}-h_2(\beta)\frac\ell{2(4+\ell)} .
\]
By \eqref{eq:hj}, $h_1(\beta)=\beta(1-\beta)(1+\frac\beta2)$ and $h_2(\beta)=\frac12\beta(1-\beta^2)(1+\frac\beta3)$. For $0\le\ell\le1/2$,
\[
 \frac\ell{2+\ell}=\eta(\ell)\,\frac{2-\ell}{2+\ell}\ge\frac35\eta(\ell),\qquad
 \frac\ell{2(4+\ell)}=\eta(\ell)\,\frac{2-\ell}{2(4+\ell)}\ge\frac16\eta(\ell).
\]
So the sum is at most $K_0(\beta)+F_\beta\eta(\ell)$, and $K_0(\beta)\le K_1(\beta)$ by \eqref{eq:K0}. This proves \eqref{eq:epart}. Clearly $F_\beta\le\beta\le1$. Since $(1-\beta)(1+\frac\beta2)\le1$ and $(1-\beta^2)(1+\frac\beta3)\le\frac43$, the bracket in \eqref{eq:Fbeta} is at least $1-\frac35-\frac19>0$. So $F_\beta\ge0$.
\end{proof}

\subsection{The contribution of $f$}

Put $r=\delta/2$. Since $\frac12<\delta<2$, we have $\frac14<r<1$.

\begin{proposition}\label{prop:fpart}
We have $\int Uf\dd x\le-D_*\,\NN_1^2$, where
\begin{equation}\label{eq:Dstar}
 D_*=(1+\alpha)r+\frac{(-\alpha)\,r^2}{(1-\alpha)(1+r)}+(-\alpha)\Bigl(1+\frac\alpha2\Bigr)\min\Bigl\{1-r,\frac{r^2}{1-r}\Bigr\}.
\end{equation}
\end{proposition}

\begin{proof}
We use \eqref{eq:expansion} with $\mu=\alpha$. Its input is $U_\alpha=s^\delta U$.

\emph{The primitive.} Both $U$ and $s^\delta U$ are integrable. By Fubini's theorem and integration by parts,
\begin{equation}\label{eq:primf}
\begin{aligned}
 \int U\,R_0(s^\delta U)\dd x&=\iint_{x<y}U(x)\,(s^\delta U)(y)\dd x\dd y=\int s^\delta U\mathcal P\dd x\\
 &=\frac12\int s^\delta\frac d{dx}\mathcal P^2\dd x=-r\NN_1^2 .
\end{aligned}
\end{equation}

\emph{The averages.} Put $V=s^rU$ and $\mathcal P_r=s^r\mathcal P$. Then $V,\mathcal P_r\in L^2(dx)$, $\|\mathcal P_r\|_2=\NN_1$ and $\dot{\mathcal P}_r-r\mathcal P_r=V$. In $U(x)\,(s^\delta U)(x\pm y)$ we distribute $s^\delta=s^r\cdot s^r$ over the two points. This produces the factor $e^{\pm ry}$, and
\[
 \int U\,L_1(s^\delta U)\dd x=\int V\,L_{1+r}V\dd x,\qquad \int U\,R_j(s^\delta U)\dd x=\int V\,R_{j-r}V\dd x\quad(j\ge1).
\]
Here $j-r\ge j(1-r)>0$, so $\|R_{j-r}|V|\|_2\le\|V\|_2/(j(1-r))$, and the series of these integrals with the coefficients $h_j(\alpha)$ converges absolutely.

Let $\tau>0$ and $Y=R_\tau V$. The operators $L_\tau$ and $R_\tau$ are adjoint to each other in $L^2(dx)$, and $V=\tau Y-\dot Y$. Hence
\[
 \int V\,L_\tau V\dd x=\int V\,R_\tau V\dd x=\tau\|Y\|_2^2 .
\]
From $\dot{\mathcal P}_r-r\mathcal P_r=V=\tau Y-\dot Y$ we get $\dot{\mathcal P}_r+\dot Y=r\mathcal P_r+\tau Y$. We multiply by $\mathcal P_r+Y$ and integrate. The left side gives $0$, so
\[
 r\NN_1^2+\tau\|Y\|_2^2=-(r+\tau)\int\mathcal P_rY\dd x\le(r+\tau)\NN_1\|Y\|_2 .
\]
This is $(\tau\|Y\|_2-r\NN_1)(\|Y\|_2-\NN_1)\le0$. So $\|Y\|_2$ lies between $\NN_1$ and $\frac r\tau\NN_1$, and
\begin{equation}\label{eq:pairing}
 \int V\,R_\tau V\dd x=\tau\|Y\|_2^2\ge\min\Bigl\{\tau,\frac{r^2}\tau\Bigr\}\NN_1^2 .
\end{equation}

\emph{Conclusion.} The coefficients $\alpha$ and $h_j(\alpha)$ in \eqref{eq:expansion} are nonpositive, and all pairings are nonnegative. We keep the primitive, the past average with $\tau=1+r$ and the future average $j=1$ with $\tau=1-r$. For $\tau=1+r$ the minimum in \eqref{eq:pairing} is $r^2/(1+r)$. Since $h_1(\alpha)=\alpha(1-\alpha)(1+\frac\alpha2)$,
\[
 \Gamma(2-\alpha)\int Uf\dd x\le-\Bigl[(1-\alpha^2)r+\frac{(-\alpha)r^2}{1+r}+(-\alpha)(1-\alpha)\Bigl(1+\frac\alpha2\Bigr)\min\Bigl\{1-r,\frac{r^2}{1-r}\Bigr\}\Bigr]\NN_1^2 .
\]
By log-convexity of $\Gamma$ between $2$ and $3$ we have $\Gamma(2-\alpha)\le2^{-\alpha}\le1-\alpha$. Dividing by $\Gamma(2-\alpha)$ and using this bound gives the claim.
\end{proof}

\subsection{Conclusion for $\beta<0$}

\begin{proposition}\label{prop:betaneg}
If $\beta<0$, then $U=0$.
\end{proposition}

\begin{proof}
Put $\gamma=-\beta$ and recall \eqref{eq:gammarange}. By \eqref{eq:basic} and Propositions~\ref{prop:epart} and~\ref{prop:fpart},
\begin{equation}\label{eq:quadratic}
 G\NN^2-c\sqrt{.548}\,\NN\NN_1+GD_*\NN_1^2\le0 .
\end{equation}
We show that
\begin{equation}\label{eq:discr}
 4GD_*>.548\,c^2 .
\end{equation}
Since $G=\Gamma(2+\gamma)\ge1$, this implies $4G^2D_*>.548c^2$. Then the quadratic form in \eqref{eq:quadratic} is positive definite, and $\NN=0$. As $U$ is continuous, $U=0$.

To prove \eqref{eq:discr} we first bound $D_*$. Here $\delta<1$ and $r<\frac12$, so the minimum in \eqref{eq:Dstar} is $r^2/(1-r)$. We bound $1/(1-\alpha)$ and $1+\alpha/2$ from below by $\frac12$ and use $\frac{r^2}{1+r}+\frac{r^2}{1-r}=\frac{2r^2}{1-r^2}=\frac{2\delta^2}{4-\delta^2}$. With $-\alpha=\delta+\gamma$ this gives
\[
 4D_*\ge g(\delta):=2\delta(1-\delta-\gamma)+\frac{4(\delta+\gamma)\delta^2}{4-\delta^2} .
\]
For fixed $\gamma$,
\[
 g'(\delta)=2(1-\delta-\gamma)-2\delta+\frac{4\delta^2}{4-\delta^2}+\frac{32(\delta+\gamma)\delta}{(4-\delta^2)^2}\ge2(1-\delta-\gamma)-2\delta+2(\delta+\gamma)\delta=2(1-\delta-\gamma)(1-\delta)\ge0 .
\]
Hence
\[
 4D_*\ge g\bigl(\tfrac12\bigr)=\frac12-\gamma+\frac4{15}\Bigl(\frac12+\gamma\Bigr)=\frac{19}{30}-\frac{11}{15}\gamma>0 .
\]
The tangent of $\log\Gamma$ at $2$ has the slope $\psi(2)>.42$ by Lemma~\ref{lem:gamma}. So $G\ge e^{.42\gamma}\ge1+.42\gamma$. Finally $c=1-\gamma^2$ and $\gamma^4\le\gamma^2/4$. Therefore
\begin{align*}
 4GD_*-.548c^2&\ge(1+.42\gamma)\Bigl(\frac{19}{30}-\frac{11}{15}\gamma\Bigr)-.548\bigl(1-2\gamma^2+\gamma^4\bigr)\\
 &\ge\Bigl(\frac{19}{30}-.548\Bigr)-.468\gamma+.651\gamma^2>0 ,
\end{align*}
because $.468^2<4\cdot.651\cdot(\frac{19}{30}-.548)$.
\end{proof}

\subsection{Reduction to a scalar inequality for $\beta\ge0$}

For $0\le\beta\le1$ let
\begin{equation}\label{eq:Jbeta}
 J_\beta=\bigl(1+.08(1-\beta)^2\bigr)\max\Bigl\{\frac{2.67}{1+\beta},\ .6(3+\beta),\ (3+\beta)\bigl(1-1.6(1-\beta)\bigr)\Bigr\}.
\end{equation}

\begin{lemma}\label{lem:LambdaD}
If $\beta\ge0$, then $\Lambda\le J_\beta D_*$.
\end{lemma}

\begin{proof}
By \eqref{eq:Wpos} it suffices to bound $\Lambda_0/D_*$ by the maximum in \eqref{eq:Jbeta}.

\emph{The case $\delta\ge1$.} Then $r\ge\frac12$ and the minimum in \eqref{eq:Dstar} is $1-r$. We bound $1/(1-\alpha)$ and $1+\alpha/2$ from below by $\frac12$ and use $\frac{r^2}{1+r}+1-r=\frac1{1+r}$. This gives
\[
 D_*\ge(1+\alpha)\,r+(-\alpha)\,\frac1{2(1+r)} .
\]
Now $2r=\delta=\beta-\alpha\le1+\beta$, so $\frac1{2(1+r)}\ge\frac1{3+\beta}$. Also $r\ge\frac12\ge\frac1{3+\beta}$. The right side is a convex combination of the two numbers, so $D_*\ge\frac1{3+\beta}$. With \eqref{eq:growth} we obtain $\Lambda_0/D_*\le(3+\beta)\max\{.6,1-1.6(1-\beta)\}$.

\emph{The case $\frac12<\delta<1$.} Then $r<\frac12$ and the minimum is $r^2/(1-r)$. Since $\beta\ge0$ we have $-\alpha\le\delta$. Using $\frac r{1+r}=\frac\delta{2+\delta}$, $\frac1{1-\alpha}\ge\frac1{1+\delta}$ and $(1+\frac\alpha2)\frac r{1-r}\ge(1-\frac\delta2)\frac\delta{2-\delta}=\frac\delta2$, we get
\[
 \frac{D_*}r\ge1+\alpha+(-\alpha)\delta\Bigl[\frac1{(1+\delta)(2+\delta)}+\frac12\Bigr]\ge1+\alpha+\frac23(-\alpha)\delta ,
\]
since $(1+\delta)(2+\delta)\le6$. With $\alpha=\beta-\delta$,
\[
 \delta\Bigl(1+\alpha-\frac23\alpha\delta\Bigr)=\Bigl(\delta-\delta^2+\frac23\delta^3\Bigr)+\beta\,\delta\Bigl(1-\frac23\delta\Bigr).
\]
The first term equals $\frac13$ at $\delta=\frac12$ and has the derivative $1-2\delta+2\delta^2\ge\frac12$. The function $\delta(1-\frac23\delta)$ is concave and equals $\frac13$ at $\delta=\frac12$ and at $\delta=1$, so it is at least $\frac13$ between them. Since $r=\delta/2$,
\begin{equation}\label{eq:Dlow}
 D_*\ge\frac12\Bigl[\frac{1+\beta}3+\frac12\Bigl(\delta-\frac12\Bigr)\Bigr].
\end{equation}
For $\Lambda_0$ we use the tangent of $\log\Gamma$ at $1$. By Lemma~\ref{lem:gamma}, $\log\Gamma(\delta+\frac12)\ge-.58(\delta-\frac12)$. Also $\sqrt\pi/4<.444$. The function $e^{.58z}$ is convex in $z$, and $e^{.29}<1.35$ by Lemma~\ref{lem:logs}. So for $z=\delta-\frac12\in(0,\frac12)$
\[
 \Lambda_0\le.444\,e^{.58z}\le.444(1+.7z).
\]
Together with \eqref{eq:Dlow},
\[
 \frac{\Lambda_0}{D_*}\le\frac{2.664}{1+\beta}\cdot\frac{1+.7z}{1+\frac{3z}{2(1+\beta)}}\le\frac{2.664}{1+\beta},
\]
because $\frac3{2(1+\beta)}\ge\frac34>.7$.
\end{proof}

\begin{proposition}\label{prop:scalarform}
Let $\beta\ge0$ and
\begin{equation}\label{eq:Theta}
 \Theta_\beta=K_1(\beta)+\frac{c^2J_\beta}{4G}.
\end{equation}
Then
\begin{equation}\label{eq:scalarform}
 \int\Bigl[\frac G{s^nq_*}-\Theta_\beta-F_\beta\,\eta(\ell)\Bigr]WU^2\dd x\le0 .
\end{equation}
\end{proposition}

\begin{proof}
We insert Propositions~\ref{prop:epart} and~\ref{prop:fpart} into \eqref{eq:basic}. The terms with $\NN_1$ satisfy
\[
 c\sqrt\Lambda\,\NN_0\NN_1-GD_*\NN_1^2\le\frac{c^2\Lambda}{4GD_*}\NN_0^2\le\frac{c^2J_\beta}{4G}\NN_0^2
\]
by completion of the square and Lemma~\ref{lem:LambdaD}.
\end{proof}
\section{The scalar inequality for $\alpha\le0$}\label{sec:scalar}

In this section $\beta\ge0$, and $\varphi_1,\varphi_2$ are as in Section~\ref{sec:energy}. We show that the bracket in \eqref{eq:scalarform} is positive at every $s>0$. Then $WU^2=0$. We keep the notation $n=1-\beta\in(0,1]$ and $G=\Gamma(2-\beta)=\Gamma(1+n)$.

By \eqref{eq:Zbound} the mean $q_*$ satisfies $s^nq_*\le Z_\beta$, and $\ell\le\frac12$ gives $\eta(\ell)\le\frac13$. So it would be enough to know $G/Z_\beta>\Theta_\beta+F_\beta/3$. This is true for $\beta\le.8$. As $\beta\to1$, however, $G/Z_\beta$ and $\Theta_\beta$ both tend to $2$, while $F_\beta\to1$. There we use that $s^nq_*$ can be close to $Z_\beta$ only where $\ell$ is small. This follows from \eqref{eq:qsize} and \eqref{eq:slope}.

The following facts are proved in the appendix by exact arithmetic with rational numbers.

\begin{lemma}\label{lem:three}
We have
\begin{align}
 \frac G{Z_\beta}&>\Theta_\beta+\frac{F_\beta}3&&(0\le\beta\le.8),\label{eq:three1}\\
 \frac G{Z_\beta}&>\Theta_\beta+.21&&(.8\le\beta\le.9),\label{eq:three2}\\
 \Theta_\beta&\le2&&(.8\le\beta\le1).\label{eq:three3}
\end{align}
\end{lemma}

\begin{proposition}\label{prop:bracket}
Let $0\le\beta<1$. For every $s>0$,
\begin{equation}\label{eq:bracket}
 \frac G{s^nq_*(s)}-\Theta_\beta-F_\beta\,\eta(\ell(s))>0 .
\end{equation}
\end{proposition}

\begin{proof}
For $\beta\le.8$ this is \eqref{eq:three1} together with $s^nq_*\le Z_\beta$ and $\eta(\ell)\le\frac13$.

Let $.8<\beta<1$, so that $0<n<.2$. Fix $s$, choose $i$ such that $q_i(s)=\max(q_1(s),q_2(s))$, and put $h=1-Q_i(s)\in(0,1)$. Then $q_*\le q_i$. By \eqref{eq:qsize} and the bound $\log G\ge-.58n$ of Lemma~\ref{lem:gamma},
\begin{equation}\label{eq:Tnh}
 \log\frac G{2s^nq_*}\ge T(n,h):=-.58n-n\log(6h)-(1-2n)\log(1-h).
\end{equation}
Since $e^t\ge1+t$, we have $G/(s^nq_*)\ge2+2T(n,h)$. By \eqref{eq:three3} the inequality \eqref{eq:bracket} holds whenever
\begin{equation}\label{eq:Tgoal}
 2T(n,h)>F_\beta\,\eta(\ell).
\end{equation}

\emph{The range $.1\le n<.2$.} We apply the first bound of \eqref{eq:slope} to $\varphi_i$ and the bound $\frac12$ to the other profile. This gives
\begin{equation}\label{eq:lh}
 \ell\le l(h):=\frac h{(1+h)^2}+\frac14 .
\end{equation}
The function $\eta(l(h))$ is increasing in $h\in(0,1)$, with
\begin{equation}\label{eq:etaslope}
 \frac d{dh}\eta(l(h))=\frac2{(2-l(h))^2}\cdot\frac{1-h}{(1+h)^3}\le\frac89,
\end{equation}
because $l(h)\le\frac12$. Put
\[
 h_0=3.2n-.1\in[.22,.54].
\]
By Lemma~\ref{lem:rest} we have
\begin{equation}\label{eq:h0}
 F_\beta\,\eta(l(h_0))\le.21 .
\end{equation}

If $h\le h_0$, then $F_\beta\eta(\ell)\le.21$, and \eqref{eq:bracket} follows from \eqref{eq:three2}.

If $h\ge h_0$, we prove \eqref{eq:Tgoal}. We first consider the values on the line $h=h_0(n)$ for $.1\le n\le.2$. With $n=(h+.1)/3.2$ and $1-2n=(1.5-h)/1.6$ a computation gives
\[
 \frac{d^2}{dn^2}T(n,h_0(n))=3.2\Bigl[-\frac{h-.1}{h^2}+\frac{2h-1}{(1-h)^2}\Bigr],\qquad h=h_0(n).
\]
On $[.22,.54]$ the function $h-.1-h^2$ is concave and positive at both ends. So the first fraction exceeds $1$. The second fraction is at most $.08/.46^2<1$. Hence $T(n,h_0(n))$ is concave in $n$, and it is at least the smaller of its two end values. By Lemma~\ref{lem:logs},
\begin{align*}
 T(.1,.22)&=-.058-.1\log1.32-.8\log.78>-.058-.0278+.1984>.11,\\
 T(.2,.54)&=-.116-.2\log3.24-.6\log.46>-.116-.2352+.4656>.11 .
\end{align*}
So $2T(n,h_0)>.22$. Next we consider the derivative in $h$,
\[
 \partial_hT(n,h)=\frac{1-2n}{1-h}-\frac nh,
\]
which is increasing in $h$. At $h=h_0$ it equals $\frac{1.5-h_0}{1.6(1-h_0)}-\frac{h_0+.1}{3.2h_0}$. Both terms increase with $h_0$, so the value is at least the value at $h_0=.22$, which is $\frac{.8}{.78}-\frac{.1}{.22}>\frac12$. Hence $\partial_h(2T)>1$ for $h\ge h_0$. By \eqref{eq:etaslope} and $F_\beta\le1$ the function $F_\beta\eta(l(h))$ grows at most with slope $\frac89$, and by \eqref{eq:h0} it starts from a value of at most $.21$. So $2T(n,h)>F_\beta\eta(l(h))\ge F_\beta\eta(\ell)$ for $h_0\le h<1$.

\emph{The range $0<n\le.1$.} Let $k$ be the index different from $i$. By \eqref{eq:th} and \eqref{eq:zetaH},
\[
 1-Q_k\le\frac{s\zeta_k}2\le\sqrt3\,\frac{s\zeta_i}2\le\frac{\sqrt3\,h}{(1-h)^2}\le u(h):=\frac{7h}{4(1-h)^2}.
\]
We claim that
\begin{equation}\label{eq:etalines}
 \eta(\ell)\le2h,\qquad\eta(\ell)\le.06+.86h,\qquad F_\beta\le1-1.8n .
\end{equation}
The function $y\mapsto2y/(1+y)^2$ is increasing on $[0,1]$. For $h\le.28$ we have $u(h)\le u(.28)=.49/.5184<1$. So \eqref{eq:slope}, applied to both profiles, gives
\begin{equation}\label{eq:lu}
 \ell\le\frac h{(1+h)^2}+\frac{u(h)}{(1+u(h))^2}\qquad(0<h\le.28).
\end{equation}
Lemma~\ref{lem:rest} deduces the first two bounds of \eqref{eq:etalines} from this for $h\le.28$, and it also contains the third bound. For $h>.28$ we use \eqref{eq:lh}. At $h=.28$ we have $l(h)<.421$ and $\eta(l(h))<.27$, which is below $2h=.56$ and below $.06+.86h=.3008$. For $h>.28$ the slope in \eqref{eq:etaslope} is at most $\frac89(1.28)^{-3}<.86$. So the two bounds persist.

Now fix $h$ and $\ell$. Both $2T(n,h)$ and $(1-1.8n)\eta(\ell)$ are affine functions of $n$. We compare them at $n=0$ and at $n=.1$. At $n=0$,
\[
 2T(0,h)=-2\log(1-h)>2h\ge\eta(\ell).
\]
At $n=.1$ we use the tangents $\log(6h)\le6h-1$ and $-\log(1-h)\ge\log\frac65+\frac65(h-\frac16)$, and $\log\frac65>.182$ from Lemma~\ref{lem:logs}. They give
\[
 2T(.1,h)=-.116-.2\log(6h)-1.6\log(1-h)>.0552+.72h>.82(.06+.86h)\ge.82\,\eta(\ell).
\]
By affine interpolation $2T(n,h)>(1-1.8n)\eta(\ell)\ge F_\beta\eta(\ell)$ for $0<n\le.1$. This is \eqref{eq:Tgoal}.
\end{proof}

We can now conclude the case of a nonpositive exponent.

\begin{proposition}\label{prop:nonpositive}
Let $-1<\alpha\le0$ and $\alpha\le\beta<1$. Then two profiles of the same mass are equal almost everywhere.
\end{proposition}

\begin{proof}
If $\beta-\alpha\le\frac12$, this follows from Proposition~\ref{prop:small} and Lemma~\ref{lem:reduction}.

Let $\beta-\alpha>\frac12$, and let $\varphi_1,\varphi_2$ be profiles with $p_1(0)=p_2(0)$. By a common dilation, which exists by Lemma~\ref{lem:dilation}, we may assume that both values are $1$. If $\beta<0$, then $U=0$ by Proposition~\ref{prop:betaneg}. If $\beta\ge0$, the bracket in \eqref{eq:scalarform} is positive by Proposition~\ref{prop:bracket}. So $WU^2=0$ almost everywhere, and $U=0$ by continuity. In both cases $v=0$, that is, $p_1q_1=p_2q_2$. By \eqref{eq:product}, $(C_1/s)'=(C_2/s)'$. Since
\[
 \frac{C_i(s)}s=\int_0^\infty k_0(sx)\,x\varphi_i(x)\dd x\to0\qquad(s\to\infty)
\]
by dominated convergence, $C_1=C_2$. This is the hypothesis (2) of Lemma~\ref{lem:reduction}, and the proposition follows.
\end{proof}
\section{Continuation in the exponents}\label{sec:continuation}

We turn to two positive exponents. In this section $0<\alpha\le\beta$ and $\lambda=\alpha+\beta<1$. We reduce uniqueness to a statement about the linearized equation at a single profile. The reduction is a continuation argument. The number of profiles of mass one cannot change along a path of exponents on which the linearized equation has no nontrivial solution of mass zero. The path starts at the product kernel, where uniqueness is known.

\subsection{Statement}

\begin{definition}\label{def:tangent}
Let $\varphi$ be a profile. A \emph{tangent} at $\varphi$ is a measurable function $\xi$ on $(0,\infty)$ with $|\xi(x)|\le C_\xi x^{-1-\lambda}(1+x)^{-3}$ for some constant $C_\xi$ and almost every $x$, which satisfies
\begin{equation}\label{eq:tangent}
 x^2\xi(x)=\iint_{0<y<x<y+z}yK(y,z)\bigl[\varphi(y)\xi(z)+\xi(y)\varphi(z)\bigr]\dd y\dd z\qquad\text{for almost every }x>0 .
\end{equation}
The number $\int_0^\infty x\xi(x)\dd x$ is the \emph{mass} of $\xi$. The pair $(\alpha,\beta)$ is \emph{nondegenerate} if $\xi=0$ is the only tangent of mass zero at every profile of mass one.
\end{definition}

The bound on $\xi$ is natural. We show in Lemma~\ref{lem:envelope} that every profile satisfies it. The derivative of the dilations $\varphi_\kappa$ at $\kappa=1$ is a tangent as well, by Lemma~\ref{lem:dilation-tangent}. Its mass is $\lambda-1$ times the mass of $\varphi$, which is not zero.

\begin{theorem}\label{thm:continuation}
Let $(\alpha_0,\beta_0)$ and $(\alpha_1,\beta_1)$ satisfy $0<\alpha_i\le\beta_i$ and $\alpha_i+\beta_i<1$. Suppose that every point of the segment between them is nondegenerate. If there is at most one profile of each mass for $(\alpha_0,\beta_0)$, then the same is true for $(\alpha_1,\beta_1)$.
\end{theorem}

The theorem is used with $\alpha_0=\beta_0=\alpha_1$. By Proposition~\ref{thm:product} uniqueness holds at this starting point. What remains is the nondegeneracy for all $0<\alpha\le\beta$ with $\alpha+\beta<1$. This is the subject of Sections~\ref{sec:bounds} to~\ref{sec:regions}.

The proof has four steps. First we bound all profiles of mass one, uniformly for exponents in a compact set. Then we identify their behavior at small sizes: $x^{1+\lambda}\varphi(x)$ tends to an explicit constant. This is the main difficulty, and it is a nonlinear rigidity statement for solutions on the whole line. The third step is the corresponding linear statement. It shows that the linearized operator is an isomorphism when it is injective. The last step is the implicit function theorem together with compactness.

Throughout the section $\mathcal K$ denotes a compact subset of $\{0<\alpha\le\beta,\ \alpha+\beta<1\}$. Constants depend only on $\mathcal K$ unless we say otherwise. We write $\theta=1-\lambda$. Sums over $(i,j)$ run over the two pairs $(\alpha,\beta)$ and $(\beta,\alpha)$.

\subsection{Logarithmic variables}

Put $v=\log x$ and
\[
 \Omega=\{(y,z):0<y<1,\ z>1-y\},\qquad w(y,z)=\sum_{(i,j)}y^{-i}z^{-1-j}.
\]
For bounded measurable functions $f,g$ on $\R$ let
\[
 B(f,g)(v)=\iint_\Omega w(y,z)\,f(v+\log y)\,g(v+\log z)\dd y\dd z .
\]
The integral $W=\iint_\Omega w$ is finite, because $\int_{1-y}^\infty z^{-1-j}\dd z=(1-y)^{-j}/j$ and $i,j<1$. Let
\[
 c=\frac1W,\qquad \mathcal B=cB .
\]
Write a profile as
\begin{equation}\label{eq:fphi}
 \varphi(x)=c\,x^{-1-\lambda}f(\log x).
\end{equation}
The substitution $y\mapsto xy$, $z\mapsto xz$ turns \eqref{eq:flux} into
\begin{equation}\label{eq:fixed}
 f=\mathcal B(f,f).
\end{equation}
The constant function $f=1$ is a solution. It corresponds to the pure power $cx^{-1-\lambda}$, which has infinite mass. Lemma~\ref{lem:weak} and the product identity of Proposition~\ref{prop:product} only use Tonelli's theorem. They hold for every measurable $\varphi\ge0$ that satisfies \eqref{eq:flux}, also if its mass is infinite. We use them in this generality below.

If $f$ is bounded and measurable, the right side of \eqref{eq:fixed} is continuous, as we see in Lemma~\ref{lem:equi}. We always choose the continuous representative of $f$.

\begin{lemma}\label{lem:envelope}
There is a constant $C$ such that every profile $\varphi$ of mass one with $(\alpha,\beta)\in\mathcal K$ satisfies
\[
 x^{1+\lambda}(1+x)^3\varphi(x)\le C\qquad\text{for almost every }x>0 .
\]
\end{lemma}

\begin{proof}
Choose $\delta_0\in(0,1)$ with $\alpha\ge\delta_0$ and $\lambda\le1-\delta_0$ on $\mathcal K$.

\emph{Step 1: the fifth moment.} Use \eqref{eq:weak} with $h(t)=\min(t,R)^3$. Let $M=\max(y,z)$. Then $K(y,z)\le2M^\lambda$ and the bracket in \eqref{eq:weak} is at most $16\,yz\min(M,R)^3$, since $h\le8\min(M,R)^3$ on $(0,2M)$. So
\[
 I_R:=\int x^2\min(x,R)^3\varphi\dd x\le16\iint M^\lambda\,yz\min(M,R)^3\varphi(y)\varphi(z)\dd y\dd z .
\]
Let $X\ge1$ be defined by $X^{-\delta_0}=1/128$. For $M\le X$ we use $M^\lambda\le X$. For $M>X$ we use $M^\lambda\le X^{-\delta_0}M$. Since the mass is one, we get
\[
 I_R\le16X^4+\frac{16}{128}\cdot2\int y^2\min(y,R)^3\varphi(y)\dd y=16X^4+\tfrac14I_R .
\]
The quantity $I_R$ is finite by Lemma~\ref{lem:moments}. Hence $I_R\le22X^4$, and $R\to\infty$ bounds $M_5$.

\emph{Step 2: integrals over $(0,X)$ and $(X,\infty)$.} Let $\{i,j\}=\{\alpha,\beta\}$. Proposition~\ref{prop:product} gives $\int k(sx)x^j\varphi\dd x\le s^i$. With $k(u)\ge\frac12\min(1,u)$ and $s=1/X$ we obtain, for every $X>0$,
\begin{equation}\label{eq:shell}
 \int_0^Xx^{1+j}\varphi\dd x\le2X^{1-i},\qquad\int_X^\infty x^j\varphi\dd x\le2X^{-i},\qquad\int_X^\infty x^j(1+x)^3\varphi\dd x\le CX^{-i}.
\end{equation}
The last bound follows from the second and from $(1+x)^3\le4(1+x^3)$. Indeed $\int_X^\infty x^{j+3}\varphi$ is bounded for $X\le1$, and for $X\ge1$ it is at most $X^{-i}\int x^{\lambda+3}\varphi$. The moments of orders between $1$ and $5$ are bounded by Step 1.

\emph{Step 3: an integral inequality.} Put $F(t)=t^{1+\lambda}(1+t)^3\varphi(t)$ and fix $\vartheta\in(0,1]$. In the integral
\[
 F(t)=t^{\lambda-1}(1+t)^3\sum_{(i,j)}\iint_{y<t<y+z}y^{1+i}z^j\varphi(y)\varphi(z)\dd y\dd z
\]
we distinguish three parts. If $y\le t/2$, then $z>t/2$ and $(1+t)^3\le8(1+z)^3$. By \eqref{eq:shell} this part is at most $Ct^{\lambda-1}t^{1-j}t^{-i}=C$. If $y>t/2$ and $z>\vartheta t/2$, then $y^{1+i}\le ty^i$ and $(1+t)^3\le8(1+y)^3$. This part is at most $Ct^\lambda t^{-j}(\vartheta t)^{-i}\le C_\vartheta$. In the last part $t/2<y<t$ and $z\le\vartheta t/2$. Here
\[
 y^{1+i}\varphi(y)=y^{-j}(1+y)^{-3}F(y)\le16\,t^{-j}(1+t)^{-3}F(y).
\]
So $F\le C_\vartheta+TF$ almost everywhere, where
\[
 TF(t)=16\sum_{(i,j)}t^{i-1}\int_0^{\vartheta t/2}z^j\varphi(z)\int_{t-z}^tF(y)\dd y\dd z .
\]
The operator $T$ is positive. By \eqref{eq:shell}, $T1(t)\le16\sum t^{i-1}\cdot2(\vartheta t)^{1-i}\le64\,\vartheta^{\delta_0}$. Let $F\ge0$ be integrable. In $\int TF\dd t$ we integrate first over $t\in(y,y+z)$, for fixed $y$ and $z$. There $z\le\vartheta t/2\le t/2$ gives $y\ge t/2$, hence $z\le\vartheta y$, and $t^{i-1}\le y^{i-1}$. The same bound gives $\int TF\le64\,\vartheta^{\delta_0}\int F$. We fix $\vartheta$ with $64\,\vartheta^{\delta_0}\le\frac12$.

\emph{Step 4: absorption.} Let $C=C_\vartheta$ and $u=(F-2C)_+$. The function $F$ is integrable, because $F\le4(x^{1+\lambda}+x^{4+\lambda})\varphi$ and $1\le1+\lambda$, $4+\lambda\le5$. So $u\in L^1(0,\infty)$. From $F\le u+2C$ we get $TF\le Tu+C$ and $F-2C\le Tu$. As $Tu\ge0$, this gives $u\le Tu$ and $\int u\le\frac12\int u$. Hence $u=0$ and $F\le2C$.
\end{proof}

By the lemma the function $f$ in \eqref{eq:fphi} is bounded by a constant that depends only on $\mathcal K$.

\subsection{Compactness}

\begin{lemma}\label{lem:equi}
For every $\varepsilon>0$ there is $d>0$, depending only on $\mathcal K$ and $\varepsilon$, such that
\[
 |B(f,g)(v+u)-B(f,g)(v)|\le\varepsilon\,\|f\|_\infty\|g\|_\infty\qquad\text{for }|u|\le d,\ v\in\R,
\]
and all bounded measurable $f,g$.
\end{lemma}

\begin{proof}
The function $w$ is homogeneous of degree $-1-\lambda$. So
\[
 B(f,g)(v+u)=\iint w_u(y,z)f(v+\log y)g(v+\log z)\dd y\dd z,\qquad w_u=e^{-\theta u}w\,\one_{e^u\Omega}.
\]
The choice $f=g=1$ shows $\iint w_u=\iint w\one_\Omega$. Therefore
\[
 \iint|w_u-w\one_\Omega|=2\iint(w\one_\Omega-w_u)_+\le2\iint_\Omega w\bigl(\one_{\Omega\setminus e^u\Omega}+1-e^{-|u|}\bigr).
\]
If $0<l\le\alpha\le\beta\le l'<1$ on $\mathcal K$, then $w\le2y^{-l'}(z^{-1-l}+z^{-1-l'})$ on $\Omega$. The right side is integrable on $\Omega$. By dominated convergence the bound tends to $0$ as $u\to0$, uniformly on $\mathcal K$.
\end{proof}

\begin{lemma}\label{lem:lipschitz}
Let $C>0$. Every solution of \eqref{eq:fixed} with $|f|\le C$ and $(\alpha,\beta)\in\mathcal K$ is Lipschitz continuous, with a constant that depends only on $\mathcal K$ and $C$.
\end{lemma}

\begin{proof}
For $\tau>0$ let $D(v)=f(v+\tau)-f(v)$ and $M=\sup|D|\le2C$. Then
\[
 D=\mathcal B\bigl(D,f(\cdot+\tau)\bigr)+\mathcal B(f,D).
\]
By Lemma~\ref{lem:equi} there is $d>0$ with $|D(v+u)-D(v)|\le M/2$ for $|u|\le d$. If $\tau>d$, then $|D|\le2C\tau/d$. Let $\tau\le d$ and let $n$ be the integer part of $d/\tau$. Since $\sum_{l<n}D(v+l\tau)=f(v+n\tau)-f(v)$, we have
\[
 nD(v)=f(v+n\tau)-f(v)-\sum_{l=0}^{n-1}\bigl[D(v+l\tau)-D(v)\bigr].
\]
So $|D(v)|\le2C/n+M/2$. Taking the supremum gives $M\le4C/n\le8C\tau/d$.
\end{proof}

Consequently a sequence of solutions with exponents in $\mathcal K$ and a common bound has a subsequence along which the exponents converge and the solutions converge locally uniformly. The limit solves \eqref{eq:fixed} for the limit exponents, by dominated convergence. The same applies to arbitrary translates of solutions, because \eqref{eq:fixed} is invariant under translations. We call this fact \emph{compactness of translates}.

\begin{lemma}\label{lem:small-left}
Let $C\ge1$. There is $\eta\in(0,1)$, depending only on $\mathcal K$ and $C$, with the following properties. Let $f$ be a solution of \eqref{eq:fixed} with $0\le f\le C$.
\begin{enumerate}
\item If $f\le\frac14$ on $(-\infty,V+1/\eta]$, then $f=0$ on $(-\infty,V]$.
\item If $f=0$ on $(-\infty,V-\eta]$, then $f=0$ on $(-\infty,V]$.
\item If $f$ has a zero, then $f=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $S_\eta=\{(y,z)\in\Omega:\log y>-\eta\text{ or }\log z>1/\eta\}$. These sets decrease to the empty set as $\eta\to0$. So we can choose $\eta$ with $cC\iint_{S_\eta}w\le\frac14$ on $\mathcal K$. Let $Z=\sup_{(-\infty,V]}f$ and $v\le V$. In $f(v)=\mathcal B(f,f)(v)$ the first factor is at most $Z$, because $v+\log y<V$. The part over $S_\eta$ is at most $Z/4$. On $\Omega\setminus S_\eta$ the second factor is at most $\frac14$ under the hypothesis of (1), and the first factor vanishes under the hypothesis of (2). So this part is at most $Z/4$ as well. Hence $Z\le Z/2$ and $Z=0$.

Let $f(v_0)=0$. The integrand in $\mathcal B(f,f)(v_0)$ is continuous and nonnegative, so it vanishes on $\Omega$. At the points $y=z\in(\frac12,1)$ this gives $f=0$ on $(v_0-\log2,v_0)$. By iteration $f=0$ on $(-\infty,v_0]$. Then (2) extends the zero set to the right in steps of length $\eta$.
\end{proof}

\begin{lemma}\label{lem:lower-left}
There are $\delta_1>0$ and $V\in\R$, depending only on $\mathcal K$, such that the function $f$ in \eqref{eq:fphi} of every profile of mass one satisfies $f\ge\delta_1$ on $(-\infty,V]$. Moreover $f>0$ on $\R$.
\end{lemma}

\begin{proof}
The mass condition reads $c\int e^{\theta v}f(v)\dd v=1$. By Lemma~\ref{lem:envelope} we have $f(v)\le C(1+e^v)^{-3}$, so the tails of this integral are uniformly small. Hence there are $R$ and $\varepsilon_0>0$ such that each $f$ takes a value of at least $\varepsilon_0$ in $[-R,R]$. In particular $f\ne0$, and $f>0$ by Lemma~\ref{lem:small-left}(3).

Suppose the first claim is false. Then there are profiles with functions $f_n$ and points $v_n\to-\infty$ with $f_n(v_n)\to0$. By compactness of translates, $f_n(v_n+\cdot)$ has a subsequential limit. It vanishes at $0$, so it is zero by Lemma~\ref{lem:small-left}(3). Let $\varepsilon_1=\min(\varepsilon_0,\frac14)$, and let $b_n$ be the first point to the right of $v_n$ with $f_n(b_n)=\varepsilon_1$. It exists for large $n$, and $b_n-v_n\to\infty$. Let $F$ be a subsequential limit of $f_n(b_n+\cdot)$. Then $F(0)=\varepsilon_1$ and $F\le\frac14$ on $(-\infty,0]$. By Lemma~\ref{lem:small-left}(1) and~(3) we get $F=0$. This is a contradiction.
\end{proof}

\subsection{The differentiated equation}

For $u>0$ put
\[
 \kappa_0(u)=u^{-1-\alpha}+u^{-1-\beta},\qquad\kappa(u)=\sum_{(i,j)}u^{-1-i}(1-u)^{-1-j}\quad(0<u<1).
\]

\begin{lemma}\label{lem:flux-derivative}
Let $f$ be bounded and Lipschitz continuous. Then $B(f,f)$ is continuously differentiable, and $B(f,f)'+\theta B(f,f)=R[f]$ with
\begin{equation}\label{eq:Rf}
 R[f](v)=\int_0^\infty\Bigl[\kappa_0(u)f(v)f(v+\log u)-\one_{u<1/2}\,\kappa(u)f(v+\log u)f(v+\log(1-u))\Bigr]\dd u .
\end{equation}
The integral converges absolutely.
\end{lemma}

\begin{proof}
For $u<\frac12$ we have $\kappa-\kappa_0=O(u^{-\beta})$ and $f(v)-f(v+\log(1-u))=O(u)$. So the integrand in \eqref{eq:Rf} is $O(u^{-\beta})$ near $0$. At infinity it is $O(u^{-1-\alpha})$.

Let $F(y)=f(\log y)$ and
\[
 \sigma(y,z)=\bigl(y^{-1-\alpha}z^{-1-\beta}+y^{-1-\beta}z^{-1-\alpha}\bigr)F(y)F(z).
\]
By homogeneity $x^\theta B(f,f)(\log x)=\iint_{0<y<x<y+z}y\,\sigma(y,z)\dd y\dd z$. For $\varepsilon>0$ let $J_\varepsilon(x)$ be the same integral restricted to $y,z>\varepsilon$. By Fubini's theorem $J_\varepsilon$ is absolutely continuous, and for $x>2\varepsilon$
\[
 J_\varepsilon'(x)=x\int_\varepsilon^\infty\sigma(x,z)\dd z-\int_\varepsilon^{x-\varepsilon}y\,\sigma(y,x-y)\dd y .
\]
The first term comes from the boundary $y=x$ and the second from $y+z=x$. Since $\sigma$ is symmetric, the second integral equals $x\int_\varepsilon^{x/2}\sigma(z,x-z)\dd z$. We substitute $z=xu$ and obtain
\[
 J_\varepsilon'(x)=x^{-\lambda}\int_{\varepsilon/x}^\infty[\,\cdots]\dd u
\]
with the integrand of \eqref{eq:Rf} at $v=\log x$. As $\varepsilon\to0$, this converges to $x^{-\lambda}R[f](\log x)$, boundedly on compact intervals. So
\[
 x^\theta B(f,f)(\log x)\Big|_{x_1}^{x_2}=\int_{x_1}^{x_2}x^{-\lambda}R[f](\log x)\dd x .
\]
The function $R[f]$ is continuous by dominated convergence. Differentiation gives the claim.
\end{proof}

For a bounded solution of \eqref{eq:fixed} the lemma gives $f\in C^1$ and
\begin{equation}\label{eq:fprime}
 f'=cR[f]-\theta f .
\end{equation}
For $f=1$ we get $cR[1]=\theta$.

We need one more elementary fact. It expresses that the two halves of $(0,1)$ can be mapped to $(0,1)$ by $u\mapsto u/(1-u)$.

\begin{lemma}\label{lem:halves}
Let $h$ be continuous on $(0,\infty)$ with $|h(u)|\le Cu^{-1-\beta}$ for $u\le1$. If the function
\[
 \Delta h(u)=h(u)+h(1-u)-(1-u)^{-2}h\Bigl(\frac u{1-u}\Bigr)
\]
is integrable on $(0,\frac12)$, then $\int_0^{1/2}\Delta h\dd u=0$.
\end{lemma}

\begin{proof}
Let $H(x)=\int_{1/2}^xh$. Then $\Delta h$ is the derivative of $H(u)-H(1-u)-H(u/(1-u))$. At $u=\frac12$ this function equals $-H(1)$. As $u\to0$ the difference $H(u)-H(u/(1-u))$ is $O(u^2u^{-1-\beta})$ and tends to $0$. So the function tends to $-H(1)$ there as well.
\end{proof}

Put
\begin{equation}\label{eq:Nrho}
 N(u)=(1+u)^\lambda\kappa_0(u),\qquad\rho(u)=\frac{N(u)}{\kappa(u)}\quad(0<u<1).
\end{equation}
A direct computation gives
\begin{equation}\label{eq:Ntransform}
 (1-u)^{-2}N\Bigl(\frac u{1-u}\Bigr)=\kappa(u).
\end{equation}
Since $(1-u)^{-1}>1+u$, we have $\kappa>N$ on $(0,1)$ and $\kappa-N=O(u^{-\beta})$ at $0$.

\subsection{Solutions on the whole line}

The next proposition is the nonlinear rigidity statement. It occupies this and the following two subsections.

\begin{proposition}\label{prop:rigid}
Let $f$ be a solution of \eqref{eq:fixed} on $\R$ with $0<\delta_1\le f\le C$ for some constants. Then $f=1$.
\end{proposition}

Fix such an $f$. By Lemma~\ref{lem:lipschitz} it is Lipschitz continuous. We say that a function $E(N)$ of $N\ge0$ is an \emph{end error} if it is bounded, and if it tends to $0$ as $N\to\infty$ in the case that $f(v)\to1$ for $v\to-\infty$ and for $v\to\infty$. Most end errors arise as follows. Let $g$ be bounded and $l\in\R$. Then
\begin{equation}\label{eq:shift}
 \int_{-N}^N\bigl[g(v+l)-g(v)\bigr]\dd v=\int_N^{N+l}g\dd v-\int_{-N}^{-N+l}g\dd v ,
\end{equation}
which is at most $2|l|\sup|g|$ and tends to $0$ if $g$ has the same limit at both ends. Dominated convergence extends this to averages over a parameter: if $g_u$ is bounded and has equal limits at both ends when $f$ does, and if $\int|\omega(u)l(u)|\dd u<\infty$, then the integral of $\int\omega(u)[g_u(v+l(u))-g_u(v)]\dd u$ over $(-N,N)$ is an end error. Here the $g_u$ are uniformly bounded and uniformly Lipschitz, so that all integrals converge.

\begin{lemma}\label{lem:excess}
There is an end error $E$ with $\int_{-N}^N(f-1)\dd v\le E(N)$ for all $N\ge0$.
\end{lemma}

\begin{proof}
Let $\varphi$ be given by \eqref{eq:fphi}, and take $s=e^{-v}$ in the product identity $\int j(sx)\varphi\dd x=A(s)B(s)$ of Proposition~\ref{prop:product}. With $x=e^{v+u}$ we find
\begin{gather*}
 A=c\,s^\alpha\!\int H_\alpha(u)f(v+u)\dd u,\qquad B=c\,s^\beta\!\int H_\beta(u)f(v+u)\dd u,\\
 \int j(sx)\varphi\dd x=c\,s^\lambda\!\int H_\lambda(u)f(v+u)\dd u
\end{gather*}
with $H_\mu(u)=e^{-\mu u}k(e^u)$ for $\mu=\alpha,\beta$ and $H_\lambda(u)=e^{-\lambda u}j(e^u)$. These kernels are positive and decay exponentially. Let $\mathcal P,\mathcal Q,\mathcal Z$ be the averages of $f$ against the normalized kernels $H_\alpha,H_\beta,H_\lambda$. Since $f=1$ is a solution too, the constants cancel and
\begin{equation}\label{eq:PQZ}
 \mathcal P\mathcal Q=\mathcal Z .
\end{equation}

We next express $\mathcal P$ by $\mathcal Z$. Proposition~\ref{prop:recovery} with $\mu=\beta$ applies to the restriction of $\varphi$ to $(0,R)$, because $\int_0^Rx^{1+\beta}\varphi<\infty$. All coefficients in \eqref{eq:recovery} are positive for $\mu=\beta$. So we may let $R\to\infty$ by monotone convergence. We multiply the resulting formula by $s^{1-\alpha}$. The functions $s^{1-\alpha}E$ and $s^{1-\alpha}U$ are constant multiples of $\mathcal P$ and $\mathcal Z$. In the variable $v=-\log s$ the past and the future are exchanged. The term with $L_1$ becomes an average over $v+y$ with rate $\alpha$, and the terms with $R_l$ become averages over $v-y$ with rates $l+1-\alpha$. Hence
\[
 \mathcal P=\sum_{n\ge0}\omega_n\,\mathcal U_n,\qquad \mathcal U_n(v)=r_n\int_0^\infty e^{-r_ny}\mathcal Z(v\pm y)\dd y,\qquad\omega_n\ge0 ,
\]
with the rates $r_0=\alpha$ and $r_{l+1}=l+1-\alpha$. Inserting $f=1$ shows $\sum\omega_n=1$. All rates are at least $\alpha$, since $\alpha<\frac12$.

By Jensen's inequality $1/\mathcal P\le\sum\omega_n/\mathcal U_n$. So \eqref{eq:PQZ} gives
\[
 \mathcal Q-1\le\sum_n\omega_n\Bigl(\frac{\mathcal Z}{\mathcal U_n}-1\Bigr)=\sum_n\omega_n\Bigl(\mp\frac{\mathcal U_n'}{r_n\,\mathcal U_n}\Bigr),
\]
because $\mathcal U_n'=\pm r_n(\mathcal U_n-\mathcal Z)$. We integrate the right side over $(-N,N)$ and obtain the sum of the numbers $\mp(\omega_n/r_n)[\log\mathcal U_n]_{-N}^N$. All $\mathcal U_n$ take values in $[\delta_1,C]$, and they tend to $1$ at both ends if $f$ does. By dominated convergence this is an end error. Finally $f-\mathcal Q$ is an average of the differences $f(v)-f(v+u)$ against a kernel with finite first moment. So its integral is an end error as well.
\end{proof}

For $x>0$ let
\[
 e(x)=x\log x-x+1,\qquad d(x)=x-1-\log x .
\]
Both functions are nonnegative and vanish only at $x=1$. For $0<u<\frac12$ and $v\in\R$ write
\[
 a=\frac{f(v+\log u)}{f(v)},\qquad b=\frac{f(v+\log(1-u))}{f(v)}
\]
and define
\begin{equation}\label{eq:entropy}
 \mathcal E(v)=\int_0^{1/2}\kappa(u)f(v)\Bigl[(1-\rho(u))e(a)+a\,d(b)-\rho(1-u)e(b)\Bigr]\dd u .
\end{equation}

\begin{lemma}\label{lem:entropy}
The integral \eqref{eq:entropy} converges absolutely and $\mathcal E$ is continuous. There is an end error $E$ with
\[
 \int_{-N}^N\mathcal E\dd v=\frac\theta c\int_{-N}^N(f-1)\dd v+E(N).
\]
\end{lemma}

\begin{proof}
We have $\kappa(1-\rho)=\kappa-N=O(u^{-\beta})$. Since $b-1=O(u)$, both $d(b)$ and $e(b)$ are $O(u^2)$. So the integrand is $O(u^{-\beta})$, uniformly in $v$. Continuity follows by dominated convergence.

Fix $v$ and write $F=f(v)$, $A=f(v+\log u)$ and $B=f(v+\log(1-u))$. For $0<u<\frac12$ put $\omega=u/(1-u)$ and
\[
 g_u(x)=f(x+\log\omega)\bigl[\log f(x+\log\omega)-\log f(x)\bigr]-f(x+\log\omega).
\]
Since $\log(1-u)+\log\omega=\log u$, we have $g_u(v+\log(1-u))=A\log(A/B)-A$. Therefore
\[
 F e(a)-A\log b=g_u(v+\log(1-u))+F .
\]
Let $h(u)=N(u)\bigl[g(u)+F\bigr]$ where $g(u)=f(v+\log u)\log\bigl(f(v+\log u)/F\bigr)-f(v+\log u)$. Then $h(u)=N(u)Fe(a)$, and \eqref{eq:Ntransform} gives $(1-u)^{-2}h(\omega)=\kappa(u)[g_u(v)+F]$. Moreover $\kappa(u)\rho(1-u)=N(1-u)$, because $\kappa(1-u)=\kappa(u)$. Collecting terms, the integrand of \eqref{eq:entropy} equals
\begin{equation}\label{eq:entropy-pointwise}
 \kappa(u)\bigl[g_u(v+\log(1-u))-g_u(v)\bigr]+\kappa(u)A\Bigl(\frac BF-1\Bigr)-\Delta h(u).
\end{equation}
The first two terms are $O(u^{-\beta})$. So $\Delta h$ is integrable, and its integral vanishes by Lemma~\ref{lem:halves}. For the second term let $\kappa_1(u)=\kappa_0(u)-\one_{u<1/2}\kappa(u)$. The definition \eqref{eq:Rf} gives
\[
 \int_0^{1/2}\kappa A\Bigl(\frac BF-1\Bigr)\dd u=-\frac{R[f](v)}F+\int_0^\infty\kappa_1(u)f(v+\log u)\dd u .
\]
We insert $R[f]=(f'+\theta f)/c$ and $\int\kappa_1=R[1]=\theta/c$. Altogether
\begin{multline*}
 \mathcal E(v)=\int_0^{1/2}\kappa(u)\bigl[g_u(v+\log(1-u))-g_u(v)\bigr]\dd u\\
 +\int_0^\infty\kappa_1(u)\bigl[f(v+\log u)-f(v)\bigr]\dd u+\frac\theta c\bigl(f(v)-1\bigr)-\frac{f'(v)}{cf(v)} .
\end{multline*}
We integrate over $(-N,N)$. The last term gives a difference of logarithms of $f$ at the two ends. The two integrals over $u$ have the form discussed after \eqref{eq:shift}. Indeed $\kappa(u)\log(1-u)=O(u^{-\beta})$, and $\kappa_1(u)\log u$ is integrable. The functions $g_u$ are uniformly bounded and Lipschitz, and they tend to $-1$ where $f$ tends to $1$.
\end{proof}

\subsection{The slope bound}

To see that the bracket in \eqref{eq:entropy} is nonnegative we need a bound for the growth of $f$.

\begin{lemma}\label{lem:slope}
For $f$ as in Proposition~\ref{prop:rigid} we have $f'\le\bigl(1+\frac\lambda4\bigr)f$.
\end{lemma}

\begin{proof}
Let $\sigma=\sup f'/f$. Suppose that $\sigma>1+\lambda/4$. By compactness of translates, and since \eqref{eq:fprime} passes to the limit, there is a solution with the same bounds for which the supremum is attained at $v=0$. We call it $f$ again. So $f'\le\sigma f$ and $f'(0)=\sigma f(0)$. Put
\[
 s=\sigma-\lambda>1-\tfrac34\lambda>\tfrac14 .
\]
Let $\varphi$ be given by \eqref{eq:fphi} and $D_0=\varphi(1)$. Then
\begin{equation}\label{eq:extremal}
 \varphi(x)\ge D_0x^{s-1}\quad(x<1),\qquad\varphi(x)\le D_0x^{s-1}\quad(x>1).
\end{equation}
For $\mu\in\{0,\alpha,\beta\}$ let $T_\mu=\int_1^\infty x^\mu\varphi\dd x$, and for $\mu\in\{\alpha,\beta\}$ let $U_\mu=\int_0^1x^{1+\mu}\varphi\dd x$. These integrals are finite, because $f$ is bounded.

\emph{Two inequalities.} By \eqref{eq:fprime}, $cR[f](0)=(1+s)f(0)$. Put $S(u)=\kappa(u)f(\log u)f(\log(1-u))$. This function is symmetric about $u=\frac12$. So its integral over $(d,\frac12)$ equals that of $(1-u)S(u)$ over $(d,1-d)$, and
\[
 R[f](0)=\lim_{d\to0}\Bigl[\int_d^\infty\kappa_0(u)f(0)f(\log u)\dd u-\int_d^{1-d}(1-u)S(u)\dd u\Bigr].
\]
By the choice of $\sigma$ we have $f(\log(1-u))\ge f(0)(1-u)^\sigma$. Since $\sigma-j=s+i$, this gives
\[
 (1-u)S(u)\ge f(0)f(\log u)\sum_{(i,j)}u^{-1-i}(1-u)^{s+i}.
\]
Using $cf(\log u)u^{-1-i}=u^j\varphi(u)$ we obtain
\begin{equation}\label{eq:slopeV}
 1+s\le T_\alpha+T_\beta+\sum_{(i,j)}\int_0^1x^j\varphi(x)\bigl[1-(1-x)^{s+i}\bigr]\dd x .
\end{equation}
Next we take $h(t)=t^{-2}\one_{t>1}$ in \eqref{eq:weak}. The bracket equals $\min(y,1)+\min(z,1)-\min(y+z,1)$. It is $1$ if $y,z>1$, it is the smaller variable if exactly one variable exceeds $1$, and it is nonnegative otherwise. Hence
\begin{equation}\label{eq:slopeT}
 T_0\ge T_\alpha T_\beta+U_\alpha T_\beta+U_\beta T_\alpha .
\end{equation}

\emph{Comparison with the power.} Write $T_0=D_0Z$ and $T_\mu=D_0(Z+Z_\mu)$ for $\mu=\alpha,\beta$. Then $Z>0$ and $0\le Z_\alpha\le Z_\beta$. By \eqref{eq:extremal},
\[
 U_\mu\ge\frac{D_0}{1+s+\mu}.
\]
Bernoulli's inequality gives $0\le1-(1-x)^{s+i}\le(1+s)x$ on $(0,1)$. So $\varphi$ may be replaced by $D_0x^{s-1}$ in $\int_0^1x^j\varphi\,[(1+s)x-1+(1-x)^{s+i}]\dd x$ to obtain a lower bound. This means
\[
 \int_0^1x^j\varphi\bigl[1-(1-x)^{s+i}\bigr]\dd x\le(1+s)U_j-D_0\Bigl[\frac{1+s}{1+s+j}-\int_0^1x^{s+j-1}\bigl(1-(1-x)^{s+i}\bigr)\dd x\Bigr].
\]
We sum over the two pairs, and we write $b_*$ for the sum of the two brackets. We show below that $b_*>\frac13$. Multiply \eqref{eq:slopeV} by $Z$ and \eqref{eq:slopeT} by $(1+s)/D_0$. After subtraction and division by $D_0$ the terms $(1+s)Z(U_\alpha+U_\beta)$ cancel, and we get
\begin{equation}\label{eq:slope-combined}
 b_*Z+(1+s)(Z+Z_\alpha)(Z+Z_\beta)+(1+s)\Bigl[\frac{Z_\beta}{1+s+\alpha}+\frac{Z_\alpha}{1+s+\beta}\Bigr]\le Z\bigl(2Z+Z_\alpha+Z_\beta\bigr).
\end{equation}
Let $\Sigma=Z_\alpha+Z_\beta$. In the bracket the larger number $Z_\beta$ has the larger weight. By convexity the bracket times $1+s$ is at least
\[
 \frac{1+s}{1+s+\lambda/2}\,\Sigma\ge\tfrac57\Sigma .
\]
The last step is $4(1+s)\ge5\lambda$, which follows from $s>1-\frac34\lambda$. We drop $(1+s)Z_\alpha Z_\beta$ in \eqref{eq:slope-combined} and arrive at
\begin{equation}\label{eq:slope-final}
 \tfrac13Z+\bigl(sZ+\tfrac57\bigr)\Sigma<(1-s)Z^2 .
\end{equation}
This is impossible if $s\ge1$.

\emph{A lower bound for $\Sigma$.} Let $\frac14<s<1$ and put $r=\lambda/(2s)$ and $\varkappa=(8s-2)/(9s)$. Then $0<\varkappa<1$. From $\lambda>\frac43(1-s)$ we get $r>\frac{2(1-s)}{3s}\ge\frac{4-7s}{9s}=1-2\varkappa$. So for $X\ge0$
\[
 (1+X)^{r-1}\ge(1+X)^{-2\varkappa}\ge(1+\varkappa X)^{-2},\qquad(1+X)^r-1\ge\frac{rX}{1+\varkappa X}.
\]
For $x>1$ let $m(x)=\min\bigl((x^s-1)/s,Z\bigr)$. Since $x^s\ge1+sm$, the inequality between the means gives
\[
 x^\alpha+x^\beta-2\ge2\bigl(x^{\lambda/2}-1\bigr)\ge2\bigl[(1+sm)^r-1\bigr]\ge\frac{\lambda m(x)}{1+\varkappa sZ}.
\]
We integrate against $\varphi$. Writing $m=Z-(Z-(x^s-1)/s)_+$ and using \eqref{eq:extremal},
\[
 \int_1^\infty m\varphi\dd x\ge ZT_0-D_0\int_1^\infty\Bigl(Z-\frac{x^s-1}s\Bigr)_+x^{s-1}\dd x=D_0Z^2-\tfrac12D_0Z^2 .
\]
Hence
\[
 \Sigma\ge\frac{\lambda Z^2}{2(1+\varkappa sZ)}\ge\frac{2(1-s)Z^2}{3(1+\varkappa sZ)}.
\]
We insert this into \eqref{eq:slope-final}, divide by $Z$ and multiply by $1+\varkappa sZ$. With $Y=(1-s)Z$ and $\varkappa s=(8s-2)/9$ the result is
\[
 \tfrac13+\tfrac13\varkappa sZ-\tfrac{11}{21}Y+\tfrac29Y^2<0 .
\]
But $\frac13-\frac{11}{21}Y+\frac29Y^2\ge\frac13-\frac98\bigl(\frac{11}{21}\bigr)^2>0$. This is a contradiction.

\emph{The bound $b_*>\frac13$.} Let $p=s+\beta$ and $q=s+\alpha$. Then $q\le p\le1+q$, $p+q>2-\frac\lambda2>\frac32$ and $2(1+s)>1+p+q$. Substituting $1-x$ for $x$ in one of the two integrals we find
\begin{multline*}
 \int_0^1x^{q-1}\bigl[1-(1-x)^p\bigr]\dd x+\int_0^1x^{p-1}\bigl[1-(1-x)^q\bigr]\dd x\\
 =\int_0^1\Bigl[1-(1-x^{q-1})\bigl(1-(1-x)^{p-1}\bigr)\Bigr]\dd x .
\end{multline*}
Suppose $q\ge1$ or $p\le1$. Then the two factors have the same sign, and the integral is at most $1$. Moreover
\[
 (1+s)\Bigl(\frac1{1+p}+\frac1{1+q}\Bigr)\ge\frac{4(1+s)}{2+p+q}>\frac{2(1+p+q)}{2+p+q}\ge\frac{10}7>\frac43 .
\]
So $b_*>\frac13$. Now let $q<1<p$, and write $p=1+c_1$, $q=1-d_1$. We have $c_1,d_1>0$, $c_1+d_1\le1$ and $e_1:=c_1-d_1>-\frac12$. From $(1-x)^{c_1-1}\ge1+(1-c_1)x$ we get $1-(1-x)^{c_1}\le c_1x+(1-c_1)x^2$. So the integral is at most
\[
 1+\int_0^1(x^{-d_1}-1)\bigl[c_1x+(1-c_1)x^2\bigr]\dd x=1+\frac{c_1d_1}{2(2-d_1)}+\frac{(1-c_1)d_1}{3(3-d_1)}\le1+\frac{d_1+2c_1d_1}6 .
\]
On the other hand
\[
 (1+s)\Bigl(\frac1{1+p}+\frac1{1+q}\Bigr)>\frac{(1+p+q)(2+p+q)}{2(1+p)(1+q)}=\frac{(3+e_1)(4+e_1)}{2(2+c_1)(2-d_1)}.
\]
It suffices that $3(3+e_1)(4+e_1)\ge(8+d_1+2\pi_1)(4+2e_1-\pi_1)$ with $\pi_1=c_1d_1$. The difference of the two sides is
\[
 4+5e_1+3e_1^2-2d_1(2+e_1)+\pi_1(d_1-4e_1+2\pi_1).
\]
Since $2d_1\le1-e_1$, the terms without $\pi_1$ are at least $2(1+e_1)(1+2e_1)\ge0$. If $e_1\le0$, the last term is nonnegative. If $e_1>0$, it is at least $-4\pi_1e_1\ge-e_1$, because $\pi_1\le\frac14$. In both cases the difference is nonnegative.
\end{proof}

\subsection{Positivity of the entropy and rigidity}

\begin{lemma}\label{lem:bracket}
Let $0<u<\frac12$ and $m=1+\lambda/4$. Suppose $a\ge u^m$ and $a\ge b\,\bigl(\frac u{1-u}\bigr)^m$ with $b>0$. Then
\[
 (1-\rho(u))e(a)+a\,d(b)-\rho(1-u)e(b)\ge\tfrac1{50}(1-\rho(u))e(a).
\]
\end{lemma}

\begin{proof}
\emph{Bounds for $\rho$.} We claim that
\begin{align}
 1-\rho(u)&\ge\frac{2u^2}{1+u},\label{eq:rho1}\\
 \rho(1-u)&\le\tfrac54u,\qquad\rho(1-u)\le\Bigl(\frac u{1-u}\Bigr)^m,\qquad\tfrac7{10}\rho(1-u)\le u^m,\label{eq:rho2}\\
 \rho(1-u)&\le u^m\quad\text{if }u\le\tfrac1{20}.\label{eq:rho3}
\end{align}
From the definitions,
\[
 \rho(x)=\frac{(1-x)(1+x)^\lambda(x^\alpha+x^\beta)(1-x)^\lambda}{x^\alpha(1-x)^\beta+x^\beta(1-x)^\alpha}.
\]
For \eqref{eq:rho1} we have to show that
\[
 (1+u)(1+u)^\lambda(u^\alpha+u^\beta)(1-u)^\lambda\le(1+2u)\bigl[u^\alpha(1-u)^\beta+u^\beta(1-u)^\alpha\bigr].
\]
Since $(1-u)^\mu(1+\mu u)\le1$ for $\mu=\alpha,\beta$, the right side is at least $(1+2u)(1-u)^\lambda[u^\alpha(1+\alpha u)+u^\beta(1+\beta u)]$. On the left $(1+u)^\lambda\le1+\lambda u$. So it suffices that
\[
 (1+\lambda u)(1+u)(u^\alpha+u^\beta)\le(1+2u)\bigl[u^\alpha(1+\alpha u)+u^\beta(1+\beta u)\bigr].
\]
The difference of the two sides is $u$ times
\[
 (1-\beta)u^\alpha+(1-\alpha)u^\beta+(\beta-\alpha)(u\,u^\beta-u\,u^\alpha),
\]
and $u\,u^\alpha\le u^\beta$ because $\beta-\alpha\le1$. So the difference is nonnegative.

For the other bounds put $r=1-u$. We have $r^\alpha+r^\beta\le1+r^\lambda\le2\bigl(\frac{1+r}2\bigr)^\lambda$, and the denominator of $\rho(r)$ is at least $2(ru)^{\lambda/2}$. So
\[
 \rho(r)\le u\,Y^{\lambda/2},\qquad Y=\frac{(1+r)^4u}{4r}.
\]
If $0<\nu\le1$ and $\nu^4Y^2\le X$, then $\nu\le\nu^\lambda$ gives $\nu\rho(r)\le u\,X^{\lambda/4}$. We use this four times. The function $(2-u)^4u$ has its maximum $1.6^4\cdot0.4<2.622$ at $u=\frac25$. With $(\nu,X)=(\frac45,1)$ we need $0.4096\,(2-u)^8u^2\le16(1-u)^2$. The left side is below $2.82$ and the right side is at least $4$. With $(\nu,X)=(r,u/r)$ we need $r^3(1+r)^8u\le16$. This holds because $(1-u)^3(1+u)^3\le1$, $(2-u)^8(1+\frac u2)^8\le256$ and
\[
 (1+u)^3\bigl(1+\tfrac u2\bigr)^8\ge(1+3u)(1+4u+7u^2)+3u^2\ge1+7u+22u^2>16u .
\]
With $(\nu,X)=(\frac7{10},u)$ we need $0.2401\,(2-u)^8u\le16(1-u)^2$. The left side is at most $0.63\,(2-u)^4$. So it suffices that $0.794\,(2-u)^2\le4(1-u)$. This is true at $u=0$ and $u=\frac12$, and hence between them by convexity. With $(\nu,X)=(1,u)$ and $u\le\frac1{20}$ we need $(2-u)^8u\le16(1-u)^2$. The left side is at most $12.8$ and the right side is at least $14.4$.

\emph{The bracket.} We use four elementary inequalities:
\begin{gather*}
 b\,d(b)\ge e(b)\quad(b\ge1),\qquad d(b)\ge e(b)\quad(b\le1),\qquad e(a)\ge\tfrac12(1-a)^2\quad(a\le1),\\
 e(b)\le\tfrac7{10}d(b)+0.031\quad(b\le1).
\end{gather*}
The first follows from $2b\log b\le b^2-1$, the second from $(1+b)\log b\le2(b-1)$, and the third from $a^2\cdot2a^{-1}\log a^{-1}\le1-a^2$. For the fourth put $b=\omega^2$. Since $\log\omega\le2(\omega-1)/(\omega+1)$, it suffices that
\[
 -2.3\,\omega^3+5.7\,\omega^2-4.469\,\omega+1.131\ge0 .
\]
The left side is at least $(\omega-0.64)^2(2.756-2.3\,\omega)$ for $\omega\ge0$.

If $b\ge1$, then $a\ge\rho(1-u)b$ by \eqref{eq:rho2}, and $\rho(1-u)e(b)\le\rho(1-u)b\,d(b)\le a\,d(b)$. If $b<1$ and $a\ge\rho(1-u)$, then $\rho(1-u)e(b)\le a\,d(b)$. By \eqref{eq:rho3} this includes all $u\le\frac1{20}$. In these cases the claim holds, since $(1-\rho(u))e(a)\ge0$. In the remaining case $b<1$, $u>\frac1{20}$ and $a<\rho(1-u)\le\frac54u$. By \eqref{eq:rho2},
\[
 \rho(1-u)e(b)\le\tfrac7{10}\rho(1-u)d(b)+0.031\,\rho(1-u)\le a\,d(b)+0.03875\,u .
\]
By \eqref{eq:rho1}, $(1-\rho(u))e(a)\ge\frac{u^2}{1+u}\bigl(1-\frac54u\bigr)^2$. It is enough that $0.03875(1+u)\le0.98\,u\bigl(1-\frac54u\bigr)^2$ on $[\frac1{20},\frac12]$. This follows from
\[
 0.98\,u\bigl(1-\tfrac54u\bigr)^2-0.03875(1+u)\ge\bigl(u-\tfrac1{20}\bigr)\bigl(\tfrac12-u\bigr)(1.6-1.53125\,u)\ge0 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rigid}]
Integrating Lemma~\ref{lem:slope} we get $f(v+t)\le e^{mt}f(v)$ for $t\ge0$, with $m=1+\lambda/4$. For $0<u<\frac12$ this gives $a\ge u^m$ and $a\ge b\,(u/(1-u))^m$. So Lemma~\ref{lem:bracket} applies to the integrand in \eqref{eq:entropy}, and
\[
 \mathcal E(v)\ge\frac1{50}\int_0^{1/2}(\kappa-N)(u)\,f(v)\,e(a)\dd u\ge0 .
\]
By Lemmas~\ref{lem:entropy} and~\ref{lem:excess}, $\int_{-N}^N\mathcal E\dd v\le E(N)$ for an end error $E$. Therefore $\mathcal E$ is integrable on $\R$.

Let $F$ be a limit of translates $f(v_n+\cdot)$ with $v_n\to\infty$ or $v_n\to-\infty$. The corresponding functions $\mathcal E$ converge pointwise and boundedly, and their integrals over each bounded interval tend to $0$. So $\mathcal E$ vanishes for $F$. Since $\kappa-N>0$, we get $F(v+\log u)=F(v)$ for all $v$ and all $u\in(0,\frac12)$. Hence $F$ is constant, and the only positive constant solution of \eqref{eq:fixed} is $1$. By compactness of translates $f(v)\to1$ at both ends.

Now end errors tend to $0$. So $\int_\R\mathcal E\dd v=0$ and $\mathcal E=0$. As before $f$ is constant, and $f=1$.
\end{proof}

\begin{corollary}\label{cor:left}
For every $\varepsilon>0$ there is $V_\varepsilon\in\R$, depending only on $\mathcal K$ and $\varepsilon$, such that the function $f$ of every profile of mass one with exponents in $\mathcal K$ satisfies $|f(v)-1|<\varepsilon$ for $v\le V_\varepsilon$.
\end{corollary}

\begin{proof}
Otherwise there are such functions $f_n$ and points $v_n\to-\infty$ with $|f_n(v_n)-1|\ge\varepsilon$. A subsequence of $f_n(v_n+\cdot)$ converges to a solution $F$ on $\R$. By Lemmas~\ref{lem:envelope} and~\ref{lem:lower-left} it is bounded, and it is at least $\delta_1$. So $F=1$ by Proposition~\ref{prop:rigid}. This contradicts $|F(0)-1|\ge\varepsilon$.
\end{proof}

In terms of the profile this says that $x^{1+\lambda}\varphi(x)\to c$ as $x\to0$.

\subsection{Bounded solutions of the linear equation}

For bounded $H$ let
\[
 \mathcal LH=\mathcal B(1,H)+\mathcal B(H,1),\qquad \Lambda H(v)=\int_0^\infty e^{-\theta r}H(v-r)\dd r .
\]
The operator $\mathcal L$ is the linearization of $\mathcal B(f,f)$ at $f=1$. The second operator is an auxiliary one. It will serve as the starting point of a path of operators.

\begin{proposition}\label{prop:linear-rigid}
Let $0\le t\le1$, and let $H$ be a bounded continuous function with
\begin{equation}\label{eq:linear}
 H=t\,\mathcal LH+(1-t)\,2\theta\Lambda H .
\end{equation}
Then $H=0$.
\end{proposition}

The right side of \eqref{eq:linear} has the form $\int H(v+y)\dd\nu(y)$ with a finite positive measure $\nu$ that has exponential moments of small order. We first show that the Fourier transform of $\nu$ is never equal to $1$.

For $z_1,z_2\in i\R$ let
\[
 m(z_1,z_2)=\iint_\Omega w(y,z)\,y^{z_1}z^{z_2}\dd y\dd z=\sum_{(i,j)}\frac{\Gamma(1-i+z_1)\Gamma(1-j+z_2)}{\Gamma(2-\lambda+z_1+z_2)\,(j-z_2)} .
\]
The second form follows by integrating first in $z$. In particular $W=m(0,0)=\frac{\Gamma(1-\alpha)\Gamma(1-\beta)}{\Gamma(2-\lambda)}\cdot\frac\lambda{\alpha\beta}$. Applying \eqref{eq:linear} to $H=e^{zv}$ we see that the Fourier transform of $\nu$ at $z=i\xi$ is
\begin{equation}\label{eq:symbol}
 t\,c\,M(z)+(1-t)\frac{2\theta}{\theta+z},\qquad M(z)=m(z,0)+m(0,z).
\end{equation}
Put
\[
 \mathsf p_\mu(z)=\frac{\mu\,\Gamma(1-\mu+z)}{(\mu-z)\Gamma(1-\mu)}\quad(\mu=\alpha,\beta),\qquad\mathsf z(z)=\frac{\lambda\,\Gamma(2-\lambda+z)}{(\lambda-z)\Gamma(2-\lambda)} .
\]

\begin{lemma}\label{lem:symbol-facts}
For $z\in i\R$ the following holds.
\begin{enumerate}
\item $c\,M(z)=(\mathsf p_\alpha(z)+\mathsf p_\beta(z))/\mathsf z(z)$ and $c\operatorname{Re}m(z,-z)=\operatorname{Re}\bigl(\overline{\mathsf p_\beta(z)}\,\mathsf p_\alpha(z)\bigr)$.
\item $|\mathsf z(z)|\le1$, $|\mathsf p_\beta(z)|\le1$ and $|\mathsf p_\beta(z)|^2\le\operatorname{Re}\bigl(\overline{\mathsf p_\beta(z)}\,\mathsf z(z)\bigr)$.
\item If $z\ne0$, then $\theta\bigl(W+\operatorname{Re}m(z,-z)\bigr)<\operatorname{Re}\bigl[(\theta+z)M(z)\bigr]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The first identity follows by inserting the values of $m(z,0)$ and $m(0,z)$ and adding fractions. For the second note that $\overline{\mathsf p_\beta(z)}=\mathsf p_\beta(-z)$. We replace the term of $m(z,-z)$ with $(i,j)=(\beta,\alpha)$ by its complex conjugate. This does not change the real part, and both terms now contain $\Gamma(1-\alpha+z)\Gamma(1-\beta-z)$. The remaining factors add up to
\[
 \frac1{\beta+z}+\frac1{\alpha-z}=\frac\lambda{(\beta+z)(\alpha-z)} .
\]

(2) We have $|\Gamma(2-\lambda+z)|\le\Gamma(2-\lambda)$ and $|\lambda-z|\ge\lambda$. This gives the first bound. For the others we show that $\omega=\mathsf p_\beta/\mathsf z$ lies in the disc $|\omega-\frac12|\le\frac12$. By the formula for the Beta function and the binomial series,
\[
 \frac{\Gamma(1-\beta+z)\Gamma(1-\alpha)}{\Gamma(2-\lambda+z)}=\int_0^1x^{z-\beta}(1-x)^{-\alpha}\dd x=\sum_{n\ge0}\frac{b_n(\alpha)}{r_n+z},\qquad r_n=n+1-\beta ,
\]
with the positive numbers $b_n(\alpha)$ from \eqref{eq:hj}. Moreover
\[
 \frac{\lambda-z}{(\beta-z)(r_n+z)}=\frac\alpha{n+1}\cdot\frac1{\beta-z}+\frac{n+1+\alpha}{n+1}\cdot\frac1{r_n+z} .
\]
So $\omega$ is a linear combination, with positive coefficients, of the numbers $\frac\beta{\beta-z}$ and $\frac{r_n}{r_n+z}$. These numbers lie on the circle $|\omega-\frac12|=\frac12$. At $z=0$ all of them and $\omega$ are equal to $1$. So the coefficients have sum $1$, and $\omega$ lies in the disc. This means $|\omega|^2\le\operatorname{Re}\omega$. In particular $|\omega|\le1$ and $|\mathsf p_\beta|\le|\mathsf z|\le1$. Multiplying by $|\mathsf z|^2$ gives the last inequality.

(3) Let $z=i\xi$ with $\xi\ne0$, and let $f_1(v)=1-\cos\xi v$ and $f_2(v)=\sin\xi v$. Since
\[
 (1-\cos a)(1-\cos b)+\sin a\sin b=1-\cos a-\cos b+\cos(a-b),
\]
the function $L=B(f_1,f_1)+B(f_2,f_2)$ equals $W+\operatorname{Re}m(z,-z)-\operatorname{Re}\bigl(e^{i\xi v}M(z)\bigr)$. Hence
\[
 L'(0)+\theta L(0)=\theta\bigl(W+\operatorname{Re}m(z,-z)\bigr)-\operatorname{Re}\bigl[(\theta+z)M(z)\bigr].
\]
By Lemma~\ref{lem:flux-derivative} this equals $R[f_1](0)+R[f_2](0)$. Both functions vanish at $0$. With $A=\xi\log u$ and $B=\xi\log(1-u)$ we get
\[
 R[f_1](0)+R[f_2](0)=-\int_0^{1/2}\kappa(u)\bigl[(1-\cos A)+(1-\cos B)-(1-\cos(A-B))\bigr]\dd u .
\]
Apply Lemma~\ref{lem:halves} to $h(u)=N(u)(1-\cos(\xi\log u))$. By \eqref{eq:Ntransform} the last term of $\Delta h$ is $\kappa(u)(1-\cos(A-B))$. So the integral on the right equals
\[
 \int_0^{1/2}\Bigl[\bigl(\kappa(u)-N(u)\bigr)(1-\cos A)+\bigl(\kappa(u)-N(1-u)\bigr)(1-\cos B)\Bigr]\dd u .
\]
Here $\kappa(u)-N(1-u)=\kappa(u)(1-\rho(1-u))\ge0$ by \eqref{eq:rho2}, and $\kappa-N>0$. So the integral is positive.
\end{proof}

\begin{lemma}\label{lem:symbol}
For $0\le t\le1$ and $z\in i\R$ the number \eqref{eq:symbol} is different from $1$.
\end{lemma}

\begin{proof}
For $z=0$ the number is $2tcW+2(1-t)=2$. Let $z\ne0$ and suppose that the number is $1$. Put $D=(\theta-z)/(\theta+z)$. Then $|D|=1$ and $2\theta/(\theta+z)=1+D$. So
\begin{equation}\label{eq:symbol-one}
 t\,c\,M(z)=t-(1-t)D .
\end{equation}
For $t=0$ this is false. Let $t>0$. Multiply \eqref{eq:symbol-one} by $\theta+z$ and take real parts. This gives $tc\operatorname{Re}[(\theta+z)M]=(2t-1)\theta$. Parts (3) and (1) of Lemma~\ref{lem:symbol-facts} yield
\[
 t\theta\bigl(1+\operatorname{Re}(\overline{\mathsf p_\beta}\,\mathsf p_\alpha)\bigr)<(2t-1)\theta,\qquad\text{that is,}\qquad t\operatorname{Re}(\overline{\mathsf p_\beta}\,\mathsf p_\alpha)+1-t<0 .
\]
On the other hand \eqref{eq:symbol-one} and (1) give $t\,\mathsf p_\alpha=\bigl(t-(1-t)D\bigr)\mathsf z-t\,\mathsf p_\beta$. Multiplying by $\overline{\mathsf p_\beta}$ and using (2),
\[
 t\operatorname{Re}(\overline{\mathsf p_\beta}\,\mathsf p_\alpha)=t\bigl[\operatorname{Re}(\overline{\mathsf p_\beta}\,\mathsf z)-|\mathsf p_\beta|^2\bigr]-(1-t)\operatorname{Re}\bigl(\overline{\mathsf p_\beta}\,\mathsf zD\bigr)\ge-(1-t).
\]
This is a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:linear-rigid}]
Let $\hat\nu(\xi)=\int e^{i\xi y}\dd\nu(y)$. This is \eqref{eq:symbol} at $z=i\xi$. All moments of $\nu$ are finite, so $\hat\nu$ is smooth. By Lemma~\ref{lem:symbol} the function $1-\hat\nu$ has no zeros. Let $\psi$ be a smooth function with compact support. Then $\psi/(1-\hat\nu)$ is smooth with compact support, and
\[
 \chi(x)=\frac1{2\pi}\int e^{-ix\xi}\frac{\psi(\xi)}{1-\hat\nu(\xi)}\dd\xi
\]
is a Schwartz function. The function $\check\psi(x)=\frac1{2\pi}\int e^{-ix\xi}\psi(\xi)\dd\xi$ satisfies $\check\psi(x)=\chi(x)-\int\chi(x-y)\dd\nu(y)$. Fubini's theorem and \eqref{eq:linear} give
\[
 \int\check\psi H\dd x=\int\chi H\dd x-\iint\chi(x)H(x+y)\dd\nu(y)\dd x=0 .
\]
Apply this to $\psi(\xi)=\psi_0(\xi/R)e^{i\xi v}$ with a fixed $\psi_0$ that equals $1$ near $0$. Then $\check\psi(x)=R\,\check\psi_0(R(x-v))$ and $\int\check\psi_0=1$. As $R\to\infty$ we obtain $H(v)=0$.
\end{proof}

\subsection{The linearized operator}

Let $X$ be the Banach space of bounded continuous functions on $\R$ and $\varpi(v)=(1+e^v)^3$. For $F,G\in X$ put
\[
 \mathcal B_\varpi(F,G)=\varpi\,B\Bigl(\frac F\varpi,\frac G\varpi\Bigr),\qquad\ell(G)=\int_\R e^{\theta v}\frac{G(v)}{\varpi(v)}\dd v .
\]
For $(y,z)\in\Omega$ and $x=e^v$ we have $1+x\le(1+xy)(1+xz)$, since $y+z>1$. So
\begin{equation}\label{eq:weight-ratio}
 \frac{\varpi(v)}{\varpi(v+\log y)\,\varpi(v+\log z)}\le1 .
\end{equation}
For fixed $(y,z)$ the quotient tends to $1$ as $v\to-\infty$ and to $0$ as $v\to\infty$. Hence $\mathcal B_\varpi$ is a bounded bilinear map on $X$. By dominated convergence there is a function $\varepsilon(v)$, depending only on $\mathcal K$, with
\begin{equation}\label{eq:right-decay}
 |\mathcal B_\varpi(F,G)(v)|\le\varepsilon(v)\|F\|\|G\|,\qquad\varepsilon(v)\to0\quad(v\to\infty).
\end{equation}
The map $\mathcal B_\varpi$ depends continuously on $(\alpha,\beta)$ in norm, and so does the functional $\ell$.

If $\varphi$ is a profile of mass one, then $G(v)=\varpi(v)\,x^{1+\lambda}\varphi(x)$ with $x=e^v$ is a nonnegative function in $X$ by Lemma~\ref{lem:envelope}, and
\begin{equation}\label{eq:G}
 G=\mathcal B_\varpi(G,G),\qquad\ell(G)=1 .
\end{equation}
Conversely each nonnegative $G\in X$ with \eqref{eq:G} gives a profile of mass one. Let
\[
 A_GH=\mathcal B_\varpi(G,H)+\mathcal B_\varpi(H,G).
\]
A tangent $\xi$ at $\varphi$ corresponds to $H(v)=\varpi(v)x^{1+\lambda}\xi(x)$. Lemma~\ref{lem:equi} gives a continuous representative. So the tangents of mass zero correspond to the kernel of the operator
\[
 X\to X\times\R,\qquad H\mapsto(H-A_GH,\ \ell(H)).
\]

\begin{lemma}\label{lem:dilation-tangent}
Let $\varphi$ be a profile of mass one. Then $\varphi$ has a continuously differentiable representative, and
\[
 \xi_0(x)=(1+\lambda)\varphi(x)+x\varphi'(x)
\]
is a tangent at $\varphi$. Its moments are $\int_0^\infty x^\mu\xi_0\dd x=(\lambda-\mu)M_\mu$ for $1\le\mu\le3$.
\end{lemma}

\begin{proof}
Let $f$ be as in \eqref{eq:fphi}. By \eqref{eq:fprime}, $f\in C^1$, and $\xi_0(x)=cx^{-1-\lambda}f'(\log x)$. We have to bound $\varpi f'$. Let $G=\varpi f$, and for $\tau>0$ let $G_\tau=\varpi f(\cdot+\tau)$ and $D_\tau=G_\tau-G$. Then $0\le G_\tau\le\|G\|$ and
\[
 D_\tau=c\,\mathcal B_\varpi(D_\tau,G_\tau)+c\,\mathcal B_\varpi(G,D_\tau).
\]
By \eqref{eq:right-decay} there is $V_0$ with $|D_\tau|\le\frac12\|D_\tau\|$ on $[V_0,\infty)$ for all $\tau$. So $\|D_\tau\|$ is the supremum over $(-\infty,V_0]$. There $\varpi$ is bounded, and $|f(\cdot+\tau)-f|\le C\tau$ by Lemma~\ref{lem:lipschitz}. Hence $\|D_\tau\|\le C'\tau$, and $\varpi|f'|\le C'$. We divide $f(\cdot+\tau)-f$ by $\tau$ in \eqref{eq:fixed} and let $\tau\to0$. By dominated convergence $f'=\mathcal B(f',f)+\mathcal B(f,f')$. This is \eqref{eq:tangent} for $\xi_0$. The moments follow by integration by parts, or from Lemma~\ref{lem:dilation}.
\end{proof}

\begin{proposition}\label{prop:isomorphism}
Let $(\alpha,\beta)$ be nondegenerate and let $G\ge0$ satisfy \eqref{eq:G}. Then $H\mapsto(H-A_GH,\ell(H))$ is an isomorphism from $X$ onto $X\times\R$.
\end{proposition}

The proof uses the following statement on paths of operators.

\begin{lemma}\label{lem:path}
Let $X,Y$ be real Banach spaces and let $T_s:X\to Y$, $0\le s\le1$, be bounded operators that depend continuously on $s$ in norm. Let $X_0\subset X$ be a closed subspace of finite codimension $n$. Suppose there is $\delta>0$ with $\|T_sx\|\ge\delta\|x\|$ for all $x\in X_0$ and all $s$. If $T_0$ is bijective and $T_1$ is injective, then $T_1$ is bijective.
\end{lemma}

\begin{proof}
Let $S_s$ be the restriction of $T_s$ to $X_0$. It is injective, and its range $Y_s$ is closed. For a linear map $J:\R^l\to Y$ let $S_s\oplus J$ be the map $(x,a)\mapsto S_sx+Ja$ on $X_0\times\R^l$. It is injective, or surjective, if and only if the induced map $\R^l\to Y/Y_s$ is. Every linear map $\R^l\to Y/Y_s$ is induced by some $J$. So $\dim Y/Y_s=l$ if and only if $S_s\oplus J$ is bijective for some $J:\R^l\to Y$.

Let $I$ be the set of $s\in[0,1]$ with $\dim Y/Y_s=n$. We show that $I$ is open and closed. Let first $\dim Y/Y_s=l<\infty$, and choose $J$ such that $S_s\oplus J$ is bijective. Bijective bounded operators form an open set. So $S_{s'}\oplus J$ is bijective for $s'$ near $s$, and $\dim Y/Y_{s'}=l$. This shows that $I$ is open, and that a point with finite dimension $l\ne n$ has a neighborhood outside $I$. Now let $\dim Y/Y_s=\infty$. There is $J:\R^{n+1}\to Y$ such that $S_s\oplus J$ is injective. Its range is the sum of a closed subspace and a finite-dimensional one, so it is closed. By the open mapping theorem $S_s\oplus J$ is bounded below. Then $S_{s'}\oplus J$ is bounded below for $s'$ near $s$. In particular it is injective, and $\dim Y/Y_{s'}\ge n+1$. So $s$ has a neighborhood outside $I$.

Choose a linear map $J_0:\R^n\to X$ such that $(x,a)\mapsto x+J_0a$ is a bijection from $X_0\times\R^n$ onto $X$. Composition with $T_s$ gives $S_s\oplus T_sJ_0$. For $s=0$ it is bijective, so $0\in I$ and $I=[0,1]$. For $s=1$ it is injective. So $T_1J_0$ induces an injective map $\R^n\to Y/Y_1$. Both spaces have dimension $n$, and the map is surjective. Hence $T_1$ is surjective.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:isomorphism}]
Let $\chi(v)=(1+e^{2\theta v})^{-1}$ and
\[
 \mathcal DH=2\theta\chi\,\Lambda H,\qquad A_s=(1-s)\mathcal D+sA_G,\qquad T_sH=(H-A_sH,\ \ell(H)).
\]
These operators are bounded and depend continuously on $s$ in norm. The operator $T_1$ is injective by assumption.

\emph{$T_0$ is bijective.} The function $Y=\Lambda H$ is the only bounded solution of $Y'=H-\theta Y$. The equation $H-\mathcal DH=L$ reads $H=L+2\theta\chi Y$. Since $2\chi-1=-\tanh(\theta v)$, it is equivalent to
\[
 \bigl(Y\cosh(\theta v)\bigr)'=L\cosh(\theta v).
\]
The solutions are $Y=\bigl(Y(0)+\int_0^vL\cosh(\theta r)\dd r\bigr)/\cosh(\theta v)$. They are bounded for every value of $Y(0)$. So the functions $H$ with $H-\mathcal DH=L$ form a line, with the direction $H_0=2\theta\chi/\cosh(\theta v)$. Since $H_0>0$, we have $\ell(H_0)>0$. So exactly one $H$ on the line has a given value of $\ell$.

\emph{A lower bound.} Let $r_1,r_2,\dots$ be an enumeration of the rational numbers. We claim that for some $n$ and some $\delta>0$ we have $\|T_sH\|\ge\delta\|H\|$ for all $s$ and all $H\in X$ with $H(r_1)=\dots=H(r_n)=0$. Otherwise there are $s_n\in[0,1]$ and $H_n\in X$ with $\|H_n\|=1$, $H_n(r_1)=\dots=H_n(r_n)=0$ and $\|H_n-A_{s_n}H_n\|\to0$. We pass to a subsequence with $s_n\to s$. Choose points $v_n$ with $|H_n(v_n)|>\frac12$ such that $v_n$ converges in $[-\infty,\infty]$.

The functions $\Lambda H_n$ have bounded derivatives. By Lemma~\ref{lem:equi} the functions $A_GH_n/\varpi$ are equicontinuous, uniformly on $\R$. Suppose $v_n\to v\in\R$. Then the functions $A_{s_n}H_n$ are equicontinuous near $v$, and so $H_n$ differs from an equicontinuous sequence by a sequence that tends to $0$ uniformly. Since $H_n\to0$ at each rational point, $H_n\to0$ uniformly near $v$. This is a contradiction. Suppose $v_n\to\infty$. Then $A_{s_n}H_n(v_n)\to0$ by \eqref{eq:right-decay} and $\chi(v_n)\to0$, which is a contradiction as well. So $v_n\to-\infty$. By equicontinuity a subsequence of $H_n(v_n+\cdot)$ converges locally uniformly to a bounded continuous function $H$ with $|H(0)|\ge\frac12$. As $v\to-\infty$ we have $\varpi\to1$, $\chi\to1$ and $G\to c$, by Corollary~\ref{cor:left}. Dominated convergence shows that $H$ satisfies \eqref{eq:linear} with $t=s$. By Proposition~\ref{prop:linear-rigid} $H=0$. This contradiction proves the claim.

The functions in $X$ that vanish at $r_1,\dots,r_n$ form a closed subspace of codimension $n$. Lemma~\ref{lem:path} shows that $T_1$ is bijective. By the open mapping theorem it is an isomorphism.
\end{proof}

\subsection{Proof of Theorem \ref{thm:continuation}}

By Lemma~\ref{lem:dilation} it is enough to consider profiles of mass one. Let $q_t=(\alpha_t,\beta_t)$, $0\le t\le1$, be the affine path between the two points, and let $\mathcal K$ be the segment. Let $\mathcal S$ be the set of pairs $(t,G)$ with $G\in X$, $G\ge0$ and \eqref{eq:G} for the exponents $q_t$.

\emph{Compactness.} The set $\mathcal S$ is compact in $[0,1]\times X$. To see this let $(t_n,G_n)\in\mathcal S$, and let $f_n$ be the corresponding solutions of \eqref{eq:fixed}. By compactness of translates a subsequence satisfies $t_n\to t$ and $G_n\to G$ locally uniformly, and $G=\mathcal B_\varpi(G,G)$. By Corollary~\ref{cor:left} the convergence is uniform on a left half-line up to an arbitrarily small error. On the right the same is true by \eqref{eq:right-decay}. So $G_n\to G$ in $X$, and $\ell(G)=1$ follows.

\emph{Local branches.} Let $(t_0,G_0)\in\mathcal S$. The map
\[
 \Phi(t,G)=\bigl(G-\mathcal B_\varpi(G,G),\ \ell(G)-1\bigr)
\]
with the exponents $q_t$ is continuous, and its derivative in $G$ is continuous in $(t,G)$. At $(t_0,G_0)$ this derivative is an isomorphism by Proposition~\ref{prop:isomorphism}. By the implicit function theorem there is a neighborhood of $(t_0,G_0)$ in $[0,1]\times X$ in which the zeros of $\Phi$ form the graph of a continuous function $t\mapsto G_t$.

We claim that $G_t\ge0$ for $t$ near $t_0$. Let $a_0=\|G_0\|+1$. By \eqref{eq:right-decay} there is $R$ such that $|\mathcal B_\varpi(F,H)(v)|\le\frac1{8a_0}\|F\|\|H\|$ for $v\ge R$ and all exponents in $\mathcal K$. The function $G_0$ is positive by Lemma~\ref{lem:lower-left}, and it has a positive limit at $-\infty$. So it is bounded below by a positive number on $(-\infty,R]$. For $t$ near $t_0$ we therefore have $G_t>0$ on $(-\infty,R]$, and $\|G_t\|\le a_0$. Write $G_t=G^+-G^-$ with the positive and negative parts. For $v\ge R$,
\[
 G_t(v)\ge-\mathcal B_\varpi(G^+,G^-)(v)-\mathcal B_\varpi(G^-,G^+)(v)\ge-\tfrac14\|G^-\| .
\]
So $\|G^-\|\le\frac14\|G^-\|$ and $G^-=0$. Hence $(t,G_t)\in\mathcal S$.

\emph{Conclusion.} By compactness and the local uniqueness, each fiber $\mathcal S_t=\{G:(t,G)\in\mathcal S\}$ is finite. Each of its points continues to nearby values of $t$. No other points appear near $t$, because a sequence of such points would have a limit in $\mathcal S_t$ and would lie on a local branch. So the number of elements of $\mathcal S_t$ is locally constant in $t$, and it is constant on $[0,1]$. This includes the case of empty fibers. At $t=0$ the number is at most one. So it is at most one at $t=1$.\qed
\section{Bounds for a profile with two positive exponents}\label{sec:bounds}

It remains to prove that every pair $0<\alpha\le\beta$ with $\alpha+\beta<1$ is nondegenerate. The diagonal $\alpha=\beta$ is included, because the continuation starts there. The tests of the next section reduce this to inequalities between a few functions attached to a single profile. In this section we introduce these functions and bound them. All bounds come from three sources: Jensen's inequality, the product identity, and the identities obtained by differentiating it.

\subsection{Notation}\label{subsec:notation}

In this and the following sections, and in Appendices~\ref{app:gamma} to~\ref{app:last}, we assume $0<\alpha\le\beta$ and $\alpha+\beta<1$. We write
\[
 n=1-\beta,\qquad m=1-\alpha,\qquad \delta=\beta-\alpha=m-n,\qquad \Gamma_\mu=\Gamma(2-\mu),\qquad c_\mu=1-\mu^2 .
\]
Since $\alpha<n$, we have $\delta>\beta-n$. For a profile $\varphi$ let $p$ and $q$ be as in Section~\ref{sec:profiles}. So $p$ carries the exponent $\beta$ and $q$ carries $\alpha$. Put
\begin{equation}\label{eq:PQ}
 P=s^mp,\qquad Q=s^nq,\qquad u=-\frac{\dot p}p,\qquad w=-\frac{\dot q}q,\qquad\tau=\frac PQ .
\end{equation}
A dot is the derivative with respect to $x=\log s$. We call $P$ and $Q$ the heights and $u$ and $w$ the slopes of the profile. We also use
\[
 g=1-u,\qquad\ell=1-w,\qquad k=u-w=\ell-g,\qquad R=\frac g\ell,\qquad I=\frac g{g+\ell}.
\]
The functions $k(\cdot)$, $j(\cdot)$, $k_0(\cdot)$, $D(\cdot)$ from \eqref{eq:kjD} are always written with their argument. By definition
\begin{equation}\label{eq:logPQ}
 \frac{\dot P}P=g-\alpha,\qquad\frac{\dot Q}Q=n-w .
\end{equation}
A dilation of the profile translates all these functions in $x$. So bounds that hold at every $s$ do not depend on the mass.

The function $D$ satisfies $D(v)=1-v/(e^v-1)$. We use the following lower bounds for $v/D(v)$.

\begin{lemma}\label{lem:Dbounds}
For $v>0$ we have $v/D(v)\ge\max(v,2,2\sqrt v)$ and
\begin{equation}\label{eq:Dtangent}
 \frac v{D(v)}\ge C_t+L_tv,\qquad C_t=2-\frac{t^2}{18},\quad L_t=\frac13+\frac t9,\qquad 0\le t\le6 .
\end{equation}
\end{lemma}

\begin{proof}
We have $D\le1$. We show that $v/D(v)\ge2+v/3+v^2/18$ for $v\le6$. This is equivalent to the nonnegativity of
\[
 v(e^v-1)-\Bigl(2+\frac v3+\frac{v^2}{18}\Bigr)(e^v-1-v).
\]
The terms up to order four of its power series vanish. The coefficient of $v^i$ for $i\ge5$ is $(i-4)(9-i)/(18\,i!)$. After division by $v^9$ the function is therefore decreasing. At $v=6$ it is positive, since the quadratic equals $6$ there. So it is positive on $(0,6]$. The right side of \eqref{eq:Dtangent} is the tangent of the quadratic at $t$. For $v\ge6$ we use $v/D(v)\ge v$. The tangent at $v=6$ equals $6-(6-t)^2/18\le6$, and its slope is at most $1$. This proves \eqref{eq:Dtangent}. The choices $t=0$ and $t=3$ give $v/D(v)\ge2$ and $v/D(v)\ge\frac32+\frac23v\ge2\sqrt v$.
\end{proof}

\subsection{Slopes and heights}

We use two probability measures on $(0,\infty)$ at each $s$. They are written in the variable $v=sx$. The brackets $\langle\cdot\rangle$ denote the mean with density proportional to $j(sx)\varphi(x)$. The symbol $\E$ denotes the mean with density proportional to $k(sx)x^\alpha\varphi(x)$.

\begin{lemma}\label{lem:slopes}
For every $s>0$,
\begin{align}
 \frac1Q&=\Bigl\langle\frac{v^\beta}{D(v)}\Bigr\rangle,& \frac1P&=\Bigl\langle\frac{v^\alpha}{D(v)}\Bigr\rangle,& u&=Q\langle v^\beta\rangle,& w&=P\langle v^\alpha\rangle,\label{eq:slopemeans}\\
 \tau&=\E v^\delta,& w&=\E D(v),& u\tau&=\E[D(v)v^\delta].\label{eq:qmean}
\end{align}
Consequently $0<w\le u<1$, $Q\le Z_\beta$, $P\le Z_\alpha$ and
\begin{gather}
 \frac wP\le\Bigl(\frac uQ\Bigr)^{\alpha/\beta}\le Q^{-\alpha/\beta},\qquad \tau\ge wQ^{-\delta/\beta}+\frac\alpha\beta\,g\tau,\label{eq:jensen}\\
 w\ge W_P\Bigl(1+\frac{\alpha W_P}{3m}\Bigr),\qquad W_P=P(2P)^{\alpha/m}.\label{eq:crossing}
\end{gather}
In particular $P\le2^{-\alpha}w^m$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:product}, $\int j(sx)\varphi\dd x=A(s)B(s)$. Moreover $Q=s^{-\beta}B$ and $P=s^{-\alpha}A$. From $j=kD$ we get the first two identities. Differentiating $p=A/s$ gives
\[
 -\dot p=\frac1s\int j(sx)x^\beta\varphi\dd x,
\]
and the same holds for $q$ with $x^\alpha$. This gives the other identities.

The functions $D$ and $v^\delta$ are nondecreasing. So $u\tau\ge w\tau$ by \eqref{eq:qmean}. The bounds $Q\le Z_\beta$ and $P\le Z_\alpha$ follow from $D(v)v^{-\mu}\le Z_\mu$. Jensen's inequality gives $\langle v^\alpha\rangle\le\langle v^\beta\rangle^{\alpha/\beta}$, which is the first part of \eqref{eq:jensen}. Multiplying it by $PQ^{-\delta/\beta}$ we get $wQ^{-\delta/\beta}\le\tau u^{\alpha/\beta}$, and $u^{\alpha/\beta}\le1-\frac\alpha\beta g$.

For \eqref{eq:crossing} we use \eqref{eq:Dtangent} with $t=0$ in the form $v^\alpha/D(v)\ge2v^{-m}+\frac13v^\alpha$. By Jensen's inequality
\[
 \frac1P\ge2\Bigl(\frac wP\Bigr)^{-m/\alpha}+\frac w{3P}.
\]
This is $w/P\ge[2P/(1-w/3)]^{\alpha/m}$. So $w\ge W_P(1-w/3)^{-\alpha/m}\ge W_P\bigl(1+\frac{\alpha w}{3m}\bigr)$, and we insert $w\ge W_P$ on the right. The last claim is $w\ge W_P$.
\end{proof}

A constant upper bound for $Q$ or $P$ that holds for all $s$, such as $Q\le Z_\beta$, is called a \emph{ceiling}. The next lemma makes these bounds explicit.

\begin{lemma}\label{lem:ceilings}
For $0<\mu<1$ and $0\le t\le6$,
\begin{equation}\label{eq:ceilings}
 Z_\mu\le2^{-\mu},\qquad Z_\mu\le\frac1{\min(4^\mu,2)},\qquad Z_\mu\le\frac{\mu^\mu(1-\mu)^{1-\mu}}{C_t^\mu L_t^{1-\mu}}.
\end{equation}
For $t=0$ and $\mu=\beta$ the last bound is $\mathsf K(n)=\frac12(6n)^n\beta^\beta$. We have
\begin{equation}\label{eq:Qchord}
\begin{aligned}
 2\mathsf K(n)&\le e^{-2.15n}\le1-2n&&(n\le.05),\\
 Q&\le.471-.42n&&(.05\le n\le.10),\\
 Q&\le.429&&(.10\le n\le.20).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:Dbounds}, $D(v)\le\min(1,\frac12\sqrt v,\frac12v)$. The first two bounds are interpolations between two of these three functions. For the third we maximize $v^{1-\mu}/(C_t+L_tv)$.

Since $\log(1-n)\le-n$, we have $\log2\mathsf K(n)=n\log(6n)+\beta\log\beta\le n\log(6n)-n(1-n)$. At $n=.05$ this is at most $-2.15n$, and $\log(6n)+n$ is increasing. The second inequality in \eqref{eq:Qchord} holds by convexity of the exponential and its values at $0$ and $.05$. As a function of $\mu$, $Z_\mu$ is a supremum of exponentials, hence convex. For the other two bounds we use the third inequality in \eqref{eq:ceilings} at $\mu=.95$ with $t=.25$, at $\mu=.9$ with $t=.5$, and at $\mu=.8$ with $t=1.125$. They give $Z_{.95}\le.450$, $Z_{.9}\le.4283$ and $Z_{.8}\le.4190$. The claims follow by convexity.
\end{proof}

The height $Q$ is smaller when the slope $w$ is far from $n$.

\begin{lemma}\label{lem:logistic}
Let $Z$ be a constant with $Q\le Z$ for all $s$. Then for every $s$
\begin{equation}\label{eq:logistic}
 \dot w\le gw\le w(1-w),\qquad Q\le Z\Bigl(\frac wn\Bigr)^n\Bigl(\frac{1-w}\beta\Bigr)^\beta\le Z\Bigl(\frac wn\Bigr)^ne^{n-w}.
\end{equation}
\end{lemma}

\begin{proof}
The bound for $\dot w$ is proved in Lemma~\ref{lem:tilted} below. Put $F(w)=n\log w+\beta\log(1-w)$. This function has its maximum at $w=n$, and
\[
 \frac d{dx}F(w)=\frac{\dot w\,(n-w)}{w(1-w)} .
\]
While $w<n$ this is at most $n-w=\dot Q/Q$. While $w>n$ it is at least $n-w$. Consider a point $x$ with $w(x)<n$. Since $Q$ is bounded, $\int(n-w)$ over the maximal interval to the right of $x$ on which $w<n$ is finite. So $w$ attains $n$ or comes arbitrarily close to it. On the way $\log Q$ grows at least as much as $F(w)$. This gives $\log Q(x)\le\log Z+F(w(x))-F(n)$. If $w(x)>n$, we go to the left until $w=n$. This happens because $w\to0$ as $s\to0$. We get the same inequality. The last step is $\beta\log\frac{1-w}\beta\le1-w-\beta$.
\end{proof}

The next estimate bounds the ratio $\tau$ of the heights from below.

\begin{lemma}\label{lem:chord}
Let $L>0$ be a constant with $Q\le1/L$ for all $s$. Put
\begin{equation}\label{eq:T0}
 T_0=\frac{n(1+\delta)}{m\,\Gamma_\delta\,(1+n)^{\delta/n}}\,(LQ)^{\delta/n}.
\end{equation}
Then $\tau\ge T_0$ and $g\tau\ge T_0\,\ell^{m/n}$. If $\delta\le n$, then also $w\ge H_0Q^{1/n}$ with $m\log H_0=\alpha\log2+\frac\delta n(\log L-1)$.
\end{lemma}

\begin{proof}
For $\delta=0$ we have $\tau=T_0=1$, $m=n$ and $g=\ell$, and the first two claims are trivial. Let $\delta>0$. Let $H$ be one of the functions $1$ and $1-D(v)$, and let $h=\E H$. So $h=1$ or $h=\ell$. For $t>0$ we have $k_0(v)\le1$ and therefore
\[
 \E[Hk_0(tv)]\le\E\Bigl[\frac{k_0(tv)}{k_0(v)}\Bigr]=\frac{q(ts)}{q(s)}\le\frac{t^{-n}}{LQ}.
\]
The function $f(t)=\E[H(1-k_0(tv))]$ is concave, $f(0)=0$, and $f(t)\ge h-t^{-n}/(LQ)$. Let $T$ be defined by $T^{-n}=hLQ/(1+n)$. Then $f(T)\ge\frac{nh}{1+n}$, and $f(t)\ge\frac{nh}{1+n}\frac tT$ for $t\le T$. We integrate these bounds against $t^{-1-\delta}$ over $(0,T)$ and $(T,\infty)$. Since $n+\delta=m$, the result is
\[
 \int_0^\infty f(t)t^{-1-\delta}\dd t\ge hT^{-\delta}\Bigl[\frac n{(1+n)(1-\delta)}+\frac1\delta-\frac1{(1+n)m}\Bigr]=\frac{hnT^{-\delta}}{\delta m(1-\delta)} .
\]
On the other hand $1-k_0(t)=\int_0^1(1-e^{-rt})\dd r$ gives
\[
 \int_0^\infty(1-k_0(t))t^{-1-\delta}\dd t=\frac{\Gamma(1-\delta)}{\delta(1+\delta)} ,
\]
so the left side is this constant times $\E[Hv^\delta]$. Hence $\E[Hv^\delta]\ge T_0h^{m/n}$. By \eqref{eq:qmean} this is the claim, as $\E[(1-D)v^\delta]=g\tau$.

Let $0\le\delta\le n$. Then $(1+n)^{\delta/n}\le1+\delta$ and $\Gamma_\delta\le1$. So $P=\tau Q\ge\frac nmL^{\delta/n}Q^{m/n}$. We combine this with $P\le2^{-\alpha}w^m$ and use $\log\frac mn=\log(1+\frac\delta n)\le\frac\delta n$.
\end{proof}

\subsection{Tilted moments}

Let $\E_\mu$ denote the mean with density proportional to $x^{1+\mu}e^{-sx}\varphi(x)$, again in the variable $v=sx$. Put
\[
 M_\mu=\E_1v^\mu,\qquad M=M_1,\qquad J=\E_\alpha v .
\]
In this section the letter $M$ no longer denotes a moment of $\varphi$.

\begin{lemma}\label{lem:tilted}
The following identities hold.
\begin{align}
 g&=Q(g+\ell)M_{-n},& \ell&=P(g+\ell)M_{-m},& J&=PM_\alpha(1+R),\label{eq:tilt1}\\
 \dot w&=\ell(J-w),& \dot g&=g(u-\E_\beta v),& g\,\E_\beta v&=(g+\ell)QM_\beta,\label{eq:tilt2}\\
 M&=1-\frac{2g\ell}{g+\ell}+PM_\alpha+QM_\beta .&&&&\label{eq:tilt3}
\end{align}
Moreover
\begin{gather}
 PM_\alpha\le w,\qquad \dot w\le gw,\qquad M\le\frac2{g+\ell},\label{eq:tiltb1}\\
 M\le1+PM^\alpha+QM^\beta,\qquad M\le1+PM_\alpha+(1+PM_\alpha-2\ell)R,\label{eq:tiltb2}\\
 \frac Q{M^n}\le I\le Q\Bigl(\frac{1-I}P\Bigr)^{n/m},\qquad g\ge\frac Q{2^n}(g+\ell)^{1+n},\label{eq:tiltb3}\\
 R\le\frac Q{P^{n/m}-(1-\frac nm)Q}\quad\text{if the denominator is positive.}\label{eq:tiltb4}
\end{gather}
\end{lemma}

\begin{proof}
Let $T_\mu=\int x^\mu e^{-sx}\varphi\dd x$. From \eqref{eq:ABC}, $A'=T_{1+\beta}$ and $B'=T_{1+\alpha}$. So $g=sA'/A=sT_{1+\beta}/A$ and $\ell=sT_{1+\alpha}/B$. Differentiating $AB=\int j(sx)\varphi\dd x$ gives
\begin{equation}\label{eq:T2}
 (g+\ell)AB=s^2T_2 .
\end{equation}
With $Q=s^{-\beta}B$ and $P=s^{-\alpha}A$ these formulas give \eqref{eq:tilt1}. For instance $(g+\ell)QM_{-n}=(g+\ell)s^{-1}BT_{1+\beta}/T_2=sT_{1+\beta}/A=g$. Taking logarithmic derivatives of $\ell=sT_{1+\alpha}/B$ and of $g$ we get $\dot\ell=\ell(w-J)$ and $\dot g=g(u-\E_\beta v)$. The logarithmic derivative of \eqref{eq:T2} gives
\[
 2-M=g+\ell+\frac{\dot g+\dot\ell}{g+\ell} .
\]
We insert $\dot g$ and $\dot\ell$ and use $2(g+\ell)-(g+\ell)^2-gu-\ell w=g+\ell-2g\ell$. This is \eqref{eq:tilt3}.

The density $x^2e^{-sx}\varphi$ is $j(sx)\varphi$ times a multiple of $Y(v)=v^2/(e^v-1-v)$, and $\langle Y\rangle=g+\ell$ by \eqref{eq:T2}. The function $Y$ is decreasing. So $M_\alpha\le\langle v^\alpha\rangle=w/P$. Then $\dot w=\ell(PM_\alpha(1+R)-w)\le\ell Rw=gw$. Next we show $vY(v)\le2$. This is the nonnegativity of
\[
 \frac{2(e^v-1-v)-v^3}{v^2}\ge1-\frac{2v}3+\frac{v^2}{12}+\frac{v^3}{60}+\frac{v^4}{360} .
\]
The right side is convex. Its tangent at $2$ is positive on $[0,3]$, and at $3$ its value and its derivative are positive. So $M=\langle vY\rangle/\langle Y\rangle\le2/(g+\ell)$.

The first bound in \eqref{eq:tiltb2} follows from \eqref{eq:tilt3} by Jensen's inequality. For the second, $M_\beta=\E_1[v\cdot v^{-n}]\le MM_{-n}$, since the two factors are monotone in opposite directions. So $QM_\beta\le IM$ by \eqref{eq:tilt1}, and \eqref{eq:tilt3} gives $M(1-I)\le1+PM_\alpha-2\ell I$. We multiply by $1+R=1/(1-I)$. By \eqref{eq:tilt1}, $I=QM_{-n}$ and $1-I=PM_{-m}$. Jensen's inequality gives $M^{-n}\le M_{-n}\le M_{-m}^{n/m}$, which is the first part of \eqref{eq:tiltb3}. The second follows from $g\ge Q(g+\ell)M^{-n}$ and $M\le2/(g+\ell)$. Finally $I=R/(1+R)$ and $1-I=1/(1+R)$ turn the upper bound for $I$ into
\[
 R\le QP^{-n/m}(1+R)^{1-n/m}\le QP^{-n/m}\Bigl(1+\Bigl(1-\frac nm\Bigr)R\Bigr),
\]
and this is \eqref{eq:tiltb4}.
\end{proof}

To verify a bound $M\le M_0$ from the first inequality in \eqref{eq:tiltb2} it suffices that $1+PM_0^\alpha+QM_0^\beta\le M_0$. Indeed, after division by $M$ the right side of that inequality is decreasing in $M$. Since $P\le2^{-\alpha}$ and $Q\le2^{-\beta}$, the value $M_0=4$ is always admissible: $1+2^\alpha+2^\beta\le3+\alpha+\beta<4$.

\begin{lemma}\label{lem:kbound}
If $n\le.15$, then
\[
 \frac k{2-k}\le1-\frac{2Q}{2^n},\qquad\frac k{2-k}\le\ell(1-2I).
\]
The second inequality holds for all $n$.
\end{lemma}

\begin{proof}
We have $1-2I=(1-R)/(1+R)$ and $k=\ell(1-R)$. The second claim is therefore $2-k\ge1+R$, that is, $(1-R)(1-\ell)\ge0$. Let $n\le.15$ and $t=Q/2^n$. By \eqref{eq:Qchord}, $t\le(1-n)/2$. From \eqref{eq:tiltb3}, $g\ge t\ell^n(g+\ell)$, so
\[
 g\ge\frac{t\ell^{1+n}}{1-t\ell^n}=\sum_{i\ge1}t^i\ell^{1+in} .
\]
The right side is convex in $\ell$. Its derivative at $\ell=1$ is $\frac t{1-t}+\frac{nt}{(1-t)^2}$, which is at most $\frac{(1-n)(1+3n)}{(1+n)^2}\le1$. Hence $g\ge\frac t{1-t}-(1-\ell)$, and $k=1-g-w\le\frac{1-2t}{1-t}$. This is the first claim.
\end{proof}

The next two lemmas are used for $\beta$ close to $1$ and for small $\alpha$.

\begin{lemma}\label{lem:secondtilt}
Let $V=M_2/M_1$. Then
\[
 V\le2+QV^\beta+PV^\alpha-3\ell QV^{-n}-3gPV^{-m}.
\]
\end{lemma}

\begin{proof}
With $T_\mu$ as before, \eqref{eq:T2} reads $sT_2=T_{1+\beta}B+T_{1+\alpha}A$. Two differentiations give
\[
 sT_4=2T_3+T_{3+\beta}B+T_{3+\alpha}A-3\bigl(T_{2+\beta}T_{1+\alpha}+T_{2+\alpha}T_{1+\beta}\bigr).
\]
We divide by $T_3$. Then $V=sT_4/T_3$ is the mean of $v$ for the density $x^3e^{-sx}\varphi$. We insert $T_{1+\alpha}=\ell B/s$ and $T_{1+\beta}=gA/s$ and use Jensen's inequality for the powers $v^\beta,v^\alpha,v^{-n},v^{-m}$.
\end{proof}

\begin{lemma}\label{lem:past}
Let $c<1-\alpha$, and suppose that $w\le c$ on $(0,s]$. Then at $s$
\[
 \frac wP\le\frac1{\Gamma_\alpha\,\bigl(1-\frac\alpha{1-c}\bigr)} .
\]
\end{lemma}

\begin{proof}
An integration by parts gives, for $v>0$,
\[
 \alpha\int_0^\infty e^{\alpha t}j(ve^{-t})\dd t=v^\alpha\int_0^vr^{1-\alpha}e^{-r}\dd r-j(v).
\]
Since $r^{-\alpha}$ is decreasing, $\int_0^vr^{1-\alpha}e^{-r}\dd r\ge\Gamma_\alpha j(v)$. We integrate against $\varphi$ with $v=sx$. Let $N(s)=\int j(sx)\varphi\dd x$. Its logarithmic derivative is $g+\ell\ge1-c$ on $(0,s]$. So
\[
 \Gamma_\alpha\frac wPN(s)\le N(s)+\alpha\int_0^\infty e^{\alpha t}N(se^{-t})\dd t\le N(s)\Bigl(1+\frac\alpha{1-c-\alpha}\Bigr).\qedhere
\]
\end{proof}

\subsection{The beginning of the profile}

\begin{lemma}\label{lem:start}
Let $\varphi$ be dilated so that $p(0)=1$. Then
\[
 2^{-\delta/m}\le q(0)\le\tfrac12\,6^{n/m},\qquad P(s)\ge s^mk_0\bigl(6^{1/m}s\bigr),
\]
and with $H=1-q/q(0)$,
\[
 k\le\frac{2(1-w)H}{1+H},\qquad\frac H{1+H}\le6^{\alpha/m}s^\alpha P .
\]
\end{lemma}

\begin{proof}
Let $X,Y,Z$ be random variables with densities proportional to $x^2\varphi$, $x^{1+\beta}\varphi$ and $x^{1+\alpha}\varphi$. By \eqref{eq:M23}, $M_2=2q(0)$ and $\E X=\frac34(\E Y+\E Z)$. Here $M_2$ is the moment of $\varphi$. Moreover $\E Z=2\E X^\alpha$ and $\E Y\le\E X$. So $\E X\le3\E Z\le6(3\E Z)^\alpha$ and $\E X\le3\E Z\le6^{1/m}$. Jensen's inequality applied to
\[
 \E Z^m=2,\qquad\E Z^\delta=\frac1{q(0)},\qquad\E Y^n=2q(0)
\]
gives the bounds for $q(0)$. Since $p(s)=\E k_0(sY)$ and $k_0$ is convex and decreasing, $p(s)\ge k_0(s\,\E Y)$.

Put $f=q/q(0)$ and $J_0=\int_0^sp(t)f(t)\dd t$. Integration of \eqref{eq:product} gives
\[
 J_0=\frac1{s\,q(0)}\int(sx-1+e^{-sx})\varphi(x)\dd x,\qquad \frac{J_0}s+pf=2\,\E k_0(sX)\le2p .
\]
The logarithmic derivative of $\E k_0(sX)$ is at most $-u$, because $X$ has the larger size bias. Differentiating the second identity we get $pf-\frac{J_0}s-(u+w)pf\le-u\bigl(\frac{J_0}s+pf\bigr)$. This means $gJ_0/s\ge\ell pf$. Also $J_0/s\le p(2-f)=p(1+H)$. So
\[
 k=\ell-g\le\ell\Bigl(1-\frac{pfs}{J_0}\Bigr)\le\ell\Bigl(1-\frac{1-H}{1+H}\Bigr)=\frac{2\ell H}{1+H}.
\]
Finally $q(0)-q=s^{-1}\int x^\alpha(sx-1+e^{-sx})\varphi\dd x$. So $H/J_0$ is the mean of $x^\alpha$ with density proportional to $(sx-1+e^{-sx})\varphi$. The function $(v-1+e^{-v})/v^2=\int_0^1(1-r)e^{-rv}\dd r$ is decreasing. Hence $H/J_0\le\E X^\alpha=\frac12\E Z\le6^{1/m}/6=6^{\alpha/m}$. With $J_0\le sp(1+H)$ and $sp=s^\alpha P$ this gives the last bound.
\end{proof}
\section{Three tests for nondegeneracy}\label{sec:tests}

Let $\varphi$ be a profile of mass one with $0<\alpha\le\beta$ and $\alpha+\beta<1$. In this section we derive three sufficient conditions for the absence of nontrivial tangents of mass zero at $\varphi$. Each condition is an inequality at every point $s$ between the heights and slopes of $\varphi$. It contains a weight that we may choose freely.

The idea is the same in all tests. A tangent satisfies the linearized product identity, and the recovery formula expresses its two transforms by exponential averages of one function. We multiply the resulting equation by this function and a weight and integrate. Averages with a rate of at least $1-\delta$ or $1$ are short. They contribute almost diagonally and with a favorable sign. One term is different. In the channel of the larger exponent the future average has the rate $\delta$, which can be small, and its coefficient is large. We call it the long average. The tests differ in how this average is treated. We can complete a square with the long average alone, we can couple it with the average over the past, or we can change the normalization of the tangent so that the sign of the long average becomes favorable.

We use the notation of Subsection~\ref{subsec:notation} and put
\begin{equation}\label{eq:ABdef}
 A=\frac{c_\beta Q}{\Gamma_\beta},\qquad B=\frac{c_\alpha P}{\Gamma_\alpha},\qquad \tau_\beta=\delta,\qquad\tau_\alpha=0,\qquad Q_\beta=Q,\qquad Q_\alpha=P .
\end{equation}
The transforms in \eqref{eq:ABC} do not occur any more, and $A,B$ always have this meaning. As before $x=\log s$, and $L_\rho$, $R_\rho$ are the averages over the past and the future.

\subsection{The signed equation}

\begin{lemma}\label{lem:signed}
Suppose that $\varphi$ has a nonzero tangent of mass zero. Let $\mu_0\in\{1+\alpha,2\}$. Then there is a nonzero tangent $\xi$ at $\varphi$ with $\int_0^\infty x^{\mu_0}\xi\dd x=0$. Put
\[
 T(s)=s^{m-2}\int_0^\infty j(sx)\xi(x)\dd x .
\]
Then $T\ne0$, and
\begin{equation}\label{eq:signed}
 T=\sum_{\mu\in\{\alpha,\beta\}}\frac{Q_\mu}{\Gamma_\mu}\Bigl[\mu L_{1-\tau_\mu}T+c_\mu R_{\tau_\mu}T+\sum_{i\ge1}h_i(\mu)R_{i+\tau_\mu}T\Bigr].
\end{equation}
As $s\to\infty$ we have $T=O(s^{-n})$. As $s\to0$ we have $T=O(s^m)$, and $T=O(s^{1+m})$ if $\mu_0=2$. If $\mu_0=1+\alpha$, then $\int T\dd x=0$.
\end{lemma}

\begin{proof}
Let $\xi_1\ne0$ be the given tangent and $\xi_0$ the one from Lemma~\ref{lem:dilation-tangent}. The moment of $\xi_0$ of order $\mu_0$ is $(\lambda-\mu_0)M_{\mu_0}\ne0$. So some combination $\xi=\xi_1-\kappa\xi_0$ has the moment zero. If $\xi=0$, then $\kappa\xi_0$ has mass zero. Since $\xi_0$ has the mass $\lambda-1\ne0$, we get $\kappa=0$ and $\xi_1=0$, a contradiction.

We multiply \eqref{eq:tangent} by $j(sx)/x^2$ and integrate. As in the proof of Proposition~\ref{prop:product},
\[
 \frac1{s^2}\int_0^\infty j(sx)\xi\dd x=q(s)E_\beta(s)+p(s)E_\alpha(s),\qquad E_\mu(s)=\frac1s\int_0^\infty k(sx)x^\mu\xi(x)\dd x .
\]
All integrals converge absolutely by the bound in Definition~\ref{def:tangent}. We multiply by $s^m$ and obtain $T=\sum_\mu Q_\mu s^{\tau_\mu}E_\mu$. By Proposition~\ref{prop:recovery} with $U=s^{1-\mu}V=s^{-\tau_\mu}T$,
\[
 \Gamma_\mu s^{\tau_\mu}E_\mu=s^{\tau_\mu}\Bigl[\mu L_1+c_\mu R_0+\sum_{i\ge1}h_i(\mu)R_i\Bigr]\bigl(s^{-\tau_\mu}T\bigr).
\]
Since $s^\tau L_1(s^{-\tau}T)=L_{1-\tau}T$ and $s^\tau R_i(s^{-\tau}T)=R_{i+\tau}T$, this is \eqref{eq:signed}. Formula \eqref{eq:recovery-mass} with $\mu=\alpha$ gives $\int T\dd x=\frac{\Gamma(1-\alpha)}{1+\alpha}\int x^{1+\alpha}\xi\dd x$.

If $T=0$, then the derivative of $\int j(sx)\xi\dd x$ vanishes. It equals $s\int e^{-sx}x^2\xi\dd x$. By the uniqueness of Laplace transforms, as in Lemma~\ref{lem:reduction}, $\xi=0$. So $T\ne0$. For the bounds we use $|\xi|\le Cx^{-1-\lambda}(1+x)^{-3}$. By scaling $\int j(sx)|\xi|\dd x\le Cs^\lambda$, which gives $T=O(s^{m-2+\lambda})=O(s^{-n})$. For small $s$ we use $j(v)=\frac12v^2+O(v^3)$ and the finite absolute moments of the orders $2$ and~$3$. The latter is finite because $x^3|\xi|\le Cx^{-1-\lambda}$ for $x\ge1$.
\end{proof}

\subsection{The primitive tests}

In this subsection $\mu_0=1+\alpha$. Put
\[
 Y=R_0T,\qquad Z=R_\delta Y,\qquad X=L_{1-\delta}Y .
\]
Then $\dot Y=-T$. Since $\int T\dd x=0$, the functions $Y$ and $\dot Y$ are $O(s^m)$ at $0$ and $O(s^{-n})$ at infinity. Hence $Z=O(s^\delta)$ at $0$, or $Z$ is bounded there if $\delta=0$, and $Z=O(s^{-n})$ at infinity. From
\[
 R_\rho T=Y-\rho R_\rho Y,\qquad L_\rho T=-Y+\rho L_\rho Y
\]
we obtain
\begin{equation}\label{eq:tangentprim}
 -\dot Y=\sum_\mu\frac{Q_\mu}{\Gamma_\mu}\Bigl[(c_\mu-\mu)Y+\mu(1-\tau_\mu)L_{1-\tau_\mu}Y-c_\mu\tau_\mu R_{\tau_\mu}Y+\sum_{i\ge1}h_i(\mu)\bigl(Y-(i+\tau_\mu)R_{i+\tau_\mu}Y\bigr)\Bigr].
\end{equation}
The term with $R_{\tau_\mu}$ is absent for $\mu=\alpha$. For $\mu=\beta$ it is $-\delta AZ$. It is the long average. For $\alpha=\beta$ it is absent, since $\delta=0$. We call the other terms in the bracket the short part of the channel $\mu$.

Let $W>0$ be a weight. We assume that $\log W$ is locally absolutely continuous and put
\begin{equation}\label{eq:shifts}
 \omega=\frac{\dot W}W,\qquad \gamma_\beta=\delta+\tfrac12(\omega+n-w),\qquad\gamma_\alpha=\tfrac12(\omega+g-\alpha).
\end{equation}
So $\gamma_\mu-\tau_\mu$ is half the logarithmic derivative of $WQ_\mu$. We call $\gamma_\mu$ the shifts. The weight is \emph{admissible} if $\omega$ is bounded and if for some $\varepsilon>0$
\begin{equation}\label{eq:admissible}
 |\gamma_\mu|\le1-\varepsilon\ \ (\mu=\alpha,\beta),\qquad W=O(s^{\varepsilon-2m})\ \ (s\to0),\qquad W=O(s^{2n-\varepsilon})\ \ (s\to\infty).
\end{equation}

\begin{lemma}\label{lem:short}
Let $W$ be admissible and $N=WQ_\mu$. Then $\int NY^2\dd x<\infty$, and for $i\ge1$
\begin{align*}
 \int NY\,L_{1-\tau_\mu}Y\dd x&=\int N(1-\gamma_\mu)\bigl(L_{1-\tau_\mu}Y\bigr)^2\dd x\ge0,\\
 \int NY\bigl(Y-(i+\tau_\mu)R_{i+\tau_\mu}Y\bigr)\dd x&\ge\int N\,\frac{\gamma_\mu-\tau_\mu}{i+\gamma_\mu}\,Y^2\dd x .
\end{align*}
The series in \eqref{eq:tangentprim} may be integrated against $NY$ term by term.
\end{lemma}

\begin{proof}
Since $Q_\mu$ is bounded, the decay of $Y$ and \eqref{eq:admissible} show that $\sqrt NY$ and $\sqrt N\dot Y$ are square integrable and tend to $0$ at both ends. Let $F=L_{1-\tau_\mu}Y$. The logarithmic derivative of $\sqrt N$ is $\gamma_\mu-\tau_\mu$. So $\sqrt NF$ is an average of values of $\sqrt NY$ over the past, with a kernel that is at most $e^{-\varepsilon y}$. Hence it is square integrable and tends to $0$ at both ends. From $Y=\dot F+(1-\tau_\mu)F$ and an integration by parts we get the first identity. Let now $F=R_{i+\tau_\mu}Y$. In the same way $\sqrt NF$ is an average over the future with a kernel at most $e^{-(i-1+\varepsilon)y}$. From $Y=(i+\tau_\mu)F-\dot F$ we obtain $\int NYF=\int N(i+\gamma_\mu)F^2$. Therefore
\[
 \int NYF\dd x\le\frac12\int N\Bigl[(i+\gamma_\mu)F^2+\frac{Y^2}{i+\gamma_\mu}\Bigr]\dd x,\qquad\text{so}\qquad\int NYF\dd x\le\int\frac{NY^2}{i+\gamma_\mu}\dd x .
\]
This gives the second claim. Finally $Y-(i+\tau_\mu)R_{i+\tau_\mu}Y=-R_{i+\tau_\mu}\dot Y$. The norm of $\sqrt NR_{i+\tau_\mu}\dot Y$ in $L^2$ is $O(1/(i-1+\varepsilon))$, and $\sum|h_i(\mu)|/i<\infty$ by Proposition~\ref{prop:recovery}.
\end{proof}

Put
\begin{equation}\label{eq:JH}
 J_i(\mu)=\frac{h_i(\mu)}\mu,\qquad H_\mu(\gamma)=\sum_{i\ge1}\frac{J_i(\mu)}{i+\gamma}\qquad(\gamma>-1).
\end{equation}
The lemma bounds the short part of a channel by a multiple of $Y^2$. We write such bounds in the following form. A measurable function $\mathcal L_\mu$ is called a \emph{loss} for the channel $\mu$ and the weight $W$ if
\begin{equation}\label{eq:loss}
 \int WQ_\mu\,Y\cdot\bigl(\text{short part}\bigr)\dd x\ge\int WQ_\mu\,(c_\mu-\mu\mathcal L_\mu)\,Y^2\dd x .
\end{equation}
By Lemma~\ref{lem:short},
\begin{equation}\label{eq:basicloss}
 \mathcal L_\mu=1-(\gamma_\mu-\tau_\mu)H_\mu(\gamma_\mu)
\end{equation}
is a loss. Here the average over the past is estimated by zero. We get a better loss if we use it.

\begin{lemma}\label{lem:paired}
Let $r\ge1$, and for $1\le i\le r$ let $0\le f_i\le J_i(\mu)$, $\eta_i>0$ and $\theta_i,\xi$ be real constants, $\xi>0$. Write $\tau=\tau_\mu$, $\gamma=\gamma_\mu$, and consider the quadratic form
\[
 \xi(1-\gamma)a^2+\sum_{i=1}^r\eta_i(i+\gamma)b_i^2+\sum_{i=1}^r\theta_i(i-1+2\gamma)ab_i+\Bigl(1-\tau-\xi-\sum_i\theta_i\Bigr)a+\sum_{i=1}^r\bigl(\theta_i-\eta_i-(i+\tau)f_i\bigr)b_i
\]
in $(a,b_1,\dots,b_r)$. Suppose that its quadratic part is positive definite, uniformly in $x$, and let $-\Lambda(\tau,\gamma)$ be its minimum. Then
\begin{equation}\label{eq:pairedloss}
 \mathcal L_\mu=1-\sum_{i=1}^rf_i+\Lambda(\tau,\gamma)-(\gamma-\tau)\sum_{i\ge1}\frac{J_i(\mu)-f_i}{i+\gamma}
\end{equation}
is a loss, where $f_i=0$ for $i>r$. Moreover $\Lambda$ is a convex function of $(\tau,\gamma,f_1,\dots,f_r)$.
\end{lemma}

\begin{proof}
Put $N=WQ_\mu$, $F=L_{1-\tau}Y$ and $B_i=R_{i+\tau}Y$. The short part divided by $\mu$ is $(c_\mu/\mu-1)Y+(1-\tau)F+\sum J_i(Y-(i+\tau)B_i)$. To the parts with the coefficients $J_i-f_i$ we apply Lemma~\ref{lem:short}. To the integral of the remaining terms we add the integral over $\R$ of the derivative
\[
 \frac d{dx}\Bigl[N\Bigl(-\frac\xi2F^2+\sum_i\frac{\eta_i}2B_i^2+\sum_i\theta_iFB_i\Bigr)\Bigr],
\]
which is zero. We use $\dot F=Y-(1-\tau)F$, $\dot B_i=(i+\tau)B_i-Y$ and $\dot N=2(\gamma-\tau)N$. Besides $(c_\mu/\mu-1+\sum f_i)NY^2$ we get $N$ times the given form at $a=F$, $b_i=B_i$, with its linear terms multiplied by $Y$. By homogeneity this is at least $-\Lambda NY^2$. So \eqref{eq:pairedloss} is a loss. The negative of the minimum is a supremum of functions that are affine in $(\tau,\gamma,f)$.
\end{proof}

We mostly use the lemma with $r=1$ and $f_1=J_1$. Then
\begin{equation}\label{eq:pair1}
\begin{gathered}
 \Lambda=\frac{b_0u_0^2+a_0v_0^2-2e_0u_0v_0}{a_0b_0-e_0^2},\qquad a_0=\xi(1-\gamma),\quad b_0=\eta(1+\gamma),\quad e_0=\theta\gamma,\\
 u_0=\tfrac12(1-\tau-\xi-\theta),\qquad v_0=\tfrac12(\theta-\eta-(1+\tau)J_1).
\end{gathered}
\end{equation}

\begin{proposition}[First test: the future alone]\label{prop:test1}
Let $W$ be an admissible weight and $\mathcal L_\alpha,\mathcal L_\beta$ losses. Let $r>0$ be bounded with $\log r$ locally absolutely continuous and $\dot r/r$ bounded, and suppose that $Wr^2Z^2$ has a finite limit as $x\to-\infty$. Put
\[
 K_\mu=c_\mu-\mu\mathcal L_\mu,\qquad J_*=\delta r+\frac Ar,\qquad \mathcal J=2\delta+\omega+\frac{2\dot r}r .
\]
If $\mathcal J>0$ and
\begin{equation}\label{eq:test1}
 \frac{K_\beta Q}{\Gamma_\beta}+\frac{K_\alpha P}{\Gamma_\alpha}+\delta-J_*+\frac{\dot r}r-\frac{(\mathcal J-J_*)^2}{2\mathcal J}>0
\end{equation}
almost everywhere, then $\varphi$ has no nonzero tangent of mass zero.
\end{proposition}

\begin{proof}
Suppose there is such a tangent, and let $Y\ne0$ be as above. We multiply \eqref{eq:tangentprim} by $WY$ and integrate. Since $\int WY\dot Y=-\frac12\int\omega WY^2$, the definition of the losses gives
\begin{equation}\label{eq:energy1}
 0\ge\int W\Bigl[\Bigl(\frac{K_\beta Q}{\Gamma_\beta}+\frac{K_\alpha P}{\Gamma_\alpha}-\frac\omega2\Bigr)Y^2-\delta AYZ\Bigr]\dd x .
\end{equation}
The pairing with $Z$ converges absolutely, since $Q=O(s^n)$ at $0$ and $m=n+\delta$. Next we add the derivative of $\frac12Wr^2\delta^2Z^2$. Its integral is not positive, because the boundary term at $+\infty$ vanishes and the one at $-\infty$ is nonnegative. From $\dot Z=\delta Z-Y$ we get
\[
 \frac d{dx}\Bigl[\tfrac12Wr^2\delta^2Z^2\Bigr]=W\Bigl[\tfrac12\mathcal J(\delta rZ)^2-\delta r\,(\delta rZ)Y\Bigr].
\]
So the mixed term becomes $-J_*(\delta rZ)Y$. Completing the square we see that the integrand is at least $W$ times $Y^2$ times
\[
 \frac{K_\beta Q}{\Gamma_\beta}+\frac{K_\alpha P}{\Gamma_\alpha}-\frac\omega2-\frac{J_*^2}{2\mathcal J}.
\]
With $-\frac\omega2=\delta+\frac{\dot r}r-\frac{\mathcal J}2$ this is the left side of \eqref{eq:test1}. So $Y=0$, a contradiction.
\end{proof}

In most applications we choose $r$ first and then $W$ such that $\mathcal J=J_*$. The last term in \eqref{eq:test1} vanishes, and $W$ is given by
\begin{equation}\label{eq:Wr}
 W=r^{-2}\exp\int_0^x(J_*-2\delta)\dd x' .
\end{equation}
Dividing \eqref{eq:test1} by $A$ and using $\frac{K_\beta Q}{\Gamma_\beta A}=1-\frac\beta{c_\beta}\mathcal L_\beta$ we can write it as
\begin{equation}\label{eq:test1A}
 \frac{\delta+A-J_*}A+\frac{\dot r}{rA}-\frac\beta{c_\beta}\mathcal L_\beta+\frac{\Gamma_\beta K_\alpha}{c_\beta\Gamma_\alpha}\tau>0 .
\end{equation}

\begin{lemma}\label{lem:expmult}
Let $\rho>0$ be a constant and $r=e^{\rho(A-\delta)}$. Put $z=A-\delta$. Then $\dot r/r=\rho A(n-w)$ and
\[
 \delta+A-J_*=z\sh(\rho z)-(A+\delta)(\ch(\rho z)-1).
\]
If $\rho(A+\delta)\le2$, this number lies between $\rho\bigl(1-\frac12\rho(A+\delta)\bigr)z^2$ and $\rho z^2$. If $W$ is given by \eqref{eq:Wr}, then $Wr^2Z^2$ has a finite limit as $x\to-\infty$, $W=O(s^{\varepsilon-2m})$ at $0$, and $W=O(s^{2n-\varepsilon})$ at infinity provided that $\sup A-\delta<2n$.
\end{lemma}

\begin{proof}
The first formulas are direct computations. In the power series of the right side the coefficient of $z^{2i}$ is $\rho^{2i-1}(2i-\rho(A+\delta))/(2i)!$. This gives the lower bound. The upper bound follows from $e^{\pm\rho z}\ge1\pm\rho z$. Since $A=O(s^n)$ at $0$, we have $W\asymp s^{\delta(e^{-\rho\delta}-2)}$ there. The exponent is at least $-2\delta>-2m$. If $\delta>0$, it is larger than $-2\delta$, and $Z=O(s^\delta)$ gives $Wr^2Z^2\to0$. If $\delta=0$, then $W$, $r$ and $Z$ have finite limits. At infinity we use $J_*-2\delta\le A-\delta$.
\end{proof}

In the second test the average over the past remains in the quadratic form. This is useful for larger $\beta$, where the coefficient $\beta/\Gamma_\beta$ of the past is large. Put
\begin{equation}\label{eq:test2not}
 \mathsf a=\frac{\Gamma_\beta}\beta,\qquad \bar\delta=1-\delta,\qquad z=\frac{\delta c_\beta}\beta .
\end{equation}

\begin{proposition}[Second test: past and future]\label{prop:test2}
Let $\alpha<\beta$ and $0<\sigma<\min(\delta,1)$, and let $\widetilde Q$ be a positive function that is bounded and bounded away from zero, with $\log\widetilde Q$ locally absolutely continuous with a bounded derivative. Suppose that the weight $W=s^{-2(\delta-\sigma)}/\widetilde Q$ is admissible. Put $\rho=Q/\widetilde Q$. Let $v,s_0,l$ be real constants and let $\mathcal C(\rho)$ be a number such that
\begin{multline}\label{eq:test2form}
 v(1-\sigma)a^2+s_0(2\sigma-1)ab+l\sigma b^2+(\rho\bar\delta-v-s_0)a+(s_0-l-\rho z)b\ge-\mathcal C(\rho)
\end{multline}
for all real $a,b$. Let $\mathcal L_\alpha$ be a loss and put
\[
 K_\alpha=c_\alpha-\alpha\mathcal L_\alpha,\qquad K_\beta=c_\beta-\beta+\beta(\gamma_\beta-\delta)H_\beta(\gamma_\beta).
\]
If
\begin{equation}\label{eq:test2}
 \mathsf a\Bigl(\frac{K_\beta Q}{\Gamma_\beta}+\frac{K_\alpha P}{\Gamma_\alpha}-\frac\omega2\Bigr)>\widetilde Q\,\mathcal C(\rho)
\end{equation}
almost everywhere, then $\varphi$ has no nonzero tangent of mass zero.
\end{proposition}

\begin{proof}
We proceed as before, but we do not estimate the term with $X=L_{1-\delta}Y$ in the channel $\beta$. This gives
\[
 0\ge\int W\Bigl[\Bigl(\frac{K_\beta Q}{\Gamma_\beta}+\frac{K_\alpha P}{\Gamma_\alpha}-\frac\omega2\Bigr)Y^2+\frac{\rho\widetilde Q}{\mathsf a}\bigl(\bar\delta XY-zYZ\bigr)\Bigr]\dd x .
\]
The function $\mathcal M=W\widetilde Q/\mathsf a=s^{-2(\delta-\sigma)}/\mathsf a$ has the logarithmic derivative $-2(\delta-\sigma)$. We have $\dot X=Y-\bar\delta X$ and $\dot Z=\delta Z-Y$. Therefore
\begin{multline*}
 \frac d{dx}\Bigl[\mathcal M\Bigl(-\frac v2X^2+s_0XZ+\frac l2Z^2\Bigr)\Bigr]\\
 =\mathcal M\bigl[v(1-\sigma)X^2+s_0(2\sigma-1)XZ+l\sigma Z^2-(v+s_0)XY+(s_0-l)YZ\bigr].
\end{multline*}
The function in the brackets tends to $0$ at both ends. Indeed $X=O(s^m)$ and $Z=O(s^\delta)$ at $0$, and both are bounded at infinity. We add this derivative. By \eqref{eq:test2form} and homogeneity the terms with $X$ or $Z$ are at least $-\mathcal M\mathcal C(\rho)Y^2=-W\widetilde Q\,\mathcal C(\rho)Y^2/\mathsf a$. So \eqref{eq:test2} gives $Y=0$.
\end{proof}

Two choices of the constants are used. Suppose first that $\bar\delta>z$. Then we can take
\[
 \sigma=\frac z{\bar\delta+z},\qquad s_0=\frac{2\bar\delta z}{\bar\delta+z},\qquad v=\bar\delta-s_0,\qquad l=s_0-z .
\]
The left side of \eqref{eq:test2form} is $\frac{\bar\delta-z}{(\bar\delta+z)^2}(\bar\delta a-zb)^2-(1-\rho)(\bar\delta a-zb)$. So we may use
\begin{equation}\label{eq:rankone}
 \mathcal C(\rho)=\frac{(\bar\delta+z)^2}{4(\bar\delta-z)}(1-\rho)^2 .
\end{equation}
We call this the \emph{rank-one choice}. Suppose next that $\delta>\frac12$. Then we can take $\sigma=\frac12$ and any $v,l>0$, and
\begin{equation}\label{eq:halfshift}
 \mathcal C(\rho)=\frac{(\rho\bar\delta-v-s_0)^2}{2v}+\frac{(s_0-l-\rho z)^2}{2l}.
\end{equation}
This is the \emph{half shift}.

\subsection{The second-moment test}

For $\beta$ near $1$ the long average has to be treated differently. We now take $\mu_0=2$. Put
\[
 X=R_0T,\qquad Z=R_\delta T .
\]
With \eqref{eq:ABdef} the signed equation \eqref{eq:signed} becomes
\begin{equation}\label{eq:signed2}
 T=AZ+BX+S ,
\end{equation}
where $S$ is the sum of the terms with $L_{1-\tau_\mu}T$ and $R_{i+\tau_\mu}T$, $i\ge1$. All its coefficients are positive. For $y<2$ let
\begin{equation}\label{eq:Kmu}
 \mathsf K_\mu(y)=\frac1{\Gamma_\mu}\Bigl[\frac\mu{1-y/2}+\sum_{i\ge1}\frac{h_i(\mu)}{i+y/2}\Bigr].
\end{equation}

\begin{proposition}[Third test: second moment]\label{prop:test3}
Let $\beta\ge.85$. Let $v$ be a measurable function with values in $[-.12,.15]$ that vanishes on a left half-line. Let $x_0\in(-\infty,\infty]$, and let $h\ge0$ and $\theta\in\{0,1\}$ be functions that vanish for $x<x_0$ and are constant for $x\ge x_0$. Put
\begin{gather*}
 \mathcal D=1-Q\,\mathsf K_\beta(k+v)-P\,\mathsf K_\alpha(v-\delta),\qquad R_0=\delta B+(h-1)kA+v(A+B)-\tfrac12v^2,\\
 E=(2-h)A+2B-v,\qquad \mathcal J=1+\theta(n-u+v).
\end{gather*}
If almost everywhere $\mathcal D>0$, $\mathcal J>0$ and
\begin{equation}\label{eq:test3}
 2R_0+E^2-\frac{(E-2\theta\delta B)^2}{\mathcal J}>\frac{h^2A^2}{\mathcal D},
\end{equation}
then $\varphi$ has no nonzero tangent of mass zero.
\end{proposition}

For $x<x_0$ the condition \eqref{eq:test3} is $R_0>0$, that is,
\begin{equation}\label{eq:test3before}
 \delta B-kA+v(A+B)-\tfrac12v^2>0 .
\end{equation}
For $x\ge x_0$ and $h=\theta=1$ it becomes, after the quadratic terms are collected,
\begin{equation}\label{eq:test3after}
 2\delta B+(A+2B)^2-2vB-\frac{(A+2(1-\delta)B-v)^2}{n+g+v}>\frac{A^2}{\mathcal D} .
\end{equation}

\begin{proof}
\emph{The pairing with $S$.} We write $S=\sum_\nu w_\nu Y_\nu$, where each $Y_\nu$ is one of the averages and $w_\nu>0$ its coefficient. Let
\[
 \mathcal M=\frac{\exp\int_{-\infty}^xv}{s^\delta B}.
\]
From \eqref{eq:logPQ} we see that $\mathcal MB$ and $\mathcal MA$ have the logarithmic derivatives $v-\delta$ and $v+k-2\delta$. Integrating the first-order equation of each average we get
\begin{equation}\label{eq:filters}
 \int\mathcal MTS\dd x=\int\mathcal M\sum_\nu w_\nu r_\nu Y_\nu^2\dd x ,
\end{equation}
with $r_\nu=1-\frac y2$ for an average over the past and $r_\nu=i+\frac y2$ for the average $R_{i+\tau_\mu}$. Here $y=k+v$ in the channel $\beta$ and $y=v-\delta$ in the channel $\alpha$. Since $0\le k\le1$ and $0<\delta<1$, all $r_\nu$ are at least $.425$. Moreover $\sum_\nu w_\nu/r_\nu=1-\mathcal D$.

\emph{The long terms.} Put $L=AZ+BX$. From $\dot X=-T$ and $\dot Z=\delta Z-T$ one checks the identity
\begin{equation}\label{eq:longid}
 -2\mathcal MTL=\frac d{dx}\Bigl[\mathcal M\bigl((A-B)Z^2+2BXZ\bigr)\Bigr]+\mathcal M\Bigl[\bigl((v-k)A+(v+\delta)B\bigr)Z^2-2vZL\Bigr].
\end{equation}
Indeed, if we subtract the derivative from the left side, we are left with $\mathcal M\bigl[(v+\delta)B-(v+k)A\bigr]Z^2-2\mathcal MvBXZ$, and $BXZ=ZL-AZ^2$. Put $V=B(X-Z)$. We also use, away from $x_0$,
\begin{equation}\label{eq:addedder}
 \frac d{dx}\Bigl[\mathcal M\bigl(hAZ^2+2\theta V^2\bigr)\Bigr]=\mathcal M\Bigl[hA\bigl((v+k)Z^2-2TZ\bigr)+2\theta\bigl((n-u+v)V^2-2\delta BVZ\bigr)\Bigr].
\end{equation}
This holds because $\mathcal MB^2$ has the logarithmic derivative $n-u+v$ and $\dot X-\dot Z=-\delta Z$.

We start from $\int2\mathcal MT(T-S-L)\dd x=0$, insert \eqref{eq:longid} with $L=T-S$ in its last term, and add \eqref{eq:addedder}. With $T_0=T-\frac12vZ$ the sum of all terms that are not derivatives is $\mathcal M$ times
\[
 \mathcal Q+2\theta\bigl[(n-u+v)V^2-2\delta BVZ\bigr],\qquad \mathcal Q=2T_0^2-4T_0S+2TS-2hAT_0Z+R_0Z^2 .
\]
By \eqref{eq:filters} we may replace $2TS$ by $2\sum w_\nu r_\nu Y_\nu^2$. We show at the end that the boundary terms have the right sign. Then
\begin{equation}\label{eq:energy3}
 \int\mathcal M\Bigl(\mathcal Q+2\theta\bigl[(n-u+v)V^2-2\delta BVZ\bigr]\Bigr)\dd x\le0 .
\end{equation}

\emph{The pointwise bound.} Completing the squares in the $Y_\nu$ gives
\[
 \mathcal Q\ge2\mathcal DT_0^2-2hAT_0Z+R_0Z^2\ge\Bigl(R_0-\frac{h^2A^2}{2\mathcal D}\Bigr)Z^2 .
\]
This is enough for $\theta=0$. For $\theta=1$ we keep one more square. As a function of $T_0$, with $Z$ and all $Y_\nu$ fixed, $\mathcal Q$ has its minimum at $S+\frac12hAZ$. The last bound holds for every value of $T_0$, hence for the minimum. The difference between $\mathcal Q$ and its minimum is
\[
 2\bigl(T_0-S-\tfrac12hAZ\bigr)^2=2\bigl(V+\tfrac12EZ\bigr)^2
\]
by \eqref{eq:signed2}. So the integrand in \eqref{eq:energy3} is at least $\mathcal M$ times
\[
 \Bigl(R_0-\frac{h^2A^2}{2\mathcal D}+\frac{E^2}2\Bigr)Z^2+2\mathcal JV^2+2(E-2\delta B)VZ .
\]
We minimize over $V$. By \eqref{eq:test3} the result is a positive multiple of $Z^2$. In both cases $Z=0$. Then $T=\delta Z-\dot Z=0$, which contradicts Lemma~\ref{lem:signed}.

\emph{Boundary terms and convergence.} As $x\to-\infty$ we have $T=O(s^{1+m})$. So $X$ tends to a limit $X_-$ and $s^{-\delta}Z$ to a limit $F_-$. The averages in $S$ are $O(s^{1+\delta})$ in the channel $\beta$ and $O(s)$ in the channel $\alpha$, since $1+\delta<1+m$. The ratio $s^\delta A/B$ has a positive limit $x_-$. We divide \eqref{eq:signed2} by $B\asymp s^m$ and let $s\to0$. This gives $0=x_-F_-+X_-$. On the left half-line where $v=h=\theta=0$ we have $\mathcal MB=s^{-\delta}$ up to a constant factor, which we may take as $1$. So
\[
 \mathcal M\bigl((A-B)Z^2+2BXZ\bigr)\to x_-F_-^2+2X_-F_-=-x_-F_-^2\le0 .
\]
The derivative in \eqref{eq:longid} therefore has a nonnegative integral if the boundary term at $+\infty$ vanishes. The function in \eqref{eq:addedder} is zero near $-\infty$. At $x_0$ it jumps upward, by $\mathcal M(hAZ^2+2\theta V^2)\ge0$. So the integral of its derivative over $x\ne x_0$ is not positive if it vanishes at $+\infty$. Since $0=\int2\mathcal MT(T-S-L)$ is the sum of the first derivative and the remaining terms, these signs give \eqref{eq:energy3}.

As $x\to\infty$ we have $T=O(s^{-n})$, and then also $X,Z,Y_\nu=O(s^{-n})$. For this note that $1-\delta=n+\alpha>n$. By Lemma~\ref{lem:lower-left} the profile satisfies $\varphi(x)\ge c'x^{-1-\lambda}$ for small $x$. So $P=s^{-\alpha}\int k(sx)x^\beta\varphi\dd x$ is bounded below by a positive constant as $s\to\infty$. Hence $\mathcal M=O(s^{.15-\delta})$, and $\delta=\beta-\alpha>.7$. All terms decay. Near $-\infty$ the coefficients $\mathcal Mw_\nu$ are $O(s^{-2\delta})$ in the channel $\beta$ and $O(s^{-\delta})$ in the channel $\alpha$. So all products with averages are integrable, and $\mathcal MkAZ^2=O(k)=O(s)$. For large $i$ the averages $R_{i+\tau_\mu}T$ gain a factor $O(1/i)$ at both ends, and $\sum h_i(\mu)/i<\infty$. This justifies the summation.
\end{proof}
\section{The regions of exponents and the proof of the main theorem}\label{sec:regions}

The tests of Section~\ref{sec:tests} reduce nondegeneracy to inequalities between the heights and slopes of a profile. We have not found one choice of the weight that works for all exponents. For $\beta\le\frac23$ it suffices to complete a square with the long average alone. This is the first test. For larger $\beta$ we couple the long average with the average over the past, as in the second test. As $\beta$ approaches $1$, the margins in the estimates tend to zero with $n=1-\beta$. There we use the third test. It contains a point $x_0$ at which the multiplier jumps, and to choose this point we need information on a whole piece of the profile and not only at one value of $s$.

We therefore divide the set of exponents into regions and choose the test and the weight in each of them. This part of the proof is long, and it consists of many cases. Each case is elementary. After the choice of the weight one has to prove an inequality for functions of a few real variables, and the bounds of Section~\ref{sec:bounds} restrict these variables. The proofs are contained in Appendices~\ref{app:low} to~\ref{app:last}. Appendix~\ref{app:gamma} collects the estimates for the Gamma function and for the coefficients that are used in all of them.

\begin{proposition}\label{prop:nondegenerate}
Every pair $(\alpha,\beta)$ with $0<\alpha\le\beta$ and $\alpha+\beta<1$ is nondegenerate.
\end{proposition}

\begin{proof}
The following table lists the regions. Recall that $n=1-\beta$ and that $\alpha<n$.
\[
\begin{array}{l|l|l|l}
 \beta&\alpha&\text{test}&\text{proof}\\\hline
 \beta\le\frac12&\alpha\le\beta&\text{first}&\text{Proposition~\ref{prop:low}}\\
 {[\frac12,.55]}&\alpha<n&\text{first}&\text{Proposition~\ref{prop:mid}}\\
 {[.55,\frac23]}&\alpha<n&\text{first}&\text{Proposition~\ref{prop:upper}}\\
 {[\frac23,.85]}&\alpha<n&\text{second}&\text{Proposition~\ref{prop:coupled}}\\
 {[.85,.87]}&.118\le\alpha<n&\text{second}&\text{Proposition~\ref{prop:coupled}}\\
 {[.85,.87]}&\alpha\le.118&\text{third}&\text{Proposition~\ref{prop:s15}}\\
 {[.87,.90]}&\alpha<n&\text{third}&\text{Proposition~\ref{prop:s15}}\\
 {[.90,.93]}&\alpha<n&\text{third}&\text{Proposition~\ref{prop:s10}}\\
 {[.93,1)}&\alpha<n&\text{third}&\text{Proposition~\ref{prop:s95}}
\end{array}
\]
In the seventh row $\alpha<n\le.13$, so the assumptions of Proposition~\ref{prop:s15} hold. If $\beta\ge\frac12$, then $\alpha<1-\beta\le\beta$. So the rows cover all pairs in the statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By the normalization in Section~\ref{sec:profiles} we have to show that two solutions of \eqref{eq:flux} with the same mass agree almost everywhere. For $\alpha\le0$ this is Proposition~\ref{prop:nonpositive}. Let $\alpha>0$. Then $2\alpha\le\alpha+\beta<1$, so $\alpha<\frac12$. By Proposition~\ref{thm:product} there is at most one profile of each mass for the pair $(\alpha,\alpha)$. This proves the theorem for $\alpha=\beta$. Let $\alpha<\beta$. Every point $(\alpha,\beta')$ with $\alpha\le\beta'\le\beta$ satisfies $0<\alpha\le\beta'$ and $\alpha+\beta'<1$, and it is nondegenerate by Proposition~\ref{prop:nondegenerate}. So Theorem~\ref{thm:continuation} applies to the segment from $(\alpha,\alpha)$ to $(\alpha,\beta)$. It follows that there is at most one profile of each mass for $(\alpha,\beta)$.
\end{proof}
\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} has been verified in Lean~4 with the library Mathlib. This section records the formal statement and the checks.

The statement is the public statement of the problem on the site Left to Solve. It was written by \texttt{theopavlove} (pull request 42) and brought to its present form in pull request 1388 by \texttt{GuillaumeBAUD-coder} \cite{LeftToSolve}. Without its comments the definition of a profile reads as follows.
\par\medskip
{\small
\begin{alltt}
noncomputable def kernel (\(\alpha\) \(\beta\) : \(\R\)) (x y : \(\R\)) : \(\R\) := x ^ \(\alpha\) * y ^ \(\beta\) + x ^ \(\beta\) * y ^ \(\alpha\)

def crossing (x : \(\R\)) : Set (\(\R\) \(\times\) \(\R\)) := \{p | 0 < p.1 \(\land\) p.1 < x \(\land\) x - p.1 < p.2\}

noncomputable def flux (K : \(\R\) \(\to\) \(\R\) \(\to\) \(\R\)) (\(\varphi\) : \(\R\) \(\to\) \(\R\)) (x : \(\R\)) : \(\R\) :=
  \(\int\) p in crossing x, p.1 * K p.1 p.2 * \(\varphi\) p.1 * \(\varphi\) p.2

def IsProfile (K : \(\R\) \(\to\) \(\R\) \(\to\) \(\R\)) (lam M : \(\R\)) (\(\varphi\) : \(\R\) \(\to\) \(\R\)) : Prop :=
  (\(\forall\sp{\mathrm{m}}\) x \(\partial\)(volume.restrict (Ioi 0)), 0 \(\le\) \(\varphi\) x) \(\land\)
  IntegrableOn (fun x => x * \(\varphi\) x) (Ioi 0) \(\land\)
  (\(\int\) x in Ioi 0, x * \(\varphi\) x) = M \(\land\)
  (\(\forall\sp{\mathrm{m}}\) x \(\partial\)(volume.restrict (Ioi 0)),
    IntegrableOn (fun p : \(\R\) \(\times\) \(\R\) => p.1 * K p.1 p.2 * \(\varphi\) p.1 * \(\varphi\) p.2)
      (crossing x) \(\land\)
    x ^ 2 * \(\varphi\) x = (1 - lam) * flux K \(\varphi\) x)
\end{alltt}
}
\par\medskip\noindent
The symbol $\forall^{\mathrm m}$ means ``for almost every''. So \texttt{IsProfile} is Definition~\ref{def:profile}, with $\varphi\ge0$ required almost everywhere. The integrability of the flux is part of the formal definition, because the integral of a function that is not integrable is $0$ by convention in Mathlib. In Definition~\ref{def:profile} it is automatic, since the left side of \eqref{eq:profile} is finite.

In the formal statement the exponents are ordered as $\beta\le\alpha$. The letters $\alpha$ and $\beta$ are thus exchanged in comparison with this paper. The statement is
\par\medskip
{\small
\begin{alltt}
theorem statement : \(\forall\) (\(\alpha\) \(\beta\) M : \(\R\)),
  -1 < \(\beta\) \(\to\) \(\beta\) \(\le\) \(\alpha\) \(\to\) \(\alpha\) < 1 \(\to\) \(\alpha\) + \(\beta\) < 1 \(\to\) 0 < M \(\to\)
  \(\forall\) \(\varphi\) \(\psi\) : \(\R\) \(\to\) \(\R\), IsProfile (kernel \(\alpha\) \(\beta\)) (\(\alpha\) + \(\beta\)) M \(\varphi\) \(\to\)
    IsProfile (kernel \(\alpha\) \(\beta\)) (\(\alpha\) + \(\beta\)) M \(\psi\) \(\to\)
    \(\varphi\) \(=\sp{\mathrm{m}}\)[volume.restrict (Ioi 0)] \(\psi\)
\end{alltt}
}
\par\medskip\noindent
This is Theorem~\ref{thm:main}. In the public file the proof is left open. Our theorem \texttt{Smol1.official} has exactly the type of this statement, and Lean checks this.

The proof was checked with Lean 4.33.1 and the version of Mathlib that the repository of the site prescribes. The only axioms on which it depends are the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. It consists of 327 files with 111,875 lines and 6,489,992 characters. In a separate run the kernel of Lean checked the 7,681 constants of the proof again and rejected none. We carried out all these checks ourselves. There is no independent check of this version.

The formal proof follows the argument of this paper, with variations in some of the auxiliary estimates. The files are in the directory
\begin{center}
\href{https://github.com/slitsey/left-to-solve-biology/tree/af1da22acc67ce73dbc73ade52db305d3a573dcd/notes/smoluchowski-self-similar-uniqueness/full-proof}{\texttt{notes/smoluchowski-self-similar-uniqueness/full-proof}}
\end{center}
of the public repository \texttt{slitsey/left-to-solve-biology} on GitHub, at the commit
\begin{center}
\texttt{af1da22acc67ce73dbc73ade52db305d3a573dcd}.
\end{center}

\subsection*{Acknowledgments}
The problem was brought to the author's attention by the site Left to Solve. The author thanks the contributors named above, whose formal definitions are used here.

\subsection*{Use of AI systems}
The author chose the problem, directed the work and is responsible for the results. The project used Claude Opus 5.5, Claude Opus 5.6, Claude Sonnet 5.5 and Claude Sonnet 5.6 from Anthropic in Claude Code. It also used GPT-6.3 Astra from OpenAI in Codex.

\appendix
\section{Elementary estimates}\label{app:scalar}

This appendix contains the elementary inequalities used in Sections~\ref{sec:ratio} to~\ref{sec:scalar}. All decimals are exact rational numbers. Every numerical statement reduces to a finite computation with rational numbers, and we give the data needed to repeat it.

\subsection{Logarithms}

\begin{lemma}\label{lem:logs}
We have
\begin{gather*}
 \log4.5>1.5034,\qquad 1.6<\log5,\qquad \log5.5<1.7048,\qquad \log1.35>.29,\qquad \log\tfrac65>.182,\\
 \log1.32<.278,\qquad -\log.78>.248,\qquad \log3.24<1.176,\qquad -\log.46>.776 .
\end{gather*}
\end{lemma}

\begin{proof}
By reciprocals and powers of $2$ it is enough to know the logarithm on $[1,4]$. With $z=(x-1)/(x+1)$, integration of the geometric series gives
\[
 0\le\log x-2\sum_{i=0}^9\frac{z^{2i+1}}{2i+1}\le\frac{2z^{21}}{21(1-z^2)}\qquad(1\le x\le4).
\]
Evaluating the sum with rational numbers gives the stated bounds.
\end{proof}

\subsection{The Gamma function}

Let $\psi=(\log\Gamma)'$.

\begin{lemma}\label{lem:gamma}
\begin{enumerate}
\item $\psi(1)>-.58$, $\psi(2)>.42$ and $0<\psi(\frac32)<.04$.
\item $\Gamma(u)\ge.884$ for $1\le u\le2$.
\item $\log\Gamma(1+n)\ge-.58n$ for $0\le n\le1$.
\item $\Gamma(1+n)\ge1-.58n+.74n^2$ for $0\le n\le.3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) We first show
\begin{equation}\label{eq:psizero}
 \log\bigl(u-\tfrac12\bigr)\le\psi(u)\le\log u-\frac1{2u}\qquad(u>\tfrac12).
\end{equation}
For $N\ge1$ we have $\psi(u)=\psi(u+N)-\sum_{j=0}^{N-1}\frac1{u+j}$. Since $\log\Gamma$ is convex, the slopes of its secants over $[u+N-1,u+N]$ and $[u+N,u+N+1]$ give $\log(u+N-1)\le\psi(u+N)\le\log(u+N)$. The function $1/t$ is convex. The midpoint rule and the trapezoidal rule therefore give
\[
 \int_u^{u+N}\frac{dt}t+\frac1{2u}-\frac1{2(u+N)}\le\sum_{j=0}^{N-1}\frac1{u+j}\le\int_{u-1/2}^{u+N-1/2}\frac{dt}t .
\]
Letting $N\to\infty$ we obtain \eqref{eq:psizero}. By the recurrence,
\[
 \psi(1)=\psi(5)-\tfrac{25}{12}\ge\log4.5-\tfrac{25}{12}>-.58,\qquad\psi(2)=1+\psi(1)>.42 .
\]
In the same way $\psi(\frac32)=\psi(\frac{11}2)-S_1$ with $S_1=\frac23+\frac25+\frac27+\frac29$ and $1.5746<S_1<1.5747$. Hence $\psi(\frac32)\ge\log5-S_1>0$ and $\psi(\frac32)\le\log5.5-\frac1{11}-S_1<.04$.

A second tool is the following inequality. For $u>0$, $u+t>0$ and $N\ge1$, the recurrence and the tangent of $\log\Gamma$ at $u+N$ give
\begin{equation}\label{eq:gammatool}
 \log\frac{\Gamma(u+t)}{\Gamma(u)}\ge t\,\psi(u)+\sum_{j=0}^{N-1}\Bigl[\frac t{u+j}-\log\Bigl(1+\frac t{u+j}\Bigr)\Bigr].
\end{equation}

(2) Take $u=\frac32$, $|t|\le\frac12$ and $N=4$ in \eqref{eq:gammatool}. The sum vanishes to second order at $t=0$, and its second derivative is $\sum_j(u+j+t)^{-2}\ge\sum_{i=2}^5i^{-2}>.46$. So the sum is at least $.23t^2$, and
\[
 \log\Gamma(\tfrac32+t)\ge\log\frac{\sqrt\pi}2-.04|t|+.23t^2\ge\log\frac{\sqrt\pi}2-\frac{.04^2}{.92}.
\]
With $\pi>3.141$ this gives $\Gamma\ge.884$ on $[1,2]$.

(3) This is the tangent of $\log\Gamma$ at $1$ and $\psi(1)>-.58$.

(4) Take $u=1$, $t=n\in[0,.3]$ and $N=20$ in \eqref{eq:gammatool}. For $y\ge0$ we have $\log(1+y)\le y-\frac{y^2}2+\frac{y^3}3$. So the sum is at least
\[
 \sum_{i=1}^{20}\Bigl(\frac{n^2}{2i^2}-\frac{n^3}{3i^3}\Bigr)\ge n^2\sum_{i=1}^{20}\Bigl(\frac1{2i^2}-\frac1{10i^3}\Bigr)\ge.677n^2 .
\]
Let $z=-.58n+.677n^2$. Then $-.15\le z\le0$. By Taylor's formula with a nonnegative fourth-order remainder,
\[
 e^z\ge1+z+\frac{z^2}2+\frac{z^3}6\ge1+z+\Bigl(\frac12-\frac{.15}6\Bigr)z^2\ge1+z+.45z^2 .
\]
Since $z^2=n^2(.58-.677n)^2\ge n^2(.58-.677\cdot.3)^2$ and $.677+.45(.58-.677\cdot.3)^2>.74$, we get (4).
\end{proof}

\subsection{\texorpdfstring{The function $D$ and the numbers $Z_\beta$}{The function D and the numbers Z}}

\begin{lemma}\label{lem:D}
For $0\le t\le5$ and all $x>0$,
\begin{equation}\label{eq:Dtangentzero}
 \frac x{D(x)}\ge C_t+L_tx,\qquad C_t=2-\frac{t^2}{18},\qquad L_t=\frac13+\frac t9 .
\end{equation}
In particular $D(x)\le\frac12\sqrt x$ for all $x>0$.
\end{lemma}

\begin{proof}
We have
\[
 \frac x{D(x)}=\frac{x(e^x-1)}{e^x-1-x}.
\]
We claim that this is at least $2+\frac x3+\frac{x^2}{18}$ for $0<x\le6$. Expand
\[
 x(e^x-1)-\Bigl(2+\frac x3+\frac{x^2}{18}\Bigr)(e^x-1-x)
\]
in powers of $x$. The coefficients up to $x^4$ vanish, and the coefficient of $x^i$ for $i\ge5$ is $(i-4)(9-i)/(18\,i!)$. After division by $x^9$ the terms with $i<9$ have positive coefficients and negative powers, and the terms with $i>9$ have negative coefficients and positive powers. So the quotient is decreasing in $x$. At $x=6$ the difference equals $6(e^6-1)-6(e^6-7)=36>0$. This proves the claim.

The right side of \eqref{eq:Dtangentzero} is the tangent of $2+\frac x3+\frac{x^2}{18}$ at $x=t$. So \eqref{eq:Dtangentzero} holds for $x\le6$. At $x=6$ the tangent is at most the value $6$ of the quadratic, and its slope $L_t$ is less than $1$. So $C_t+L_tx\le x\le x/D(x)$ for $x\ge6$, by $D\le1$.

For $t=3$ we get $x/D(x)\ge\frac32+\frac23x\ge2\sqrt x$, which is the last statement.
\end{proof}

\begin{lemma}\label{lem:knots}
For the numbers $\kappa_u$ in the following table we have $1/Z_u\ge\kappa_u$.
\[
\begin{array}{c|cccccccc}
 u&0&.2&.4&.6&.7&.75&.8&.9\\\hline
 t&\text{--}&4.375&3.125&2.125&1.625&1.375&1.125&.5\\
 \kappa_u&1&1.388&1.809&2.188&2.323&2.366&2.387&2.335
\end{array}
\]
If $u<v$ are two of these numbers and $u\le\beta\le v$, then
\begin{equation}\label{eq:Zinterp}
 Z_\beta\le\frac{(v-\beta)\kappa_v+(\beta-u)\kappa_u}{(v-u)\kappa_u\kappa_v}.
\end{equation}
\end{lemma}

\begin{proof}
For $u=0$ the bound is $D\le1$. Let $u>0$. By definition $1/Z_u=\inf_{x>0}x^{u-1}\cdot x/D(x)$. With \eqref{eq:Dtangentzero} and the weighted inequality between the arithmetic and the geometric mean,
\[
 x^{u-1}(C_t+L_tx)\ge\Bigl(\frac{C_t}u\Bigr)^u\Bigl(\frac{L_t}{1-u}\Bigr)^{1-u}.
\]
Write $u=m/k$ in lowest terms. The right side is at least $\kappa_u$ if
\[
 C_t^mL_t^{k-m}\ge\kappa_u^k\,u^m(1-u)^{k-m}.
\]
This is a comparison of two rational numbers. The table lists $C_t$, $L_t$ and the two sides, rounded down on the left and up on the right.
\[
\begin{array}{c|ccccccc}
 u&\frac15&\frac25&\frac35&\frac7{10}&\frac34&\frac45&\frac9{10}\\\hline
 C_t&\frac{1079}{1152}&\frac{1679}{1152}&\frac{2015}{1152}&\frac{2135}{1152}&\frac{2183}{1152}&\frac{247}{128}&\frac{143}{72}\rule{0pt}{2.6ex}\\[1mm]
 L_t&\frac{59}{72}&\frac{49}{72}&\frac{41}{72}&\frac{37}{72}&\frac{35}{72}&\frac{11}{24}&\frac7{18}\\[1mm]
 \text{left}&.42232&.66955&1.7352&10.191&3.3078&6.3552&187.00\\
 \text{right}&.42203&.66953&1.7331&10.176&3.3051&6.3483&186.67
\end{array}
\]

The function $\beta\mapsto Z_\beta=\sup_{x>0}e^{-\beta\log x}D(x)$ is a supremum of convex functions, so it is convex. Hence $Z_\beta\le\frac{(v-\beta)Z_u+(\beta-u)Z_v}{v-u}$ for $u\le\beta\le v$, and \eqref{eq:Zinterp} follows from $Z_u\le1/\kappa_u$ and $Z_v\le1/\kappa_v$.
\end{proof}

\subsection{A test for positive polynomials}

Let $\Pi$ be a polynomial of degree at most $10$ and let $u<v$. Define $b_0,\dots,b_{10}$ by
\begin{equation}\label{eq:btest}
 \sum_{i=0}^{10}b_iz^i=(1+z)^{10}\,\Pi\Bigl(\frac{u+vz}{1+z}\Bigr).
\end{equation}
If all $b_i\ge0$, then $\Pi\ge0$ on $[u,v]$. Indeed for $u\le x<v$ we may take $z=(x-u)/(v-x)\ge0$, and $b_{10}=\Pi(v)$. If all $b_i>0$, then $\Pi>0$ on $[u,v]$. For $\Pi(x)=\sum_j\pi_jx^j$ the right side of \eqref{eq:btest} is $\sum_j\pi_j(u+vz)^j(1+z)^{10-j}$. So the $b_i$ are obtained from the coefficients of $\Pi$ by additions and multiplications of rational numbers.

\subsection{\texorpdfstring{Proof of Lemma \ref{lem:three}}{Proof of the scalar lemma}}

As before $n=1-\beta$, $c=1-\beta^2$ and $G=\Gamma(1+n)$. We use the lower bound $G\ge g$ with
\[
 g=.884\quad(0\le\beta\le.7),\qquad g=1-.58n+.74n^2\quad(.7\le\beta\le1),
\]
from Lemma~\ref{lem:gamma}. The three entries of the maximum in \eqref{eq:Jbeta} are $R_i/T_i$ with
\[
 \begin{aligned}
 R_1&=2.67,&R_2&=.6(3+\beta),&R_3&=(3+\beta)(1-1.6n),\\
 T_1&=1+\beta,&T_2&=1,&T_3&=1 .
 \end{aligned}
\]
The third entry is at most the second for $\beta\le.75$ and at least the second for $\beta\ge.75$. The first is at most the second for $\beta\ge.4$. Put
\begin{gather*}
 N_\beta=2(3-\beta)-n^2(6+2\beta),\qquad d_i=4g(3-\beta)T_i,\\
 \theta_i=4gN_\beta T_i+c^2(1+.08n^2)R_i(3-\beta).
\end{gather*}
Then $K_1(\beta)=N_\beta/(3-\beta)$, and $\Theta_\beta\le\theta_i/d_i$ wherever the maximum in \eqref{eq:Jbeta} is attained by the entry $i$.

Let $[u,v]$ be an interval between two consecutive numbers of Lemma~\ref{lem:knots}. Put $E=F_\beta/3$ if $v\le.8$ and $E=.21$ for $[.8,.9]$. By \eqref{eq:Zinterp} the inequality $G/Z_\beta>\Theta_\beta+E$ holds on $[u,v]$ if
\begin{equation}\label{eq:Pi}
 \Pi_i=(v-u)\,\kappa_u\kappa_v\,d_i\,g-\bigl[(v-\beta)\kappa_v+(\beta-u)\kappa_u\bigr](\theta_i+d_iE)>0
\end{equation}
for every entry $i$ that attains the maximum somewhere on $[u,v]$. For \eqref{eq:three3} it suffices that $2d_3-\theta_3\ge0$ on $[.8,1]$. All these expressions are polynomials in $\beta$ of degree at most $10$. Table~\ref{tab:one} lists the numbers $b_i$ of \eqref{eq:btest}. They are positive in the rows for \eqref{eq:Pi} and nonnegative in the last row. This proves Lemma~\ref{lem:three}.\qed

\begin{table}[ht]
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{cc|rrrrrrrrrrr}
$[u,v]$&$i$&$b_0$&$b_1$&$b_2$&$b_3$&$b_4$&$b_5$&$b_6$&$b_7$&$b_8$&$b_9$&$b_{10}$\\\hline
$[0,.2]$&1&201&1634&5912&12708&18312&19026&14916&8879&3806&1030&129\\
$[0,.2]$&2&984&8536&33185&76228&114779&118697&85706&42888&14326&2905&273\\
$[.2,.4]$&1&234&2036&8137&19902&33390&40443&35812&22721&9769&2539&300\\
$[.2,.4]$&2&494&4028&14637&31355&44163&43277&30451&15544&5612&1300&144\\
$[.4,.6]$&2&228&1708&5628&10846&13903&13098&9897&6132&2850&833&110\\
$[.6,.7]$&2&70&621&2451&5725&8798&9324&6929&3582&1239&260&25\\
$[.7,.75]$&2&34&336&1472&3835&6592&7812&6465&3689&1389&311&31\\
$[.75,.8]$&3&32&294&1202&2910&4633&5078&3886&2055&720&151&14\\
$[.8,.9]$&3&31&229&715&1301&1613&1597&1416&1059&563&177&24\\\hline
$[.8,1]$&3&371&2623&7927&13305&13392&8084&2710&389&0&0&0
\end{tabular}
\medskip
\caption{The integer parts of $10^3b_i$ for the polynomials \eqref{eq:Pi} and, in the last row, for $2d_3-\theta_3$. The three zeros in the last row are exact.}\label{tab:one}
\end{table}

\subsection{The remaining polynomial inequalities}

\begin{lemma}\label{lem:rest}
\begin{enumerate}
\item For $.8\le\beta\le.9$ and $h_0=3.2n-.1$ we have $F_\beta\,\eta(l(h_0))\le.21$, with $l$ as in \eqref{eq:lh}.
\item If $0<h\le.28$ and $\ell$ satisfies \eqref{eq:lu}, then $\eta(\ell)\le2h$ and $\eta(\ell)\le.06+.86h$.
\item For $.9\le\beta\le1$ we have $F_\beta\le1-1.8n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $I_0=(1+h_0)^2$ and $L_0=h_0+\frac14I_0$. Then $l(h_0)=L_0/I_0$ and $\eta(l(h_0))=L_0/(2I_0-L_0)$ with $2I_0-L_0>0$. The claim is $.21(2I_0-L_0)-F_\beta L_0\ge0$.

(2) Put $w=(1-h)^2$ and $t=\frac74h$, so that $u(h)=t/w$. The right side of \eqref{eq:lu} is $\mathsf M/\mathsf J$ with
\[
 \mathsf J=(1+h)^2(w+t)^2,\qquad\mathsf M=h(w+t)^2+tw(1+h)^2 .
\]
It is at most $\frac12$, and $\eta$ is increasing, so $\eta(\ell)\le\mathsf M/(2\mathsf J-\mathsf M)$. The two claims follow from $2h(2\mathsf J-\mathsf M)-\mathsf M\ge0$ and $(.06+.86h)(2\mathsf J-\mathsf M)-\mathsf M\ge0$.

(3) The claim is $1-1.8n-F_\beta\ge0$.

These four polynomials have degree at most $7$ in $\beta$ or in $h$. Table~\ref{tab:two} lists the numbers $b_i$ of \eqref{eq:btest}. They are nonnegative.
\end{proof}

\begin{table}[ht]
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{lc|rrrrrrrrrrr}
polynomial&$[u,v]$&$b_0$&$b_1$&$b_2$&$b_3$&$b_4$&$b_5$&$b_6$&$b_7$&$b_8$&$b_9$&$b_{10}$\\\hline
$.21(2I_0-L_0)-F_\beta L_0$&$[.8,.9]$&38&275&836&1411&1488&1151&890&734&460&165&25\\
$2h(2\mathsf J-\mathsf M)-\mathsf M$&$[0,.28]$&0&350&3228&13461&33335&54013&59319&44066&21300&6063&772\\
$(.06+.86h)(2\mathsf J-\mathsf M)-\mathsf M$&$[0,.28]$&120&915&2920&4920&4454&1771&44&330&760&452&90\\
$1-1.8n-F_\beta$&$[.9,1]$&16&166&725&1834&2965&3180&2265&1033&274&32&0
\end{tabular}
\medskip
\caption{The integer parts of $10^3b_i$ for the polynomials of Lemma~\ref{lem:rest}. The two zeros are exact.}\label{tab:two}
\end{table}
\section{Gamma factors and coefficient sums}\label{app:gamma}

This appendix contains estimates that are used in all regions of Section~\ref{sec:regions}. Here and in the following appendices a decimal number is an exact rational number. Logarithms of rational numbers are compared with rational numbers as follows. By reciprocals and factors of $2$ one reduces to $1\le x\le4$. With $y=\frac{x-1}{x+1}$ one has
\begin{equation}\label{eq:logseries}
 0\le\log x-2\sum_{i=0}^{N-1}\frac{y^{2i+1}}{2i+1}\le\frac{2y^{2N+1}}{(2N+1)(1-y^2)} .
\end{equation}
Powers with rational exponents and exponentials are compared by taking logarithms. We use $3.141<\pi<3.1416$.

\subsection{The Gamma function}

We need precise bounds for $\Gamma$ near $1$ and $2$, and coarser ones in between. Near $1$ and $2$ we shift the argument by $31$ with the functional equation. After the shift the increments of $\log\Gamma$ are close to those of a logarithm.

\begin{lemma}\label{lem:gamstep}
Let $p>1$ and $0\le d\le1$. Then
\begin{equation}\label{eq:gamstep}
 \log\Gamma(p+d)-\log\Gamma(p)\ge d\log\Bigl(p+\frac{d-1}2\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $f(x)$ be the difference of the two sides with $x$ in place of $p$. By the convexity of $\log\Gamma$ and the functional equation,
\[
 d\log(x-1)\le\log\Gamma(x+d)-\log\Gamma(x)\le d\log(x+d)\qquad(x>1).
\]
So $f(p+N)\to0$ as $N\to\infty$. Put $y=\frac1{2x+d}$. Then $0<y<1$ and
\[
 f(x+1)-f(x)=\log\frac{x+d}x-d\log\frac{x+(d+1)/2}{x+(d-1)/2}=\log\frac{1+dy}{1-dy}-d\log\frac{1+y}{1-y}\le0 ,
\]
because $\log\frac{1+y}{1-y}$ is a power series in $y$ with only odd powers and positive coefficients, and $d^{2i+1}\le d$. So the sequence $f(p+N)$ decreases to $0$, and $f(p)\ge0$.
\end{proof}

\begin{lemma}\label{lem:gamnear}
We have
\begin{gather}
 -\log\Gamma(1+n)\le.5774n-.82n^2+.401n^3\qquad(0\le n\le.3),\label{eq:gamseries}\\
 1+.57n-.834n^2\le\frac1{\Gamma(1+n)}\le1+.578n-.575n^2\qquad(0\le n\le.15),\label{eq:gamone}\\
 .42\alpha-.371\alpha^2\le-\log\Gamma(2-\alpha)\le.423\alpha-.3\alpha^2\qquad(0\le\alpha\le.15).\label{eq:gamtwo}
\end{gather}
\end{lemma}

\begin{proof}
From $\log2$ we have $3.465735<\log32<3.465737$. The following sums are finite:
\begin{gather*}
 4.02724<\sum_{i=1}^{31}\frac1i<4.02725,\qquad1.61318<\sum_{i=1}^{31}\frac1{i^2}<1.6132,\qquad\sum_{i=1}^{31}\frac1{i^3}<1.2016,\\
 3.058495<\sum_{i=2}^{32}\frac1i<3.058496,\qquad.6<\sum_{i=2}^{32}\frac1{i^2}<.6142 .
\end{gather*}

\emph{Near $1$.} The functional equation gives
\[
 -\log\Gamma(1+n)=\sum_{i=1}^{31}\log\Bigl(1+\frac ni\Bigr)-\bigl[\log\Gamma(32+n)-\log\Gamma(32)\bigr].
\]
By \eqref{eq:gamstep} with $p=32$ and $d=n$ the bracket is at least $n\log(31.5+\frac n2)$. For $n\le.3$ this logarithm is at least $3.44998+.0157n$. With $\log(1+x)\le x-\frac{x^2}2+\frac{x^3}3$ we get \eqref{eq:gamseries}. For $n\le.15$ the right side of \eqref{eq:gamseries} is at most $y=.5774n-.759n^2\le.087$. Since $e^y\le1+y+.52y^2$, the upper bound in \eqref{eq:gamone} follows. For the lower bound we use \eqref{eq:gamstep} with $p=32+n$ and $d=1-n$. Since $\log\Gamma(33)-\log\Gamma(32)=\log32$, the bracket is at most
\[
 \log32-(1-n)\log\Bigl(32+\frac n2\Bigr)\le n\log32-.0155\,n(1-n).
\]
With $\log(1+x)\ge x-\frac{x^2}2$ we get $-\log\Gamma(1+n)\ge.577n-.8222n^2$, and $e^y\ge1+y$.

\emph{Near $2$.} In the same way
\[
 -\log\Gamma(2-\alpha)=\sum_{i=2}^{32}\log\Bigl(1-\frac\alpha i\Bigr)+\bigl[\log\Gamma(33)-\log\Gamma(33-\alpha)\bigr].
\]
By \eqref{eq:gamstep} with $p=32$ and $d=1-\alpha$ the bracket is at most
\[
 \log32-(1-\alpha)\log\Bigl(32-\frac\alpha2\Bigr)\le\alpha\log32+.0157\,\alpha .
\]
Since $\log(1-x)\le-x-\frac{x^2}2$, the upper bound in \eqref{eq:gamtwo} follows. By \eqref{eq:gamstep} with $p=33-\alpha$ and $d=\alpha$ the bracket is at least $\alpha\log(32.5-\frac\alpha2)\ge3.4788\,\alpha$. For $0\le x\le.075$ we have $\log(1-x)\ge-x-.53x^2$. This gives the lower bound.
\end{proof}

Between $1$ and $2$ we use the logarithmic derivative $\psi=\Gamma'/\Gamma$.

\begin{lemma}\label{lem:psi}
For $u>\frac12$,
\begin{equation}\label{eq:psi}
 \log\bigl(u-\tfrac12\bigr)\le\psi(u)\le\log u-\frac1{2u},\qquad \psi'(u)=\sum_{j\ge0}\frac1{(u+j)^2}\le\frac1{u-\frac12} .
\end{equation}
Moreover
\[
 \psi(1)>-.578,\qquad .42<\psi(2)<.423,\qquad 0<\psi(\tfrac32)<.04,\qquad\psi'(2)>.64,\qquad\psi'(\tfrac32)>.93 .
\]
\end{lemma}

\begin{proof}
The bounds for $\psi$ are \eqref{eq:psizero}. Differentiation of the recurrence gives the series for $\psi'$, and the midpoint rule gives its upper bound. The numerical values follow by applying \eqref{eq:psi} at $u+N$ and subtracting the first $N$ reciprocals. We take $N=20$ at $u=1$ and $u=2$, and $N=4$ at $u=\frac32$. For $\psi'$ we use the first nine terms at $u=2$ and the remainder $\frac1{11}$. At $u=\frac32$ we use four terms and the trapezoidal bound $\frac2{11}+\frac2{121}$.
\end{proof}

\begin{lemma}\label{lem:gammas}
For $0\le j\le1$ we have $\Gamma_j\le1$ and
\begin{gather}
 \log\Gamma_j\ge-.423j+.32j^2,\qquad\log\frac{c_j}{\Gamma_j}\le.423j-1.32j^2<.034\quad(j<1),\label{eq:gam1}\\
 \Gamma_j>.884,\qquad\Gamma_j\le e^{-.24j}\quad(j\le\tfrac12),\qquad\Gamma_j\le.90\quad(.45\le j\le\tfrac23).\label{eq:gam2}
\end{gather}
For $n=1-\beta$,
\begin{equation}\label{eq:gam3}
 \log\Gamma_\beta\ge-.58n\quad(0\le n\le1),\qquad\Gamma_\beta\ge1-.58n+.74n^2\quad(0\le n\le.3).
\end{equation}
Moreover $1/\Gamma_\alpha\ge1+.29\alpha$ for $0<\alpha\le\frac13$, and $1/\Gamma_\alpha\ge1+.36\alpha$ for $0<\alpha\le.15$.
\end{lemma}

\begin{proof}
The function $\log\Gamma$ is convex and vanishes at $1$ and $2$, so $\Gamma_j\le1$. We expand $\log\Gamma$ at $2$ with $\psi(2)<.423$ and $\psi'\ge\psi'(2)>.64$ on $[1,2]$. With $\log c_j\le-j^2$ this gives \eqref{eq:gam1}. In the same way, with $\log\Gamma(\frac32)=\log\frac{\sqrt\pi}2$,
\begin{equation}\label{eq:gam32}
 \log\Gamma(\tfrac32+t)\ge\log\tfrac{\sqrt\pi}2+\psi(\tfrac32)t+\begin{cases}.465t^2,&-\frac12\le t\le0,\\.32t^2,&0\le t\le\frac12 .\end{cases}
\end{equation}
Completing the square we get $\Gamma_j\ge\frac{\sqrt\pi}2\exp\bigl(-\frac{.04^2}{1.28}\bigr)>.884$. The chord of $\log\Gamma$ from $\frac32$ to $2$ has slope $-2\log\frac{\sqrt\pi}2>.24$, which gives the second bound in \eqref{eq:gam2}. On $[.45,\frac23]$ we use convexity. At $j=.45$ the chord gives $\Gamma_j\le e^{-.108}<.90$. At $j=\frac23$ we integrate $\psi(y)\ge\log(y-\frac12)$ from $\frac43$ to $\frac32$ and get $\log\Gamma_j\le\log\frac{\sqrt\pi}2+.015$.

By \eqref{eq:gamseries} the slope of $\log\Gamma$ at $1$ is at least $-.5774$. So the first bound in \eqref{eq:gam3} follows from convexity. For the second let $n\le.3$. Then \eqref{eq:gamseries} gives $\log\Gamma(1+n)\ge-.58n+.677n^2$. Let $y=-.58n+.677n^2\in[-.15,0]$. Then $e^y\ge1+y+.45y^2$, and $.677+.45(.58-.677\cdot.3)^2>.74$.

Next, $\log\Gamma(\frac53)\le\log\Gamma(\frac32)+\frac{.04}6+\frac1{72}<-\frac{.29}3$, since $\psi'\le1$ on $[\frac32,\frac53]$ and $\log\Gamma(\frac32)<-.12$. So the chord of $\log\Gamma$ from $\frac53$ to $2$ gives $\log\Gamma_\alpha\le-.29\alpha$ for $\alpha\le\frac13$. For $\alpha\le.15$ the lower bound in \eqref{eq:gamtwo} gives $-\log\Gamma_\alpha\ge.364\alpha$.
\end{proof}

\subsection{The coefficients of the short averages}

With $(\mu)_i=\mu(\mu+1)\cdots(\mu+i-1)$ we have from \eqref{eq:hj} and \eqref{eq:JH}
\begin{equation}\label{eq:Ji}
 J_i(\mu)=\frac{1-\mu}\mu\Bigl(1+\frac\mu{i+1}\Bigr)\frac{(\mu)_i}{i!}=\frac{1-\mu}i\Bigl(1+\frac\mu{i+1}\Bigr)\prod_{j=1}^{i-1}\Bigl(1+\frac\mu j\Bigr).
\end{equation}
In particular $J_1(\mu)=1-\frac{\mu+\mu^2}2$. The numbers $J_i(\mu)$ are positive and decrease in $i$, and each is log-concave in $\mu$.

\begin{lemma}\label{lem:Hsum}
For $0<\mu<1$ let $S_\mu=\sum_{i\ge1}\frac1{i(i+1-\mu)}$. Then
\begin{gather}
 \mu H_\mu(0)=2-\mu-(1-\mu)^2\bigl[1+(1+\mu)S_\mu\bigr],\qquad\frac1{1-\mu/3}\le S_\mu\le\frac1{1-\mu/2},\label{eq:H0}\\
 \frac12+\frac34\mu+\frac{\mu^2(1-2\mu)}{4(2-\mu)}\le H_\mu(0)-J_1(\mu)\le\frac{2-2\mu^2}{3-\mu}+\frac{\mu+\mu^2}2,\qquad H_\mu(0)<1.69 .\label{eq:H1}
\end{gather}
For $-1<\gamma\le0$,
\begin{equation}\label{eq:Hgamma}
 H_\mu(\gamma)\le\frac{J_1(\mu)}{1+\gamma}+\frac{H_\mu(0)-J_1(\mu)}{1+\gamma/2},
\end{equation}
and for $\gamma\ge0$ the reverse inequality holds. Moreover
\begin{equation}\label{eq:Szeta}
 S_\beta\ge1.6449-1.203\,n\qquad(0<n=1-\beta<1).
\end{equation}
\end{lemma}

\begin{proof}
Let $b_i=(\mu)_i/i!$, so $b_0=1$. By Bernoulli's inequality and induction, $b_i\le(i+1)^{\mu-1}$. So $b_i\to0$. The formula for $H_\mu(0)$ comes from one double series with positive terms, summed in both orders. For $i,k\ge0$ put
\[
 t_{ik}=\frac{i!\,k!}{(i+k)!},\qquad e_{ik}=\frac{t_{ik}}{i+k+1}.
\]
Then $b_{i+1}t_{i+1,k}=b_it_{ik}\frac{i+\mu}{i+k+1}$ and $t_{i,k+1}=t_{ik}\frac{k+1}{i+k+1}$. Hence
\[
 b_ie_{ik}=\frac{b_it_{ik}-b_{i+1}t_{i+1,k}}{k+1-\mu},\qquad e_{ik}=\frac{t_{ik}-t_{i,k+1}}i\quad(i\ge1).
\]
Both expressions telescope. We have $t_{ik}\le1$, and $t_{ik}\to0$ as $k\to\infty$ for $i\ge1$. Since $t_{0k}=t_{i0}=1$, we get
\[
 \sum_{i\ge0}b_ie_{ik}=\frac1{k+1-\mu},\qquad\sum_{k\ge0}e_{ik}=\frac1i\quad(i\ge1).
\]
We sum $b_ie_{ik}$ over $i\ge1$ and $k\ge0$. The term with $i=0$ in the first sum is $\frac1{k+1}$. So
\[
 \sum_{i\ge1}\frac{b_i}i=\sum_{k\ge0}\Bigl(\frac1{k+1-\mu}-\frac1{k+1}\Bigr)=\frac1{1-\mu}-(1-\mu)S_\mu .
\]
In the last step we subtracted $\frac1{k+2-\mu}$ from both fractions. The case $k=0$ of the first sum is $\sum_{i\ge1}\frac{b_i}{i+1}=\frac1{1-\mu}-1$. By \eqref{eq:Ji},
\[
 \frac{\mu J_i(\mu)}i=(1-\mu)\,b_i\Bigl[\frac{1+\mu}i-\frac\mu{i+1}\Bigr].
\]
Summation over $i$ gives $\mu H_\mu(0)=1+\mu-\mu^2-(1+\mu)(1-\mu)^2S_\mu$. This is the formula in \eqref{eq:H0}.

The number $S_\mu$ is the mean of $(1-\mu x_i)^{-1}$ with $x_i=\frac1{i+1}$ and the weights $\frac1{i(i+1)}$, whose sum is $1$. Since $x_i\le\frac12$, we get the upper bound in \eqref{eq:H0}. For the lower bound we replace the function $(1-\mu x)^{-1}$ by its tangent at $x=\frac13$. The mean of the $x_i$ is $\sum_{i\ge1}\frac1{i(i+1)^2}>\frac13$, as the first six terms show. For \eqref{eq:Szeta} we use $\frac1{i(i+n)}\ge\frac1{i^2}-\frac n{i^3}$. Here $\sum i^{-2}=\pi^2/6>1.6449$. We have $\sum i^{-3}<1.203$, since $\sum_{i\ge6}i^{-3}\le\sum_{i\ge6}\frac1{(i-1)i(i+1)}=\frac1{60}$.

Inserting the bounds for $S_\mu$ we get the first part of \eqref{eq:H1}. Since $J_1\le1-\frac{\mu+\mu^2}2$, it also gives $H_\mu(0)\le1+\frac{2-2\mu^2}{3-\mu}$. This is less than $1.69$, because $2\mu^2-.69\mu+.07>0$. For \eqref{eq:Hgamma} we use $\frac1{i+\gamma}=\frac1i\cdot\frac1{1+\gamma/i}$ and $i\ge2$ in all terms but the first.
\end{proof}

\subsection{Polynomials near a corner}\label{subsec:corner}

Several scalar inequalities in the following appendices concern a polynomial in two variables that is smallest at or near a corner of its domain. We then introduce variables $x,z\ge0$ that vanish at the corner and print the expansion of the polynomial in $x$ and $z$. Its coefficients are rounded to four digits, and the rounding changes the values by less than $10^{-4}$. In the expansion the sign can be read off. The terms of higher order are compared with those of lower order by means of the bounds for $x$ and $z$. If $x+z\le\sigma$, we also use $4xz\le\sigma(x+z)$.
\section{The region $\beta\le\frac12$}\label{app:low}

\begin{proposition}\label{prop:low}
Let $0<\alpha\le\beta\le\frac12$ and $\alpha+\beta<1$. Then $(\alpha,\beta)$ is nondegenerate.
\end{proposition}

We use the first test with a constant multiplier. The diagonal $\alpha=\beta$ is included. We treat two cases,
\[
 \text{(A)}\quad 0<\beta\le\beta_1=.45,\qquad\qquad\text{(B)}\quad .45\le\beta\le\beta_1=.5 .
\]
The argument is the same in both, with different constants. We write $\sigma=\delta/\beta_1\in[0,1)$ and $\bar\sigma=1-\alpha/\beta_1\in[0,1)$. In the expansions of Subsection~\ref{subsec:corner} we write $x=\delta$ and $z=\beta_1-\beta$, if nothing else is said. So $x+z\le\beta_1$, and $z\le.05$ in case (B).

\subsection{The multiplier and the sign}

Let $r=1-\frac\delta2$ and $\mathcal J=J_*$ in Proposition~\ref{prop:test1}. Then $J_*=\delta-\frac{\delta^2}2+\frac Ar$, and \eqref{eq:Wr} and \eqref{eq:shifts} give
\begin{equation}\label{eq:low-omega}
 \omega=\frac Ar-\delta-\frac{\delta^2}2,\qquad \gamma_\beta=\delta+\tfrac12(\omega+n-w),\qquad\gamma_\alpha=\tfrac12(\omega+m-u).
\end{equation}
We multiply \eqref{eq:test1} by $\Gamma_\beta/Q$. Since $\delta-\delta r=\frac{\delta^2}2$, the condition becomes
\begin{equation}\label{eq:low-sign}
 \frac{\delta^2\Gamma_\beta}{2Q}-c_\beta\Bigl(\frac1r-1\Bigr)-\beta\mathcal L_\beta+(c_\alpha-\alpha\mathcal L_\alpha)\frac{\Gamma_\beta}{\Gamma_\alpha}\,\tau>0 .
\end{equation}

The weight satisfies the assumptions of the test. By Lemma~\ref{lem:ceilings}, $4^\beta Q\le1$, and $4^\beta\ge1+\beta$. So $A\le n/\Gamma_\beta$, and $\omega\le\frac Ar\le2n-.1$ since $r\Gamma_\beta\ge.66$ and $n\ge\frac12$. As $s\to0$ we have $\omega\to-\delta-\frac{\delta^2}2>-2m$ and $\omega+2\delta\to\delta-\frac{\delta^2}2$. If $\delta>0$, it follows that $WZ^2\to0$. If $\delta=0$, then $W$ and $Z$ have finite limits. The bounds for the shifts are proved next.

\subsection{Bounds for the profile}

Put $X=4^\beta Q\in(0,1]$. We have $\delta<\beta\le n$ or $\delta=0$, and $\delta\le\frac12$.

\begin{lemma}\label{lem:low-profile}
We have
\begin{gather}
 w\le(1-\delta)\tau,\qquad\tau\ge\frac nm(1+.2274\delta)X^{\delta/n},\label{eq:low-tau}\\
 w\ge\frac{(1-\frac32\alpha+.84\alpha^2)(1+.2274\delta)}{4^\beta m}\Bigl(X-\frac\delta m\Bigr)-\frac{.1116\,\alpha}m.\label{eq:low-w}
\end{gather}
\end{lemma}

\begin{proof}
By \eqref{eq:jensen}, $w\le PQ^{-\alpha/\beta}=\tau Q^{\delta/\beta}\le4^{-\delta}\tau$, and $4^{-\delta}\le1-\delta$ on $[0,\frac12]$ by convexity. For the second bound we use Lemma~\ref{lem:chord} with $L=4^\beta$. Here $(1+n)^{\delta/n}\le1+\delta$. By convexity of $\Gamma$ on $[\frac32,2]$ we have $\Gamma_\delta\le1-.2274\delta\le(1+.2274\delta)^{-1}$.

For the third bound we start from $2P\le(2w)^m$, which is Lemma~\ref{lem:slopes}. The inequality between the weighted means gives
\[
 2Pe^{-3\alpha/2}\le(e^{-3/2})^\alpha(2w)^m\le\alpha e^{-3/2}+2mw .
\]
Here $e^{-3/2}<.2232$, and $e^{-3\alpha/2}\ge1-\frac32\alpha+.84\alpha^2$ on $[0,\frac12]$ by the alternating series. By \eqref{eq:low-tau}, $4^\beta P=\tau X\ge(1+.2274\delta)\frac nmX^{m/n}$. Bernoulli's inequality gives $\frac nmX^{m/n}\ge X-\frac\delta m$. Inserting this we get \eqref{eq:low-w}.
\end{proof}

\begin{lemma}\label{lem:low-range}
We have $\frac Ar-w\le\varsigma$ with
\[
 \varsigma=.165+.62\delta\ \text{ in case \textup{(A)}},\qquad\varsigma=.115+.48\delta\ \text{ in case \textup{(B)}} .
\]
Consequently $l_\beta\le\gamma_\beta\le r_\beta$ and $l_\alpha\le\gamma_\alpha\le r_\alpha$ with
\[
\begin{array}{c|cccc}
 &l_\beta&r_\beta&l_\alpha&r_\alpha\\\hline
 \text{(A)}&-.225+.174375\sigma&.597+.087\sigma&-.225-.050625\bar\sigma&.583\\
 \text{(B)}&-.25+.1875\sigma&.349+.308\sigma&-.25-.0625\bar\sigma&.39
\end{array}
\]
\end{lemma}

\begin{proof}
By the convexity of $4^\beta$ we have $4^\beta\ge L$ with $L=.9239+1.96\beta$ in case (A) and $L=.6137+2.7726\beta$ in case (B). These are slightly lowered tangents at $\frac14$ and at $\frac12$. Moreover $\Gamma_\beta\ge.886$ because $\Gamma$ increases on $[\frac32,2]$, and $\Gamma_\beta\ge1-.447\beta$ by \eqref{eq:gam1}. Finally $\frac1r\le1+\frac\delta2+\frac{\delta^2}4+\frac{\delta^3}6$. So
\[
 \frac Ar\le\frac{c_\beta X}{4^\beta\Gamma_\beta}\Bigl(1+\frac\delta2+\frac{\delta^2}4+\frac{\delta^3}6\Bigr).
\]
This and \eqref{eq:low-w} bound $\frac Ar-w$ by a function that is affine in $X\in[0,1]$. It is at most $\varsigma$ at $X=0$ and at $X=1$ if
\begin{align*}
 2e_\alpha(1+.2274\delta)\,\delta&\le(2m\varsigma-.2232\alpha)\,mL,\\
 2m^2c_\beta\Bigl(1+\frac\delta2+\frac{\delta^2}4+\frac{\delta^3}6\Bigr)&\le\bigl[(2m\varsigma-.2232\alpha)\,mL+2e_\alpha(1+.2274\delta)\,n\bigr]\Gamma_\beta ,
\end{align*}
where $e_\alpha=1-\frac32\alpha+.84\alpha^2$. Let $T_0$ and $T_1$ denote the right sides minus the left sides, with $\Gamma_\beta$ replaced by a lower bound.

\emph{Case \textup{(A)}.} We have
\begin{align*}
 T_0={}&.0805+.3830x+.6085z+1.749x^2+1.483xz+.2438z^2+.2209x^3-1.084z^3\\
 &-2.977x^2z-4.283xz^2-.3820x^4-3.194x^3z-5.243x^2z^2-2.430xz^3 .
\end{align*}
Here $1.084z^3\le.22z$ and $.382x^4\le x^2$. All terms divisible by $xz$ add up to at least $-1.51xz\ge-.17(x+z)$. So $T_0>.08$.
For $\beta\le.26$ we use $\Gamma_\beta\ge1-.447\beta$ and put $z=.26-\beta$. Then $x+z\le.26$ and
\[
 T_1\ge.0255-.0668x+.87x^2+z\bigl(.2851+.8667x+1.899z-.8442x^2-1.041x^2z-3.281x^3-1.2x^4\bigr)>0 .
\]
We have moved $.9262x^4+.3108x^5\le.07x^2$ to the quadratic term and omitted positive terms. The polynomial in $x$ has no real zero, and the last factor is positive.
For $\beta\ge.26$ we use $\Gamma_\beta\ge.886$ and put $y=\beta-.26\le.19$. Now $.9262x^4+.3108x^5\le.22x^2$, and
\begin{align*}
 T_1&\ge.0281-.0588x+.73x^2+y(.2366+.3451y-2.448y^2)\\
 &\qquad+xy\,(.7381-.16y-3.15y^2-1.77xy-2.5xy^2-1.4x^2y^2-.7x^3y^2).
\end{align*}
The quadratic polynomial in $x$ has no real zero. Both brackets are positive, since $x\le.45$ and $y\le.19$.

\emph{Case \textup{(B)}.} Here we put $y=\beta-.45\in[0,.05]$. Then
\begin{align*}
 T_0&\ge.0266-.4728y+x(.0628-.5963y-5.334y^2)\\
 &\quad+x^2(1.096-5.71y^2-.2315x-.3820x^2)>0,\\
 T_1&\ge.0236-.2280x+.8796x^2+x^3(.4528-.6912x-.2658x^2)\\
 &\quad+y(.2777-.7619y-.7752y^2)\\
 &\quad+xy\,(1.153-2.66y-2.18y^2+3.34x-3.482xy-2.1xy^2-1.1x^2y^2-.7x^3y^2)>0 .
\end{align*}
In $T_0$ the first two terms are positive, and so are both brackets. In $T_1$ the quadratic polynomial in $x$ has no real zero, and all brackets are positive since $x\le.5$.

Since $0<w\le u<1$ and $A>0$, we get from \eqref{eq:low-omega}
\begin{align*}
 \tfrac12\bigl(\delta-\tfrac{\delta^2}2-\beta\bigr)&\le\gamma_\beta\le\tfrac12\bigl(\delta-\tfrac{\delta^2}2+\varsigma+1-\beta\bigr),\\
 \tfrac12\bigl(-\delta-\tfrac{\delta^2}2-\alpha\bigr)&\le\gamma_\alpha\le\tfrac12\bigl(\varsigma+1-\alpha-\delta-\tfrac{\delta^2}2\bigr).
\end{align*}
In the first bound the difference to $l_\beta$ is $\frac{x(\beta_1-x)}4+\frac z2\ge0$. For $r_\beta$ we use $\beta\ge\delta$ in case (A) and $\beta\ge.45$ in case (B). The differences to $r_\beta$ are then at least $.0145-.1167\delta+.25\delta^2$ and $.0165-.124\delta+.25\delta^2$, which have no real zero. In the third bound we insert $\delta\le\beta_1-\alpha$. The difference to $l_\alpha$ is at least $\frac14\alpha(\beta_1-\alpha)\ge0$. Finally let us consider $r_\alpha$. In case (A) the last bound is at most $\frac12(1.165-.38\delta)\le.583$. In case (B) we use $\alpha+\delta=\beta\ge.45$ for $\delta\le.45$ and get at most $.3325+.24\delta-.25\delta^2\le.39$. For $\delta\ge.45$ we use $\alpha\ge0$ and get at most $\frac12(1.115-.52\delta-.5\delta^2)\le.39$.
\end{proof}

\subsection{The losses}

\begin{lemma}\label{lem:low-loss}
The function $\mathcal L_\beta=\Lambda_\beta-\xi(\omega+n-w)$ is a loss for the channel $\beta$, and the constant $\mathcal L_\alpha=\Lambda_\alpha$ is a loss for the channel $\alpha$. Here
\[
\begin{array}{ll}
\text{\textup{(A)}}&\Lambda_\beta=.5367+.8102\delta-.7649\delta^2+.1044(.45-\beta)-.3097(.45-\beta)\delta,\quad\xi=.516+.157\sigma,\\[2pt]
&\Lambda_\alpha=.9103-.2358\alpha-.1713\alpha^2,\\[4pt]
\text{\textup{(B)}}&\Lambda_\beta=.4482+.5622\delta-.0019\delta^2+.1976(.5-\beta)+.2672(.5-\beta)\delta,\quad\xi=.596+.12\sigma,\\[2pt]
&\Lambda_\alpha=.9412-.436\alpha-.1087\alpha^2 .
\end{array}
\]
\end{lemma}

\begin{proof}
We use Lemma~\ref{lem:paired} with two futures. In case (A) we take $f_1=.67$, $f_2=.458$, and in case (B) $f_1=.625$, $f_2=.4375$. Since $J_1(\mu)=1-\frac{\mu+\mu^2}2$ and $J_2(\mu)=\frac12(1-\mu^2)(1+\frac\mu3)$, we have $f_i\le J_i(\mu)$ for $0\le\mu\le\beta_1$. In the channel $\beta$ the other constants of the lemma, which we write as $(\eta_1,\eta_2,\theta_1,\theta_2,\xi_0)$, are affine functions of $\sigma$. In the channel $\alpha$ they do not depend on $\alpha$:
\begin{center}
\begin{tabular}{ll}
(A), $\beta$, $\sigma=0$:&$(.485,.58,.611,.267,.637)$\\
(A), $\beta$, $\sigma=1$:&$(.663,.863,.435,.238,.422)$\\
(A), $\alpha$:&$(.362,.475,.495,.248,.573)$\\
(B), $\beta$, $\sigma=0$:&$(.431,.661,.698,.386,.414)$\\
(B), $\beta$, $\sigma=1$:&$(.496,.702,.409,.242,.437)$\\
(B), $\alpha$:&$(.259,.539,.668,.248,.403)$
\end{tabular}
\end{center}
For fixed $\tau$ the loss \eqref{eq:pairedloss} is a convex function of $\gamma$. This holds for $\Lambda$ by the lemma, and $-\frac{\gamma-\tau}{i+\gamma}=-1+\frac{i+\tau}{i+\gamma}$ is convex. The asserted bounds are affine in $\gamma$, because $\omega+n-w=2(\gamma_\beta-\delta)$. So it is enough to prove them at the ends of the intervals of Lemma~\ref{lem:low-range}.

\emph{The quadratic form.} At the end $\gamma=l_\beta$ or $\gamma=r_\beta$ the numbers $\gamma$, $\tau=\delta=\beta_1\sigma$ and the constants are affine in $\sigma$. We claim that
\begin{equation}\label{eq:low-Lambda}
 1-f_1-f_2+\Lambda\le(1-\sigma)^2D_0+2\sigma(1-\sigma)D_1+\sigma^2D_2,
\end{equation}
where $(D_0,D_1,D_2)$ is
\[
\begin{array}{c|cc}
 &\gamma=l_\beta&\gamma=r_\beta\\\hline
 \text{(A)}&(.571,.8047,1.027)&(.2218,.3973,.5369)\\
 \text{(B)}&(.5359,.7705,1.0962)&(.2338,.3819,.5853)
\end{array}
\]
In the channel $\alpha$ the same holds with $\bar\sigma$ in place of $\sigma$ and $\tau=0$. At $\gamma=l_\alpha$ the numbers are $(.5895,.6171,.6479)$ in case (A) and $(.4866,.5368,.6098)$ in case (B). At $\gamma=r_\alpha$ they are all equal to $.5648$ in case (A) and to $.2766$ in case (B).

To prove this, let $\mathsf q(a,b_1,b_2,y)$ be the form of Lemma~\ref{lem:paired} with the linear terms multiplied by $y$, plus $(f_1+f_2-1)y^2$ and the right side of \eqref{eq:low-Lambda} times $y^2$. We have to show that $\mathsf q\ge0$. Each coefficient of $\mathsf q$ is a polynomial of degree at most $2$ in $\sigma$. So
\[
 \mathsf q=(1-\sigma)^2\mathsf q_0+2\sigma(1-\sigma)\mathsf q_1+\sigma^2\mathsf q_2 .
\]
Here $\mathsf q_0$ and $\mathsf q_2$ are the forms at $\sigma=0$ and $\sigma=1$. In $\mathsf q_1$ every product of two affine functions $v,v'$ of $\sigma$ is replaced by $\frac12(v(0)v'(1)+v(1)v'(0))$. In each $\mathsf q_i$ we complete the squares for $b_1$, $b_2$ and $a$ in this order:
\[
 \mathsf q_i=r_1\bigl(b_1+\cdots\bigr)^2+r_2\bigl(b_2+\cdots\bigr)^2+r_3\bigl(a+\cdots\bigr)^2+r_4y^2 .
\]
The numbers $(r_1,r_2,r_3,10^4r_4)$, rounded down, are as follows. All of them are positive, and this proves \eqref{eq:low-Lambda}.
\begin{center}\small
\begin{tabular}{l|ccc}
 &$\mathsf q_0$&$\mathsf q_1$&$\mathsf q_2$\\\hline
(A), $l_\beta$&$.375,1.029,.724,.78$&$.487,1.331,.578,.04$&$.629,1.682,.435,.17$\\
(A), $r_\beta$&$.774,1.506,.027,.74$&$.937,1.898,.019,296$&$1.116,2.316,.019,112$\\
(A), $l_\alpha$&$.280,.843,.652,.38$&$.271,.831,.655,.17$&$.262,.819,.656,.85$\\
(A), $r_\alpha$&$.573,1.226,.034,.61$&$.573,1.226,.034,.61$&$.573,1.226,.034,.61$\\
(B), $l_\beta$&$.323,1.156,.415,.85$&$.388,1.254,.468,.58$&$.465,1.360,.454,.48$\\
(B), $r_\beta$&$.581,1.552,.098,.58$&$.691,1.702,.020,.13$&$.821,1.865,.019,.56$\\
(B), $l_\alpha$&$.194,.943,.356,.77$&$.186,.926,.323,.05$&$.178,.909,.281,.17$\\
(B), $r_\alpha$&$.360,1.288,.019,252$&$.360,1.288,.019,252$&$.360,1.288,.019,252$
\end{tabular}
\end{center}

\emph{The remaining futures.} Let $T(\gamma)=\sum_{i\ge3}\frac{J_i(\mu)}{i+\gamma}$. Then $T(0)=H_\mu(0)-J_1-\frac12J_2$, and \eqref{eq:H1} gives
\[
 \tfrac12+\tfrac34\mu-\tfrac12J_2(\mu)\le T(0)\le\tfrac5{12}+.68\mu\qquad(0<\mu\le\tfrac12).
\]
As in \eqref{eq:Hgamma}, $T(\gamma)\le T(0)/(1+\frac\gamma3)$ for $\gamma\le0$, and the reverse holds for $\gamma\ge0$. So the loss at $\gamma$ is at most the right side of \eqref{eq:low-Lambda} plus
\[
 (\tau-\gamma)\Bigl[\frac{J_1(\mu)-f_1}{1+\gamma}+\frac{J_2(\mu)-f_2}{2+\gamma}+\frac{T_\pm}{1+\gamma/3}\Bigr],
\]
with $T_-=\frac5{12}+.68\mu$ at the left end and $T_+=\frac12+\frac34\mu-\frac12J_2(\mu)$ at the right end. We have to show that this is at most $\Lambda_\beta-2\xi(\gamma-\delta)$ in the channel $\beta$ and at most $\Lambda_\alpha$ in the channel $\alpha$. For $\gamma\le0$ the functions $\frac1{1+\gamma}$, $\frac1{2+\gamma}$ and $\frac1{1+\gamma/3}$ are convex in $\sigma$ or $\bar\sigma$, and we replace them by their chords, rounded up. For $\gamma\ge0$ we replace them by the following lower bounds.
\begin{center}\small
\begin{tabular}{l|ccc}
(A), $r_\beta$&$.6252-.032\sigma$&$.3842-.012\sigma$&$.8337-.02\sigma$\\
(B), $r_\beta$&$.733-.136\sigma$&$.4237-.049\sigma$&$.8936-.075\sigma$\\
(A), $r_\alpha$&$.6317$&$.3871$&$.8372$\\
(B), $r_\alpha$&$.7194$&$.4184$&$.8849$
\end{tabular}
\end{center}
In the first two rows one multiplies by the denominator and gets a quadratic polynomial in $\sigma$ with a negative maximum. Let $\mathsf d$ be the difference of the two sides after this replacement. We expand it as before, with $x=\delta$, $z=\beta_1-\beta$, and with $z=\beta_1-\alpha$ in the channel $\alpha$.

\emph{Case \textup{(A)}, $l_\beta$.}
\begin{align*}
 \mathsf d={}&.0209+.1025x-.0548z-.2171x^2-.6424xz+.2371z^2\\
 &+.2737x^2z+.5678xz^2-.0211z^3-.2110x^2z^2-.0533xz^3+.0114x^2z^3 .
\end{align*}
For fixed $z$ this is concave in $x\in[0,.45-z]$. At $x=0$ it is at least $.017-.002$. At $x=.45-z$ it is at least $.0231-.1956z+.52z^2$, which has no real zero.

\emph{Case \textup{(A)}, $r_\beta$.}
\begin{align*}
 \mathsf d&\ge.0030+.0187x+.0782z-.0028x^2-.2957xz-.1725z^2\\
 &\qquad+.0289x^2z+.2562xz^2-.0313x^2z^2-.0033z^3 .
\end{align*}
For fixed $x$ this is concave in $z\in[0,.45-x]$. At $z=0$ it is positive. At $z=.45-x$ it is at least $.0030+x(.0168-.1102x+.24x^2)>0$.

\emph{Case \textup{(B)}, $l_\beta$.} Here $.0238z^3+.2185x^2z^2+.055xz^3\le.5972xz^2+.01z^2$, and so
\[
 \mathsf d\ge.0039-.0008x-.0004x^2-z(.0158+.1439x-.3058x^2)+.26z^2\ge.0034-.0328z+.26z^2>.002 .
\]

\emph{Case \textup{(B)}, $r_\beta$.} Here $\mathsf d\ge.0030+.2158z-.15z^2-.001x^2+.0004x>.002$.

\emph{The channel $\alpha$.} At $l_\alpha$ we have
\[
 \mathsf d\ge.0030+z(.0122-.0726z+.1063z^2),\qquad\mathsf d\ge.0030+z(.0177-.0944z+.1229z^2)
\]
in the cases (A) and (B). Both brackets are at least $-.001$. At $r_\alpha$ we have $\mathsf d\ge.5+z(.36-.35z)$ and $\mathsf d\ge.6+z(.56-.25z)$.
\end{proof}

\subsection{The scalar inequality}

It remains to prove \eqref{eq:low-sign}. We estimate its terms one by one.

\emph{The first two terms.} Since $\Gamma_\beta\ge.886$ and $4^\beta\ge L$, the first term is at least $.443L\,\delta^2/X$. The second is at least $-c_\beta\delta(\frac12+\frac\delta4+\frac{\delta^2}6)$.

\emph{The loss in the channel $\beta$.} By Lemma~\ref{lem:low-loss} and \eqref{eq:low-omega},
\[
 -\beta\mathcal L_\beta=-\beta\Lambda_\beta+\beta\xi\Bigl(\frac Ar-\delta-\frac{\delta^2}2+n-w\Bigr).
\]
Let $\phi=.4197$ in case (A) and $\phi=.375$ in case (B). Then $\phi(1+2\beta)\le c_\beta$. Since $4^\beta\le1+2\beta$ and $\Gamma_\beta\le1$, we get $\frac Ar\ge\phi(1+\frac\delta2)X$. Put $\Phi=\beta\xi\phi(1+\frac\delta2)$. For every $\kappa>0$ we have $X\ge2\kappa\delta-\kappa^2\delta^2/X$.

\emph{The coefficient of $\tau$.} By \eqref{eq:low-tau}, $-\beta\xi w\ge-\beta\xi(1-\delta)\tau$. Moreover $\frac1{\Gamma_\alpha}\ge\frac1{1-.2274\alpha}\ge1+.2274\alpha+.05\alpha^2$. So the coefficient of $\tau$, including the contribution of $w$, is at least
\[
 .886\,(1-\alpha^2-\alpha\Lambda_\alpha)(1+.2274\alpha+.05\alpha^2)-\beta\xi(1-\delta)\ \ge\ N\ \ge\ 0 ,
\]
where
\[
\begin{array}{ll}
\text{(A)}&N=.8842-.6006\alpha_0-.8432\alpha_0^2-.45\,\xi(1-\delta)-.3(.45-\beta),\quad\alpha_0=.45-\delta,\\
\text{(B)}&N=.884-.6241\alpha_0-.6895\alpha_0^2-.5\,\xi(1-\delta),\quad\alpha_0=.5-\delta .
\end{array}
\]
To see this we first replace the product with the factor $.886$ by a quadratic polynomial $\mathsf N(\alpha)$. This is $.8842-.6006\alpha-.8432\alpha^2$ in case (A) and $.884-.6241\alpha-.6895\alpha^2$ in case (B). With $z=\beta_1-\alpha$ the product exceeds $\mathsf N$ by at least
\[
 .0015+z(.0041-.0227z+.0259z^2),\qquad.0015+z(.0081-.0427z+.0531z^2),
\]
respectively. The brackets are at least $-.001$, so both expressions are positive. Now let $z=\beta_1-\beta$ again. At $z=0$ we have $\mathsf N(\alpha)-\beta\xi(1-\delta)=N$. In general the difference of the two sides is
\[
 z(2.175-1.854x-.8432z-.3489x^2),\qquad z(1.910-1.735x-.6895z-.2400x^2),
\]
and both are nonnegative. Finally $N=.2110+1.435x-.3z-.6862x^2$ and $N=.1016+1.492x-.5695x^2$, respectively. Both are positive.

\emph{A lower bound for $\tau$.} We have $\frac mn=1+\frac\delta n\le1+2\delta$. So \eqref{eq:low-tau} gives $(1+2\delta)\tau\ge(1+.2274\delta)X^{2\delta}$. Let $\kappa,q,\vartheta>0$. The inequality $\log x\ge1-\frac1x$ yields
\[
 \log X\ge\log(\kappa\delta)+1-\frac{\kappa\delta}X,\qquad\log(\kappa\delta)\ge-q+1-\frac{e^{-q}}{\kappa\delta}.
\]
Let $\varepsilon_0\ge e^{-q}$ and $\varrho\le e^{-\vartheta}$ be rational numbers. Put
\[
 V=1+\vartheta-\frac{2\varepsilon_0}\kappa+2(1-q)\delta,\qquad V'=1+2\delta-\frac{2\kappa\delta^2}X .
\]
Then $2\delta\log X\ge-\vartheta+(V-1)+(V'-1)$. If $V\ge0$, it follows that $X^{2\delta}\ge\varrho VV'$. This is trivial for $V'<0$, and for $V'\ge0$ we use $e^{x-1}\ge x$. With
\[
 U=(1+.2274\delta)\,\varrho\,V
\]
we obtain
\begin{equation}\label{eq:low-tau2}
 \tau\ge U\Bigl(1-\frac{2\kappa\delta^2}{(1+2\delta)X}\Bigr).
\end{equation}

\emph{Conclusion.} Collecting all terms we see that the left side of \eqref{eq:low-sign} is at least $\mathsf M+\mathsf S\,\delta^2/X$ with
\begin{align*}
 \mathsf M&=NU+2\kappa\delta\,\Phi+\beta\xi\Bigl(1-\beta-\delta-\frac{\delta^2}2\Bigr)-c_\beta\,\delta\Bigl(\frac12+\frac\delta4+\frac{\delta^2}6\Bigr)-\beta\Lambda_\beta,\\
 \mathsf S&=.443L-\frac{2\kappa NU}{1+2\delta}-\kappa^2\Phi .
\end{align*}
We divide the range of $\delta$ and choose the constants as follows:
\[
\begin{array}{cc|ccccc}
 &\delta&\kappa&q&\vartheta&\varepsilon_0&\varrho\\\hline
 \text{(A)}&[0,.12]&1.35&2.51&.30&.0813&.7405\\
 &[.12,.45]&1.24&1.09&.59&.3363&.5498\\
 \text{(B)}&[0,.08]&1.63&3.59&.12&.0276&.8869\\
 &[.08,.24]&1.51&1.49&.44&.2254&.6426\\
 &[.24,.5]&1.29&.85&.56&.4275&.5675
\end{array}
\]
In each row $V>0$, since $V$ is affine in $\delta$ and exceeds $.67$ at the ends of the interval. We show that $\mathsf S>0$ and $\mathsf M>.009$. Let $\delta_0$ be the left end of the interval, and put $x=\delta-\delta_0$.

\emph{The function $\mathsf M$.} With $z=\beta_1-\beta$, its expansion up to the second order is as follows.
\[
\begin{array}{cc|l}
 &\delta_0&\\\hline
 \text{(A)}&0&.0704+.1772x+.1761z-3.449x^2+1.007xz-.4116z^2\\
 &.12&.0244+.1102x+.3026z-.2630x^2+.1853xz-.4267z^2\\
 \text{(B)}&0&.0227+.4627x+.3494z-7.307x^2-.2040xz-.3984z^2\\
 &.08&.0304+.2855x+.3352z-1.287x^2-.2056xz-.3545z^2\\
 &.24&.0140+.1152x+.3212z-.2294x^2-.1927xz-.2552z^2
\end{array}
\]
The negative terms of higher order are, in the same order,
\[
\begin{array}{l}
 -.9182x^2z-.1586xz^2-.1732x^3z,\\
 -.1765x^3-1.065x^2z-.0914xz^2-.1571x^3z,\\
 -.3716x^2z-.1934x^3z,\\
 -.0410x^3-.3670x^2z-.1826x^3z,\\
 -.2533x^3-.3516x^2z-.1628x^3z-.0221x^4 .
\end{array}
\]
In the first row $z(.1761-.4116z)\ge-.005$, and the terms with $xz$ are nonnegative. The quadratic polynomial in $x$ is concave, and it is at least $.041$ at both ends of $[0,.12]$. In the other rows the terms that contain $z$ add up to $z$ times a positive factor. In the second row this uses $z\le.33-x$. The remaining polynomial in $x$ is smallest at $x=0$ or at the right end. Its values at these points exceed $.0125$ in the third row and $.013$ in all other rows.

\emph{The function $\mathsf S$.} We expand $(1+2\delta)\mathsf S$. In case (A) with $\delta_0=0$ it is at least
\[
 .1248-1.187x+9.323x^2-1.926x^3-.9423x^4+z(.2339-2.133x)>.07 ,
\]
since the quadratic polynomial exceeds $.086$ and $x\le.12$. In case (A) with $\delta_0=.12$ it equals
\[
 .2427-.8268x+.4836x^2+.0148x^3-.0383x^4-z(.1723+.4344x-.9602x^2-.2251x^3).
\]
This decreases in $z\le.33-x$. At $z=.33-x$ it is at least $.1858-.7980x+1.235x^2-1.02x^3$. This decreases on $[0,.33]$, and at $x=.33$ it exceeds $.02$. In case (B) we use $y=\beta-.45$ in place of $z$. For $\delta_0=0$ we get at least
\[
 .2384-2.362x+22.87x^2-3.15x^3-1.94x^4+y(.6344-1.192x^2-.24x^3)>.17 .
\]
For $\delta_0=.08$ we get at least
\[
 .2146-1.715x+2.863x^2-.3224x^3-.2464x^4+y(.7902-1.072x^2-.2053x^3).
\]
The first part decreases on $[0,.16]$ and exceeds $.011$ at $x=.16$. For $\delta_0=.24$ we get
\[
 .2775-1.168x-.5322x^2+.2585x^3+.0568x^4+y(1.142+.9928x-.8542x^2-.1498x^3).
\]
This increases in $y$ and decreases in $x$, and $\delta\le\beta$ means $x\le.21+y$. At $y=0$, $x=.21$ it exceeds $.011$. Along $x=.21+y$ its derivative in $y$ is at least $-.05$, and $y\le.05$. So it exceeds $.008$.

This proves \eqref{eq:low-sign}, and Proposition~\ref{prop:low} follows from Proposition~\ref{prop:test1}.\qed
\section{The region $\frac12\le\beta\le.55$}\label{app:mid}

\begin{proposition}\label{prop:mid}
Let $0<\alpha<\beta$, $\alpha+\beta<1$ and $\frac12\le\beta\le.55$. Then $(\alpha,\beta)$ is nondegenerate.
\end{proposition}

We use the first test throughout, with $\mathcal J=J_*$. The multiplier $r$ depends on the region. If $\alpha$ is small, then $\delta$ is large, and $r=\sqrt{A/\delta}$ minimizes $J_*$. If $\delta$ is small, a constant $r$ close to $1$ suffices. In between we use $r=e^{\rho(A-\delta)}$. The four cases are
\[
 \text{(i)}\ \alpha\le.15,\qquad\text{(ii)}\ \delta\le.10,\qquad\text{(iii)}\ .10\le\delta\le.20,\qquad\text{(iv)}\ \alpha\ge.15,\ \delta\ge.20 .
\]

\subsection{Common bounds}

We have $.45\le n\le.5$. By Lemmas~\ref{lem:ceilings} and~\ref{lem:gammas}, $Q\le\frac12$ and $.884\le\Gamma_\beta\le.90$. Moreover $.6975\le c_\beta\le.7975$. Hence
\begin{equation}\label{eq:mid-A}
 .775\,Q\le A\le.903\,Q,\qquad A<.452,\qquad\frac\beta{c_\beta}\le.789 .
\end{equation}
In fact $c_\beta\le.75$ for $.50\le\beta\le.55$, and we use this where we need it.
Lemma~\ref{lem:chord} holds with $L=2$. From \eqref{eq:H1} we get
\begin{equation}\label{eq:mid-sum}
\begin{gathered}
 H_\mu(0)-J_1(\mu)\le1\quad(0<\mu\le.55),\qquad H_\mu(0)-J_1(\mu)\le.98\quad(\mu\le.5),\\
 H_\mu(0)-J_1(\mu)\ge\begin{cases}.83,&.5\le\mu\le.55,\\.76,&.4\le\mu\le.5,\\.68,&.3\le\mu\le.45.\end{cases}
\end{gathered}
\end{equation}
For the first bound we multiply by $3-\mu$. It becomes $1-\frac52\mu+\mu^2+\frac12\mu^3\ge0$. The left side decreases on $[0,.55]$ and is positive at $.55$. For the second bound the corresponding polynomial is $.94-2.48\mu+\mu^2+\frac12\mu^3$, which is positive at $\mu=.5$. In the lower bound the last term of \eqref{eq:H1} is nonnegative for $\mu\le\frac12$ and at least $-.006$ for $\mu\le.55$.
Put
\[
 h_\mu=2(\gamma_\mu-\tau_\mu).
\]
For the losses we use Lemma~\ref{lem:paired} with $r=1$ and $f_1=J_1$. In each case we give the constants $(\xi,\eta,\theta)$ of \eqref{eq:pair1}. We call $1-J_1+\Lambda$ the first part of the loss. It is convex in $(\tau,\gamma)$ for fixed $J_1$ and convex in $(J_1,\gamma)$ for fixed $\tau$. So an upper bound that is affine on a polygon has to be checked only at the vertices. The second part of the loss is $-\frac{h_\mu}2\sum_{i\ge2}\frac{J_i}{i+\gamma_\mu}$. It is at most
\begin{equation}\label{eq:mid-tail}
 \frac{(-h_\mu)_+}{2+\min(0,\gamma_\mu)}\,\bigl(H_\mu(0)-J_1(\mu)\bigr),
\end{equation}
and for $h_\mu\ge0$ it is at most $-h_\mu(H_\mu(0)-J_1(\mu))/(2+\max(0,\gamma_\mu))$.

\subsection{Small \texorpdfstring{$\alpha$}{alpha}}

Let $\alpha\le.15$. Then $.30\le\delta\le.55$. We take
\[
 r=\sqrt{A/\delta},\qquad\gamma=\sqrt{\delta A},\qquad W=Q^{-1}\exp\int_0^x2(\gamma-\delta)\dd x' .
\]
Then $J_*=2\gamma=\mathcal J$ and $\dot r/r=\frac12(n-w)$. The shifts are $\gamma_\beta=\gamma$ and $\gamma_\alpha=\gamma-\frac12(\delta+k)$. Since $\gamma^2\le.55\cdot.452<\frac14$, they lie between $-.775$ and $.5$. At $0$ we have $W\asymp s^{-n-2\delta}$, and $n+2\delta=2m-n$. At infinity $Q\ge cs^{-\beta}$, since $sq$ increases. So $W=O(s^{1-2\delta+\beta})$. Here $1-2\delta+\beta\le2n-.15$, because $3\beta-2\delta=\beta+2\alpha\le.85$. Finally $Wr^2Z^2$ has a limit at $-\infty$, because $\sqrt A$ is integrable there and $s^{-\delta}Z$ has a limit.

With $\delta+A-J_*=(\sqrt\delta-\sqrt A)^2$ the condition \eqref{eq:test1} follows from
\begin{equation}\label{eq:mid1}
 (\sqrt\delta-\sqrt A)^2+\frac{n-w}2-\frac\beta{\Gamma_\beta}Q\,\mathcal L_\beta+\frac{K_\alpha}{\Gamma_\alpha}P>0 .
\end{equation}

\emph{The loss in the channel $\beta$.} We use $(\xi,\eta,\theta)=(.50,.62,.56)$. The determinant in \eqref{eq:pair1} is $.31-.6236\gamma^2\ge.1541$, and $.573\le J_1\le.674$. The first part of the loss is at most
\[
\begin{array}{c|ccc}
 \delta&.30&.40&.55\\\hline
 \gamma=0&.80&.85&1.014\\
 \gamma=.5&.68&.69&.834
\end{array}
\]
So it is at most $.87+.96(\delta-.4)_+-.36\gamma$. By \eqref{eq:mid-sum} the second part is at most $(\delta-\gamma)_+$. By \eqref{eq:mid-A} we may insert $\gamma\ge\sqrt{.775\,\delta Q}$. We claim that the result is at most
\[
 \mathcal L_\beta=1.564-.887\sqrt Q-1.10\,\alpha .
\]
So $\mathcal L_\beta$ is a loss. To prove the claim, consider first the sum that contains $\delta-\gamma$. Its derivative with respect to $\delta$ is at least $1-.68\sqrt{.775\cdot.5/.30}>0$ for $\delta\le.40$ and at least $1.96-.68\sqrt{.775\cdot.5/.40}>1.10$ for $\delta\ge.40$. Since $\delta\le.55-\alpha$ and $.55-\alpha\ge.40$, the sum is at most its value at $\delta=.55$ minus $1.10\alpha$. This is at most $\mathcal L_\beta$, as $1.36\sqrt{.775\cdot.55}>.887$. Without the term $\delta-\gamma$ the difference to $\mathcal L_\beta$ is at least $.529-(.887-.36\sqrt{.775\cdot.30})\sqrt{.5}>0$.

\emph{The channel $\alpha$.} By \eqref{eq:tiltb3} we have $g\ge Q(g+\ell)M^{-n}$. Here $M\le4$ and $4^n\le2^{1.1}<2.144$. So $g\ge\mathsf R\ell$ with $\mathsf R=\frac Q{2.144-Q}$. Therefore
\[
 2+2\gamma_\alpha=2+2\gamma-\delta-\ell+g\ge\mathsf D:=.45+1.3\sqrt Q+w+(1-w)\mathsf R .
\]
Here we used that $1+2\sqrt{.775\,\delta Q}-\delta\ge.45+1.3\sqrt Q$. The left side is concave in $\delta$. At $\delta=.55$ the inequality is clear, and at $\delta=.30$ it follows from $(1.3-2\sqrt{.775\cdot.30})\sqrt{.5}<.25$.
For $\gamma_\alpha<0$ we have $H_\alpha(\gamma_\alpha)\le H_\alpha(0)/(1+\gamma_\alpha)\le1.7/(1+\gamma_\alpha)$. With $\mathsf h=(-2\gamma_\alpha)_+$ we obtain the loss $1+\frac{1.7\,\mathsf h}{2-\mathsf h}$, and
\begin{equation}\label{eq:mid1-K}
 K_\alpha=1-\alpha^2-\alpha\Bigl[1+\frac{1.7\,\mathsf h}{2-\mathsf h}\Bigr].
\end{equation}
Suppose that $2+2\gamma_\alpha\ge c+ew$ with constants $c,e$. Then we may replace $\mathsf h$ by $(2-c-ew)_+$. The bracket no longer depends on $\alpha$, so $\alpha=.15$ is the worst case and
\begin{equation}\label{eq:mid1-K2}
 K_\alpha\ge\min\Bigl(.8275,\ 1.0825-\frac{.51}{c+ew}\Bigr).
\end{equation}

\emph{The heights.} By \eqref{eq:jensen}, $P\ge wQ^{\alpha/\beta}\ge wQ^{\alpha/.45}\ge wQ^{1/3}$. By Lemma~\ref{lem:chord} we also have $P\ge P_*:=.42\,Q(2Q)^{11/9}$. For this note that $\frac nm\ge.45$, $\frac\delta n\le\frac{11}9$ and $(1+\delta)(1+n)^{-\delta/n}\ge.96$. The last bound is clear for $\delta\le n$. For $\delta>n$ the logarithm is at least $-\int_n^\delta\frac t{1+t}\dd t\ge-.036$.

\emph{Conclusion for $Q\le.35$.} We use $\Gamma_\beta\ge.884$, $\Gamma_\alpha\le1$ and $\frac n2\ge.225$. Put $z=Q^{1/3}$. By \eqref{eq:mid-A} the left side of \eqref{eq:mid1} is at least
\[
 .225+(\sqrt{.30}-\sqrt{.903Q})_+^2-w\Bigl(\frac12-zK_\alpha\Bigr)-\frac{.55}{.884}Q\,\mathcal L_\beta .
\]
Let $Q\le.10$. Then $2+2\gamma_\alpha\ge1-\delta+w\ge v+\alpha$ with $v=.45+w$. If $\mathsf h>0$, then $K_\alpha\ge1-\alpha^2+.7\alpha-\frac{3.4\alpha}{v+\alpha}$. The derivative of this bound in $\alpha$ is at most $.7-3.4\cdot1.45/1.6^2<0$. So \eqref{eq:mid1-K2} holds with $c=.60$ and $e=1$. The function $w\bigl[\frac12-z\bigl(1.0825-\frac{.51}{.60+w}\bigr)\bigr]$ increases in $w$, since $.465(1.0825-.306/1.6^2)<.5$. Its value at $w=1$ is at most $.5-.76z$, and $.5-.8275z$ is smaller. Since $.55\cdot1.564/.884<.98$ and $2\sqrt{.30\cdot.903}<1.042$, we get the lower bound
\[
 .225+.30-.5-1.042\,Q^{1/2}-.077\,Q+.76\,Q^{1/3} .
\]
It is a concave function of $z$. At $Q=0$ it is $.025$, and at $Q=.10$ it exceeds $.039$.

For $Q\ge.10$ we use the following table.
\[
\begin{array}{c|ccc|ccc}
 Q&z\ge&c&e&\text{loss}&\text{gain}&\text{cost}\\\hline
 [.10,.15]&.464&.86&1&.126&.032&.117\\
 {[.15,.23]}&.531&1.028&.925&.066&.008&.164\\
 {[.23,.35]}&.612&1.193&.88&.018&&.191
\end{array}
\]
The numbers $c$ and $e$ follow from $\mathsf D$ at the left end of the interval, with $\mathsf R\ge0,.075,.12$. The column ``loss'' contains an upper bound for $w(\frac12-zK_\alpha)$. For the value $.8275$ in \eqref{eq:mid1-K2} this is clear. For the other value the first row is treated as before, with $.464(1.0825-.51\cdot.86/1.86^2)<.5$ and the value at $w=1$. In the other rows put $\mathsf a=.51z$, $\mathsf b=1.0825z-\frac12>0$ and $v=c+ew$. Then
\[
 e\Bigl[\frac{\mathsf aw}v-\mathsf bw\Bigr]=\mathsf a+c\,\mathsf b-\frac{\mathsf ac}v-\mathsf bv\le\bigl(\sqrt{\mathsf a}-\sqrt{c\,\mathsf b}\bigr)^2 .
\]
This decreases in $z$ as long as $\mathsf a>c\,\mathsf b$. At $z=.531$ we have $\sqrt{\mathsf a}<.521$ and $\sqrt{c\,\mathsf b}>.277$, and at $z=.612$ we have $\sqrt{\mathsf a}<.559$ and $\sqrt{c\,\mathsf b}>.440$. The gain is a lower bound for $(\sqrt{.30}-\sqrt{.903Q})^2$ at the right end of the interval. The cost is an upper bound for $\frac{.55}{.884}Q\mathcal L_\beta$. It increases in $Q$, because $1.564-.165-1.3305\sqrt Q>0$. In the first two rows we take it at $\alpha=0$, and the left side of \eqref{eq:mid1} is at least $.225+.032-.126-.117>0$ and $.225+.008-.066-.164>0$.

In the third row we use $2\sqrt{\delta A}\le.9\delta+A/.9$ and $\delta\ge.45-\alpha$. So the square is at least $.045-.1\alpha-.903\cdot.35/9\ge.00988-.1\alpha$. With $P=wz$ and the bracket in \eqref{eq:mid1-K} frozen, the lower bound for \eqref{eq:mid1} is a concave quadratic function of $\alpha$. So we need only $\alpha=0$ and $\alpha=.15$. At $\alpha=0$ we have $z>\frac12$, $K_\alpha=1$ and a cost of at most $.227$. The bounds are $.225+.00988-.227>0$ and $.225-.00512-.018-.191>0$.

\emph{Conclusion for $Q\ge.35$.} Now $2+2\gamma_\alpha\ge.45+1.3\sqrt{.35}+\mathsf R>1.414$, so $\mathsf h<.586$ and $K_\alpha\ge1-1.71\alpha-\alpha^2$. We omit the square and use $w\le PQ^{-\alpha/.45}$. The left side of \eqref{eq:mid1} is at least
\[
 .225+P\Bigl(1-1.71\alpha-\alpha^2-\tfrac12Q^{-\alpha/.45}\Bigr)-\frac{.55}{.884}Q\bigl(1.564-.887\sqrt Q-1.10\alpha\bigr).
\]
This is concave in $\alpha$. The factor of $P$ is $\frac12$ at $\alpha=0$ and $.721-\frac12Q^{-1/3}>0$ at $\alpha=.15$. So we may replace $P$ by $P_*$ and check $\alpha=0$ and $\alpha=.15$.
At $\alpha=0$ we get a convex function of $Q$. At $Q=.5$ its value exceeds $.33-.292=.038$ and its derivative is below $.09$. So it is at least $.038-.09\cdot.15>0$ on $[.35,.5]$.
At $\alpha=.15$ the cost has a derivative of at least $\frac{.55}{.884}(1.399-1.3305\sqrt{.5})>.28$. We have $P_*\le.21$, $P_*'\le.42\cdot\frac{20}9$, $.721-\frac12Q^{-1/3}<.104$ and $\frac16Q^{-4/3}<.77$. So the derivative of the gain is less than $.10+.17$. The minimum is at $Q=.5$, and there the value exceeds $.225+.21\cdot.091-.241>.003$.
This proves \eqref{eq:mid1}.

\subsection{Small gaps}\label{subsec:mid2}

Let $0<\delta\le.10$. From $\alpha+\beta<1$ we get $\beta<\frac12(1+\delta)$. Hence $\alpha\ge.4$ and $n\ge\frac12(1-\delta)$. We take the constant multiplier $r=1-.30\,\delta$. So
\[
 J_*=\delta r+\frac Ar,\qquad\omega=\frac Ar-(2-r)\delta .
\]
The deviation of $r$ from $1$ tends to zero with $\delta$. The resulting gain $.30\,\delta^2$ matters when $A$ is of the order $\delta$. We have $\omega\le.452/.97<2n$, and $W\asymp s^{-(2-r)\delta}$ and $Wr^2Z^2=O(s^{r\delta})$ at $0$. We put
\[
 \lambda_0=\frac{\delta}{.45},\qquad\varpi=1+\lambda_0,\qquad T=\frac{(2A)^{\lambda_0}}\varpi .
\]

\emph{Shifts.} By Lemma~\ref{lem:chord}, $w\ge1.27\,Q^{1/n}$, since $.4\log2-\frac{.10}{.45}(1-\log2)>.6\log1.27$. Since $c_\beta\le.75$, we have $A\le.849\,Q$. Thus $\frac Ar-w\le.877Q-1.27Q^{20/9}\le.20$, and
\begin{align*}
 -.25+.23\delta&\le\gamma_\beta=\tfrac12\Bigl(n+r\delta+\frac Ar-w\Bigr)\le.36+.50\delta,\\
 -.25-.27\delta&\le\gamma_\alpha=\tfrac12\Bigl(n-(1-r)\delta+\frac Ar-u\Bigr)\le.36 .
\end{align*}

\emph{Losses.} We claim that the following functions are losses:
\begin{equation}\label{eq:mid2-loss}
\begin{aligned}
 \mathcal L_\beta&=.474+1.02\delta+\max(-.34h_\beta,-.554h_\beta),\\
 \mathcal L_\alpha&=.465+.70\delta+\max(-.30h_\alpha,-.55h_\alpha).
\end{aligned}
\end{equation}
In the channel $\beta$ we use $(\xi,\eta,\theta)=(.38,.27,.69)$. Let $X_1=.07+\delta$ and $X_2=J_1(1+\delta)-.42$. The first part of the loss is
\[
 1-J_1+\frac{.27(1+\gamma)X_1^2+.38(1-\gamma)X_2^2-1.38\gamma X_1X_2}{4(.1026-.5787\gamma^2)},\qquad\gamma=\gamma_\beta .
\]
This function is convex in $(J_1,X_1,X_2,\gamma)$. We have $.625-.52\delta\le J_1\le.625$. At the upper end $X_2=.205+.625\delta$. At the lower end $.205+.053\delta\le X_2\le.205+.105\delta$. At the vertices, which have $\delta\in\{0,.10\}$ and the extreme shifts, the value is at most $.474$ for $\delta=0$ and at most $.576$ for $\delta=.10$. In the channel $\alpha$ we use $(.36,.25,.70)$ and $.625\le J_1\le.625+\delta$. The first part is at most $.465$ at $\delta=0$ and $.535$ at $\delta=.10$. For the second parts let first $h_\mu\ge0$. By \eqref{eq:mid-sum}, $\frac{.83}{2.41}>.34$ and $\frac{.76}{2.36}>.30$. Let now $h_\mu<0$. We separate the term $i=2$, where $\frac12J_2(\mu)=\frac14(1-\mu^2)(1+\frac\mu3)$ is at most $.23$ for $\mu=\beta$ and at most $.25$ for $\mu=\alpha$. The coefficients of $-h_\mu$ are at most
\[
 \frac{.23}{1.75}+\frac{.77}{2-.5/3}<.554,\qquad\frac{.25}{1.723}+\frac{.73}{2-.554/3}<.55 .
\]
This proves \eqref{eq:mid2-loss}.

\emph{Reduction.} By \eqref{eq:test1A} we have to show
\begin{equation}\label{eq:mid2}
 \frac{.30\,\delta^2}A-\Bigl(\frac1r-1\Bigr)-\frac\beta{c_\beta}\mathcal L_\beta+\frac{\Gamma_\beta K_\alpha}{c_\beta\Gamma_\alpha}\tau>0 .
\end{equation}
Let $\xi\in\{.34,.554\}$ be the coefficient for which the maximum in $\mathcal L_\beta$ is attained. Put
\[
 a_0=.667+1.22\,\delta,\qquad D=a_0\xi,\qquad Y_0=.31\delta+a_0(.474+1.02\delta)-D(.50-1.53\delta).
\]
Then $\beta/c_\beta\le a_0$, because $\beta<\frac12(1+\delta)$. We have $\frac1r-1\le.31\delta$ and $h_\beta\ge.50-1.53\delta+A-w$. The loss $\mathcal L_\beta$ is positive, since $h_\beta\le.72$. So the second and third term of \eqref{eq:mid2} are at least $-Y_0-Dw+DA$.

In the channel $\alpha$ we have $-h_\alpha\le\zeta-A-g$ with $\zeta=.50+.53\delta$. We claim that for the coefficient $\eta\in\{.30,.55\}$ at which the maximum is attained
\begin{equation}\label{eq:mid2-B}
 \frac{\Gamma_\beta K_\alpha}{c_\beta\Gamma_\alpha}\ge B_\eta+.625\,\eta(A+g),\qquad B_{.30}=.59+.77\delta,\quad B_{.55}=.505+.73\delta .
\end{equation}
Let $l=.465+.70\delta+\eta(\zeta-A-g)$. The larger of the two values of $l$ is at least $.187+.859\delta\ge2.5\delta$ and at most $.84$. By \eqref{eq:psi}, $\psi\le.20$ on $[1,1.65]$. So $\Gamma_\beta/\Gamma_\alpha\ge1-.20\delta$. For fixed $\delta$ and $l$ the numerator of the derivative of $(c_\alpha-\alpha l)/c_\beta$ with respect to $\beta$ is $2\delta(1+\alpha\beta)-l(1+\beta^2-2\beta\delta)\le0$. Hence we may insert $\beta=\frac12(1+\delta)$ and $\alpha=\frac12(1-\delta)$. Then $\alpha/c_\beta=\frac2{3+\delta}$, and $\frac{2(1-.20\delta)}{3+\delta}\ge.625$ gives the coefficient of $A+g$. For the constant term we have
\[
 \frac{c_\alpha-\alpha l}{c_\beta}\ge\frac{3+5\delta+4\delta^2-2l}{3+\delta},\qquad l=.465+.70\delta+\eta\zeta .
\]
We multiply by $1-.20\delta$ and compare with $B_\eta$. After multiplication by $3+\delta$ the difference is at least $.028\delta+2.5\delta^2-.8\delta^3$ for $\eta=.30$ and $.005+.018\delta+2.6\delta^2-.8\delta^3$ for $\eta=.55$.

Since $A<.49$, we have $B_\eta+.625\eta A\ge.505+.73\delta+.343A$ and $B_\eta(1-\lambda_0)+.625\eta>.70$ in both cases. By \eqref{eq:jensen}, Lemma~\ref{lem:chord} and $2A\le2Q\le1$,
\[
 g\tau\ge T(1-w)^\varpi,\qquad\tau\ge wQ^{-\delta/\beta}+(1-\lambda_0)T(1-w)^\varpi .
\]
Altogether the left side of \eqref{eq:mid2} is at least
\begin{equation}\label{eq:mid2-G}
 Hw+.70\,T(1-w)^\varpi+\frac{.30\,\delta^2}A+DA-Y_0,\qquad H=(.505+.73\delta+.343A)Q^{-\delta/\beta}-D>0 .
\end{equation}
Since $(1-w)^\varpi\ge(1-\varpi w)_+$, it suffices to consider $w=0$ and $w=1/\varpi$.

\emph{The case $w=0$.} Here $Y_0\le.031+.789(.576-.34\cdot.347)<.394$. The inequality between the weighted means with the weights $1/\varpi$ and $\lambda_0/\varpi$ gives
\[
 .70\,T+\frac{.30\,\delta^2}A\ge.70\Bigl(\frac{.27\,\delta\varpi}{.70}\Bigr)^{\lambda_0/\varpi}>.40 .
\]
The middle term decreases in $\delta$, since $\log\frac{.27\delta\varpi}{.70}+\varpi+\lambda_0<0$. At $\delta=.10$ the claim follows from $(\frac{33}{700})^2>(\frac47)^{11}$.

\emph{The case $w=1/\varpi$.} We use $Q^{-\delta/\beta}\ge1+\frac\delta{.55}\log\frac{.775}A$. It suffices that
\begin{equation}\label{eq:mid2-5}
 .505+.73\delta+.91\delta\log\frac{.775}A+(.343+\varpi D)A+\frac{.30\,\delta^2}A>\varpi Y_0+D .
\end{equation}
The left side increases for $A\ge.40$, because $.343+\varpi D>.56$ and $\frac{.091}{.40}+\frac{.003}{.16}<.25$. So let $A\le.40$. After all terms with $D$ are moved to the right, the coefficient of $D$ is $1-\varpi(.50-1.53\delta+A)>0$. So we may take $\xi=.554$. Then $.343+\varpi D>.71$. We minimize $.91\delta\log\frac{.775}A+.55A$ over $A$ and apply the inequality between the means to $.16A+.30\delta^2/A$. The left side of \eqref{eq:mid2-5} is at least
\[
 .505+.73\delta+.91\delta\Bigl(1+\log\frac{.775\cdot.55}{.91\delta}\Bigr)+2\delta\sqrt{.048}>.505+3.47\,\delta ,
\]
as $\log\frac{.775\cdot.55}{.091}>1.53$. For $\xi=.554$ we have $D\le.3696+.6759\delta$ and $Y_0\le.1315+1.7961\delta+2.279\delta^2$. So the right side of \eqref{eq:mid2-5} is at most $.5011+2.7642\delta+6.28\delta^2+5.07\delta^3<.505+3.47\delta$. This proves \eqref{eq:mid2}.

\subsection{Intermediate gaps}

Let $.10\le\delta\le.20$. Then $.30\le\alpha<\frac12$. We put
\begin{gather*}
 t=10\delta-1\in[0,1],\qquad\rho=.10+.30t,\qquad\lambda_0=\frac\delta{.45},\qquad\varpi=1+\lambda_0,\\
 T=\frac{e^{.24\delta}(2A)^{\lambda_0}}\varpi,\qquad\chi=\Bigl(\frac{.775}A\Bigr)^{\delta/.55}.
\end{gather*}
We use $r=e^{\rho(A-\delta)}$ and \eqref{eq:Wr}. Let
\[
 E_0=\delta+A-J_*.
\]
By Lemma~\ref{lem:expmult} the weight satisfies the assumptions, since $A<2n$, and
\[
 \rho\bigl(1-\tfrac12\rho(A+\delta)\bigr)(A-\delta)^2\le E_0\le\rho(A-\delta)^2 .
\]

\emph{Profile bounds.} In \eqref{eq:T0} we have $\Gamma_\delta\le e^{-.24\delta}$ and $(1+\delta)(1+n)^{-\delta/n}\ge1$. With \eqref{eq:jensen} we get
\begin{equation}\label{eq:mid3-tau}
 g\tau\ge U:=T(1-w)^\varpi,\qquad\tau\ge X:=w\chi+\Bigl(1-\frac\delta{.45}\Bigr)U .
\end{equation}
We have $T\le1$, so $X\le\chi$.

\emph{Shifts.} By \eqref{eq:shifts},
\[
 2\gamma_\beta=J_*+(1-2\rho A)(n-w),\qquad2\gamma_\alpha=2\gamma_\beta-\delta-k .
\]
We claim that
\begin{equation}\label{eq:mid3-shift}
 -.275+.46\delta\le\gamma_\beta\le.50,\qquad-.284\le\gamma_\alpha\le.40 .
\end{equation}
The lower bounds follow from $J_*\ge.92\delta+.85A$. This holds because $\rho\delta\le.08$ and $\rho(A-\delta)\le.14$. For the upper bounds let first $w\ge n$. Then we use $J_*\le\delta+A$. If $w<n$, then $A+(1-2\rho A)(n-w)\le n+.91A-.902w$, since $\rho\ge.10$. By Lemma~\ref{lem:chord}, $w\ge Q^{20/9}$, because $.30\log2>\frac{.20}{.45}(1-\log2)$. The maximum of $.91A-.902(A/.903)^{20/9}$ is less than $.22$. This gives \eqref{eq:mid3-shift}.

\emph{Losses.} We use $(\xi,\eta,\theta)=(.44,.37,.65)$ for $\mu=\beta$ and $(.40,.32,.68)$ for $\mu=\alpha$. We have $.573\le J_1(\beta)\le.625$ and $.673\le J_1(\alpha)\le.764+.085t$. The first parts of the losses are at most
\[
 .522+.032t+.20(-h_\beta)_+,\qquad.46+.06t+.16(-h_\alpha)_+ .
\]
This follows from the values at the vertices, where the middle column is $h_\mu=0$:
\[
\begin{array}{cc|ccc}
 \mu&\delta&\text{lowest shift}&h_\mu=0&\text{highest shift}\\\hline
 \beta&.10&\le.64&\le.522&\le.522\\
 \beta&.20&\le.70&\le.554&\le.554\\
 \alpha&.10&\le.55&\le.46&\le.46\\
 \alpha&.20&\le.61&\le.52&\le.52
\end{array}
\]
For the second parts we use \eqref{eq:mid-sum}. Since $.20+\frac1{1.771}<.77$, $.16+\frac{.98}{1.716}<.75$, $\frac{.83}{2.5}>.33$ and $\frac{.68}{2.4}>.28$, we obtain the losses
\begin{equation}\label{eq:mid3-loss}
\begin{aligned}
 \mathcal L_\beta&=.522+.032t+\max(-.33h_\beta,-.77h_\beta),\\
 \mathcal L_\alpha&=.46+.06t+\max(-.28h_\alpha,-.75h_\alpha).
\end{aligned}
\end{equation}

\emph{Reduction.} The condition \eqref{eq:test1A} is
\begin{equation}\label{eq:mid3}
 \frac{E_0}A+\rho(n-w)-\frac\beta{c_\beta}\mathcal L_\beta+\frac{\Gamma_\beta K_\alpha}{c_\beta\Gamma_\alpha}\tau>0 .
\end{equation}
For $\xi\in\{.33,.77\}$ put
\[
 D=.789\,\xi,\qquad Y_0=.789(.522+.032t)-.45\rho-D(.45-\delta).
\]
We have $h_\beta\ge.45-\delta+(1-1.1\rho)A-(1-2\rho A)w-E_0$ and $h_\alpha\ge-.55+g+(1-1.1\rho)A-E_0$. The loss $\mathcal L_\beta$ is positive. In the channel $\alpha$ we claim that for the coefficient $\eta$ at which the maximum is attained
\begin{equation}\label{eq:mid3-B}
 \frac{\Gamma_\beta K_\alpha}{c_\beta\Gamma_\alpha}\ge B_\eta+C_\eta\bigl[g+(1-1.1\rho)A\bigr]-.50E_0,\qquad
 \begin{array}{c|cc}
 \eta&B_\eta&C_\eta\\\hline
 .28&.72+.134t&.115-.033t\\
 .75&.56+.175t&.31-.09t
 \end{array}
\end{equation}
By $\psi(1.75)<.28$ and \eqref{eq:gam2}, $1-.28\delta\le\Gamma_\beta/\Gamma_\alpha\le\frac{.90}{.884}$. Since $.35-.10t\le\alpha\le.45$, the coefficient $\eta\alpha\Gamma_\beta/(c_\beta\Gamma_\alpha)$ lies between $C_\eta$ and $.50$. For the constant term let $l=.46+.06t+.55\eta$. Then $l\ge.614>2.5\delta$. As in Subsection~\ref{subsec:mid2}, $(c_\alpha-\alpha l)/c_\beta$ decreases in $\beta$. At $\beta=.55$ it remains to check
\[
 (1-.28\delta)\Bigl(1+\frac{\delta(1.10-\delta)-(.55-\delta)l}{.6975}\Bigr)\ge B_\eta ,
\]
where $\delta=.10(1+t)$. For $\eta=.28$ the left side is at least $.726+.152t-.011t^2$, and for $\eta=.75$ it is at least $.564+.193t-.012t^2$.

We multiply \eqref{eq:mid3-B} by $\tau$ and insert \eqref{eq:mid3-tau}. In both rows
\[
 B_\eta+C_\eta(1-1.1\rho)A\ge\mathsf B+\mathsf cA,\qquad\mathsf B=.56+.175t,\quad\mathsf c=(.31-.09t)(1-1.1\rho),
\]
and, by concavity in $t$ and the values at $t=0,1$,
\[
 \Bigl(B_\eta\Bigl(1-\frac\delta{.45}\Bigr)+C_\eta\Bigr)e^{.24\delta}\ge(.67-.116t)(1+.24\delta)\ge L_*:=.686-.106t .
\]
Therefore the left side of \eqref{eq:mid3} is at least
\[
 Hw+\frac{L_*(2A)^{\lambda_0}(1-w)^\varpi}\varpi+D(1-1.1\rho)A+R_1-Y_0
\]
with
\[
 H=(\mathsf B+\mathsf cA)\chi-\rho-D(1-2\rho A),\qquad R_1=\frac{E_0}A\bigl(1-.608A-.50A\chi\bigr).
\]
Since $A\chi\le.56$, we have $R_1\ge0$. For $A\le.16$ we have $A\chi<.29$, and hence
\begin{equation}\label{eq:mid3-R}
 R_1\ge\frac{.65\,\rho(\delta-A)^2}A\qquad(A\le.16).
\end{equation}

\emph{The coefficient $H$ is positive.} The worst case is $D=.60753$. Then $\mathsf c+2\rho D>.39$. With $\alpha_0=.101(1+t)\le\mathsf B\frac\delta{.55}$ we have $\mathsf B\chi\ge\mathsf B+\alpha_0\log\frac{.775}A$. Minimizing over $A$ we get
\[
 H\ge\mathsf B+\alpha_0\Bigl(1+\log\frac{.775\cdot.39}{\alpha_0}\Bigr)-\rho-.60753>0 ,
\]
by concavity in $t$ and the values at $t=0,1$. By $(1-w)^\varpi\ge(1-\varpi w)_+$ it is enough to prove \eqref{eq:mid3} at $w=0$ and $w=1/\varpi$. So we need
\begin{align}
 \frac{L_*(2A)^{\lambda_0}}\varpi+D(1-1.1\rho)A+R_1&>Y_0,\label{eq:mid3-a}\\
 (\mathsf B+\mathsf cA)\chi+D\bigl[2\rho+\varpi(1-1.1\rho)\bigr]A&>\varpi Y_0+D+\rho .\label{eq:mid3-b}
\end{align}

\emph{Proof of \eqref{eq:mid3-a}.} The worst case is the smallest value $D=.26037$. Then $Y_0\le.276-.083t$. Let $A\ge.16$. Then $(2A)^{\lambda_0}/\varpi\ge.32^{4/9}/(1+\frac49)>.416$ and $D(1-1.1\rho)A>.023$. Since $L_*\ge.633$ for $t\le\frac12$ and $L_*\ge.58$ for $t\ge\frac12$, the claim follows. Let $A\le.16$. The inequality between the means gives $\frac{.10\rho\delta^2}A+(.26+.364\rho)A\ge.63\rho\delta$. With \eqref{eq:mid3-R} we get
\[
 R_1+D(1-1.1\rho)A\ge\frac{.55\,\rho\delta^2}A-.67\,\rho\delta .
\]
Moreover $Y_0+.67\rho\delta\le.283-.036t$ by convexity. We apply the inequality between the weighted means to the remaining two terms. It suffices that
\begin{equation}\label{eq:mid3-9}
 .45\log L_*+\delta\log(.495\,\rho\delta\varpi)-(.45+\delta)\log(.283-.036t)>0 .
\end{equation}
The first term is concave in $t$, and its chord gives the lower bound $-.170-.076t$. The third term is convex, and its tangent at $0$ gives $.694+.196t$. In the second term $.495\rho\delta\varpi=.00605(1+3t)(1+t)(1+\frac{2t}{11})$. Since $\log(1+x)\ge\frac x{1+x/2}$ and
\[
 \frac{3(1+t)}{1+1.5t}+\frac{1+t}{1+.5t}\ge3.70,\qquad(1+t)\log\Bigl(1+\frac{2t}{11}\Bigr)\ge\frac t6 ,
\]
it is at least $-.511(1+t)+.386t$. The sum of the three bounds is $.013-.005t>0$.

\emph{Proof of \eqref{eq:mid3-b}.} Let $z=\frac\delta{.55}$. The left side is at least $\mathsf B\bigl(\frac{.775}A\bigr)^z+CA$, where $C$ is a constant with $C\le\mathsf c+D(2\rho+\varpi(1-1.1\rho))$. We use
\[
\begin{array}{c|c|c}
 D&C&\text{upper bound for }\varpi Y_0+D+\rho\\\hline
 .26037&.54&.698+.260t\\
 .60753&1.05&.897+.275t
\end{array}
\]
Minimization over $A$ gives the lower bound
\[
 \mathsf Z(t)=\mathsf B(1+z)\Bigl(\frac{.775\,C}{\mathsf Bz}\Bigr)^{z/(1+z)},\qquad
 \frac{\mathsf Z'}{\mathsf Z}=\frac{\mathsf B'}{\mathsf B(1+z)}+\frac{z'}{(1+z)^2}\log\frac{.775\,C}{\mathsf Bz} .
\]
The logarithmic derivative is decreasing, so $\log\mathsf Z$ is concave. In the first row $\mathsf Z(0)>.82$ and $\mathsf Z(1)>1.12$. In the second row $\mathsf Z(0)>.91$ and $\mathsf Z(1)>1.33$. So $\mathsf Z\ge.82(1+.30t)$ and $\mathsf Z\ge.91(1+.36t)$, respectively. This proves \eqref{eq:mid3-b}, and with it \eqref{eq:mid3}.

\subsection{Large gaps}

Let $\alpha\ge.15$ and $\delta\ge.20$. Then $\alpha\le.35$ and $\delta\le.40$. We take $r=e^{A-\delta}$ and \eqref{eq:Wr}. So Lemma~\ref{lem:expmult} applies with $\rho=1$. With $E_0=\delta+A-J_*$ we have
\begin{equation}\label{eq:mid4-E}
 \bigl(1-\tfrac12(A+\delta)\bigr)(A-\delta)^2\le E_0\le(A-\delta)^2 .
\end{equation}

\emph{Profile bounds.} In \eqref{eq:T0} we have $\delta\le n$, $\frac nm\ge\frac{.45}{.85}$ and $(2Q)^{\delta/n}\ge2Q\ge\frac{2A}{.903}$. Since $\frac mn\le2$, Lemma~\ref{lem:chord} gives
\begin{equation}\label{eq:mid4-tau}
 \tau\ge1.08A,\qquad g\tau\ge1.08A(1-w)^2 .
\end{equation}
By \eqref{eq:jensen}, $w\le\tau Q^{\delta/\beta}$, and $\delta/\beta\ge\frac4{11}$. So $w\le v_0\tau$ with $v_0=\min(.42+A,.78)$, because $Q^{4/11}-.775Q$ has the maximum $\frac7{11}\bigl(\frac4{11\cdot.775}\bigr)^{4/7}<.42$ and $2^{-4/11}<.78$.

\emph{Shifts.} We have $2\gamma_\beta=J_*+(1-2A)(n-w)$ and $2\gamma_\alpha=2\gamma_\beta-\delta-k$. From $J_*\le\delta+A$ and $J_*\ge\delta e^{-\delta}+.90A$ we get
\begin{equation}\label{eq:mid4-shift}
 -.20\le\gamma_\beta\le.45,\qquad-.35\le\gamma_\alpha\le.275 .
\end{equation}
Indeed $\delta e^{-\delta}\ge.16$, $\delta(1-e^{-\delta})<.14$ and $e^{\delta-A}>.74$.

\emph{Losses.} We use $(\xi,\eta,\theta)=(.50,.62,.56)$ in both channels. Here $.573\le J_1(\beta)\le.625$ and $.763\le J_1(\alpha)\le.914$. At the vertices the first part of the loss is at most
\[
\begin{array}{cc|ccc}
 \mu&\delta&\text{lowest shift}&h_\mu=0&\text{highest shift}\\\hline
 \beta&.20&.85&.632&.63\\
 \beta&.40&1.05&.704&.704\\
 \alpha&\text{any}&.807&.52&.52
\end{array}
\]
So it is at most $.56+.36\delta+.29(-h_\beta)_+$ for $\mu=\beta$ and $.52+.41(-h_\alpha)_+$ for $\mu=\alpha$. By \eqref{eq:mid-tail} the following are losses:
\begin{equation}\label{eq:mid4-loss}
 \mathcal L_\beta=.56+.36\delta+.85(-h_\beta)_+,\qquad\mathcal L_\alpha=.52+1.02(-h_\alpha)_+ .
\end{equation}

\emph{Reduction.} Let $e=\delta-.20\in[0,.20]$. We have
\[
 \frac{\Gamma_\beta(c_\alpha-.52\alpha)}{\Gamma_\alpha c_\beta}\ge\mathsf B:=.934+.80e,\qquad\frac{1.02\,\alpha\Gamma_\beta}{\Gamma_\alpha c_\beta}\le.515 .
\]
To see this, note that $\psi(y)\le\log y-\frac1{2y}$ is less than $.35$ at $y=1.85$, and the right side has a derivative of at least $.5$ on $[1,1.85]$. Integrating from $2-\beta$ to $2-\alpha$ we get $\Gamma_\beta/\Gamma_\alpha\ge1-.35\delta+.25\delta^2$. This equals $.94-.25e+.25e^2$. Moreover
\[
 c_\alpha-.52\alpha-c_\beta=.52\delta-\delta^2+(2\delta-.52)\beta\ge-.002+.88e ,
\]
by concavity in $\delta$ and the values at $\delta=.20,.40$ and $\beta=.5,.55$. We divide by $c_\beta\in[.6975,.75]$ and get $\frac{c_\alpha-.52\alpha}{c_\beta}\ge.997+1.17e$. The product of the two lower bounds is at least $.937+.85e-.05e^2\ge\mathsf B$. By \eqref{eq:gam32} and $\psi\ge\log.95$ on $[1.45,1.5]$ we have $\Gamma_\beta\le\Gamma_\alpha$, and the second claim follows from $\alpha\le.35$.

Put $X=\max(w/v_0,1.08A)\le\tau$ and
\[
 \zeta=.55-(.10+2w)A,\qquad l=(1-2A)w-.25+e-.10A .
\]
Then $-h_\beta\le l+E_0$ and $-h_\alpha\le\zeta+E_0-g$. Since $\mathsf B-.515(\zeta+E_0)>0$, the last term of \eqref{eq:test1A} is at least
\[
 \min\bigl\{\mathsf BX,\ (\mathsf B-.515\zeta)X+.55A(1-w)^2\bigr\}-.515E_0X .
\]
We have $.789(.56+.36\delta)-.45\le.049+.285e$ and $.789\cdot.85<.671$. So \eqref{eq:test1A} holds if both expressions in the minimum are greater than
\begin{equation}\label{eq:mid4-7}
 \nu_iw+T_i-R_1,\qquad
 \begin{aligned}
 \nu_0&=1,& T_0&=.049+.285e,\\
 \nu_1&=1.671-1.342A,& T_1&=-.11875+.956e-.0671A,
 \end{aligned}
\end{equation}
for $i=0$ and $i=1$. Here
\[
 R_1=E_0\Bigl(\frac1A-.671-.515X\Bigr)\ge\bigl(1-\tfrac12(A+\delta)\bigr)(A-\delta)^2\Bigl(\frac1A-.671-\frac{.515}{v_0}\Bigr),
\]
since $X\le1/v_0$ and the last factor is positive. We insert the upper ends of the intervals for $A$ in the first and third factor and complete the square. This gives
\begin{equation}\label{eq:mid4-R}
\begin{array}{c|c|c}
 A&R_1\ge&\text{affine bound}\\\hline
 A\le.30&.32(\delta-A)^2/A&.25\delta-.30A\\
 A\le.22&.38(\delta-A)^2/A&.30\delta-.36A\\
 A\le.10&.45(\delta-A)^2/A&.45(2\delta-3A)
\end{array}
\end{equation}
In each comparison below we use one of the affine bounds or $R_1\ge0$. Then the comparison is affine in $e$ for fixed $A$ and $w$. So it suffices to check $e=0$ and $e=.20$, with the same bound for $R_1$ at both ends. Here $v_0$ is replaced by $v=.42+A$ for $A\le.36$ and by $v=.78$ for $A\ge.36$.

\emph{The first expression.} We have $\nu_0v\le.78$ and $\nu_1v\le.927$, where the second product is largest at $A=.36$. So $\mathsf BX-\nu_iw\ge1.08A(\mathsf B-\nu_iv)$.

Let $i=0$. For $A\le.22$ the second row of \eqref{eq:mid4-R} gives $T_0-R_1\le-.011+.36A$. This is less than $1.08A(.934-.64)$. For $A\ge.22$ we omit $R_1$. Up to $A=.36$ the function $1.08A(\mathsf B-v)$ is concave, and it increases afterwards. At $A=.22$ and $A=.36$ it exceeds $T_0$, both for $e=0$ and for $e=.20$.

Let $i=1$. We use the first row of \eqref{eq:mid4-R} for $A\le.30$ and $R_1\ge0$ for $A\ge.30$. At $e=0$ the number $T_1-R_1$ is negative. At $e=.20$ we have $\mathsf B-\nu_1v\ge.167$. Then $1.08\cdot.167A$ exceeds $-.02755+.2329A$ for $A\le.30$ and $.07245-.0671A$ for $A\ge.30$.

\emph{The second expression.} We use $X\ge w/v$. After subtraction of $\nu_iw$ the expression is
\[
 .55A-\frac{D_i}vw+\frac{A(1.03+.55v)}vw^2,\qquad D_i=(\nu_i+1.10A)v-.65075-.8e-.0515A .
\]
If $(D_i)_+\le\mathsf HA$, it is at least
\begin{equation}\label{eq:mid4-9}
 A\Bigl(.55-\frac{\mathsf H^2}{4v(1.03+.55v)}\Bigr).
\end{equation}
For $A\le.36$ we have
\[
 D_0=-.23075-.8e+1.4105A+1.1A^2,\qquad D_1=.05107-.8e+1.51786A-.242A^2 .
\]
For $A\ge.36$ we have $D_0=.12925-.8e+.8065A$ and $D_1=.65263-.8e-.24026A$.

Let $i=0$. For $A\le.22$ we take $\mathsf H=.605$. Then \eqref{eq:mid4-9} is more than $.37A>-.011+.36A\ge T_0-R_1$. For $.22\le A\le.30$ we take $v\ge.64$, with $\mathsf H=.972$ at $e=0$ and $\mathsf H=.44$ at $e=.20$. For $A\ge.30$ we take $v\ge.72$, with $\mathsf H=1.167$ and $\mathsf H=.841$. In these four cases \eqref{eq:mid4-9} exceeds $T_0$ already at the left end of the interval for $A$.

Let $i=1$ and $e=.20$. For $A\le.20$ we take $\mathsf H=.926$ and $v\ge.42$. So \eqref{eq:mid4-9} exceeds $.14A>-.02755+.2329A$. For $A\ge.20$ we take $\mathsf H=1.13$. Up to $A=.30$ we have $v\ge.62$, and \eqref{eq:mid4-9} exceeds $.17A>-.02755+.2329A$. For $A\ge.30$ we have $v\ge.72$, and it exceeds $.23A>.07245-.0671A$.

Let $i=1$ and $e=0$. For $A\ge.36$ we take $\mathsf H=1.574$ and $v=.78$. Then \eqref{eq:mid4-9} is positive and $T_1<0$. For $.10\le A\le.36$ we use $D_1\le.0511+1.518A$. Without $R_1$ we need
\[
 4Av(1.03+.55v)(.11875+.6171A)>(.0511+1.518A)^2 .
\]
The difference of the two sides is at least $-.00262+A(.096-.30A+3.6A^2)>0$. For $A\le.30$ we also need the inequality with the first row of \eqref{eq:mid4-R}, because this row was used at $e=.20$. It replaces $.11875+.6171A$ by $.16875+.3171A$. The difference is then at least $-.00262+A(.201-.63A+2.26A^2)>0$. Finally let $A\le.10$. We use the third row of \eqref{eq:mid4-R} at both ends. It gives $R_1\ge.045$, and it is larger than the bound in the first row. We estimate $-.0511w/v\ge-.0511/v$ and apply \eqref{eq:mid4-9} with $\mathsf H=1.518$ to the remaining terms. The expression is at least $-\frac{.0511}v-.54A\ge-.122-.31A$. This exceeds $T_1-.045$.

So \eqref{eq:test1A} holds, and Proposition~\ref{prop:mid} follows from Proposition~\ref{prop:test1}.\qed
\section{The region $.55\le\beta\le\frac23$}\label{app:upper}

\begin{proposition}\label{prop:upper}
Let $0<\alpha<\beta$, $\alpha+\beta<1$ and $.55\le\beta\le\frac23$. Then $(\alpha,\beta)$ is nondegenerate.
\end{proposition}

We use the first test. For these exponents the loss with one future average from \eqref{eq:pair1} is too large, and we keep several future averages in the quadratic form. We distinguish four cases. Put
\[
 \zeta=\frac\delta\beta,\qquad\text{so that}\qquad1-\zeta=\frac\alpha\beta .
\]
\begin{center}
\begin{tabular}{llll}
Case&$\beta$&$\alpha$&Subsection\\\hline
(i)&$[.60,\frac23)$&$\alpha\ge2\beta-1$, that is $\delta\le n$&\ref{subsec:up1}\\
(ii)&$[.55,.60]$&$\alpha\ge2\beta-1$&\ref{subsec:up2}\\
(iii)&$[.55,.60]$&$\alpha\le2\beta-1$, that is $\delta\ge n$&\ref{subsec:up3}\\
(iv)&$[.60,\frac23]$&$\alpha\le2\beta-1$&\ref{subsec:up4}
\end{tabular}
\end{center}
For $\beta=\frac23$ we have $\alpha<\frac13=2\beta-1$, so this line belongs to (iv).

\subsection{The loss with several future averages}\label{subsec:several}

We write Lemma~\ref{lem:paired} in a form that is convenient for several averages. The correction belongs to a fixed number $\tau_0$, which may differ from $\tau_\mu$.

\begin{lemma}\label{lem:several}
In the situation of Lemma~\ref{lem:paired} let $\tau_0\ge0$ and $\eta_i=f_i(i+\tau_0)-\theta_i>0$. Put $e_i=\frac{i-1}2+\gamma$ and
\begin{gather*}
 D=\sum_i\frac{\theta_i}{i+\gamma},\qquad E=\xi(1-\gamma)-\sum_i\frac{\theta_i^2e_i^2}{\eta_i(i+\gamma)},\\
 A_0=\sum_i\frac{f_i^2}{4\eta_i(i+\gamma)},\qquad C_0=\sum_i\frac{\theta_ie_if_i}{2\eta_i(i+\gamma)},\qquad X=\frac{1-\tau-\xi-(1-\gamma)D}2+(\tau-\tau_0)C_0 .
\end{gather*}
If $E$ is bounded below by a positive constant, then
\begin{equation}\label{eq:several}
 \mathcal L_\mu=V-(\gamma-\tau)H_\mu(\gamma),\qquad V=1-D+(\tau-\tau_0)^2A_0+\frac{X^2}E ,
\end{equation}
is a loss.
\end{lemma}

\begin{proof}
Since $\theta_i-\eta_i-(i+\tau)f_i=-2\eta_i-(\tau-\tau_0)f_i$, the terms of the quadratic form with $b_i$ are
\[
 \eta_i(i+\gamma)b_i^2+2\theta_ie_iab_i-2\bigl(\eta_i+\tfrac12(\tau-\tau_0)f_i\bigr)b_i .
\]
We complete the square in every $b_i$. From $2e_i=(i+\gamma)-(1-\gamma)$ we see that the remaining function of $a$ is
\[
 Ea^2+2Xa-\sum_i\frac{\eta_i+(\tau-\tau_0)f_i}{i+\gamma}-(\tau-\tau_0)^2A_0 .
\]
So $\Lambda=\frac{X^2}E+\sum_i\frac{\eta_i+(\tau-\tau_0)f_i}{i+\gamma}+(\tau-\tau_0)^2A_0$. We insert this into \eqref{eq:pairedloss}. The terms with $f_i$ combine, since $-f_i(i+\gamma)+f_i(i+\tau_0)+(\tau-\tau_0)f_i+(\gamma-\tau)f_i=0$.
\end{proof}

We call $V$ the first part of the loss. By Lemma~\ref{lem:paired} the loss is a convex function of $\gamma$ for fixed $\tau$, and of $\tau$ for fixed $\gamma$ as long as $\xi,\theta_i,\eta_i$ are fixed. So an upper bound that is affine on an interval has to be checked only at its ends. Here we use that the matrix of the quadratic part is affine in $\gamma$, and that it is positive definite between two points if it is positive definite at both.

\subsection{Case (i): \texorpdfstring{$.60\le\beta<\frac23$ and $\delta\le n$}{beta at least .60, small gap}}\label{subsec:up1}

In this case $.2\le\delta\le.4$ and $.2\le\alpha\le.4$.

\emph{The weight.} We take
\[
 \rho=\frac{3\beta}{4c_\beta},\qquad r=e^{\rho(A-\delta)},\qquad \mathcal J=J_*,\qquad \mathsf M=\delta+A-J_* .
\]
Then $.70<\rho\le.90$. By Lemma~\ref{lem:gammas}, $.884\le\Gamma_\beta\le.90$. The bound $2^{-\beta}$ for $Q$ is not sufficient here. By \eqref{eq:ceilings} with $t=\frac98$ we have $Q<.46$ for $\beta=.60$. The logarithm of the right side of \eqref{eq:ceilings} has the derivative $\log\frac{\beta L_t}{nC_t}$, which is negative for $\beta\le\frac23$. So $Q<.46$ holds in the whole region, and $A<.334$. By Lemma~\ref{lem:expmult},
\begin{equation}\label{eq:up1-M}
 \rho\bigl(1-\tfrac12\rho(A+\delta)\bigr)(\delta-A)^2\le\mathsf M\le\rho(\delta-A)^2 .
\end{equation}
Lemma~\ref{lem:chord} with $L=1/.46$ gives
\begin{equation}\label{eq:up1-T}
 \tau\ge T,\qquad g\tau\ge T(1-w)^{m/n},\qquad T=\frac nme^{.24\delta}\Bigl(\frac Q{.46}\Bigr)^{\delta/n},
\end{equation}
because $(1+n)^{\delta/n}\le1+\delta$ and $\Gamma_\delta\le e^{-.24\delta}$. We also have $w\ge Q^3$. Indeed $w^m\ge2^\alpha P\ge2^\alpha TQ$. With $x=\delta/n\in[0,1]$ this is at least $Q^{m/n}2^\alpha(1/.46)^x/(1+x)\ge Q^{m/n}$, since the minimum of $(1/.46)^x/(1+x)$ is larger than $.97$. Finally $\frac1n\le3$.

\emph{The shifts.} Put
\[
 \mathsf L(w)=\frac{n(1-\beta/2)+\frac32\beta w}{\Gamma_\beta} .
\]
Since $\dot r/r=\rho A(n-w)$, the logarithmic derivatives $h_\mu=2(\gamma_\mu-\tau_\mu)$ of $WQ$ and $WP$ are
\begin{equation}\label{eq:up1-h}
 h_\beta=n-\delta-w+Q\mathsf L(w)-\mathsf M,\qquad h_\alpha=-\beta+g+Q\mathsf L(w)-\mathsf M .
\end{equation}
We claim
\begin{equation}\label{eq:up1-shifts}
 -.25\le\gamma_\beta\le.255+\tfrac\delta2,\qquad-.40\le\gamma_\alpha\le.255 .
\end{equation}
For the upper bounds we use $g\le1-w$ and $Q\mathsf L(w)-w\le.317Q-.479w\le.317Q-.479Q^3<.11$. For the lower bounds we note that $J_*\ge\delta e^{-\rho\delta}\ge\delta-.9\delta^2$ and $2\rho A<1$. Hence
\[
 2\gamma_\beta=J_*+(1-2\rho A)(n-w)\ge\delta-.9\delta^2-\beta\ge-.5,
\]
since $\beta\le\frac{1+\delta}2$. Moreover $J_*\ge\delta-\rho\delta^2+Ae^{\rho(\delta-A)}$, and $e^{\rho(\delta-A)}\ge e^{-.301}>.72\ge2\rho n$. So $2\gamma_\alpha\ge-\beta-\rho\delta^2\ge-.80$, where $\rho\delta^2\le\frac{3\beta n}{4(1+\beta)}$. With Lemma~\ref{lem:expmult} we see that $W$ is admissible, as $A-\delta<.334<2n$.

\emph{The two losses.} We apply Lemma~\ref{lem:several} with $\tau_0=\tau_\mu$ and
\[
\begin{array}{c|c|l|l}
 \text{channel}&\xi&f_1,f_2,\dots&\theta_1,\theta_2,\dots\\\hline
 \beta&.38&.444,\ .339,\ .287,\ .256,\ .231&.36,\ .27,\ .21,\ .16,\ .13\\
 \alpha&.36&.72,\ .476,\ .369&.33,\ .42,\ .28
\end{array}
\]
The inequalities $f_i\le J_i$ hold at the ends of the intervals $[.60,\frac23]$ and $[.2,.4]$, and $J_i$ is log-concave. We claim that the following numbers are losses,
\begin{equation}\label{eq:up1-loss}
\begin{aligned}
 \mathcal L_\beta&=\max_{\varkappa\in\{.20,.97\}}\bigl[.505+.60(\delta-\tfrac13)_+-\varkappa h_\beta\bigr],\\
 \mathcal L_\alpha&=\max\{.37,\ .37-.90h_\alpha,\ .025-1.66h_\alpha\}.
\end{aligned}
\end{equation}
From Lemma~\ref{lem:Hsum} we get
\begin{gather*}
 H_\beta(-.25)<1.86,\qquad H_\alpha(-.40)<2.48,\qquad H_\alpha(-.22)<2.04,\\
 H_\beta(\gamma)>1.05\ (0\le\gamma\le.455),\qquad H_\alpha(.255)>1.14 .
\end{gather*}
For the first line we note that $J_1(\mu)$ and $1+\frac{2-2\mu^2}{3-\mu}$ decrease for $\mu\ge.2$.

In the channel $\alpha$ we have $\tau_\alpha=0$. Direct substitution gives
\[
\begin{array}{c|cccc}
 \gamma&-.40&-.22&0&.255\\\hline
 E>&.41&.38&.28&.11\\
 V<&.34&.30&.37&.64
\end{array}
\]
With the bounds for $H_\alpha$ the loss is at most $1.332$, $.749$, $.37$, $.35$ at these shifts. The last expression in \eqref{eq:up1-loss} is at least $1.353$ and $.755$ at the first two shifts, the middle one is at least $.766$ and $.37$ at the second and the third, and $.37$ is the third. By convexity this proves the claim for $\mathcal L_\alpha$.

In the channel $\beta$ we write $\tau=\delta\in[.2,.4]$ and use the three shifts $-.25$, $\tau$ and $.255+\frac\tau2$. The right side of \eqref{eq:up1-loss} is affine between them. At $\gamma=-.25$ we have $.779<D<.781$, and at $\tau=.20,\frac13,.40$
\[
 E>.36,\ .38,\ .39,\qquad V<.44,\ .54,\ .59 .
\]
Since $2\cdot.97-1.86=.08$, it suffices that $V\le.505+.60(\tau-\frac13)_++.08(\tau+.25)$. The right side is $.541$, $.5516$ and $.597$ at the three points. At this fixed shift $V$ is convex in $\tau$, so the claim follows.

On each of the two lines $\gamma=\tau$ and $\gamma=.255+\frac\tau2$ the numbers $D$, $E$ and $X$ decrease in $\tau$. This is clear for $D$. Let $\gamma'$ be the slope of the line. Then
\[
 2X'=-1+\gamma'\sum_i\frac{\theta_i(i+1)}{(i+\gamma)^2},
\]
and the sum is less than $.825$ at $\gamma=.20$. For $E$ consider $R_i=\theta_i^2e_i^2/[\eta_i(i+\gamma)]$ and put $u_i=i-\theta_i/f_i$, so that $\eta_i=f_i(\tau+u_i)$. The logarithmic derivative of $R_i$ is
\[
 \frac{2\gamma'}{e_i}-\frac1{\tau+u_i}-\frac{\gamma'}{i+\gamma} .
\]
On the line $\gamma=\tau$ we have $\tau+u_i\ge e_i$ and $i+\tau>e_i$. So $R_i$ increases and $E$ decreases. On the other line let first $i\ge2$, and put $x=\tau+i-.49$ and $y=i+1$. Since $u_i\ge i-.8$, the logarithmic derivative is at least $\frac2x-\frac1{x-.31}-\frac1{x+y}$. Its numerator is $x(y-.31)-.62y>0$, because $x\ge1.71$ and $y\ge3$. For $i=1$ the logarithmic derivative is larger than $-.75$, and $R_1<.12$. So $E'\le-.19+.75\cdot.12<0$. The following upper bounds for $R_i$ control the small values of $E$.
\[
\begin{array}{cc|ccccc}
 \tau&\gamma&R_1&R_2&R_3&R_4&R_5\\\hline
 1/3&1/3&.0466&.0417&.0316&.0210&.0157\\
 .40&.40&.05662&.04527&.03320&.02174&.01614\\
 .27&.39&.0696&.0484&.0346&.0224&.0165\\
 1/3&253/600&.0699&.0491&.0350&.0226&.0167\\
 .40&.455&.0705&.0499&.0353&.0228&.0168
\end{array}
\]

Let $\gamma=\tau$. For $\tau\le\frac13$ monotonicity gives $D\ge.510$, $E>.096$ and $|X|<.027$, so $V<.505$. For $e=\tau-\frac13\ge0$ we have $-D'\le.285$ and $-X'\le.18$, and therefore $D\ge.510-.31e$, $|X|\le.027+.20e$ and $E>.055$. So
\[
 V\le.49+.31e+\frac{(.027+.20e)^2}{.055} .
\]
The right side is convex. It is less than $.504$ at $e=0$ and less than $.541$ at $e=\frac1{15}$. Hence $V\le.505+.60e$.

Let $\gamma=.255+\frac\tau2$. At $\tau=.20,.27,\frac13,.40$ the number $D$ is larger than $.503,.494,.486,.477$. With the monotonicity we get
\[
\begin{array}{c|cccc}
 \tau&D>&E>&|X|<&V<\\\hline
 {}[.20,.27]&.494&.040&.048&.5637\\
 {}[.27,\frac13]&.486&.026&.025&.5381\\
 {}[\frac13,.40]&.477&.0115&.021&.5614
\end{array}
\]
Since $H_\beta>1.05$, it suffices that $V\le.505+.60(\tau-\frac13)_++.65(\gamma-\tau)$. Here $\gamma-\tau=.255-\frac\tau2$. The right side is at least $.583$, $.5624$ and $.5624$ on the three intervals. This proves \eqref{eq:up1-loss}.

\emph{The remaining inequality.} We multiply \eqref{eq:test1A} by $c_\beta/\beta$ and insert $c_\beta\dot r/(\beta rA)=\frac34(n-w)$ and \eqref{eq:up1-loss}. Put $\ell_0=.505+.60(\delta-\frac13)_+$. It suffices to show for $\varkappa\in\{.20,.97\}$ and for $(l,e)\in\{(.37,0),(.37,.90),(.025,1.66)\}$ that
\begin{multline}\label{eq:up1-goal}
 \frac{\Gamma_\beta\mathsf M}{\beta Q}+\tfrac34n-\ell_0+\varkappa(n-\delta)+\varkappa(Q\mathsf L(w)-\mathsf M)-(\tfrac34+\varkappa)w\\
 +\bigl[\mathsf B+\mathsf C(g+Q\mathsf L(w)-\mathsf M)\bigr]\tau>0,
\end{multline}
where
\[
 \mathsf B=\frac{\Gamma_\beta}{\Gamma_\alpha}\Bigl[\frac1\beta-\beta(1-\zeta)^2-(1-\zeta)(l+e\beta)\Bigr],\qquad\mathsf C=\frac{\Gamma_\beta}{\Gamma_\alpha}(1-\zeta)e .
\]
We number the three pairs $(l,e)$ by $i=0,1,2$. In the rest of this subsection
\[
 \mathsf x=(\tfrac12-\zeta)_+,\qquad\mathsf y=(\zeta-\tfrac12)_+,\qquad\vartheta=6\mathsf x,\qquad\mathsf L_0=.246+1.06w .
\]
Since $\frac13\le\zeta\le\frac23$, we have $\mathsf x,\mathsf y\in[0,\frac16]$. At most one of them is not zero. We have $\mathsf L_0\le\mathsf L(w)$. Indeed $.90\,\mathsf L(w)\ge n(1-\frac\beta2)+\frac32\beta w$, which at $w=0$ and $w=1$ is at least $.222$ and $1.18$.

\emph{Bounds for $\mathsf B$ and $\mathsf C$.} From $\delta\le n$ and $\alpha<n$ we get
\begin{equation}\label{eq:up1-beta}
 \beta\le\min\Bigl(\frac1{1+\zeta},\frac1{2-\zeta}\Bigr)=\frac1{\frac32+\mathsf x+\mathsf y} .
\end{equation}
We claim that $\Gamma_\beta/\Gamma_\alpha\ge.97-.20\mathsf y$. By \eqref{eq:psi} the function $\psi$ is concave. So its mean between $2-\beta$ and $2-\alpha$ is at most $\psi(2-\frac{\alpha+\beta}2)$. The argument is at most $1.55+.30\mathsf y$, because $\beta\ge.60$. Since $\psi(\frac32)<.04$ and $\psi'\le1$ on $[\frac32,\infty)$, the mean is at most $.09+.30\mathsf y$. By \eqref{eq:up1-beta}, $\delta=\beta\zeta\le\frac13+\frac49\mathsf y$. This gives the claim.

With the constants
\[
\begin{array}{c|ccc}
 i&b_i&c_i&p_i\\\hline
 0&1.11&0&1.60\\
 1&.82&.435&2.20\\
 2&.74&.80&2.55
\end{array}
\]
we have
\begin{equation}\label{eq:up1-BC}
 \mathsf B\ge b_i-.36\mathsf x+p_i\mathsf y,\qquad\mathsf C\ge c_i(1+2\mathsf x-2.21\mathsf y).
\end{equation}
For $\mathsf B$ we insert the upper bound \eqref{eq:up1-beta}. If $\mathsf y=0$, we have to show
\[
 .97\Bigl(\frac{2+2\mathsf x-e(\frac12+\mathsf x)}{\frac32+\mathsf x}-\bigl(\tfrac12+\mathsf x\bigr)l\Bigr)\ge b_i-.36\mathsf x .
\]
The derivative of the difference is $.97\bigl[\frac{1-e}{(3/2+\mathsf x)^2}-l\bigr]+.36>0$. At $\mathsf x=0$ the left sides are larger than $1.113$, $.822$ and $.744$. If $\mathsf x=0$, we have to show
\[
 (.97-.20\mathsf y)\Bigl(\frac{2+4\mathsf y-e(\frac12-\mathsf y)}{\frac32+\mathsf y}-\bigl(\tfrac12-\mathsf y\bigr)l\Bigr)\ge b_i+p_i\mathsf y .
\]
The second factor is increasing and concave, and the first is positive, affine and decreasing. So the left side is concave. At $\mathsf y=\frac16$ its values are larger than $1.38$, $1.21$ and $1.17$. For $\mathsf C$ we use $.485e\ge c_i$ and $2+\frac{.20}{.97}<2.21$.

\emph{Bounds for $\tau$.} Put $\chi=Q^{-\zeta}$ and $U=1.14(1+2\mathsf x)Q(1-w)^2$. Then
\begin{equation}\label{eq:up1-tau}
 \tau\ge1.14(1+2\mathsf x)Q,\qquad g\tau\ge U,\qquad\tau\ge\chi w+(1-\zeta)U .
\end{equation}
For the first two bounds we use \eqref{eq:up1-T} with $\frac nm\ge\frac12+\mathsf x$, $\frac\delta n\le1$, $\frac mn\le2$ and $e^{.24\delta}/.92\ge1.14$. The third one follows from \eqref{eq:jensen}.

In \eqref{eq:up1-goal} we replace $\mathsf L(w)$ by $\mathsf L_0$. The factor $\mathsf B+\mathsf C(Q\mathsf L_0-\mathsf M)$ is positive, because $\mathsf M\le.9\cdot.16$ and $\mathsf C\le\frac{.90}{.884}\cdot\frac23\cdot1.66$. So we may replace the factor $\tau$ of this term by any convex combination of the two lower bounds for $\tau$ in \eqref{eq:up1-tau}. Each of them is at most $\chi$, since $1.14(1+2\mathsf x)Q\le1$. The terms with $\mathsf M$ are then at least
\begin{equation}\label{eq:up1-R}
 \mathsf M\Bigl(\frac{\Gamma_\beta}{\beta Q}-\varkappa-\mathsf C\chi\Bigr).
\end{equation}
This number is nonnegative, as $.97Q+\mathsf CQ^{1-\zeta}\le.97\cdot.46+\frac{.90}{.884}\cdot1.66\cdot\frac23(.46)^{1/3}<1.326\le\Gamma_\beta/\beta$.

\emph{Reduction to $\zeta\le\frac12$.} Let $\mathsf y>0$, and put $\mathsf V=Q\mathsf L_0$ and $t_0=1.14Q$. We show that the second channel without its $\mathsf M$-term is at least
\begin{equation}\label{eq:up1-two}
 (b_i+c_i\mathsf V)t_0+c_iU\qquad\text{and}\qquad(b_i+c_i\mathsf V)\bigl(Q^{-1/2}w+\tfrac12U\bigr)+c_iU .
\end{equation}
These are the bounds that one gets at $\zeta=\frac12$. For the first one we use the first two bounds in \eqref{eq:up1-tau} and \eqref{eq:up1-BC}. The surplus divided by $t_0\mathsf y$ is at least $p_i-2.21c_i[\mathsf V+(1-w)^2]$. This is concave in $w$ and positive at $w=0$ and $w=1$. For the second one put
\[
 b'=b_i(1-.65\mathsf y)+1.90c_i\mathsf y\mathsf V .
\]
This is at most $b_i+p_i\mathsf y$. We apply the third bound in \eqref{eq:up1-tau} to the part with the coefficient $b'+c_i(1-2.21\mathsf y)\mathsf V$ and the first bound to the part with the coefficient $b_i+p_i\mathsf y-b'$. The term with $w$ is sufficient, because $Q^{\mathsf y}\le1-.65\mathsf y$ by the chord at $Q=.46$, and $1-.31\mathsf y\ge1-.65\mathsf y$. In the coefficient of $U$ we lose at most $\mathsf y(1.325b_i+1.155c_i\mathsf V+2.21c_i)$. Hence it suffices that
\[
 p_i+.65b_i-3.055c_i\mathsf V\ge(1.325b_i+2.21c_i)(1-w)^2 .
\]
The difference is concave in $w$. At $w=0$ and $w=1$ it is positive by the table and $Q\le.46$. Both bounds in \eqref{eq:up1-two} come from a convex combination in \eqref{eq:up1-tau}, so \eqref{eq:up1-R} remains available. Therefore we may assume $\mathsf y=0$ in the terms that contain $\tau$.

\emph{Interpolation.} For the positive terms in \eqref{eq:up1-goal} we use the fraction $\nu$ of the third bound in \eqref{eq:up1-tau} and the fraction $1-\nu$ of the first. We take $\nu=1$ for $i=1,2$, and for $i=0$ we choose $\nu$ below. From the terms with $\mathsf V$ we keep only $\mathsf C\chi w\mathsf V$. Let $\overline Q=\max(Q,.20)$. Then the second channel without its $\mathsf M$-term is at least
\begin{equation}\label{eq:up1-interp}
 \mathsf A_i\overline Q^{-j}w+\mathsf C_iQ\overline Q^{-j}\mathsf L_0w+\mathsf D_iQ+\mathsf E_iQ(1-w)^2 ,
\end{equation}
where the values at $\vartheta=0$ (with $j=\frac12$) and at $\vartheta=1$ (with $j=\frac13$) are interpolated linearly in $\vartheta$, and
\[
\begin{array}{cc|cccc|c}
 i&\vartheta&\mathsf A_i&\mathsf C_i&\mathsf D_i&\mathsf E_i&\mathsf E_i\ (Q\le.32)\\\hline
 0&0&1.09\nu&0&1.26(1-\nu)&.63\nu&.63\nu\\
 0&1&1.03\nu&0&1.59(1-\nu)&1.018\nu&1.12\nu\\
 1&0&.807&.435&0&.96&.96\\
 1&1&.747&.58&0&1.56&1.70\\
 2&0&.728&.80&0&1.33&1.33\\
 2&1&.667&1.06&0&2.18&2.40
\end{array}
\]
For $\mathsf C_i$ this holds because $(1+2\mathsf x)\overline Q^{\mathsf x}$ is concave in $\mathsf x$, as $|\log\overline Q|\le\log5$. For $\mathsf A_i$ we note that $(b_i-.36\mathsf x)\overline Q^{-1/2+\mathsf x}$ is log-concave. So it is at least the geometric interpolation of its two end values. Let $h$ be the logarithm of the ratio of these values. The arithmetic interpolation is at most $e^{h^2/8}$ times the geometric one. Indeed the second derivative in $h$ of the logarithm of the arithmetic mean is the variance of a variable with two values at distance one. It is at most $\frac14$, and the constant and linear terms cancel. We have $h\le\log\frac{b_i}{b_i-.06}+\frac16\log5$, which is less than $.326$, $.348$ and $.357$ for $i=0,1,2$. Multiplying $b_i$ and $b_i-.06$ by $1-\frac{h^2}8$ we get at least the entries of the table. The entries $\mathsf D_i$ come from $1.14(1+2\mathsf x)(1-\nu)(b_i-.36\mathsf x)$, which is concave in $\mathsf x$. For $\mathsf E_i$ put $r_0=\frac12\nu b_i+c_i\ge.37\nu$. The coefficient divided by $1.14$ is at least
\[
 (1+2\mathsf x)^2(r_0-.18\nu\mathsf x)=r_0+(4r_0-.18\nu)\mathsf x+\mathsf x^2(4r_0-.72\nu-.72\nu\mathsf x),
\]
and the last parenthesis is nonnegative.

For $Q\le.32$ the entries $\mathsf E_i$ at $\vartheta=1$ can be increased as in the last column. We have $\frac\delta n\le\frac\zeta{1-\zeta}$ and hence $1-\frac\delta n\ge3\mathsf x$. So the bound for $g\tau$ in \eqref{eq:up1-tau} holds with the additional factor $(.46/.32)^{3\mathsf x}\ge1+1.08\mathsf x$. We multiply only the term with $\mathsf E_i$ by this factor. The resulting lower bound for $\tau$ is still at most $\chi$, because $1.14\cdot\frac43\cdot.32\cdot1.18<.58$ and $(1-w)^2\le1-w$. The coefficient divided by $1.14$ is now at least $r_0+(5.08r_0-.18\nu)\mathsf x$.

\emph{The square near $Q=0$.} Put $\varepsilon=\frac23-\beta$. Then $n-\delta=\frac32\varepsilon+\beta(\mathsf x-\mathsf y)$, $\varepsilon\ge.4\mathsf x$ and $\delta-\frac13\le\varepsilon$. We divide the range of $Q$ into three intervals. In each of them we fix numbers $\phi$, $\sigma$ and $\nu$ according to the following table. The triples refer to $i=0,1,2$, and $\nu$ to $i=0$.
\[
\begin{array}{cc|ccc}
 Q&\varkappa&\phi&\sigma&\nu\\\hline
 (0,.20]&.20&.72,\ .60,\ .50&.90,\ .90,\ .90&.70\\
 (0,.20]&.97&.64,\ .52,\ .42&.78,\ .78,\ .78&.94\\
 {}[.20,.32]&.20&.68,\ .53,\ .39&.55,\ .55,\ .55&.70\\
 {}[.20,.32]&.97&.55,\ .39,\ .26&.50,\ .24,\ .10&.94\\
 {}[.32,.46]&.20&\text{---}&0,\ 0,\ 0&.64\\
 {}[.32,.46]&.97&\text{---}&0,\ 0,\ 0&.90
\end{array}
\]
In the first four rows the number \eqref{eq:up1-R} is at least
\[
 \frac{\phi(\delta-A)^2}Q\ge\sigma(\delta-A)-\frac{\sigma^2Q}{4\phi} .
\]
To see this we use \eqref{eq:up1-M}, $A\le.725Q$ and the monotonicity of $\rho(1-\frac12\rho(A+\delta))$ in $\rho$. At the right end $Q_0$ of the interval the available value of $\phi$ is at least
\[
 .70\bigl(1-.35(.4+.725Q_0)\bigr)\Bigl(1.326-\varkappa Q_0-\frac{.90}{.884}eN\Bigr),
\]
where $N$ is an upper bound for $(1-\zeta)Q^{1-\zeta}$. We take $N=.229$ for $Q_0=.20$, from the maximum $1/(\mathrm e\log5)$, and $N=.312$ for $Q_0=.32$, from $1-\zeta=\frac23$. In the last two rows we drop \eqref{eq:up1-R}.

Since $c_\beta/\Gamma_\beta\le.629+1.51\varepsilon$, we have $\delta-A\ge\frac13-.629Q-(\frac12+1.51Q)\varepsilon-\beta(\mathsf x-\mathsf y)$. We claim that
\begin{multline}\label{eq:up1-U0}
 \tfrac34n-\ell_0+\varkappa(n-\delta)+\sigma(\delta-A)-\frac{\sigma^2Q}{4\phi}\ge U_0:=-.255+\frac\sigma3-Q\Bigl(.629\sigma+\frac{\sigma^2}{4\phi}\Bigr)\\
 +\frac\vartheta6\bigl[.30+1.20\varkappa-(.80+.604Q)\sigma-.067(\sigma-\varkappa)_+\bigr].
\end{multline}
For $\sigma=0$ the fraction with $\phi$ is omitted. The left side contains $\varepsilon$ with the coefficient $.75+1.5\varkappa-(.5+1.51Q)\sigma$, if we disregard $\ell_0$. It is positive for all rows of the table. Let $\mathsf y=0$. Then $\delta\le\frac13$, and we use $\varepsilon\ge.4\mathsf x$. In the remaining term $(\varkappa-\sigma)\beta\mathsf x$ we use $\beta\ge.60$ or $\beta\le\frac23$ according to the sign of $\varkappa-\sigma$. Let $\mathsf y>0$. If $\sigma\le\varkappa$, we use $\beta\mathsf y\le\frac32\varepsilon$. The coefficient of $\varepsilon$ is then at least $.75+(1-1.51Q)\sigma$, and it covers $.60(\delta-\frac13)_+$. If $\sigma>\varkappa$, we use $\delta-\frac13=\beta\mathsf y-\frac12\varepsilon$ if this is positive. After subtraction of $.60(\delta-\frac13)$ the coefficient of $\varepsilon$ is at least $.15+(1-1.51Q)\sigma$ if $\sigma-\varkappa\le.60$, and at least $1.05+1.5\varkappa-(.5+1.51Q)\sigma$ otherwise. Both are positive. This proves \eqref{eq:up1-U0}.

\emph{The corners.} In \eqref{eq:up1-interp} we replace $\overline Q^{-j}$ in the first term by a lower bound $T_j$ and $Q\overline Q^{-j}$ in the second term by a lower bound $H_j$. Both are affine in $Q$ on each of the three intervals. For $Q\le.20$ we use $(.20/Q)^\zeta\ge1.41-2.1Q$, which holds for $\zeta\ge\frac13$. On the other intervals $T_j$ is a tangent of $Q^{-j}$, at $.25$ and at $.345$, and $H_j$ is a chord of $Q^{1-j}$. The values at the two ends of the intervals are at least
\[
\begin{array}{c|cccc}
 Q&T_{1/2}&H_{1/2}&T_{1/3}&H_{1/3}\\\hline
 (0,.20]&3.15,\ 2.20&0,\ .447&2.40,\ 1.69&0,\ .341\\
 {}[.20,.32]&2.20,\ 1.72&.447,\ .565&1.69,\ 1.439&.341,\ .467\\
 {}[.32,.46]&1.762,\ 1.418&.565,\ .678&1.459,\ 1.266&.467,\ .595
\end{array}
\]
For the tangents we use the lower bounds $2$, $1.5872$ for $.25^{-1/2}$, $.25^{-1/3}$ and $1.702$, $1.425$ for $.345^{-1/2}$, $.345^{-1/3}$. All these bounds are checked by squaring or cubing.

We insert \eqref{eq:up1-interp} and \eqref{eq:up1-U0} into \eqref{eq:up1-goal}. The result is affine in $\vartheta$, and for $\vartheta\in\{0,1\}$ it is affine in $Q$. So it suffices to consider the corners. There it is a quadratic polynomial $\mathsf I+\mathsf Jw+\mathsf Kw^2$ with
\begin{align*}
 \mathsf I&=U_0+Q(.246\varkappa+\mathsf D_i+\mathsf E_i),\\
 \mathsf J&=\mathsf A_iT_j+.246\,\mathsf C_iH_j-(\tfrac34+\varkappa)+Q(1.06\varkappa-2\mathsf E_i),\\
 \mathsf K&=1.06\,\mathsf C_iH_j+Q\mathsf E_i .
\end{align*}
At $Q=0$ we have $\mathsf K=0$. There it suffices that $\mathsf I>0$ and $\mathsf I+\mathsf J>0$. We get $\mathsf I\ge.045,\ .007,\ .005,\ .145$ for $(\varkappa,\vartheta)=(.20,0),(.20,1),(.97,0),(.97,1)$. With the smallest $\mathsf A_i$ we get $\mathsf I+\mathsf J\ge1.388,\ .657,\ .578,\ .025$.

At the other corners it suffices that $\mathsf I>0$ and $4\mathsf I\mathsf K>(-\mathsf J)_+^2$. Each triple $(p,u,v)$ in the following table means $10^3\mathsf I\ge p$, $10^3(-\mathsf J)_+\le u$ and $10^3\mathsf K\ge v$. The last column gives the minimum of $4pv-u^2$ over the three triples.
\begin{center}\small
\begin{tabular}{cccc|ccc|r}
interval&$Q$&$\varkappa$&$\vartheta$&$i=0$&$i=1$&$i=2$&min\\\hline
1&.20&.20&0&49, 0, 88&66, 0, 398&126, 0, 645&17248\\
1&.20&.20&1&81, 3, 156&158, 277, 549&284, 652, 863&50535\\
1&.20&.97&0&40, 0, 118&88, 76, 398&148, 357, 645&18880\\
1&.20&.97&1&261, 300, 210&360, 884, 549&486, 1259, 863&9104\\
2&.20&.20&0&10, 0, 88&32, 0, 398&96, 0, 645&3520\\
2&.20&.20&1&100, 3, 156&182, 277, 549&311, 652, 863&62391\\
2&.20&.97&0&7, 0, 118&27, 76, 398&77, 357, 645&3304\\
2&.20&.97&1&270, 300, 210&382, 884, 549&520, 1259, 863&57416\\
2&.32&.20&0&59, 0, 141&94, 49, 567&196, 371, 904&33276\\
2&.32&.20&1&196, 347, 250&326, 829, 831&534, 1337, 1292&75591\\
2&.32&.97&0&64, 8, 189&148, 557, 567&257, 879, 904&25415\\
2&.32&.97&1&379, 672, 336&589, 1338, 831&826, 1846, 1292&57792\\
3&.32&.20&0&34, 0, 129&67, 15, 567&186, 340, 904&17544\\
3&.32&.20&1&242, 338, 208&349, 725, 786&548, 1183, 1222&87100\\
3&.32&.97&0&43, 26, 181&128, 523, 567&246, 849, 904&16775\\
3&.32&.97&1&409, 625, 293&564, 1233, 786&762, 1692, 1222&88723\\
3&.46&.20&0&161, 235, 185&209, 519, 754&379, 911, 1186&63915\\
3&.46&.20&1&420, 618, 299&575, 1258, 1083&860, 1859, 1671&120396\\
3&.46&.97&0&173, 378, 260&296, 914, 754&466, 1305, 1186&37036\\
3&.46&.97&1&593, 917, 421&816, 1652, 1083&1101, 2254, 1671&157723
\end{tabular}
\end{center}
For example, in the fourth row and for $i=1$ we have $\mathsf I=.145+.20(1.70-.33052-.2925)>.360$, $-\mathsf J=1.51436+.68-.747\cdot1.69-.14268\cdot.341<.884$ and $\mathsf K=.34+.6148\cdot.341>.549$. All entries of the last column are positive. This proves \eqref{eq:up1-goal}, and case (i) is complete.

\subsection{Case (ii): \texorpdfstring{$.55\le\beta\le.60$ and $\delta\le n$}{beta between .55 and .60, small gap}}\label{subsec:up2}

In this case $.10\le\delta\le.45$, $.10\le\alpha\le.45$ and $\frac2{11}\le\zeta\le\frac9{11}$. We follow case (i). The constants depend on $\zeta$.

\emph{The weight and the shifts.} We take $\mathcal J=J_*$ and
\[
 r=e^{\rho(A-\delta)},\qquad\rho=\frac{\mathsf k\beta}{c_\beta},\qquad
 \mathsf k=\begin{cases}.20,&\zeta\le.25,\\.35,&.25\le\zeta\le.40,\\.70,&\zeta\ge.40,\end{cases}\qquad
 \mathsf L(w)=\frac{n(1+\beta-2\mathsf k\beta)+2\mathsf k\beta w}{\Gamma_\beta} .
\]
At a common endpoint either value of $\mathsf k$ may be used. Again $\mathsf M=\delta+A-J_*$, and \eqref{eq:up1-M} holds. We have $.884\le\Gamma_\beta\le.90$. The bound \eqref{eq:ceilings} with $t=2$ is less than $.48$ at $\beta=.55$, and it decreases in $\beta$. So $Q<.48$ and $A<.38$. Lemma~\ref{lem:chord} with $L=1/.48$ and \eqref{eq:jensen} give, as in case (i),
\begin{equation}\label{eq:up2-tau}
 \tau\ge T,\qquad g\tau\ge T(1-w)^{m/n},\qquad\tau\ge Q^{-\zeta}w+(1-\zeta)g\tau,\qquad T=\frac nme^{.24\delta}\Bigl(\frac Q{.48}\Bigr)^{\delta/n}.
\end{equation}
Moreover $w\ge Q^{1/n}\ge Q^{5/2}$, because $2^{.1}(1/.48)^x/(1+x)>1$ for $0\le x\le1$.

Since $\dot r/r=\rho A(n-w)$, we have $A-2\dot r/r=Q\mathsf L(w)$. Therefore
\begin{equation}\label{eq:up2-shift}
 2\gamma_\beta=m-w+Q\mathsf L(w)-\mathsf M,\qquad2\gamma_\alpha=n-u+Q\mathsf L(w)-\mathsf M ,
\end{equation}
and \eqref{eq:up1-h} holds with the present $\mathsf L$. We claim
\begin{equation}\label{eq:up2-shifts}
\begin{array}{c|cc}
 \mathsf k&\gamma_\beta&\gamma_\alpha\\\hline
 .20,\ .35&[-.25,.46]&[-.32,.34]\\
 .70&[-.25,.51]&[-.38,.31]
\end{array}
\end{equation}
For the upper bounds we estimate $Q\mathsf L(w)-w$ with $w\ge Q^{5/2}$. The number $n(1+\beta-2\mathsf k\beta)$ is largest at $\beta=.55$. In the term $2\mathsf k\beta wQ$ we use $\beta\le.60$ and $Q\le.48$. For $\mathsf k=.10,.35,.70$ we get the bounds
\[
 .734Q-.934Q^{5/2},\qquad.60Q-.77Q^{5/2},\qquad.40Q-.54Q^{5/2}.
\]
The function $aQ-bQ^{5/2}$ has the maximum $.6aQ_0$ at $Q_0=(\frac{.4a}b)^{2/3}$. This gives $.21$, $.17$ and $.12$. Since $Q\mathsf L(w)-w$ is affine in $\mathsf k$, the bound $.21$ also holds for $\mathsf k=.20$. We have $m\le.69$ for $\zeta\le.40$ and $m\le.90$ always. The upper bounds in \eqref{eq:up2-shifts} follow.

For the lower bounds we note that $\rho<.33$ and $\delta\le.24$ if $\mathsf k\le.35$, and $\rho<.66$ if $\mathsf k=.70$. Hence
\[
 J_*\ge\delta e^{-\rho\delta}+Ae^{-\rho A}\ge\delta(1-\rho\delta)+Ae^{-.66\cdot.38},\qquad e^{-.66\cdot.38}>2\rho n .
\]
So $2\gamma_\beta\ge\delta-\rho\delta^2-\beta$ and $2\gamma_\alpha\ge-\beta-\rho\delta^2$. With $\beta\le\frac{1+\delta}2$ this gives \eqref{eq:up2-shifts}. By Lemma~\ref{lem:expmult} the weight is admissible, since $A<.38<2n$.

\emph{The losses.} In Lemma~\ref{lem:several} we now keep the correction in the channel $\beta$ fixed while $\delta$ varies. We take
\begin{equation}\label{eq:up2-param}
\begin{array}{c|cc|l|l}
 \text{channel}&\tau_0&\xi&f_1,f_2,\dots&\theta_1,\theta_2,\dots\\\hline
 \beta&.36&.39&.52,\ .384,\ .318,\ .279,\ .25&.35,\ .26,\ .20,\ .14,\ .10\\
 \alpha&0&.42&.673,\ .458,\ .35&.33,\ .42,\ .28
\end{array}
\end{equation}
The smallest values of $J_1,\dots,J_5$ for $\beta\in[.55,.60]$ are attained at $.60$ and are at least $.52$, $.384$, $.3189$, $.2795$, $.252$. For $\alpha\in[.10,.45]$ the smallest values of $J_1,J_2,J_3$ are at least $.67375$, $.4585$, $.355$. So $f_i\le J_i$. The numbers $\eta_i=f_i(i+\tau_0)-\theta_i$ are
\[
 (.3572,\ .64624,\ .86848,\ 1.07644,\ 1.24)\qquad\text{and}\qquad(.343,\ .496,\ .77).
\]
We claim that for $\mathsf k=.70$ the following numbers are losses,
\begin{equation}\label{eq:up2-loss}
 \mathcal L_\beta=\max_{\varkappa\in\{.20,.99\}}\bigl[.43+.36\delta-\varkappa h_\beta\bigr],\qquad\mathcal L_\alpha=.39+1.19(-h_\alpha)_+ .
\end{equation}
For $\mathsf k=.20$ and $\mathsf k=.35$ the same holds with $.89$ and $1$ in place of $.99$ and $1.19$.

First we bound the sums $H_\mu$. By Lemma~\ref{lem:Hsum} and $J_1(\beta)\le.57375$ we have $H_\beta(-.25)<1.91$. The lower bound for $H_\beta(0)-J_1(\beta)$ in \eqref{eq:H1} increases in $\beta$ and is larger than $.907$ at $.55$. So
\[
 H_\beta(\gamma)\ge H_\beta(.51)>\frac{.52}{1.51}+\frac{.907}{1.255}>1.06\qquad(0\le\gamma\le.51).
\]
For the channel $\alpha$ we use $H_\alpha(0)<1.69$ and $J_1(\alpha)\le.945$. This gives
\[
 H_\alpha(-.38)\le\frac{.945}{.62}+\frac{.745}{.81}<2.45,\qquad H_\alpha(.31)\ge H_\alpha(.34)>\frac{.673}{1.34}+\frac{.575}{1.17}>.99 .
\]
For $\mathsf k\le.35$ we have $\alpha\ge.33$, $J_1(\alpha)<.781$ and $H_\alpha(0)<1.668$, and therefore $H_\alpha(-.32)<2.22$.

In the channel $\beta$ the sums $D$, $A_0$ and $C_0$ of Lemma~\ref{lem:several} depend only on $\gamma$, and so does $E$. Direct substitution gives the following bounds.
\[
\begin{array}{r|cccc}
 \gamma&D\in&E>&A_0<&C_0\in\\\hline
 -.25&(.746,.747)&.432&.305&(-.055,-.053)\\
 .10&(.560,.561)&.292&.217&(.069,.071)\\
 .22&(.518,.519)&.223&.198&(.096,.098)\\
 .24&(.512,.513)&.211&.195&(.100,.102)\\
 .43&(.460,.461)&.088&.172&(.133,.135)\\
 .45&(.455,.456)&.074&.170&(.136,.138)\\
 .46&(.452,.453)&.068&.169&(.138,.140)\\
 .51&(.441,.442)&.0335&.164&(.145,.146)
\end{array}
\]
For example, at $\gamma=.51$ the five terms that are subtracted from $.1911$ in $E$ are less than $.0591$, $.0426$, $.0300$, $.0164$ and $.0093$. We insert these bounds into $V=1-D+(\delta-.36)^2A_0+X^2/E$. At the vertices of the relevant region in the $(\delta,\gamma)$-plane we get the following upper bounds for $V$.
\[
\begin{array}{cc|ccc}
 \mathsf k&\delta&\gamma=-.25&\gamma=\delta&\text{largest }\gamma\\\hline
 .20,.35&.10&.37&.456&.70\\
 .20,.35&.24&.44&.494&.59\\
 .70&.22&.43&.489&.696\\
 .70&.45&.62&.563&.57
\end{array}
\]
The two largest entries are the closest ones. They follow from
\[
 .559+.14^2\cdot.164+\frac{.066655^2}{.0335}<.696,\qquad.548+.26^2\cdot.169+\frac{.09708^2}{.068}<.699 .
\]
We compare them with the claim. Since $h_\beta=2(\gamma-\delta)$, it suffices that at the three shifts
\begin{align*}
 V&\le.43+.36\delta+(2\varkappa-1.91)(\delta+.25),&&\gamma=-.25,\ \varkappa=.89\text{ or }.99,\\
 V&\le.43+.36\delta,&&\gamma=\delta,\\
 V&\le.43+.36\delta+.66(\gamma-\delta),&&\gamma=.46\text{ or }.51 .
\end{align*}
In the third line we used $\varkappa=.20$ and $H_\beta>1.06$. All inequalities hold by the table. The narrowest one is $.696<.7006$ at $\delta=.22$ and $\gamma=.51$. Now we interpolate. For a fixed shift the loss is convex in $\delta$. On the line $\gamma=\delta$ the loss equals $V$, and $V$ is convex in $(\delta,\gamma)$. So the claim holds on the three lines. For a fixed $\delta$ the loss is convex in $\gamma$, and the claimed bound is affine between two consecutive lines. This proves the first part of \eqref{eq:up2-loss}. The values of $\delta$ in the table are sufficient, since $\delta\in[.10,.24]$ for $\zeta\le.40$ and $\delta\in[.22,.45]$ for $\zeta\ge.40$.

In the channel $\alpha$ we have $\tau_\alpha=\tau_0=0$, and substitution gives
\[
\begin{array}{r|ccccc}
 \gamma&-.38&-.32&0&.31&.34\\\hline
 D\in&(.898,.899)&(.839,.840)&(.633,.634)&(.518,.519)&(.509,.510)\\
 E>&.487&.481&.34&.11&.087\\
 V<&.33&.31&.39&.61&.67
\end{array}
\]
At the negative shifts the loss is less than $.33+.38\cdot2.45<.39+1.19\cdot.76$ for $\mathsf k=.70$, and less than $.31+.32\cdot2.22<.39+.64$ for $\mathsf k\le.35$. At the two positive shifts it is less than $.39$, since we subtract at least $.99\gamma$. Convexity in $\gamma$ proves the second part of \eqref{eq:up2-loss}.

\emph{The remaining inequality.} As in case (i) we multiply \eqref{eq:test1A} by $c_\beta/\beta$. Put $\ell_0=.43+.36\delta$ and $l=.39$, and let $e\in\{0,1.19\}$ for $\mathsf k=.70$ and $e\in\{0,1\}$ for $\mathsf k\le.35$. With these values and with $\mathsf B$ and $\mathsf C$ as in \eqref{eq:up1-goal} we have to show
\begin{multline}\label{eq:up2-goal}
 \frac{\Gamma_\beta\mathsf M}{\beta Q}+\mathsf kn-\ell_0+\varkappa(n-\delta)+\varkappa(Q\mathsf L(w)-\mathsf M)-(\mathsf k+\varkappa)w\\
 +\bigl[\mathsf B+\mathsf C(g+Q\mathsf L(w)-\mathsf M)\bigr]\tau>0
\end{multline}
for both values of $\varkappa$. Let $\mathsf R$ be the number in \eqref{eq:up1-R}. It is nonnegative, because $\Gamma_\beta/\beta\ge1.473$ and $\mathsf CQ^{1-\zeta}\le\frac{.90}{.884}\cdot1.19\cdot.60\cdot(.48)^{.18}$ for $\zeta\ge.40$. For $\zeta\le.40$ and $e=1$ we have $\mathsf CQ^{1-\zeta}\le\frac{.90}{.884}(1-\zeta)(.48)^{1-\zeta}<.57$ and $.89Q<.43$.

For the ratio of the Gamma factors we argue as in case (i). The mean of $\psi$ between $2-\beta$ and $2-\alpha$ is at most $\psi$ at the midpoint $2-\beta(1-\frac\zeta2)$. Since $\beta\ge.55$, this is at most $.54-.55(1-\frac\zeta2)$. Hence
\begin{equation}\label{eq:up2-gamma}
 \frac{\Gamma_\beta}{\Gamma_\alpha}\ge1-\delta\Bigl(.54-.55\Bigl(1-\frac\zeta2\Bigr)\Bigr)=1-\delta(.275\zeta-.01).
\end{equation}

\emph{The range $\zeta\ge.40$: bounds for the second channel.} Put $\mathsf y=(\zeta-\frac12)_+\in[0,.32]$ and $\mathsf V=Q(.336+.90w)$. Comparing the ends $w=0$ and $w=1$ we see that $\mathsf V\le Q\mathsf L(w)$. By \eqref{eq:up2-tau},
\begin{equation}\label{eq:up2-tau2}
\begin{gathered}
 \tau\ge t_0,\qquad g\tau\ge U=t_0(1-w)^2,\qquad\tau\ge Q^{-\zeta}w+(1-\zeta)U,\\
 t_0=1.24Q\ \ (\zeta\le.50),\qquad t_0=1.11Q\ \ (\zeta\ge.50).
\end{gathered}
\end{equation}
Here we used $.22\le\delta\le.30$ and $\frac nm\ge\frac47$ for $\zeta\le.50$, and $\delta\ge.275$ and $\frac nm\ge\frac12$ for $\zeta\ge.50$. We claim that the second channel without its $\mathsf M$-term is at least
\begin{equation}\label{eq:up2-second}
 \mathsf A\,Q^{-j}w+\mathsf C_0\,Q^{1-j}(.336+.90w)w+\mathsf D\,t_0+\mathsf E\,U
\end{equation}
with the constants
\[
\begin{array}{c|ccc|cccc}
 \zeta&j&e&\varkappa&\mathsf A&\mathsf C_0&\mathsf D&\mathsf E\\\hline
 {}[.40,.50]&.40&0&.20&.75&0&.40&.375\\
 &.40&0&.99&.94&0&.21&.47\\
 &.40&1.19&\text{both}&.75&.55&0&1\\\hline
 {}[.50,\frac9{11}]&.50&0&.20&.72&0&.50&.36\\
 &.50&0&.99&.93&0&.29&.465\\
 &.50&1.19&\text{both}&.89&.40&0&.82
\end{array}
\]
The term with $\mathsf M$ then contributes to $\mathsf R$, as in case (i), because $\mathsf B-\mathsf C\mathsf M>0$ and only convex combinations of the lower bounds in \eqref{eq:up2-tau2} are used.

We have $\delta\le.60\zeta$ for $\zeta\le\frac34$ and $\delta\le.45$ for larger $\zeta$. So \eqref{eq:up2-gamma} gives
\[
 \frac{\Gamma_\beta}{\Gamma_\alpha}\ge.96\quad(\zeta\le.50),\qquad\frac{\Gamma_\beta}{\Gamma_\alpha}\ge.95-.16\mathsf y\quad(\zeta\ge.50).
\]
Let $\zeta\le.50$. We insert $\beta\le.60$ into $\mathsf B$. Then $\mathsf B\ge1.15$ for $e=0$, and $\mathsf B\ge.75+1.4(\zeta-.40)$ for $e=1.19$ by concavity. In the second case $\mathsf C\ge1.14(1-\zeta)$, so $\mathsf B(1-\zeta)+\mathsf C\ge1$. For $e=0$ we apply the third bound in \eqref{eq:up2-tau2} to the part $\mathsf A$ of the coefficient $\mathsf B$ and the first bound to the rest. For $e=1.19$ we use the third bound throughout. This proves \eqref{eq:up2-second} for $\zeta\le.50$.

Let $\zeta\ge.50$ and $e=0$. Then $\mathsf B\ge1.22+.65\mathsf y$. For this we use $\beta\le.60$ for $\mathsf y\le.25$ and $\beta\le\frac1{1+\zeta}\le\frac47$ for larger $\mathsf y$, and we check the ends of both intervals, since the left side is concave on each of them. We apply the third bound in \eqref{eq:up2-tau2} to the part $f=\mathsf A(1-.63\mathsf y)$ of $\mathsf B$ and the first bound to the rest. By the chord at $Q=.48$ we have $Q^{\mathsf y}\le1-.63\mathsf y$. So the coefficient of $w$ is large enough. The other terms are sufficient because $\mathsf B-f\ge\mathsf D$ and $\mathsf B-\zeta f\ge\mathsf D+\mathsf E$.

Let $\zeta\ge.50$ and $e=1.19$. In the same way, with $\beta\le.60$,
\[
 \mathsf B\ge.91+1.20\mathsf y,\qquad\mathsf C\ge c:=.55-1.15\mathsf y .
\]
For $\mathsf C$ the difference of the two sides is at least $.01525-.0757\mathsf y+.1904\mathsf y^2$, which has a negative discriminant. Put
\[
 f=.89(1-.63\mathsf y)+\bigl(.40(1-.63\mathsf y)-c\bigr)_+\mathsf V .
\]
Then $f\le\mathsf B$, since $\mathsf V\le.594$. We use the third bound in \eqref{eq:up2-tau2} for the part with the coefficient $f+c\mathsf V$ and the first for the part with the coefficient $\mathsf B-f$. We have $f+c\mathsf V\ge(.89+.40\mathsf V)Q^{\mathsf y}$. Expansion on both sides of the positive part gives $\mathsf B-\zeta f+c\ge.82$. This proves \eqref{eq:up2-second}.

\emph{The range $\zeta\ge.40$: the remaining terms.} Put
\[
 \mathsf Y=\ell_0-.70n-\varkappa(n-\delta),\qquad\text{so that the terms of \eqref{eq:up2-goal} without $Q$, $w$, $\tau$, $\mathsf M$ are }-\mathsf Y .
\]
For $\zeta\le.50$ we have $n\ge.40$, $\delta\le.30$ and $n-\delta\ge.10+(.30-\delta)$, hence
\[
 \mathsf Y\le.258-.10\varkappa-(.36+\varkappa)(.30-\delta).
\]
For $\zeta\ge.50$ we write $.36\delta-.70n=-.34n-.36(n-\delta)$ and get $\mathsf Y\le.294-(.36+\varkappa)(n-\delta)$.

We treat $\mathsf R$ as in case (i). With $A\le.79Q$,
\[
 \mathsf R\ge\frac{\phi(\delta-A)^2}Q\ge\sigma(\delta-.79Q)-\frac{\sigma^2Q}{4\phi}
\]
for every $\sigma\ge0$. The admissible values of $\phi$ are found as in case (i), from $\rho\ge.55$, $\delta\le.45$, $\Gamma_\beta/\beta\ge1.473$ and the values $N=.229$ and $N=.304$. Our choices are as follows, where pairs refer to $\varkappa=.20$ and $\varkappa=.99$.
\[
\begin{array}{c|ccc}
 Q&\phi&\sigma\ (\zeta\le.50)&\sigma\ (\zeta\ge.50)\\\hline
 (0,.20]&.52,\ .44&\text{see below},\ .75&.85,\ .78\\
 {}[.20,.32]&.45,\ .34&.32,\ .15&.56,\ .38\\
 {}[.32,.48]&\text{---}&0,\ 0&0,\ 0
\end{array}
\]
For $\zeta\le.50$ and $\varkappa=.20$ we divide $(0,.20]$ at $.10$ and take $\sigma=1.10$ on the left and $\sigma=.85$ on the right. Then
\begin{equation}\label{eq:up2-Y}
 \mathsf Y-\mathsf R\le\mathsf Y_*-\sigma\delta_*+\epsilon+Q\Bigl(.79\sigma+\frac{\sigma^2}{4\phi}\Bigr)
\end{equation}
with the following constants.
\begin{itemize}
\item For $\zeta\le.50$ we have $\mathsf Y_*=.258-.10\varkappa$ and $\delta_*=.22$. For $\varkappa=.20$ we take $\epsilon=0$, except on $[.10,.20]$. There $\epsilon=-.0448$, because $.85\delta+.56(.30-\delta)\ge.85\cdot.22+.56\cdot.08$. For $\varkappa=.99$ we take $\epsilon=-.08\sigma$, because $\sigma\delta+1.35(.30-\delta)\ge.30\sigma$.
\item For $\zeta\ge.50$ we have $\mathsf Y_*=.294$, $\delta_*=.40$ and $\epsilon=.125(\sigma-.36-\varkappa)_+$. Here we use $\delta=n-(n-\delta)\ge.40-(n-\delta)$ if $n-\delta\le.125$, and $\delta\ge.275$ otherwise.
\end{itemize}

\emph{The range $\zeta\ge.40$: the corners.} As in case (i) we replace $Q^{-j}$ and $Q^{1-j}$ in \eqref{eq:up2-second} by affine lower bounds $T_j$ and $H_j$. For $T_j$ we take the tangents at $.20$, $.25$ and $.36$, and for $H_j$ the chords on the three intervals. The values at the ends are at least
\[
\begin{array}{c|cccc}
 Q&T_{.40}&H_{.40}&T_{.50}&H_{.50}\\\hline
 (0,.20]&2.66,\ 1.90&0,\ .38&3.35,\ 2.23&0,\ .447\\
 {}[.20,.32]&1.88,\ 1.545&.38,\ .504&2.20,\ 1.72&.447,\ .565\\
 {}[.32,.48]&1.57,\ 1.30&.504,\ .643&1.75,\ 1.388&.565,\ .692
\end{array}
\]
For $\zeta\le.50$ we have $\frac\delta n\le\frac34$. So we can improve $t_0$ to $1.24Q(.48/Q)^{1/4}$. This function is concave, and we replace it by chords. For $\varkappa=.20$ and $Q\le.32$ we use the values $0$, $.183$, $.308$, $.438$ at $Q=0,.10,.20,.32$. For $\varkappa=.99$ we use $0$, $.308$, $.438$ at $Q=0,.20,.32$. For $Q\ge.32$ we keep $t_0=1.24Q$. At $Q=.10$ the values of $T_j$ and $H_j$ are the means of those at the two ends of $(0,.20]$.

On every interval the resulting lower bound for the left side of \eqref{eq:up2-goal} is affine in $Q$ for fixed $w$. At the ends of the intervals it is $\mathsf I+\mathsf Jw+\mathsf Kw^2$ with
\begin{align*}
 \mathsf I&=-\mathsf Y_*+\sigma\delta_*-\epsilon+Q\Bigl(.336\varkappa-.79\sigma-\frac{\sigma^2}{4\phi}\Bigr)+(\mathsf D+\mathsf E)t_0,\\
 \mathsf J&=\mathsf AT_j+.336\,\mathsf C_0H_j-.70-(1-.90Q)\varkappa-2\mathsf Et_0,\\
 \mathsf K&=.90\,\mathsf C_0H_j+\mathsf Et_0 .
\end{align*}
At $Q=0$ we have $\mathsf K=0$. There $\mathsf I$ is at least $.004$ and $.066$ for $j=.40$ and $\varkappa=.20,.99$, and at least $.00975$ and $.018$ for $j=.50$. Moreover $\mathsf J>0$. Indeed the smaller value of $\mathsf AT_j$ is $1.995$, $1.995$, $2.412$, $2.98$ in these four cases, and $.70+\varkappa$ is $.90$ or $1.69$.

At the other ends it suffices that $\mathsf I>0$ and $4\mathsf I\mathsf K>(-\mathsf J)_+^2$. As before a triple $(p,u,v)$ means $10^3\mathsf I\ge p$, $10^3(-\mathsf J)_+\le u$ and $10^3\mathsf K\ge v$. The last column is the minimum of $4pv-u^2$ over the two triples. A point where two intervals meet occurs twice, once with each value of $\sigma$.
\begin{center}\small
\begin{tabular}{cccc|cc|r}
$j$&$\varkappa$&$Q$&$\sigma$&$e=0$&$e=1.19$&min\\\hline
.40&.20&.10&1.10&7, 0, 68&48, 0, 277&1904\\
.40&.20&.10&.85&40, 0, 68&81, 0, 277&10880\\
.40&.20&.20&.85&42, 0, 115&111, 0, 496&19320\\
.40&.20&.20&.32&22, 0, 115&91, 0, 496&10120\\
.40&.20&.32&.32&94, 13, 164&192, 467, 687&61495\\
.40&.20&.32&0&91, 0, 148&180, 366, 646&53872\\
.40&.20&.48&0&255, 285, 223&389, 911, 913&146235\\
.40&.99&.20&.75&159, 16, 144&258, 633, 496&91328\\
.40&.99&.20&.15&134, 35, 144&233, 648, 496&42368\\
.40&.99&.32&.15&247, 365, 205&387, 1029, 687&4635\\
.40&.99&.32&0&217, 303, 186&344, 928, 646&27712\\
.40&.99&.48&0&405, 600, 279&595, 1359, 913&91980\\
.50&.20&.20&.85&10, 0, 79&1, 0, 342&1368\\
.50&.20&.20&.56&11, 0, 79&2, 0, 342&2736\\
.50&.20&.32&.56&59, 0, 127&45, 0, 494&29972\\
.50&.20&.32&0&32, 0, 127&18, 0, 494&16256\\
.50&.20&.48&0&196, 198, 191&175, 360, 686&110540\\
.50&.99&.20&.78&59, 0, 103&74, 0, 342&24308\\
.50&.99&.20&.38&10, 0, 103&25, 0, 342&4120\\
.50&.99&.32&.38&102, 136, 165&125, 381, 494&48824\\
.50&.99&.32&0&80, 108, 165&103, 354, 494&41136\\
.50&.99&.48&0&267, 467, 247&302, 808, 686&45707
\end{tabular}
\end{center}
For example, for $j=.40$, $\varkappa=.99$, $Q=.32$, $\sigma=.15$ and $e=1.19$ we have
\begin{align*}
 \mathsf I&=-.159+.30\cdot.15+.32\Bigl(.33264-.1185-\frac{.0225}{1.36}\Bigr)+.438>.387,\\
 -\mathsf J&=1.40488+.876-.75\cdot1.545-.1848\cdot.504<1.029,\qquad\mathsf K=.495\cdot.504+.438>.687 .
\end{align*}
The smallest value of $\mathsf I$ occurs for $j=.50$, $\varkappa=.20$, $Q=.20$, $\sigma=.85$ and $e=1.19$. It is $.00975+.20(.0672-.6715-\frac{.7225}{2.08})+.18204>.001$, and $\mathsf J>0$ there. All entries of the last column are positive. This proves \eqref{eq:up2-goal} for $\zeta\ge.40$.

\emph{The range $\zeta\le.40$: two tests.} We call $\zeta\le.25$, with $\mathsf k=.20$, range~I and $.25\le\zeta\le.40$, with $\mathsf k=.35$, range~II. Now $\varkappa\in\{.20,.89\}$ and $e\in\{0,1\}$. Let $\varpi=\frac mn\le1.6$ and $U=T(1-w)^\varpi$. We write $\mathsf B_0$ and $\mathsf B_1$ for the values of $\mathsf B$ for $e=0$ and $e=1$, and $\mathsf C=(1-\zeta)\Gamma_\beta/\Gamma_\alpha$ for $e=1$. We have the lower bounds
\begin{equation}\label{eq:up2-low}
\begin{array}{c|ccccc}
 \text{range}&n&\mathsf L(0)&\mathsf L(1)&\mathsf B_1&\mathsf CQ^{-\zeta}\\\hline
 \text{I}&3/7&.61&.89&.675&.87\\
 \text{II}&.40&.52&.99&.70&.77
\end{array}
\end{equation}
and
\begin{equation}\label{eq:up2-B0}
 \mathsf B_0\ge\max(.77+.93\zeta,\ .94+.53\zeta,\ .895+.66\zeta),\qquad(1-\zeta)\mathsf B_1+\mathsf C\ge1.03 .
\end{equation}
The bound for $n$ holds because $\alpha<n$ gives $\beta\le\frac1{2-\zeta}$. For the bounds on $\mathsf B_e$ we use \eqref{eq:up2-gamma} with $\delta\le.60\zeta$ and replace its concave right side by chords on $[\frac2{11},.25]$, $[.25,\frac13]$ and $[\frac13,.40]$. In $\mathsf B_e$ we insert $\beta\le\frac1{2-\zeta}$ for $\zeta\le\frac13$ and $\beta\le.60$ for $\zeta\ge\frac13$. Apart from the ratio of the Gamma factors, $\mathsf B_e$ is then at least
\[
 \frac{3-2\zeta-e(1-\zeta)}{2-\zeta}-.39(1-\zeta),\qquad\tfrac53-.60(1-\zeta)^2-(.39+.60e)(1-\zeta),
\]
respectively. These functions are increasing and concave. Their products with the decreasing affine factors are concave, and the affine lower bounds have to be checked only at the ends of the intervals. For the last bound in \eqref{eq:up2-B0} we use $\mathsf B_1\ge.675$ and $\Gamma_\beta/\Gamma_\alpha\ge.97$ for $\zeta\le\frac13$, and $\mathsf B_1\ge.72+1.3(\zeta-\frac13)$ and $\Gamma_\beta/\Gamma_\alpha\ge.976$ for $\zeta\ge\frac13$. For $\mathsf CQ^{-\zeta}$ we note that $(1-\zeta)(.48)^{-\zeta}$ decreases in $\zeta$.

Put
\[
 \mathsf Y=.43+.36\delta-\mathsf kn-\varkappa(n-\delta),\qquad\mathsf S=\mathsf k+\varkappa .
\]
Then $\mathsf Y>0$. We use the following constants. They will give the lower bound \eqref{eq:up2-pos} for the positive terms in \eqref{eq:up2-goal}.
\[
\begin{array}{c|cc}
 &\mathsf E&\mathsf M_*\\\hline
 e=1&(1-\zeta)\mathsf B_1+\mathsf C&\mathsf B_1Q^{-\zeta}+(\varkappa\mathsf L(1)+c\,\mathsf L_*)Q\\
 e=0&\mathsf B_0-f\zeta&fQ^{-\zeta}+\varkappa\mathsf L(1)Q
\end{array}
\]
For $e=1$ we use the third bound in \eqref{eq:up2-tau} for the whole coefficient of $\tau$, and $c=.87$ or $c=.77$ is the bound for $\mathsf CQ^{-\zeta}$ in \eqref{eq:up2-low}. We take $\mathsf L_*=\mathsf L(0)$ for $\varkappa=.20$ and $\mathsf L_*=\mathsf L(1)$ for $\varkappa=.89$. For $e=0$ we use the third bound for a part $f\le\mathsf B_0$ of the coefficient and the first bound for the rest. Since $\mathsf L(w)=(1-w)\mathsf L(0)+w\mathsf L(1)$, the positive terms in \eqref{eq:up2-goal} exceed $\mathsf Sw$ by at least
\begin{equation}\label{eq:up2-pos}
 \mathsf R+\mathsf P_*Q(1-w)+(\mathsf M_*-\mathsf S)w+\mathsf ET(1-w)^\varpi .
\end{equation}
Here $\mathsf P_*=\varkappa\mathsf L(0)$, except for $e=1$ and $\varkappa=.89$. In that case $\mathsf L(w)$ was replaced by $\mathsf L(1)$ in one term. This costs $cQ(\mathsf L(1)-\mathsf L(0))w(1-w)$. Since $\mathsf L(1)-\mathsf L(0)=2\mathsf k\beta/\Gamma_\beta$, we can take $\mathsf P_*=.29$ in range~I and $\mathsf P_*=.09$ in range~II.

Let $\mathsf Z=\mathsf R+\mathsf P_*Q+\mathsf ET$. We claim that \eqref{eq:up2-pos} is larger than $\mathsf Y$ if
\begin{equation}\label{eq:up2-tests}
\begin{aligned}
 &\mathsf Z>1.25\mathsf Y\ \text{ and }\ \mathsf M_*-\mathsf S>1.25\mathsf Y&&(\varkappa=.89),\\
 &\mathsf Z>\mathsf Y\ \text{ and }\ \mathsf M_*-\mathsf S>\varpi\mathsf Y&&(\varkappa=.20).
\end{aligned}
\end{equation}
In the first case \eqref{eq:up2-pos} is at least $\mathsf Z(1-w)^\varpi+(\mathsf M_*-\mathsf S)w$, and $w+(1-w)^\varpi>.8$ for $\varpi\le1.6$. In the second case we use $(1-w)^\varpi\ge(1-\varpi w)_+$. Then it suffices to consider $w=0$, $w=\frac1\varpi$ and $w=1$.

For $e=0$ there is an alternative to the second test. We keep $(\mathsf B_0-f)T$ as a constant and use the tangent $1-\varpi w$ only for the term $f(1-\zeta)U$. So for $e=0$ and $\varkappa=.20$ the inequality $\mathsf Z>\mathsf Y$ is sufficient if
\begin{equation}\label{eq:up2-alt}
 f\bigl[Q^{-\zeta}-(1-\zeta)\varpi T\bigr]+\varkappa[\mathsf L(1)-\mathsf L(0)]Q\ge\mathsf S .
\end{equation}

\emph{The range $\zeta\le.40$: the second test.} For $\varkappa=.89$, and for $\varkappa=.20$ and $Q\ge.25$, we take $f=.93$. For $\varkappa=.20$ and $Q<.25$ we take
\[
\begin{array}{c|cc}
 Q&\text{I}&\text{II}\\\hline
 (0,.16]&.56&.53\\
 {}[.16,.20]&.75&.66\\
 {}[.20,.25]&.75&.74
\end{array}
\]
In these cases we verify \eqref{eq:up2-alt}. We have $\varpi T=e^{.24\delta}(Q/.48)^{\delta/n}$. This increases in $n$ and decreases in $\delta$, so we may take $n=.45$ and $\delta=.10$ in range~I, and $n=.45$ and $\delta=.1375$ in range~II. In the other places we take $\zeta=\frac2{11}$ and $\zeta=.25$. Moreover $\mathsf L(1)-\mathsf L(0)$ is at least $.24$ and $.42$. The resulting lower bounds decrease in $Q$. In range~I the bracket is larger than $.73$ at $Q=.16$ and $.55$ at $Q=.25$. In range~II it is larger than $1.025$, $.89$ and $.77$ at $Q=.16,.20,.25$. With $\mathsf S=.40$ and $\mathsf S=.55$ this gives \eqref{eq:up2-alt}.

In the remaining cases we verify $\mathsf M_*-\mathsf S>1.25\mathsf Y$ or $\mathsf M_*-\mathsf S>\varpi\mathsf Y$. If $\mathsf M_*\ge bQ^{-\zeta}+tQ$ with constants $b,t>0$, then minimization over $Q$ gives
\begin{equation}\label{eq:up2-F}
 \mathsf M_*\ge F(\zeta)=b(1+\zeta)\Bigl(\frac t{b\zeta}\Bigr)^{\zeta/(1+\zeta)} .
\end{equation}
For $e=1$ we have $b=.675$ in range~I and $b=.70$ in range~II. For $\varkappa=.89$ we take $t=1.76\cdot.89$ and $t=1.66\cdot.99$ in the two ranges. For $\varkappa=.20$ we take $t=.7087$ and $t=.5984$. For $e=0$ and $\varkappa=.89$ we have $b=.93$ and $t=.89\cdot.89$ and $t=.89\cdot.99$. For $e=0$ and $\varkappa=.20$ we simply use $\mathsf M_*\ge.93(.48)^{-\zeta}$. In \eqref{eq:up2-F}, $(\log F)'=(1+\zeta)^{-2}\log\frac t{b\zeta}$ is positive and decreasing. So $F$ is increasing and log-concave.

For $\varkappa=.20$ we have $\mathsf S+\varpi\mathsf Y<.86$ in range~I and $<1.103$ in range~II, while $\mathsf M_*$ exceeds $1.03$ and $1.11$. Let $\varkappa=.89$. For both values of $e$ the function $F$ is at least $1.177$ and $1.31$ at the left and right ends of range~I. At the ends of range~II it is at least $1.368$ and $1.62$. Let $v\in[0,1]$ be the relative position of $\zeta$ in its range. From the chord of $\log F$ and $e^x\ge1+x$ we get
\[
 F\ge1.177+.12v\quad\text{(I)},\qquad F\ge1.368+.22v\quad\text{(II)}.
\]
In $\mathsf S+1.25\mathsf Y$ we insert the upper bound $\beta\le\frac1{2-\zeta}$ for $\zeta\le\frac13$ and $\beta\le.60$ for larger $\zeta$. The result is convex in $\zeta$ on each piece. In range~I its values at the ends are at most $1.171$ and $1.268$. In range~II its values at $.25$, $\frac13$ and $.40$ are at most $1.338$, $1.471$ and $1.533$. This proves the second test.

\emph{The range $\zeta\le.40$: the first test.} We have to show that $\mathsf Z$ exceeds $\mathsf Y$ for $\varkappa=.20$ and $1.25\mathsf Y$ for $\varkappa=.89$. In range~I these numbers are at most $.339$ and $.18$. In range~II they are at most $.21+.56\delta\le.3444$ and $.293$.

Let first $Q\le.16$. Let $N=\frac37$ and $\delta_0=\frac17$ in range~I, and $N=\frac25$ and $\delta_0=.24$ in range~II. So $n\ge N$ and $\delta\le\delta_0$. We use
\begin{equation}\label{eq:up2-Rlow}
 \mathsf E\ge\mathsf E_0,\qquad\mathsf R\ge\frac{\phi(\delta-.79Q)_+^2}Q,\qquad\mathsf R+\mathsf P_*Q\ge\frac{\mathsf U_*\delta^2}Q-\mathsf V_*\delta
\end{equation}
with the following constants.
\[
\begin{array}{ccc|ccccc}
 \text{range}&\varkappa&e&\mathsf E_0&\phi&\mathsf U_*&\mathsf V_*&\mathsf D_*\\\hline
 \text{I}&.20&0,1&.93&.17&.15&.14&.359\\
 \text{I}&.89&0,1&.77&.17&.15&.14&.20\\
 \text{II}&.20&0&.94&.37&.30&.28&.412\\
 \text{II}&.20&1&1.03&.32&.28&.29&.414\\
 \text{II}&.89&0&.77&.28&.20&0&.293\\
 \text{II}&.89&1&1.03&.28&.24&.24&.351
\end{array}
\]
For $\phi$ we insert $\Gamma_\beta/\beta\ge1.473$ and $\mathsf CQ^{1-\zeta}\le\frac{.90}{.884}\cdot\frac1{\mathrm e\log(1/.16)}<.205$ into \eqref{eq:up1-R}. For $e=0$ the second term is absent. In $\rho(1-\frac12\rho(\delta+A))$ we may replace $\rho$ by its lower bound $.157$ or $.275$. The last inequality in \eqref{eq:up2-Rlow} follows for $\delta\ge.79Q$ from
\[
 2\phi\cdot.79-\mathsf V_*\le2\sqrt{(\phi-\mathsf U_*)(.79^2\phi+\mathsf P_*)} .
\]
For $\delta\le.79Q$ the right side of \eqref{eq:up2-Rlow} is convex in $\delta$, and we check $\delta=0$ and $\delta=.79Q$.

The number $\mathsf D_*$ is an upper bound for the required lower bound of $\mathsf Z$ plus $\mathsf V_*\delta$. So it suffices that $\mathsf E_0T+\mathsf U_*\delta^2/Q>\mathsf D_*$. In $T$ we may replace $n$ by $N$. The weighted inequality of the arithmetic and geometric means with the weights $\frac N{N+\delta}$ and $\frac\delta{N+\delta}$ eliminates $Q$. The result is that it suffices to show
\[
 N\log\frac{\mathsf E_0}{\mathsf D_*}+.24N\delta+\delta\log\frac{\mathsf U_*\delta(N+\delta)}{.48\,\mathsf D_*}>0 .
\]
The left side is convex in $\delta$. At $\delta_0$ it is larger than $.04$, $.18$, $.003$, $.015$, $.035$, $.07$ in the six rows. Its derivative there is negative except in the third row, where it is less than $.02$. In this row $\delta_0-\delta\le.24-.1375$. So the tangent at $\delta_0$ gives the claim.

Let $Q\ge.16$. In range~I the bounds $\mathsf E\ge.77$ and $T\ge\frac34(Q/.48)^{1/3}$ suffice. In range~II we have
\[
 T\ge.625\,e^{.0576}\Bigl(\frac Q{.48}\Bigr)^{.60}\qquad(Q\le.25),
\]
since for $n=.40$ the function $T$ decreases in $\delta$. Its values at $Q=.16,.20,.25$ exceed $.341$, $.391$ and $.447$, and for $Q\ge.25$ we use the last value. For $\varkappa=.89$ we use $\mathsf E\ge.77$ and $\mathsf P_*\ge.89\cdot.52$ if $e=0$, and $\mathsf E\ge1.03$ if $e=1$. For $\varkappa=.20$ we have $\mathsf P_*Q\ge.104Q$. If $e=1$, then $\mathsf E\ge1.03$. If $e=0$, we use $\mathsf E\ge.77$ for $Q\ge.25$ and $\mathsf E\ge.863$ for $.20\le Q<.25$, which follows from \eqref{eq:up2-B0}. These bounds are sufficient in all cases except one.

The exception is $\varkappa=.20$, $e=0$ and $.16\le Q\le.20$ in range~II. Here we use $\mathsf E\ge.895$ and $\mathsf R\ge.35(\delta-.79Q)_+^2/Q$, which is obtained as before. It suffices that
\[
 .895\cdot.625\,e^{.0576}\Bigl(\frac Q{.48}\Bigr)^{.60}+.104Q+\frac{.35(\delta-.79Q)_+^2}Q>.21+.56\delta .
\]
The derivative of the left side in $\delta$ is less than $.50$, so we may take $\delta=.24$. Then the left side increases in $Q$. Indeed the first term has a derivative larger than $.90$, and the last term decreases at a rate of at most $.35(1.5^2-.79^2)<.57$. At $Q=.16$ the left side is larger than $.349$. This completes the proof of \eqref{eq:up2-goal} and of case (ii).

\subsection{Case (iii): \texorpdfstring{$.55\le\beta\le.60$ and $\delta\ge n$}{beta between .55 and .60, large gap}}\label{subsec:up3}

Now $0<\alpha\le2\beta-1$. We write
\[
 \delta=.40+.20\nu,\qquad0\le\nu\le1 .
\]
Then $.40\le n\le.45$, $\frac\delta n\le\frac32$, $\alpha\le.20(1-\nu)$ and $\zeta\ge\frac{2+\nu}3$.

\emph{Bounds for $\tau$.} As in case (ii), $.884\le\Gamma_\beta\le.90$ and $Q<.48$. We need only
\begin{equation}\label{eq:up3-tau}
 w\le\tau Q^\zeta,\qquad\tau\ge T=.42\Bigl(\frac Q{.48}\Bigr)^{3/2} .
\end{equation}
The first inequality is \eqref{eq:jensen}. For the second we use \eqref{eq:T0} with $L=1/.48$. By the convexity of $\log\Gamma$ and $\Gamma_{.60}\le.90$, $\Gamma_{.40}\le\Gamma(\frac32)^{.8}<.91$, we have $\Gamma_\delta\le.91$. Since $\log(1+n)/n$ decreases in $n$, the factor $(1+\delta)(1+n)^{-\delta/n}$ is at least $(1+\delta)(1.4)^{-\delta/.40}$. This decreases in $\delta$ and equals $1.6/1.4^{3/2}$ at $\delta=.60$. Finally $\frac nm\ge.4$, and $.4\cdot1.6/(.91\cdot1.4^{3/2})>.42$.

\emph{The weight.} We take $r=e^{\rho(A-\delta)}$ with $\rho=\frac1{2n}$ and $\mathcal J=J_*$. This corresponds to $\mathsf k=\frac{1+\beta}{2\beta}$ in case (ii). Put
\[
 \mathsf X=\frac An=\frac{1+\beta}{\Gamma_\beta}Q .
\]
Then $1.72Q\le\mathsf X<1$ and $A\le.79Q<.38<\delta$. With this choice of $\rho$ the term $A-2\dot r/r$ equals $\mathsf Xw$. So
\begin{equation}\label{eq:up3-h}
 h_\beta=n-\delta-\mathsf M-(1-\mathsf X)w\le0,\qquad h_\alpha=n-u-\mathsf M+\mathsf Xw ,
\end{equation}
where again $h_\mu=2(\gamma_\mu-\tau_\mu)$. We have $\delta+A<.98$, and $\rho-.49\rho^2>.48$ at both ends of the interval $[\frac{10}9,\frac54]$ for $\rho$. Hence Lemma~\ref{lem:expmult} gives
\begin{equation}\label{eq:up3-M}
 \mathsf M\ge.48(\delta-.79Q)^2 .
\end{equation}
We claim
\begin{equation}\label{eq:up3-shifts}
 -.18\le\gamma_\beta\le\min(\delta,.50),\qquad-.46\le\gamma_\alpha\le.25 .
\end{equation}
The upper bounds follow from $2\gamma_\beta\le m\le1$, $h_\beta\le0$ and $2\gamma_\alpha\le n$. For the lower bounds we have $2\gamma_\beta=J_*+(1-\mathsf X)(n-w)\ge\delta e^{-\delta/(2n)}-\beta$. The function $\delta e^{-\delta/.8}$ increases on $[.40,.60]$, and $.40e^{-1/2}>.24$. Moreover $e^{-\delta/(2n)}\le r\le1$ gives $\mathsf M\le\delta(1-e^{-\delta/(2n)})$. So $h_\alpha\ge-\beta-\mathsf M\ge-.60-.60(1-e^{-.75})>-.92$. By Lemma~\ref{lem:expmult} the weight is admissible, since $A<\delta$.

\emph{The losses.} We use Lemma~\ref{lem:several} with the parameters \eqref{eq:up2-param}, except that in the channel $\alpha$
\[
 f_1=.88,\qquad f_2=.50,\qquad f_3=\tfrac13 .
\]
These numbers are at most $J_i(\alpha)$, by the log-concavity of $J_i$ and its values at $0$ and $.20$. We claim that
\begin{equation}\label{eq:up3-loss}
 \mathcal L_\beta\le\ell_0-.96h_\beta,\quad\ell_0=.55+.11\nu,\qquad\mathcal L_\alpha\le.39+1.37(-h_\alpha)_+\le1.22+1.37\mathsf M .
\end{equation}
The last inequality follows from $h_\alpha\ge-\beta-\mathsf M$. By Lemma~\ref{lem:Hsum}, $H_\beta(0)<1.57$ and $H_\alpha(0)<1.69$, and
\begin{gather*}
 H_\beta(-.18)\le\frac{.574}{.82}+\frac{.996}{.91}<1.80,\qquad H_\alpha(-.46)\le\frac1{.54}+\frac{.69}{.77}<2.75,\\
 H_\beta(.50)\le1.57-\frac{.52}3<1.40,\qquad H_\alpha(.25)\ge\frac{.88}{1.25}+\frac{.50}{1.125}>1.14 .
\end{gather*}
Substitution gives the following bounds.
\[
\begin{array}{cr|c|cc}
 \text{channel}&\gamma&E>&\delta&V<\\\hline
 \beta&-.18&.41&.40,\ .60&.55,\ .74\\
 \beta&.40&.10&.40&.55\\
 \beta&.50&.040&.50,\ .60&.60,\ .70\\
 \alpha&-.46&.51&\text{---}&.38\\
 \alpha&0&.34&\text{---}&.39\\
 \alpha&.25&.16&\text{---}&.60
\end{array}
\]
For example, at $\gamma=.50$ we have $.443<D<.445$, $A_0<.17$ and $.143<C_0<.146$. At $\delta=.60$ then $|X|<.072$ and $V<.557+.24^2\cdot.17+\frac{.072^2}{.040}<.70$.

In the channel $\beta$ we have to compare $V$ with $\ell_0+(1.92-H_\beta(\gamma))(\delta-\gamma)$. This inequality holds at the five points of the table. For a fixed shift the loss is convex in $\delta$, and on the line $\gamma=\delta$ it equals the convex function $V$. So the claim holds on the two boundary lines $\gamma=-.18$ and $\gamma=\min(\delta,.50)$. Convexity in $\gamma$ gives it between them. In the channel $\alpha$ we divide at $\gamma=0$ and use $.38+.46\cdot2.75<.39+.92\cdot1.37$ and $.60-.25\cdot1.14<.39$.

\emph{The remaining inequality.} We multiply \eqref{eq:test1} by $\frac{\Gamma_\beta}{\beta Q}$. Put $\mathsf k=\frac{1+\beta}{2\beta}$. With \eqref{eq:up3-h} and \eqref{eq:up3-loss} it suffices to show that
\begin{equation}\label{eq:up3-goal}
 \mathsf M\Bigl(\frac{\Gamma_\beta}{\beta Q}-.96\Bigr)+\mathsf kn-\ell_0+.96(n-\delta)-(\mathsf k+.96-.96\mathsf X)w+(\mathsf B-\mathsf C\mathsf M)\tau>0 ,
\end{equation}
where now
\[
 \mathsf B=\frac{\Gamma_\beta}{\beta\Gamma_\alpha}(1-\alpha^2-1.22\alpha),\qquad\mathsf C=\frac{\Gamma_\beta}{\beta\Gamma_\alpha}\,1.37\alpha .
\]
Put $\mathsf G=\mathsf B-(\mathsf k+.96-.96\mathsf X)Q^\zeta$. We first show
\begin{equation}\label{eq:up3-G}
 \mathsf G\ge.18+.57\nu,\qquad\mathsf C\le.48(1-\nu).
\end{equation}
The second inequality follows from $\frac\alpha\beta\le\frac{1-\nu}3$ and $\Gamma_\beta/\Gamma_\alpha\le\frac{.90}{.884}$. For the first we use $\Gamma_\alpha\le e^{-.24\alpha}$ and $\alpha\le.20$ and get
\[
 \frac{1-\alpha^2-1.22\alpha}{\Gamma_\alpha}\ge(1-\alpha^2-1.22\alpha)(1+.24\alpha)\ge1-1.25\alpha .
\]
Let $\kappa=\frac{2+\nu}3$. Since the coefficient of $Q^\zeta$ is positive, we may replace $Q^\zeta$ by $Q^\kappa$. Here $\mathsf k=\frac12+\frac1{2\beta}$. In the resulting lower bound for $\mathsf G$ the coefficient of $\frac1\beta$ is at least $.884(1-.25)-\frac12Q^\kappa>0$. So we may put $\beta=.60$. With $\alpha\le.20(1-\nu)$ and $\mathsf X\ge1.72Q$ we get
\[
 \mathsf G\ge1.473(.75+.25\nu)-(2.294-1.65Q)Q^\kappa .
\]
The subtracted term increases in $Q\le.48$, because $\kappa\ge\frac23$. At $Q=.48$ it is convex in $\nu$. We check $\nu=0$ and $\nu=1$ with $(.48)^{2/3}<.614$. This proves \eqref{eq:up3-G}.

Since $\mathsf M\le.60(1-e^{-.75})<.32$, we have $\mathsf G-\mathsf C\mathsf M>0$. So by \eqref{eq:up3-tau} the last two terms in \eqref{eq:up3-goal} are at least $(\mathsf G-\mathsf C\mathsf M)\tau\ge(\mathsf G-\mathsf C\mathsf M)T$. From $\mathsf kn=\frac{c_\beta}{2\beta}\ge\frac8{15}$ we get
\[
 \ell_0-\mathsf kn+.96(\delta-n)\le.017+.302\nu .
\]
For the terms with $\mathsf M$ we use \eqref{eq:up3-M}, $T\le.42$ and $.48\bigl(1.473-.48(.96+.48\cdot.42)\bigr)>.435$. It remains to prove
\begin{equation}\label{eq:up3-last}
 \frac{.435(\delta-.79Q)^2}Q+.42(.18+.57\nu)\Bigl(\frac Q{.48}\Bigr)^{3/2}>.017+.302\nu .
\end{equation}
The first term is large for small $Q$ and the second for large $Q$. The tangent at $Q=.48(.9)^2$ gives $.42(Q/.48)^{3/2}\ge1.18Q-.154$. Put $a=.435$ and $b=.18+.57\nu$. We expand the square and apply the inequality of the arithmetic and geometric means to the terms with $\frac1Q$ and $Q$. Then it suffices that
\[
 2\delta\sqrt{a(.79^2a+1.18b)}>2\delta\cdot.79a+.154b+.017+.302\nu .
\]
Both sides are positive. With $y=1-\nu$ the difference of their squares is
\[
 4a(.60-.20y)^2\bigl(.79^2a+1.18(.75-.57y)\bigr)-(.84688-.52724y)^2>.006-.013y+.082y^2-.047y^3 .
\]
For $0\le y\le1$ this is at least $.006-.013y+.035y^2$, which has a negative discriminant. So \eqref{eq:up3-last} holds, and case (iii) is complete.

\subsection{Case (iv): \texorpdfstring{$.60\le\beta\le\frac23$ and $\delta\ge n$}{beta at least .60, large gap}}\label{subsec:up4}

In this case $0<\alpha\le2\beta-1$. Two refinements are needed. The lower bound for $\tau$ is improved by using the ceiling for $Q$ at the point $(1+t)s$ instead of $ts$. Moreover we do not take $\mathcal J=J_*$ in the first test. We write
\[
 \varepsilon=\tfrac23-\beta,\qquad\nu=3\delta-1,\qquad n=\tfrac13+\varepsilon,\qquad\delta=\frac{1+\nu}3,\qquad\alpha=\frac{1-\nu}3-\varepsilon .
\]
Then $0\le\nu<1$, $\delta\ge n$ and $\zeta\ge\frac{1+\nu}2$. The value $\nu=1$ is admitted in scalar estimates. As in case (i) we have $.884\le\Gamma_\beta\le.90$ and $Q\le Z<.46$, where $Z$ is the right side of \eqref{eq:ceilings} with $\mu=\beta$ and $t=2$, that is,
\[
 Z=\frac{9\beta}{16}\Bigl(\frac{16n}{5\beta}\Bigr)^n .
\]

\emph{A lower bound for $\tau$.} Put
\begin{equation}\label{eq:up4-T}
 T_0=\frac{1-.04\nu}{.925(2+\nu)}\Bigl(\frac Q{.44}\Bigr)^{1+\nu},\qquad T=T_0\Bigl(1-(.25+.06\nu)\Bigl(\frac Q{.44}\Bigr)^3\Bigr)^{-\delta} .
\end{equation}
We claim
\begin{equation}\label{eq:up4-tau}
 \tau\ge T,\qquad g\tau\ge T_0(1-w)^{2+\nu},\qquad w\le Q^\zeta\bigl(\tau-(1-\zeta)g\tau\bigr).
\end{equation}
The last bound is \eqref{eq:jensen}. For the first two we modify the proof of Lemma~\ref{lem:chord}. Let $H$ and $h=\E H$ be as there, so $h=1$ or $h=1-w$. Since $k_0(v)=\int_0^1e^{-rv}\dd r$, and the functions $e^{-trv}$ and $e^{-rv}$ of $r$ are both decreasing, we have $k_0(tv)k_0(v)\le k_0((1+t)v)$. So the concave function $f(t)=\E[H(1-k_0(tv))]$ satisfies
\[
 f(t)\ge h-\E\Bigl[\frac{k_0((1+t)v)}{k_0(v)}\Bigr]\ge h-\frac ZQ(1+t)^{-n} .
\]
Put $a_0=[(1+n)Z/(hQ)]^{1/n}>1$. We use the chord of $f$ from $0$ to $a_0-1$, where the lower bound is $\frac{nh}{1+n}$, and the last bound for larger $t$. We integrate against $t^{-1-\delta}$. After an integration by parts,
\[
 \frac{\Gamma(1-\delta)}{\delta(1+\delta)}\E[Hv^\delta]\ge\frac{nh}{\delta(1+n)}\Bigl[\frac{(a_0-1)^{-\delta}}{1-\delta}+a_0^n\int_{a_0}^\infty x^{-1-m}\Bigl(1-\frac1x\Bigr)^{-\delta}\dd x\Bigr].
\]
We factor out $a_0^{-\delta}$. Without the shift by $1$ we would get the bound of Lemma~\ref{lem:chord}. The two terms in the brackets contribute to it with the relative weights $\frac m{1+n}$ and $\frac{1-\delta}{1+n}$. In the first one the argument of $(1-y)^{-\delta}$ is $y=\frac1{a_0}$. In the second one $y=\frac1x$ has the mean $\frac m{(1+m)a_0}$ with respect to the density proportional to $x^{-1-m}$. By Jensen's inequality for the convex function $(1-y)^{-\delta}$ we gain the factor $(1-\kappa/a_0)^{-\delta}$, that is,
\begin{equation}\label{eq:up4-chord}
 \E[Hv^\delta]\ge\frac{n(1+\delta)}{m\Gamma_\delta(1+n)^{\delta/n}}\Bigl(\frac QZ\Bigr)^{\delta/n}h^{m/n}\Bigl(1-\frac\kappa{a_0}\Bigr)^{-\delta},\qquad\kappa=\frac{m(2+n)}{(1+m)(1+n)} .
\end{equation}
We have $\kappa\ge.70+.17\nu$. Indeed for fixed $\delta$ the derivative of $\log\kappa$ in $n$ is $\frac1{m(1+m)}-\frac1{(1+n)(2+n)}>0$, and at $n=\frac13$ the number $\kappa$ is concave in $\nu$. For $h=1$ we have $\frac1{a_0}\ge(\frac{3Q}{4\cdot.46})^3$, because $\log(1+n)/n$ decreases. So $\kappa/a_0\ge(.25+.06\nu)(Q/.44)^3$. For $h=1-w$ we omit the last factor.

It remains to show that the product of the factors in \eqref{eq:up4-chord} up to $(Q/Z)^{\delta/n}$ is at least $T_0$. We fix $\delta$ and $Q$ and decrease $n$ to $\frac13$. The factor $(1+n)^{-\delta/n}$ decreases. The logarithmic derivative in $n$ of $\frac nm(Q/Z)^{\delta/n}$ is
\[
 \frac\delta n\Bigl(\frac1m-\log\frac{16n}{5\beta}-\frac1n\log\frac QZ\Bigr)>0,
\]
since $m\le1$, $\log\frac{16n}{5\beta}<.76$, $Z>.438$ and $Q<.46$. At $n=\frac13$ we have $Z<.44$. By the convexity of $\log\Gamma$, $\Gamma(\frac53)<.925$ and $\Gamma(\frac43)<.90$, we have $\Gamma_\delta\le.925-.025\nu$. Finally
\[
 \Bigl(1+\frac\nu4\Bigr)\Bigl(\frac34\Bigr)^\nu\ge1-\frac\nu{16}\ge(1-.04\nu)\,\frac{.925-.025\nu}{.925},
\]
where the first inequality follows from concavity and the values at $\nu=0,1$. Since $\frac mn\le2+\nu$, this proves \eqref{eq:up4-tau}.

\emph{The weight.} Put
\[
 \mathsf X=\frac An,\qquad\mathsf k=\frac{1+\beta}{2\beta},\qquad r=\sqrt{\frac n\delta}\,e^{(\mathsf X-1)/2},\qquad J_*=\delta r+\frac Ar,\qquad\mathsf M=\delta+A-J_* .
\]
Here $1.77Q\le\mathsf X\le1.886Q<.868$. So $\sqrt{A/\delta}\le r\le1$ and $0\le\mathsf M\le\delta(1-r)\le\delta-e^{-1/2}\sqrt{\delta n}<.382$. We also have
\begin{equation}\label{eq:up4-M}
 \mathsf M\ge\bigl(\sqrt\delta-\sqrt n\bigr)^2+\bigl(\sqrt{\delta n}-n\bigr)(1-\mathsf X)+\tfrac14\sqrt{\delta n}(1-\mathsf X)^2\ge\Bigl(\sqrt\delta-\tfrac12\sqrt n(1+\mathsf X)\Bigr)^2 .
\end{equation}
For this we insert $y=\frac{1-\mathsf X}2$ into $J_*/\sqrt{\delta n}=e^{-y}+(1-2y)e^y$ and use $2-2y-e^{-y}-(1-2y)e^y\ge y^2$, which follows from the power series.

We change $\mathcal J$ by a small positive term and take
\[
 \Delta=.60Q(\delta-n),\qquad\mathcal J=J_*+\Delta,\qquad W=r^{-2}\exp\int_0^x(\mathcal J-2\delta)\dd x' .
\]
This improves both shifts by $\frac12\Delta$ and costs $\Delta^2/(2\mathcal J)$ in \eqref{eq:test1}. From $\dot r/r=\frac12\mathsf X(n-w)$ we get for $h_\mu=2(\gamma_\mu-\tau_\mu)$
\begin{equation}\label{eq:up4-h}
 h_\beta=n-\delta-\mathsf M+\Delta-(1-\mathsf X)w,\qquad h_\alpha=-\beta+g-\mathsf M+\Delta+\mathsf Xw .
\end{equation}
We claim
\begin{equation}\label{eq:up4-shifts}
 -.24\le\gamma_\beta\le\min(\delta,.52),\qquad-.53\le\gamma_\alpha\le.22 .
\end{equation}
Since $\Delta\le\delta-n$, we have $h_\beta\le0$. Moreover $2\gamma_\beta\le m+\Delta-\mathsf M$ and $2\gamma_\alpha\le n+\Delta-\mathsf M$. By \eqref{eq:up4-M},
\[
 \Delta-\mathsf M\le.276(\delta-n)-\bigl(\sqrt\delta-.934\sqrt n\bigr)^2\le.276\,n\Bigl(\frac{.934^2}{.724}-1\Bigr)<.024 ,
\]
where we completed the square in $\sqrt\delta$. The lower bounds follow from $2\gamma_\beta=\mathcal J+(1-\mathsf X)(n-w)\ge e^{-1/2}\sqrt{\delta n}-\beta$ and $h_\alpha\ge-\beta-\mathsf M$.

The weight is admissible. At $0$ we have $\mathcal J=e^{-1/2}\sqrt{\delta n}+O(s^n)$. So $W\asymp s^{e^{-1/2}\sqrt{\delta n}-2\delta}$ there, and $Wr^2Z^2\to0$. At infinity $\mathcal J-2\delta=A-\delta-\mathsf M+\Delta\le0$, because $A\le n$ and $\Delta\le\delta-n$. So $W$ is bounded there.

\emph{The losses.} We claim that
\begin{equation}\label{eq:up4-loss}
\begin{aligned}
 \mathcal L_\beta&\le\ell_0(\nu)-.74h_\beta+2(.06-\gamma_\beta)_+,\qquad\ell_0(\nu)=\min(.505+.25\nu,\ .54+.14\nu),\\
 \mathcal L_\alpha&\le.38+.95(-h_\alpha)_++1.60(-h_\alpha-.54)_+ .
\end{aligned}
\end{equation}
We use Lemma~\ref{lem:several} with the following parameters.
\[
\begin{array}{c|c|c|cc|l}
 \text{row}&\text{channel}&\delta&\tau_0&\xi&\theta_i\\\hline
 1&\beta&[\frac13,.44]&.345&.38&.36,\ .27,\ .21,\ .16,\ .13\\
 2&\beta&[.44,.52]&.43&.34&.335,\ .24,\ .175,\ .12,\ .085\\
 3&\beta&\frac23&\frac23&.18&.29,\ .19,\ .13,\ .09,\ .065\\
 4&\alpha&&0&.40&.33,\ .42,\ .28
\end{array}
\]
The numbers $\eta_i$ are as follows.
\[
\begin{array}{c|l}
 \text{row}&\eta_i\\\hline
 1&.23718,\ .524955,\ .750015,\ .95232,\ 1.104695\\
 2&.29992,\ .58377,\ .80941,\ 1.01408,\ 1.16933\\
 3&.45,\ .714,\ \frac{2767}{3000},\ \frac{1657}{1500},\ 1.244\\
 4&.44,\ .56,\ .72
\end{array}
\]
In the channel $\beta$ we take $f=(.444,.339,.287,.256,.231)$ as in case (i), and in the channel $\alpha$ we take $f=(.77,.49,\frac13)$. These numbers are at most $J_i$, by log-concavity and the values $J_i(0)=\frac1i$ and $J_1(\frac13)=\frac79$, $J_2(\frac13)=\frac{40}{81}$, $J_3(\frac13)=\frac{91}{243}$. For $.52\le\delta\le\frac23$ we interpolate the parameters $\xi,\theta_i,\eta_i$ of the rows 2 and 3 linearly in $\delta$. Then the $\eta_i$ are no longer given by the formula of Lemma~\ref{lem:several}, and we use Lemma~\ref{lem:paired} itself. These parameters depend on the exponents but not on $x$.

We need bounds for $H_\mu$. By Lemma~\ref{lem:Hsum}, $H_\beta(0)\le1+\frac{2-2\beta^2}{3-\beta}\le\frac{23}{15}$, $H_\alpha(0)<1.69$ and $H_\alpha(0)-J_1(\alpha)\ge.50$. So
\begin{gather*}
 H_\beta(-.24)\le\frac{.52}{.76}+\frac{23/15-.52}{.88}<1.84,\qquad H_\alpha(-.53)\le\frac1{.47}+\frac{.69}{.735}<3.07,\\
 H_\alpha(-.27)\le\frac1{.73}+\frac{.69}{.865}<2.17,\qquad H_\alpha(.22)\ge\frac{7/9}{1.22}+\frac{.50}{1.11}>1.07 .
\end{gather*}
Since $\sum_{i\le4}\frac{.52f_i}{i(i+.52)}>.208$, we have $H_\beta(.52)<1.33$. At $\gamma=.06$ we need a sharper estimate. The sum $S_\beta$ in Lemma~\ref{lem:Hsum} increases in $\beta$. At $\beta=.60$ its first eight terms and the lower bound $\frac19$ for the remainder give $S_\beta>1.285$. Hence
\[
 H_\beta(0)\le\frac{2-\beta-(1-\beta)^2[1+1.285(1+\beta)]}\beta\le1.5184 ,
\]
because the middle expression decreases in $\beta$. Its derivative is $.285\beta^{-2}+.285-2.57\beta$. The five differences $\frac{.06f_i}{i(i+.06)}$ exceed $.02513$, $.00493$, $.001875$, $.000945$ and $.000547$. So $H_\beta(.06)<1.485$.

Direct substitution gives the following bounds for the quantities in Lemma~\ref{lem:several}. In the rows 3 and 4 we have $\tau=\tau_0$, and $A_0$ and $C_0$ are not needed.
\[
\begin{array}{cr|cccc}
 \text{row}&\gamma&D\in&E>&A_0<&C_0\in\\\hline
 1&-.24&(.772,.774)&.389&.324&(-.072,-.069)\\
 1&.06&(.604,.605)&.282&.240&(.069,.072)\\
 1&\frac13&(.510,.511)&.098&.195&(.145,.148)\\
 1&.44&(.4816,.4817)&.0139&.182&(.168,.170)\\
 2&-.24&(.690,.691)&.370&.262&(-.053,-.050)\\
 2&.06&(.536,.537)&.274&.195&(.052,.054)\\
 2&.44&(.424,.425)&.062&.149&(.125,.127)\\
 2&.52&(.407,.408)&.0108&.142&(.136,.138)\\
 3&-.24&(.574,.575)&.197&&\\
 3&.06&(.4433,.4434)&.1468&&\\
 3&.52&(.334,.335)&.009&&\\
 4&-.53&(1.101,1.102)&.453&&\\
 4&-.27&(.797,.798)&.451&&\\
 4&0&(.633,.634)&.324&&\\
 4&.22&(.546,.547)&.177&&
\end{array}
\]
The smallest values of $E$ are obtained as follows. In row 1 at $\gamma=.44$ the five terms subtracted from $.2128$ are less than $.0735,.0503,.0355,.0228,.0168$. In row 2 at $.52$ the terms subtracted from $.1632$ are less than $.0666,.0408,.0249,.0129,.0072$. In row 3 at $.52$ the terms subtracted from $.0864$ are less than $.0333,.0209,.0121,.0067,.0040$. In row 3 at $.06$ the terms subtracted from $.1692$ are less than $.00064,.00770,.00673,.00440,.00285$.

In the rows 1 to 3 the claim \eqref{eq:up4-loss} means
\[
 V\le\ell_0(\nu)+\bigl(1.48-H_\beta(\gamma)\bigr)(\delta-\gamma)+2(.06-\gamma)_+ .
\]
In row 4 it means that $V$ is at most the right side of \eqref{eq:up4-loss} plus $\gamma H_\alpha(\gamma)$. The next table contains upper bounds for $|X|$ and $V$ and lower bounds for these right sides. Pairs correspond to the two values of $\delta$.
\[
\begin{array}{crl|lll}
 \text{row}&\gamma&\delta&|X|<&V<&\text{claimed bound}\ge\\\hline
 1&-.24&\frac13,\ .44&.337,\ .397&.53,\ .65&.8986,\ .9400\\
 1&.06&\frac13,\ .44&.142,\ .189&.47,\ .53&.5036,\ .5829\\
 1&\frac13&\frac13&.029&.50&.505\\
 1&.44&.44&.029&.581&.5848\\
 2&-.24&.44,\ .52&.320,\ .364&.60,\ .68&.9400,\ .9448\\
 2&.06&.44,\ .52&.143,\ .179&.54,\ .59&.5829,\ .6161\\
 2&.44&.44&.008&.578&.5848\\
 2&.52&.52&.0157&.618&.6184\\
 3&-.24&\frac23&.28&.83&.9536\\
 3&.06&\frac23&.13175&.676&.6769\\
 3&.52&\frac23&.004&.67&.702\\
 4&-.53&&.544&.56&.5919\\
 4&-.27&&.207&.30&.3071\\
 4&0&&.017&.37&.38\\
 4&.22&&.088&.50&.6154
\end{array}
\]
The narrowest entries follow from
\begin{gather*}
 .5184+.095^2\cdot.182+\frac{.029^2}{.0139}<.581,\qquad.593+.09^2\cdot.142+\frac{.0157^2}{.0108}<.618,\\
 |X|<\tfrac12\Bigl(.94\cdot.4434-1+.18+\tfrac23\Bigr)<.13175,\qquad.5567+\frac{.13175^2}{.1468}<.676 .
\end{gather*}

Now we interpolate. For fixed $\delta$ the loss is convex in $\gamma$, and the claimed bound is affine between consecutive shifts. In the rows 1 and 2 the loss is convex in $\delta$ for a fixed shift, and on the line $\gamma=\delta$ it equals the convex function $V$. For $.52\le\delta\le\frac23$ and a fixed shift, all coefficients of the quadratic form in Lemma~\ref{lem:paired} are affine in $\delta$, since $\xi,\theta_i,\eta_i$ are interpolated. So its negative minimum is convex in $\delta$, and the quadratic part stays positive definite. The claimed bound is concave in $\delta$ on each of these lines, because $\ell_0$ is concave. This proves \eqref{eq:up4-loss}.

\emph{The remaining inequality.} Put $\mathsf a=\Gamma_\beta/\beta$ as in \eqref{eq:test2not}. We multiply \eqref{eq:test1} by $\mathsf a/Q$. We have to show
\begin{equation}\label{eq:up4-goal}
 \frac{\mathsf a}Q\Bigl(\mathsf M-\frac{\Delta^2}{2\mathcal J}\Bigr)+\mathsf k(n-w)-\mathcal L_\beta+\frac{\mathsf a}{\Gamma_\alpha}\bigl(1-\alpha^2-\alpha\mathcal L_\alpha\bigr)\tau>0 .
\end{equation}
Let
\[
 \mathsf x=2\zeta-1,\qquad\mathsf y=1-\mathsf x .
\]
Then $0\le\mathsf x\le1$ and
\[
 \alpha=\tfrac12\beta\mathsf y,\qquad\delta=\beta\zeta,\qquad\nu=\mathsf x-3\zeta\varepsilon,\qquad\delta-n=\tfrac13\mathsf x-(1+\zeta)\varepsilon .
\]
We write $T(\mathsf x)$ for the expression $T$ in \eqref{eq:up4-T} with $\mathsf x$ and $\frac{1+\mathsf x}3$ in place of $\nu$ and $\delta$. It decreases in $\mathsf x$, because its logarithmic derivative is at most
\[
 -.04-\tfrac13+.045-\tfrac13\log(.64)+\frac{.04\cdot1.15}{.64}<0 .
\]
Since $\nu\le\mathsf x$, we have $\tau\ge T(\mathsf x)$. Moreover $T(\mathsf x)\le T(0)<.65$.

\emph{The second channel for $.30\le Q\le.46$.} Put
\begin{gather*}
 \mathsf B=\frac{\mathsf a}{\Gamma_\alpha}(1-\alpha^2-\alpha\mathcal L_\alpha),\qquad d_Q=1.99-1.365Q,\qquad g_0=\frac Q{1.49-Q},\\
 \mathsf F=d_QQ^\zeta,\qquad\mathsf F_0=d_Q\sqrt Q,\qquad\mathsf F_1=d_QQ .
\end{gather*}
We show that
\begin{equation}\label{eq:up4-second}
 \mathsf B\tau-[\mathsf k+.74(1-\mathsf X)]w\ge\mathsf G\,T(\mathsf x),\qquad\mathsf G=(.70Q-.07)\mathsf y+(1.326-\mathsf F_1)\mathsf x+.10\mathsf x\mathsf y .
\end{equation}

We begin with a lower bound for $g$. The mean $M$ in Lemma~\ref{lem:tilted} is at most $3.2$, because $1+(1.6)^{1/3}+.46(3.2)^{2/3}<3.2$. So \eqref{eq:tiltb3} gives $R\ge Q/(3.2^n-Q)$. By convexity $3.2^n\le1.474+1.80\varepsilon\le1.49+1.56\varepsilon$. Since $1.56Q/(1.49-Q)^2<.68$, we get
\[
 g\ge(g_0-.68\varepsilon)(1-w).
\]
Next, $J_*\ge2\sqrt{\delta A}$ and $A\ge.617Q$. By convexity in $\delta\le\frac{1+\mathsf x}3$ we have
\begin{equation}\label{eq:up4-M0}
\begin{gathered}
 \mathsf M-\Delta\le\mathsf M_0+N\mathsf x+1.2Q\varepsilon,\\
 \mathsf M_0=\bigl(\sqrt{1/3}-\sqrt{.617Q}\bigr)^2,\qquad N=.334-.375\sqrt Q-.20Q .
\end{gathered}
\end{equation}
In the present range $N\le.069$, $\mathsf M_0\le.022$ and $.461\mathsf M_0\le.026-.052Q$. Since $\mathsf X\ge1.85Q-1.12Q\varepsilon$, it follows that
\[
 -h_\alpha=\beta+\mathsf M-\Delta-g-\mathsf Xw\le\tfrac23+\mathsf M_0+N\mathsf x-g_0(1-w)-1.85Qw+.24\varepsilon .
\]
Here we used $1.2Q+.68-1<.24$. The right side is less than $.54$, because $g_0\ge.30/1.19$ and $1.85Q\ge.555$. So the last term in \eqref{eq:up4-loss} vanishes.

By Lemma~\ref{lem:gammas}, $1/\Gamma_\alpha\ge1+.29\alpha$. Hence
\begin{equation}\label{eq:up4-B}
 \mathsf B\ge(1+1.5\varepsilon)\mathsf B_0-.461\mathsf y(-h_\alpha)_+,\qquad\mathsf B_0=1.108\mathsf y+1.326\mathsf x+.177\mathsf x\mathsf y .
\end{equation}
For the first term we use $.884/\beta\ge1.326(1+1.5\varepsilon)$ and $\alpha\le\frac13\mathsf y$, and we expand $1.326(1-\alpha^2-.38\alpha)(1+.29\alpha)$ at $\alpha=\frac13\mathsf y$. For the second we use $.884\cdot\frac\alpha\beta(1+.29\alpha)\cdot.95\le.884\cdot\frac{\mathsf y}2(1+\frac{.29}3)\cdot.95<.461\mathsf y$.

Now we use the third bound in \eqref{eq:up4-tau} with $1-\zeta=\frac12\mathsf y$, and $\mathsf k+.74(1-\mathsf X)\le d_Q+1.64\varepsilon$. The left side of \eqref{eq:up4-second} divided by $\tau$ is at least
\begin{equation}\label{eq:up4-coef}
 \mathsf B_0-\mathsf F+\tfrac12\mathsf y\mathsf Fg_0(1-w)-.461\mathsf y\bigl(\tfrac23+\mathsf M_0+N\mathsf x-g_0(1-w)-1.85Qw\bigr)_+ .
\end{equation}
The terms with $\varepsilon$ could be omitted because $1.5\cdot1.108>1.64\cdot.679+.34\cdot.925+.461\cdot.24$. Here $\mathsf F\le\mathsf F_0<.925$, as $\mathsf F_0$ increases up to $Q=.46$.

We estimate $\mathsf F$ by its chord in $\mathsf x$. The second derivative of $\mathsf F$ in $\mathsf x$ is at least $\frac14d_QQ\log^2Q>.092$. So
\[
 \mathsf F\le\mathsf F_0\mathsf y+\mathsf F_1\mathsf x-.046\mathsf x\mathsf y,\qquad\mathsf F_0-\mathsf F_1\le.40,\qquad\tfrac12(\mathsf F_0-\mathsf F_1)g_0\le.074 .
\]
For the second bound we use $d_Q(\sqrt Q-Q)\le\frac{1.581}4$. For the third we note that $(\mathsf F_0-\mathsf F_1)g_0=d_QQ^{3/2}(1-\sqrt Q)/(1.49-Q)$ is increasing. Indeed $Q$ times its logarithmic derivative is
\[
 1.5-\frac{\sqrt Q}{2(1-\sqrt Q)}+g_0-\frac{1.365Q}{d_Q}>0 .
\]
We insert the chord into \eqref{eq:up4-coef}, separately for each of the two affine branches of the positive part. In addition to the linear interpolation of the values at $\mathsf x=0$ and $\mathsf x=1$ we get at least
\[
 \mathsf x\mathsf y\bigl(.046(1-\tfrac12g_0)-.074-.461N_+\bigr)
\]
from these terms, and $.177\mathsf x\mathsf y$ from $\mathsf B_0$. Together this is at least $.10\mathsf x\mathsf y$. At $\mathsf x=1$ the value is $1.326-\mathsf F_1$.

It remains to consider $\mathsf x=0$. On the branch where the positive part is not zero, the coefficient is at least
\[
 1.108-.461\bigl(\tfrac23+\mathsf M_0\bigr)-\mathsf F_0+\min\bigl\{(.461+\tfrac12\mathsf F_0)g_0,\ .852Q\bigr\} .
\]
We claim that this is at least $.70Q-.07$. The tangent at $.34$ gives $\mathsf F_0\le.890+.513(Q-.34)$. For the first term in the minimum we multiply by $1.49-Q$ and use $.461\mathsf M_0\le.026-.052Q$. The resulting quadratic is at least $.1922-1.041Q+1.417Q^2>0$. For the second term we use the same tangent for $Q\le.36$ and $\mathsf F_0\le.925+.08(Q-.46)$ for larger $Q$. On the branch where the positive part is zero, the coefficient for $w\le.65$ is at least $1.108-\mathsf F_0+.175\mathsf F_0g_0$. At $Q=.46$ this exceeds $.70Q-.07$, and its derivative is at most $.175\cdot.925\cdot1.41<.70$. For $w>.65$ the coefficient is still at least $1.108-\mathsf F_0\ge.183$. In this case $\tau\ge wQ^{-\zeta}>\frac{.65}{.679}$, and $.183\tau>.252T(\mathsf x)$. This proves \eqref{eq:up4-second}.

\emph{The inequality for $.30\le Q\le.46$.} Since $\mathsf X\ge.531$, we have $2\gamma_\beta\ge\frac23(\sqrt{\mathsf X}-1+\mathsf X)>.12$. So the last term in the bound for $\mathcal L_\beta$ vanishes. From $\mathcal J\ge2\sqrt{\delta n\mathsf X}$ and $\frac\delta n\le2$ we get $\frac{\delta-n}{\mathcal J}\le\frac1{2\sqrt{2\mathsf X}}$. With $\mathsf a\le1.5$,
\begin{equation}\label{eq:up4-Delta}
 .74\Delta-\frac{\mathsf a\Delta^2}{2Q\mathcal J}\ge\Bigl(.444-.27\,\frac{\delta-n}{\mathcal J}\Bigr)Q(\delta-n)\ge.30Q(\delta-n).
\end{equation}
By \eqref{eq:up4-h}, \eqref{eq:up4-loss} and \eqref{eq:up4-second} it suffices to show
\begin{equation}\label{eq:up4-11}
 \Bigl(\frac{1.326}Q-.74\Bigr)\mathsf M+\mathsf kn-\ell_0(\nu)-.74(\delta-n)+.30Q(\delta-n)+\mathsf GT(\mathsf x)>0 .
\end{equation}
Put
\[
 \sigma=.42+.40\mathsf x,\qquad\mathsf U=.5-.943Q+.474\mathsf x-.06\mathsf x^2 .
\]
By \eqref{eq:up4-M} and the tangent of the square,
\begin{align*}
 \Bigl(\frac{1.326}Q-.74\Bigr)\mathsf M&\ge\sigma\Bigl(\sqrt{3\delta}-\tfrac12\sqrt{3n}(1+\mathsf X)\Bigr)-\frac{3\sigma^2Q}{4(1.326-.74Q)}\\
 &\ge\sigma(\mathsf U-2.53\varepsilon)-(.92Q-.072)\sigma^2 .
\end{align*}
The last coefficient comes from the chord between $Q=.30$ and $Q=.46$. We also used $\sqrt{1+\mathsf x}\ge1+.474\mathsf x-.06\mathsf x^2$, $\sqrt{3\delta}=\sqrt{(1+\mathsf x)(1-1.5\varepsilon)}\ge\sqrt{1+\mathsf x}-1.12\varepsilon$ and $\sqrt{3n}\le1+1.5\varepsilon$. Moreover $\mathsf kn\ge\frac5{12}+1.625\varepsilon$ and $\ell_0(\nu)\le\ell_0(\mathsf x)$. The total coefficient of $\varepsilon$ is positive, since $1.625+1.5(.74-.30\cdot.46)>2.53\cdot.82$. So it suffices that
\begin{equation}\label{eq:up4-12}
 \sigma\mathsf U-(.92Q-.072)\sigma^2+\tfrac5{12}-\ell_0(\mathsf x)-\tfrac{.74}3\mathsf x+.10Q\mathsf x+\mathsf GT(\mathsf x)>0 .
\end{equation}

The product $\mathsf GT(\mathsf x)$ is convex in $Q$ on $[.30,.46]$. To see this let $\kappa=1+\mathsf x$ and $\mathsf R=1.326-\mathsf F_1$. The second derivative of $\mathsf GQ^\kappa$, multiplied by $Q^{2-\kappa}/\kappa$, is at least
\[
 .42(1-\mathsf x)+\mathsf x(.69\mathsf x-.726+.122)>0 ,
\]
because $\mathsf R>.69$, $Q\mathsf R'\ge-.363$ and $Q^2\mathsf R''/\kappa\ge.122$. Also $\mathsf GQ^\kappa$ is increasing, since $\kappa\mathsf R+Q\mathsf R'>0$. The remaining factor of $T(\mathsf x)$ that depends on $Q$ is positive, increasing and convex. So the product is convex.

We replace it by its tangent at $Q=.38$. The other terms in \eqref{eq:up4-12} are affine in $Q$. Hence it suffices to consider $Q=.30$ and $Q=.46$. Put
\begin{gather*}
 \mathsf G_*=.196+.670906\mathsf x-.10\mathsf x^2,\qquad\mathsf G_*'=.70-1.6526\mathsf x,\\
 c=(.25+.06\mathsf x)\Bigl(\frac{19}{22}\Bigr)^3,\qquad\mathsf H=(2+\mathsf x)T(\mathsf x)\big|_{Q=.38} .
\end{gather*}
The tangent multiplied by $2+\mathsf x$ is
\[
 \mathsf H\Bigl[\mathsf G_*+(Q-.38)\Bigl(\mathsf G_*'+\frac{1+\mathsf x}{.38(1-c)}\mathsf G_*\Bigr)\Bigr].
\]
We have $\mathsf H\ge.989-.114\mathsf x$. Indeed $\mathsf H(0)>.989$, and
\[
 \frac{\mathsf H'}{\mathsf H}=-\frac{.04}{1-.04\mathsf x}+\log\frac{19}{22}-\frac{\log(1-c)}3+\frac{(1+\mathsf x)c'}{3(1-c)}>-.115 ,
\]
since $\log\frac{19}{22}>-.1467$, $-\log(1-c)>.175$, $c'>.0386$ and $1-c<.84$. A tangent and a chord of the reciprocal give
\[
 3.13+.14\mathsf x\le\frac1{.38(1-c)}\le3.14+.16\mathsf x .
\]
We use the upper bound at $Q=.30$ and the lower bound at $Q=.46$. Let $\mathsf j$ be the chosen bound. The brackets remain positive. Multiplying \eqref{eq:up4-12} by $2+\mathsf x$ and using $\ell_0(\mathsf x)\le.505+.25\mathsf x$ we obtain the lower bound
\begin{multline*}
 (2+\mathsf x)\Bigl[\sigma\mathsf U-(.92Q-.072)\sigma^2+\tfrac5{12}-.505-\bigl(.25+\tfrac{.74}3\bigr)\mathsf x+.10Q\mathsf x\Bigr]\\
 +(.989-.114\mathsf x)\bigl[\mathsf G_*+(Q-.38)(\mathsf G_*'+(1+\mathsf x)\,\mathsf j\,\mathsf G_*)\bigr].
\end{multline*}
We expand and combine the negative terms of the orders four and five with the cubic term. At $Q=.30$ and $Q=.46$ this is at least
\begin{equation}\label{eq:up4-13}
 .022+.032\mathsf x-.307\mathsf x^2+.10\mathsf x^3\qquad\text{and}\qquad.051-.095\mathsf x-.163\mathsf x^2+.010\mathsf x^3 .
\end{equation}
For $\mathsf x\le.32$ both polynomials are concave, and they are positive at $0$ and $.32$. For $.32\le\mathsf x\le1$ we use $\ell_0(\mathsf x)\le.54+.14\mathsf x$. This adds $(-.035+.11\mathsf x)(2+\mathsf x)$ to both polynomials. The first one is then increasing, since its derivative has a negative discriminant. The second one is concave and positive at both ends. This proves \eqref{eq:up4-12}.

\emph{The second channel for $Q\le.30$.} We claim
\begin{equation}\label{eq:up4-14}
 \mathsf B\tau-[\mathsf k+.74(1-\mathsf X)]w-2(.06-\gamma_\beta)_+\ge\begin{cases}0,&0<Q\le.25,\\(.125+.725\mathsf x)\tau,&.25\le Q\le.30 .\end{cases}
\end{equation}
We use \eqref{eq:up4-M0} again. Now $N\le.334$. Since $1.56Q/(1.49-Q)^2<.34$ and $1.2Q+.34-1<0$, we can omit the terms with $\varepsilon$ in the bound for $-h_\alpha$. Put
\[
 G=g_0(1-w),\qquad\mathsf V=G+1.85Qw,\qquad\mathsf h=\tfrac23+\mathsf M_0+N\mathsf x-\mathsf V .
\]
Then $-h_\alpha\le\mathsf h$, and $\mathsf h\ge0$ because $1.85Q\le.555$. In \eqref{eq:up4-B} we now include the last term of \eqref{eq:up4-loss}. Its coefficient is $.884(1+\frac{.29}3)\cdot\frac{1.60}2<.776$. The number $1-\alpha^2-\alpha\mathcal L_\alpha$ is positive even for the largest loss, which occurs at $h_\alpha=-1.06$, since $\alpha\le\frac13$. As in \eqref{eq:up4-coef}, the first two terms in \eqref{eq:up4-14} divided by $\tau$ are at least
\begin{equation}\label{eq:up4-15}
 \mathsf B_0-\mathsf F(1-\tfrac12\mathsf yG)-.461\mathsf y\mathsf h-.776\mathsf y(\mathsf h-.54)_+ .
\end{equation}
For fixed $w$ the function $\mathsf F(1-\frac12\mathsf yG)$ is convex in $\mathsf x$. This follows from $-\frac12\log Q>.60$, $G<.253$ and $.60(1-\frac12G)>G$. So \eqref{eq:up4-15} is at least
\[
 \mathsf y\,C(w)+\mathsf x(1.326-\mathsf F_1)+\mathsf x\mathsf y(.177-1.237N),
\]
where
\[
 C(w)=.8006-\mathsf F_0(1-\tfrac12G)-.461\mathsf M_0+.461\mathsf V-.776(.127+\mathsf M_0-\mathsf V)_+ .
\]
Here $.8006$ is a lower bound for $1.108-.461\cdot\frac23$. The function $C$ is concave in $w$.

Let $Q\le.25$. The terms with $\mathsf x$ are at least $.67\mathsf x$. We show $C(0)>0$ and $C(1)>.16$. Put $t=\sqrt Q\le\frac12$. Then
\[
 \mathsf M_0\le\tfrac13-.906t+.617t^2,\qquad\mathsf F_0=1.99t-1.365t^3,\qquad g_0\ge.67t^2 .
\]
At $w=0$ we omit $\frac12\mathsf F_0G$. We get the following lower bounds for $C-1.365t^3$, according to whether the last positive part is zero or not.
\[
\begin{array}{c|ll}
 w&\text{zero}&\text{positive}\\\hline
 0&.646-1.573t+.024t^2&.289-.870t+.064t^2\\
 1&.646-1.573t+.568t^2&.289-.870t+1.52t^2
\end{array}
\]
At $w=0$ the first polynomial plus $1.365t^3$ decreases up to $t=\frac12$ and is positive there. The second plus $1.365t^3$ is positive by the tangent of the cubic term at $.45$. At $w=1$ we use the same tangent for the first polynomial and omit the cubic term in the second. The resulting quadratic polynomials exceed $.16$ on $[0,\frac12]$.

So the first two terms in \eqref{eq:up4-14} are at least $.16w\tau\ge.16w^2/t$. This covers the third one. Indeed $\mathcal J\ge\sqrt{\delta n}(e^{-1/2}+\mathsf X)$, and so $\mathcal J+(1-\mathsf X)n-.12>.41$. Therefore
\[
 2(.06-\gamma_\beta)_+\le\bigl((1-\mathsf X)w-.41\bigr)_+\le\frac{(1-\mathsf X)^2w^2}{4\cdot.41}\le\frac{.16w^2}t .
\]
In the last step we used $t(1-1.77t^2)^2<.22$. The maximum is at $t=1/\sqrt{8.85}$.

Let $.25\le Q\le.30$. Then $N\le.097$, $1.326-\mathsf F_1>.85$, $\mathsf M_0\le.035$ and $\mathsf V\ge g_0\ge.2016$. So the last positive part in $C$ vanishes. We have $.824<\mathsf F_0\le.8244+.967(Q-.25)$ and $g_0\ge.2016+.96(Q-.25)$, and hence
\[
 C(0)\ge.8006-\mathsf F_0-.017+.873g_0>.125,\qquad C(1)\ge.8006-\mathsf F_0-.017+.852Q>.16 .
\]
It follows that \eqref{eq:up4-15} is at least $.125+.725\mathsf x+.035\mathsf yw$. The last term has to cover $2(.06-\gamma_\beta)_+$. Since $3\sqrt{\delta n}\ge\sqrt{1+\mathsf x}$,
\[
 .12-2\gamma_\beta\le.12-\tfrac23\sqrt{(1+\mathsf x)\mathsf X}+(1-\mathsf X)(w-\tfrac13),\qquad2\gamma_\beta\ge\tfrac23\bigl(\sqrt{(1+\mathsf x)\mathsf X}-1+\mathsf X\bigr).
\]
We have $\mathsf X\ge.4425$. If $\mathsf x\ge.25$, then $2\gamma_\beta>.12$. Let $\mathsf x<.25$. At $w=.90$ the right side of the first inequality is negative. At $w=1$ it is at most $.049-.19\mathsf x$. It is affine in $w$, so its positive part is at most $(.049-.19\mathsf x)w$ and vanishes for $w\le.90$. For $w\ge.90$ we have $\tau\ge.90/\sqrt{.30}$, and $.035\mathsf yw\tau$ is larger. This proves \eqref{eq:up4-14}.

\emph{The inequality for $Q\le.30$.} The left side of \eqref{eq:up4-Delta} is nonnegative, since $\mathcal J\ge e^{-1/2}\sqrt{\delta n}$ and $\frac{\delta-n}{\sqrt{\delta n}}\le\frac1{\sqrt2}$. For $Q\ge.25$ it is at least $.27Q(\delta-n)$. We use the same tangent for $\mathsf M$ as before, with other values of $\sigma$.

For $Q\le.25$ we take $\sigma=1.1$. Here $\frac{3Q}{4(1.326-.74Q)}<.165$. The terms with $\varepsilon$ have the right sign, because $\ell_0(\mathsf x)-\ell_0(\nu)\ge.42\zeta\varepsilon$ and $1.625+.74(1+\zeta)+.42\zeta>1.1\cdot2.53$. By \eqref{eq:up4-14} it suffices that
\[
 1.1(.26425+.474\mathsf x-.06\mathsf x^2)-.165(1.1)^2+\tfrac5{12}-\tfrac{.74}3\mathsf x-\ell_0(\mathsf x)>0 .
\]
On $[0,.32]$ and on $[.32,1]$ we use the two upper bounds for $\ell_0$. The differences are concave and positive at the ends.

For $.25\le Q\le.30$ we take $\sigma=.60+.65\mathsf x$. Here $\frac{3Q}{4(1.326-.74Q)}\le.68Q$, and $1.625+(.74-.27\cdot.30)(1+\zeta)+.42\zeta>2.53\sigma$. Moreover
\[
 \tau\ge(.35-.30\mathsf x)\Bigl(\frac Q{.30}\Bigr)^2 .
\]
To prove this we take $T_0$ with $\mathsf x$ in place of $\nu$, which is possible because $Q<.44$ and $\nu\le\mathsf x$. At $Q=.30$ it is at least $.353e^{-.884\mathsf x}$, since $1-.04\mathsf x\ge.96$, $\log\frac{.30}{.44}>-.384$ and $\log(1+\frac{\mathsf x}2)\le\frac{\mathsf x}2$. Then we use $e^{-.884\mathsf x}\ge1-.884\mathsf x+.26\mathsf x^2$. By \eqref{eq:up4-14} it suffices that
\[
 \sigma\mathsf U-.68Q\sigma^2+\tfrac5{12}-\ell_0(\mathsf x)-\tfrac{.74}3\mathsf x+.09Q\mathsf x+(.125+.725\mathsf x)(.35-.30\mathsf x)\Bigl(\frac Q{.30}\Bigr)^2>0 .
\]
The left side decreases in $Q$. Indeed the derivative of the last term is at most $2(.125+.725\mathsf x)(.35-.30\mathsf x)/.30<.66$, and $.943\sigma+.68\sigma^2-.09\mathsf x>.80$. At $Q=.30$ the left side is
\[
 .10057+.509645\mathsf x-.03159\mathsf x^2-.039\mathsf x^3+\tfrac5{12}-\ell_0(\mathsf x)-\tfrac{.74}3\mathsf x .
\]
Again the two upper bounds for $\ell_0$ on $[0,.32]$ and $[.32,1]$ give concave functions that are positive at the ends. This proves \eqref{eq:up4-goal} in case (iv). Proposition~\ref{prop:upper} follows from Proposition~\ref{prop:test1} in all four cases.\qed
\section{The region \texorpdfstring{$\frac23\le\beta\le.87$}{2/3 <= beta <= .87}: common estimates}\label{app:coupled}

In this appendix and the next two we prove the following statement.

\begin{proposition}\label{prop:coupled}
Let $0<\alpha<\beta$ and $\alpha+\beta<1$. Suppose that $\frac23\le\beta\le.85$, or that $.85\le\beta\le.87$ and $\alpha\ge.118$. Then $(\alpha,\beta)$ is nondegenerate.
\end{proposition}

We use the second test, Proposition~\ref{prop:test2}. The average over the past is kept in the quadratic form together with the long average. Every pair of exponents gets one weight and one choice of the constants $v,s_0,l,\sigma$. This appendix describes the weights and contains the estimates that are common to all parts. The parts are treated in Appendices~\ref{app:coupled1} and~\ref{app:coupled2}.

\subsection{The weights}\label{subsec:coupled-weights}

We use the following abbreviations.
\begin{equation}\label{eq:cp-not}
\begin{gathered}
 c=\frac{c_\beta}\beta=\frac1\beta-\beta,\qquad t=1-c,\qquad\varpi=\frac\beta\alpha,\qquad\mathsf a=\frac{\Gamma_\beta}\beta,\qquad\bar\delta=1-\delta,\qquad z=c\delta,\\
 \nu=z-\bar\delta=\beta n-(1+c)\alpha,\qquad\bar\delta+z=1-\delta t,\qquad-\varpi\nu=1-\beta n(\varpi-1).
\end{gathered}
\end{equation}
Since $\alpha<n$ and $\beta\ge\frac23$ we have $\varpi>2$ and $\delta>\frac13$. Let $F>1$ be a constant. Put $q_c=F^{-\varpi}$ and
\begin{equation}\label{eq:cp-weight}
 f=\min\bigl(1,FQ^{1/\varpi}\bigr),\qquad Q_*=\begin{cases}q_ce^{-\varpi(1-f)},&Q<q_c,\\Q,&Q\ge q_c.\end{cases}
\end{equation}
So $f<1$ exactly for $Q<q_c$. The function $Q_*$ is continuous, $Q_*\ge Q$, it lies between $q_ce^{-\varpi}$ and $1$, and $(\log Q_*)^{\cdot}=f(n-w)$. Let $\chi$ be a bounded function that is continuous and piecewise affine in $\log P$ with bounded slopes. It is zero unless the contrary is said. We use
\[
 \widetilde Q=Q_*e^{\chi(P)},\qquad\rho=\frac Q{\widetilde Q},\qquad\kappa=\frac12\,\frac{d}{dx}\chi(P),\qquad d=\delta-\sigma,\qquad\Theta=1+\delta-2\sigma
\]
with $0<\sigma\le\frac12$ and $\sigma<\delta$. At a corner of $\chi$ either slope may be used, because $\dot P=0$ almost everywhere on a level set of $P$. The logarithmic derivative of $W=s^{-2d}/\widetilde Q$ is $\omega=-2d-f(n-w)-2\kappa$. So the shifts \eqref{eq:shifts} are
\begin{equation}\label{eq:cp-shifts}
 \gamma_\beta=\sigma+\tfrac12(1-f)(n-w)-\kappa,\qquad-2\gamma_\alpha=\Theta-g-fw-(1-f)n+2\kappa .
\end{equation}
In each part we check that they stay in a fixed compact subset of $(-1,1)$. Since $0<d<m$, the weight is then admissible. In these appendices we write $\gamma=\gamma_\beta$ and $h=(-2\gamma_\alpha)_+$. Let $\mathcal L_\alpha$ be a loss and put
\[
 \eta=\frac{c_\alpha-\alpha\mathcal L_\alpha}{\Gamma_\alpha},\qquad S=\eta P-\frac{fw}2 .
\]
Since $\mathsf aK_\beta/\Gamma_\beta=-[t+(\delta-\gamma)H_\beta(\gamma)]$, the condition \eqref{eq:test2} is
\begin{equation}\label{eq:cp-main}
 \mathsf a\Bigl[d+\frac{nf}2+S+\kappa\Bigr]-Q\bigl[t+(\delta-\gamma)H_\beta(\gamma)\bigr]>\widetilde Q\,\mathcal C(\rho).
\end{equation}
For $\mathcal C(\rho)$ we take \eqref{eq:rankone} or \eqref{eq:halfshift}. For the rank-one choice $d=\delta t\bar\delta/(1-\delta t)$.

\begin{lemma}\label{lem:cp-cost}
Let $\chi=0$. Then
\begin{equation}\label{eq:cp-gap}
 0\le Q_*-Q\le\frac{q_c}{3\varpi}.
\end{equation}
For the rank-one choice,
\begin{equation}\label{eq:cp-cost}
 \widetilde Q\,\mathcal C(\rho)\le L\min\Bigl\{\frac13,\frac{1-f}2\Bigr\},\qquad L=\frac{(1-\delta t)^2q_c}{4\varpi(-\nu)} .
\end{equation}
For the half shift, $\widetilde Q\,\mathcal C(\rho)\le Q\,\mathcal C(1)+(Q_*-Q)\,\mathcal C(0)$. If $\chi\ne0$, then
\begin{equation}\label{eq:cp-split}
 \widetilde Q(1-\rho)^2\le2e^\chi\frac{(Q_*-Q)^2}{Q_*}+\frac{2Q^2}{Q_*}(2\ch\chi-2),
\end{equation}
and for $Q\ge q_c$ the left side is equal to $Q(2\ch\chi-2)$.
\end{lemma}

\begin{proof}
For $Q\ge q_c$ everything is clear except for the statements with $\chi$. Let $Q<q_c$, $y_0=1-f$ and $y=\varpi y_0$. Then $Q=q_cf^\varpi$. We have
\[
 \frac{\varpi(Q_*-Q)}{q_c}=\varpi\bigl[e^{-\varpi y_0}-(1-y_0)^\varpi\bigr].
\]
As a function of $y_0\in[0,1]$ this vanishes at $0$ and has the derivative $-\varpi^2e^{-\varpi}<0$ at $1$. So it has an interior maximum. There $e^{-\varpi y_0}=(1-y_0)^{\varpi-1}$, and its value is $\varpi y_0e^{-\varpi y_0}$. We show $\varpi y_0\ge1.55$ at this point. For $0<r\le.775$ we have $-\log(1-r)\le r/(1-r/1.55)$, by differentiation and the values at the ends. If $y_0<1.55/\varpi$, then $-\log(1-y_0)/y_0<1/(1-1/\varpi)$, and equality would hold at the maximum. So the value is at most $1.55e^{-1.55}<\frac13$. This is \eqref{eq:cp-gap}.

The cost in \eqref{eq:cp-cost} divided by $L$ is $\varpi e^{-y}(1-\rho)^2=\varpi(Q_*-Q)(1-\rho)/q_c$. It is at most $\frac13$. It remains to bound it by $y_0/2$. This is clear for $y_0\ge\frac23$. For $y_0<\frac23$, differentiation and $(1-y_0)^{2/3}\le1-\frac23y_0$ give
\[
 -\log(1-y_0)-y_0\le\frac{y_0^2}{2(1-y_0)^{2/3}} .
\]
Since $1-e^{-r}\le r/(1+r/2)$ for $r=-\log\rho$, we get
\[
 \varpi e^{-y}(1-\rho)^2\le\frac{y_0\,y^3e^{-y}}{\bigl[2(1-y_0)^{2/3}+\frac12yy_0\bigr]^2}.
\]
The function in the brackets is concave in $y_0$ for fixed $y$. So it is at least $\min(2,.96+\frac y3)$, and its square is at least $\min(4,1.28y)$. The numbers $27/(4e^3)$ and $4/(1.28e^2)$ are less than $\frac12$.

The functions \eqref{eq:halfshift} are convex in $\rho$. This gives the claim for the half shift. For \eqref{eq:cp-split} we square $\widetilde Q-Q=e^\chi(Q_*-Q)+Q(e^\chi-1)$ and divide by $\widetilde Q$.
\end{proof}

The ranges of the parts are as follows. In the first four rows $\chi=0$.
\begin{equation}\label{eq:cp-table}
\begin{array}{l|l|l|l}
 \beta&\alpha&\text{choice}&F\\\hline
 [\frac23,.70]&\alpha\le\frac\beta5\ \mid\ \alpha\ge\frac\beta5&\text{half shift}\ \mid\ \text{rank one}&1.60\ \mid\ 1.28+.128(\varpi-2.5)_+\\
 {[.70,.75]}&\alpha\le.18\ \mid\ \alpha\ge.18&\text{half shift}\ \mid\ \text{rank one}&1.60\ \mid\ 1.30\\
 {[.75,.80]}&\alpha\le.14\ \mid\ \alpha\ge.14&\text{half shift}\ \mid\ \text{rank one}&1.60\ \mid\ 1.30\\
 {[.80,.85]}&\alpha\ge.13&\text{rank one}&1.30\\
 {[.80,.82]}&\alpha\le.13&\text{half shift}&1.30\\
 {[.82,.85]}&.09\le\alpha\le.13&\text{both}&1.55\\
 {[.82,.85]}&\alpha\le.09&\text{half shift}&1.55\\
 {[.85,.87]}&\alpha\ge.118&\text{rank one}&1.40
\end{array}
\end{equation}
The half shift is good when $|\nu|$ is small or $\nu>0$. The rank-one choice costs nothing for $\rho=1$, but it needs $\nu<0$ and it degenerates as $\nu\to0$.

\subsection{Slopes and heights}

The bounds of Section~\ref{sec:bounds} are used in the following form. By \eqref{eq:jensen} and \eqref{eq:crossing},
\begin{equation}\label{eq:cp-jensen}
 P\ge w\Bigl(\frac Qu\Bigr)^{1/\varpi}\ge wQ^{1/\varpi},\qquad P\le2^{-\alpha},\qquad P\le w(2w)^{-\alpha} .
\end{equation}
The last bound is $w\ge P(2P)^{\alpha/m}$ solved for $P$. By \eqref{eq:tiltb2} and \eqref{eq:tiltb3},
\begin{equation}\label{eq:cp-tilt}
\begin{gathered}
 M\le4,\qquad M\le1+PM^\alpha+QM^\beta,\\
 M\le1+PM^\alpha+R(1+PM^\alpha-2\ell),\qquad1\ge R\ge\frac Q{M^n-Q}.
\end{gathered}
\end{equation}
For the last bound we note that $I=R/(1+R)\ge QM^{-n}$.

\begin{lemma}\label{lem:cp-ceil}
We have
\[
\begin{array}{c|ccccc}
 \beta&[\frac23,.70]&[.70,.75]&[.75,.85]&[.82,.85]&[.82,.87]\\\hline
 Q<&.439&.434&.424&.4204&.423
\end{array}
\]
If $Q\le Z$ for all $s$, then $Q\le Z(w/n_0)^{n_0}e^{n_0-w}$ for $w\le n_0$, where $n_0$ is any number with $n_0\le n$. For $.80\le\beta\le.85$ also $M\le3.4$, $M^n<1.28$ and $M^\alpha<1.32$.
\end{lemma}

\begin{proof}
The ceilings follow from \eqref{eq:ceilings} at the ends of the intervals and the convexity of $Z_\mu$ in $\mu$. We use $t=2$ in the first two columns, $t=\frac65$ in the third and $t=\frac45$ in the last two. The second claim is \eqref{eq:logistic}. The function $n\mapsto n\log(w/n)+n-w$ decreases for $n\ge w$, since its derivative is $\log(w/n)$. So we may replace $n$ by a smaller number that is at least $w$. Finally $1+1.7^{.20}+.424(3.4)^{.85}<3.4$.
\end{proof}

\subsection{Gamma factors and the channel \texorpdfstring{$\beta$}{beta}}

\begin{lemma}\label{lem:cp-gamma}
The number $\mathsf a$ decreases in $\beta$, and
\[
\begin{array}{c|ccccc}
 \beta\le&.70&.75&.80&.82&.85\\\hline
 \mathsf a>&1.27&1.19&1.145&1.125&1.096
\end{array}
\]
For $.80\le\beta\le.85$ also $\mathsf a\ge1.096+.80(.85-\beta)$.
\end{lemma}

\begin{proof}
We have $-\partial_\beta\log\mathsf a=\frac1\beta+\psi(2-\beta)\ge\frac1\beta+\log(1.5-\beta)>0$. For $\beta\le.80$ put $r=\beta-\frac12$. From $\psi(\frac32)<.04$, $\psi'(\frac32)>.93$ and $-\psi''\ge.80$ on $(0,\frac32]$ we get
\[
 \log\frac{\Gamma_\beta}{\Gamma(\frac32)}\ge-.04r+.465r^2+\frac{.80}6r^3 .
\]
The bound for $\psi''$ follows from the first five terms of $2\sum(u+j)^{-3}$ at $u=\frac32$. We use $\Gamma(\frac32)>.8861$ and $e^y\ge1+y+\frac12y^2$. For $\beta=.82$ and $.85$ we use \eqref{eq:gamseries} in the form $\log\Gamma_\beta\ge-.578n+.82n^2-.41n^3$. On $[.80,.85]$ we have $-\partial_\beta\log\mathsf a>.73$.
\end{proof}

For the sum $H_\beta$ we use the following bounds. By \eqref{eq:H0} and $S_\beta\ge1.33$,
\begin{equation}\label{eq:cp-H0}
 H_\beta(0)\le\frac{2-\beta-n^2(1+(1+\beta)S)}\beta\qquad\text{for every }S\le S_\beta .
\end{equation}
Here $S_\beta\ge\sum_{i=1}^8\frac3{i(3i+1)}+\frac19>1.33$, since $n\le\frac13$. The right side with $S=1.33$ has the derivative $.33/\beta^2+.33-2.66\beta<0$. From \eqref{eq:Ji} at the two ends of each interval and the log-concavity of $J_i$ we get lower bounds for $J_i(\beta)$:
\begin{equation}\label{eq:cp-J}
\begin{array}{c|rrrrrrr}
 \beta&i=1&2&3&4&5&6&7\\\hline
 [\frac23,.70]&.405&.314&.269&.241&.222&.208&.197\\
 {[.70,.75]}&.343&.273&.237&.215&.198\\
 {[.75,.80]}&.28&.228&.201&.184&.17\\
 {[.80,.85]}&.213&.177&.159&.148&.140&.130\\
 {[.85,.87]}&.184&.154&.139&.130&.123&.117
\end{array}
\end{equation}
For $y>0$ we have $H_\beta(0)-H_\beta(y)=\sum_iJ_i(\beta)\frac y{i(i+y)}$, and every partial sum is a lower bound. The results are as follows. For $\beta\le.70$ we get $H_\beta(0)<1.464$ and $H_\beta(.47)<1.28$. For $.70\le\beta\le.75$ we get $H_\beta(0)<1.44$ and $H_\beta(.50)<1.28$. On $[.75,.80]$ the derivative of the right side of \eqref{eq:cp-H0} is at least $-1.30$, so $H_\beta(0)\le1.331+1.30(.80-\beta)$, and the partial sum at $.50$ exceeds $.131$. In particular
\begin{equation}\label{eq:cp-H}
 H_\beta(0)\le1.47,\qquad H_\beta(.50)\le\min\bigl(1.28,\,1.20+1.60(.80-\beta)\bigr)\qquad(\tfrac23\le\beta\le.80).
\end{equation}
On $[.80,.85]$ the same argument gives $H_\beta(0)\le1.262+1.50(.85-\beta)$. The function $H_\beta$ is decreasing and convex.

\subsection{The loss in the channel \texorpdfstring{$\alpha$}{alpha}}

\begin{lemma}\label{lem:cp-loss}
Let $0<\alpha\le\frac13$ and $-.43\le\gamma_\alpha\le.40$. Then
\begin{equation}\label{eq:cp-loss}
 \mathcal L_\alpha=.40+.97h+1.40(h-.54)_+,\qquad h=(-2\gamma_\alpha)_+,
\end{equation}
is a loss.
\end{lemma}

\begin{proof}
We use Lemma~\ref{lem:paired} with $r=3$ and
\[
 f=(.77,.49,\tfrac13),\qquad\theta=(.33,.42,.28),\qquad\xi=\tfrac12,\qquad\eta_i=if_i-\theta_i=(.44,.56,.72).
\]
We have $f_i\le J_i(\alpha)$, since $J_i$ is log-concave and equal to $1,\frac12,\frac13$ at $0$ and to $\frac79,\frac{40}{81},\frac{91}{243}$ at $\frac13$. Write $y=\gamma_\alpha$. Here $\tau=0$, so the coefficients of $ab_i$ are $2\theta_i(\frac{i-1}2+y)$ and those of $b_i$ are $-2\eta_i$. We complete the squares in $b_1,b_2,b_3$ and then in $a$. The result is
\begin{gather*}
 \Lambda=\sum_i\frac{\eta_i}{i+y}+\frac{X^2}E,\qquad X=\frac12\Bigl(\frac12-(1-y)D_f\Bigr),\qquad D_f=\sum_i\frac{\theta_i}{i+y},\\
 E=\frac{1-y}2-\sum_ip_i,\qquad p_i=\frac{\theta_i^2(\frac{i-1}2+y)^2}{\eta_i(i+y)} .
\end{gather*}
Since $\sum(if_i-\theta_i)/(i+y)=\sum f_i-y\sum f_i/(i+y)-D_f$, the loss \eqref{eq:pairedloss} is
\[
 1-D_f+\frac{X^2}E-yH_\alpha(y).
\]
At five values of $y$ we have the following bounds.
\[
\begin{array}{c|c|ccc|c|c|c}
 y&D_f&p_1\le&p_2\le&p_3\le&E>&|X|<&1-D_f+X^2/E<\\\hline
 -.43&[.95,.97]&.081&.001&.014&.60&.45&.39\\
 -.40&[.920,.921]&.0661&.0020&.0151&.6168&.395&.334\\
 -.27&[.797,.798]&.0248&.0097&.0213&.5792&.257&.318\\
 0&[.633,.634]&0&.0394&.0363&.4243&.067&.378\\
 .40&[.493,.494]&.0283&.1064&.0628&.1025&.103&.611
\end{array}
\]
By \eqref{eq:H1}, $H_\alpha(0)<1.69$ and $H_\alpha(0)-J_1(\alpha)\ge.50$. For $y<0$ we use \eqref{eq:Hgamma} with $J_1\le1$, so $H_\alpha(y)<\frac1{1+y}+\frac{.69}{1+y/2}$. This gives $2.64$, $2.54$ and $2.17$ at the negative values. At $y=.40$ we have $H_\alpha(y)\ge\frac{.77}{1.4}+\frac{.50}{1.2}>.90$. So the loss is at most \eqref{eq:cp-loss} at the five values. The loss is convex in $y$ by Lemma~\ref{lem:paired}, and the quadratic form is affine in $y$ and positive definite at the five values. The right side of \eqref{eq:cp-loss} is affine between them.
\end{proof}

With Lemma~\ref{lem:gammas} we therefore have
\begin{equation}\label{eq:cp-eta}
 \eta\ge(1+.29\alpha)\bigl(1-\alpha^2-\alpha[.40+.97h+1.40(h-.54)_+]\bigr),
\end{equation}
and $.29$ may be replaced by $.36$ for $\alpha\le.15$. The right side decreases in $h$.
\section{The second test for \texorpdfstring{$\frac23\le\beta\le.85$}{2/3 <= beta <= .85}}\label{app:coupled1}

We prove \eqref{eq:cp-main} for the first four rows of \eqref{eq:cp-table}. Here $\chi=0$, so $\kappa=0$ and $\widetilde Q=Q_*$. The notation is that of Appendix~\ref{app:coupled}.

\subsection{The half shift for \texorpdfstring{$\beta\le.80$}{beta <= .80}}

Let $\alpha\le\beta/5$, $\alpha\le.18$ or $\alpha\le.14$ for $\beta$ in $[\frac23,.70]$, $[.70,.75]$ or $[.75,.80]$, respectively. We take $F=1.60$ and
\[
 \sigma=\frac12,\quad d=\delta-\frac12,\quad V=.16-.20\alpha,\quad v=\frac{V\bar\delta}{\bar\delta+z},\quad l=\frac{Vz}{\bar\delta+z},\quad s_0=\frac{2\bar\delta z}{\bar\delta+z}.
\]
The two numerators in \eqref{eq:halfshift} have the sum $-(V+\rho\nu)$. We subtract this sum times $v/V$ and $l/V$, respectively. The remainders are opposite to each other and have the modulus $s_0(1-\rho)$. Hence
\begin{equation}\label{eq:c2-C}
 \mathcal C(\rho)=\frac{(V+\rho\nu)^2+4\bar\delta z(1-\rho)^2}{2V}.
\end{equation}
We have $.124\le V\le.16$ and $\bar\delta+z\le1$, so $\mathcal C(0)\le.08+\frac1{.248}<4.12$. On the rectangle $\frac23\le\beta\le.80$, $0\le\alpha\le.18$ we have $-.108\le\nu\le\frac29-1.45\alpha$. So $V+\nu>0$. Inserting the upper bound for $\nu$ we get a convex function of $\alpha$, and the values at the ends give $\mathcal C(1)\le.46-2\alpha$.

\emph{Common bounds.} The shifts are
\[
 \gamma=\tfrac12+\tfrac12(1-f)(n-w),\qquad-2\gamma_\alpha=\delta-g-fw-(1-f)n .
\]
We have $\varpi\ge\frac{35}9$, $.02\le d\le.30$, $.10\le\gamma\le\frac23$ and $|\gamma_\alpha|\le.40$. For the last bound we note that $2\gamma_\alpha\le1-\delta+n\le.80$, because $u\ge w$. Moreover $\mathsf a\ge1.145$. Put $L=\min(1.28,1.20+1.60(.80-\beta))$. By \eqref{eq:cp-H}, $\delta-\gamma\le d+.40(1-f)$, and the convexity and monotonicity of $H_\beta$,
\[
 (\delta-\gamma)H_\beta(\gamma)\le dL+.67(1-f).
\]
Since $h\le\delta\le.80-\alpha$, the loss \eqref{eq:cp-loss} is at most $1.54-2.37\alpha$. So $\eta\ge(1+.29\alpha)(1-1.54\alpha+1.37\alpha^2)>.80$. Since $P\ge wQ^{1/\varpi}\ge fw/1.60$, we get $S\ge0$. Put $Y=t+Ld+\mathcal C(1)$. By Lemma~\ref{lem:cp-cost}, \eqref{eq:cp-main} follows from
\begin{equation}\label{eq:c2-main}
 1.145\Bigl[d+\frac{nf}2+S\Bigr]>Q\bigl[Y+.67(1-f)\bigr]+4.12(Q_*-Q).
\end{equation}

\emph{The range $Q\le q_c$.} Here $Q=q_cf^\varpi$, $q_c<.162$, and $4.12(Q_*-Q)\le4.12q_c/(3\varpi)<.0573$. Moreover $Y\le1.01+1.28d-2\alpha\le1.394$. For $f\le.25$ the right side of \eqref{eq:c2-main} is at most the convex function
\[
 .162\bigl[2.064f^{35/9}+4.12e^{-(35/9)(1-f)}\bigr].
\]
At $0$ and $.25$ it is less than $.015$ and $.039$. The left side is at least $1.145(.02)$ and $1.145(.02+.20/8)$ there. For $.25\le f\le1$ the right side is at most
\[
 .162f^{35/9}\bigl[1.01+1.28d-2\alpha+.67(1-f)\bigr]+.0573 .
\]
This is convex, since $\frac{26}9(1.01-2\alpha)>2(.67)$. At $f=.25$ it is less than $.059$, while $d+n/8\ge.0575$ in each of the three ranges. At $f=1$ we write $d+\frac n2=\frac\beta2-\alpha\ge\frac13-\alpha$ and $d\le\frac\beta2-\alpha-.10$. The difference of the two sides is at least
\[
 (1.145-.162\cdot1.28)\bigl(\tfrac13-\alpha\bigr)-.162(.882-2\alpha)-.0573>0 .
\]

\emph{The range $Q\ge q_c$.} Here $f=1$ and $Q_*=Q$. We need
\begin{equation}\label{eq:c2-upper}
 1.145\Bigl(\frac\beta2-\alpha+S\Bigr)>QY .
\end{equation}
We first show $Q\le.409(.90+w)$. For $w\le.20$ we use Lemma~\ref{lem:cp-ceil} with $n_0=.30,.25,.20$ in the three ranges. The resulting functions are concave in $w\le n_0$. Their tangents at $n_0/2$ are $C(1-\frac{n_0}2+w)$ with $C\le.415,.415,.409$. These lines are below $.409(.90+w)$ at $w=0$ and $w=.20$. For $w\ge.20$ the ceiling suffices.

Let $q_0=.3681$. For $Q\ge q_0$ we claim
\begin{equation}\label{eq:c2-S}
 S\ge(.50-2.15\alpha)w .
\end{equation}
By \eqref{eq:tiltb3} and $M\le4$ we have $g\ge Q\ell/(4^{1/3}-Q)\ge.30(1-w)$. So $h\le.50-\alpha$, and the loss is at most $.885-.97\alpha$. Hence $\eta\ge(1+.29\alpha)(1-.885\alpha-.03\alpha^2)\ge1-.65\alpha$. Moreover $Q^{\alpha/\beta}\ge1-1.50\alpha$, since $\log.3681>-1$. This proves \eqref{eq:c2-S}.

For $Q\le q_0$ we use $S\ge0$ and test \eqref{eq:c2-upper} at $Q=q_0$. For $Q\ge q_0$ we use \eqref{eq:c2-S} with $w\ge Q/.409-.90$. The difference is affine in $Q$, so we test it at the ceiling. We take $q_{\max}=.439$ for $\beta\le.75$ and $q_{\max}=.424$ for $\beta\ge.75$. Then $w\ge.173$ and $w\ge.136$ at the ceiling. At the test values we may increase $\beta$ to $.75$ or $.80$ for fixed $\alpha$. Indeed $0<1+\nu/V\le2.40$, so on both intervals
\[
 \partial_\beta Y=1+\beta^{-2}+L+dL'+\Bigl(1+\frac\nu V\Bigr)\bigl[1-2\beta+(1+\beta^{-2})\alpha\bigr]\ge2.5625+1.20-.48-1.44>1.84,
\]
and $1.84q_0>1.145/2$. By \eqref{eq:c2-C}, $Y$ is convex in $\alpha$. So we need only the ends of the intervals for $\alpha$:
\[
\begin{array}{cc|cc}
 \beta&q_{\max}&Y\ (\alpha=0)&Y\ (\alpha\text{ maximal})\\\hline
 .75&.439&\le1.115&\le.510\quad(\alpha=.18)\\
 .80&.424&\le1.230&\le.773\quad(\alpha=.14)
\end{array}
\]
Each value satisfies $q_0Y<1.145(\frac\beta2-\alpha)$ and $q_{\max}Y<1.145[\frac\beta2-\alpha+(.50-2.15\alpha)w]$ with $w=.173$ or $.136$. The closest case is the last one, $.424\cdot.773<.3278<1.145(.26+.136\cdot.199)$.

\subsection{The coefficient of the cost for the rank-one choice}

In the remaining parts we use the rank-one choice. We bound $L$ from \eqref{eq:cp-cost}. Let first $\beta\le.70$ and $\alpha\ge\beta/5$. Then $2<\varpi\le5$ and $F=1.28+.128(\varpi-2.5)_+$. We have $-\varpi\nu\ge\frac{11-2\varpi}9$, $t\ge\frac16$ and $\delta\ge\frac23(1-\frac1\varpi)$. So
\[
 L\le\mathsf R(\varpi)=\frac{(8+1/\varpi)^2}{36(11-2\varpi)F^\varpi}.
\]
For $2\le\varpi\le2.5$ this function is log-convex, and its values at the ends are less than $.182$. For $2.5<\varpi\le3.4$ its logarithmic derivative is negative, because $\frac2{11-2\varpi}\le\frac2{4.2}<\log1.28+.25\le\log F+\varpi F'/F$. On $[3.4,5]$ the second derivative of $\log\mathsf R$ is at least $\frac4{4.2^2}-\frac{2(.128)}{1.28}>0$, and $\mathsf R(5)=8.2^2/(36\cdot1.60^5)<.182$. Hence
\begin{equation}\label{eq:c3-L1}
 L<.182\qquad(\tfrac23\le\beta\le.70,\ \alpha\ge\beta/5).
\end{equation}
For the other three rows $F=1.30$, and $\varpi q_c\le1/(e\log1.30)<1.407$. In each row let $U$ be a bound for $\frac14(1-\delta t)^2$ and $V'$ one for $q_c/\alpha$, let $\beta_0$ be the left end of the interval for $\beta$, and let $H'\le-\nu$. Then $\frac L3\le UV'\alpha^2/(3\beta_0H')$.
\[
\begin{array}{c|c|c|c|c}
 \beta&U&V'&H'&\text{bounds for }L/3\text{ at the two ends of }\alpha\\\hline
 [.70,.75]&.20&2.01&\frac{19}{12}\alpha-\frac3{16}&.064,\ .060\quad(\alpha=.18,.30)\\
 {[.75,.80]}&.16&1.88&.034+1.45(\alpha-.14)&.078,\ .044\quad(\alpha=.14,.25)\\
 {[.80,.85]}&.113&1.77&.0285+1.32(\alpha-.13)&.050,\ .028\quad(\alpha=.13,.20)
\end{array}
\]
Here $1-\delta t\le.892,\frac{19}{24},.67$. In the first row $-\nu$ decreases in $\beta$ for fixed $\alpha$. In the other two rows it increases in $\beta$ at the smallest $\alpha$, and $1+c\ge1.45$ and $1.32$. The ratio $\alpha^2/H'$ is convex in $\alpha$. In particular $\nu<0$ in all four rows, so the rank-one choice is possible.

\subsection{The rank-one choice for \texorpdfstring{$\beta\le.70$}{beta <= .70}}

Let $\alpha\ge\beta/5$. We have $\frac16\le t<.272$, $\mathsf a>1.27$ and $Q<.439$. Moreover $\frac13\le\delta\le.56$, $\delta\bar\delta\ge\frac29$ and $1-\delta t\le\frac{17}{18}$, so
\[
 d=\frac{\delta\bar\delta t}{1-\delta t}\ge.235t .
\]
We also have $\sigma\ge.294$ and $\Theta\le.747$. Indeed for $\delta\le.40$ we use $\frac z{\bar\delta}\ge\frac{\delta(3+\delta)}{2(1+\delta)}$, which follows from $\beta<\frac{1+\delta}2$. This is at least $(\delta+.253)/(1.747-\delta)$. For $\delta\ge.40$ we use $c\ge\frac{51}{70}$, and the resulting bound for $\Theta$ decreases in $\delta$.

\emph{The shifts.} We have $-2\gamma_\alpha\le\Theta$ and $2\gamma_\alpha\le1-\alpha-2d$. With $\alpha\ge\frac2{15}$ and $d\ge.235/6$ this gives $|\gamma_\alpha|\le.40$. Also $-.06\le\gamma\le\frac23$. Since $J_1(\beta)\le\frac49$ and $H_\beta(0)<1.464$, $H_\beta(\gamma)<1.54$.

\emph{The channel $\alpha$.} By \eqref{eq:cp-tilt}, $g\ge Q\ell4^{-n}\ge.629Q\ell$. Since $f\ge.629Q$, we have $g+fw\ge.629Q$. With $\Theta\le.747$ and $n\ge.30$ we get
\[
 h\le.447+.30FQ^{1/\varpi}-.629Q .
\]
For $2\le\varpi\le5$ we claim
\[
 h\le.529+.073(\varpi-2),\qquad\mathcal L_\alpha\le.574+.17\varpi .
\]
We take the tangent of $Q^{1/\varpi}$ at $Q=.15$. Its slope times $.30F$ is at most $\frac{.48}{.15\,e\log(1/.15)}<.629$. By concavity in $\varpi$ and the tangent at $3$, $.15^{1/\varpi}\le.20+.112\varpi$. So $h\le.447+.30F(1-\frac1\varpi)(.20+.112\varpi)$. At $\varpi=2$ this is less than $.529$, and its derivative up to $2.5$ is less than $.073$. On $[2.5,5]$ it is convex, and at $5$ it is less than $.739$. This proves the first bound. The second follows from \eqref{eq:cp-loss} at $\varpi=2$ and $5$.

If $\varpi\le2.5$, then $\alpha\varpi=\beta\le1-\alpha$ gives
\[
 \eta\ge(1+.29\alpha)(.83-.404\alpha-\alpha^2)>.64=\tfrac12F .
\]
If $\varpi\ge2.5$, then $\alpha\le.70/\varpi\le.28$ and $1+.29(\mathcal L_\alpha+\alpha)\le1.50$. So
\[
 \eta\ge1-\alpha(\mathcal L_\alpha-.29+1.50\alpha)\ge.881-\frac{.1988}\varpi-\frac{.735}{\varpi^2}>.48+.064\varpi=\tfrac12F .
\]
The last inequality holds by concavity and the values at the ends. Hence $S\ge0$ in both cases.

\emph{Conclusion.} We have $\delta-\gamma\le d+.35(1-f)$ and $1.27-1.54Q>0$. Since $F\ge1.28$ and $\varpi\ge2$, $Q\le\min(.439,.611f^2)$. So the left side of \eqref{eq:cp-main} is at least
\[
 N_1=.298t+.19f-\min(.439,.611f^2)\bigl[1.363t+.55(1-f)\bigr],\qquad\tfrac16\le t\le.272 .
\]
For $f\le.10$ the cost is at most $\varpi L e^{-\varpi(1-f)}$, hence at most $.364e^{-2(1-f)}$. This convex function is less than $.0494$ and $.061$ at the ends. The function $N_1$ increases in $t$. At $t=\frac16$ it is concave in $f$, and it exceeds $.0496$ and $.064$ at the ends.

For $f\ge.10$ we use \eqref{eq:cp-cost} and \eqref{eq:c3-L1}. Up to $f=\frac13$, $N_1>.064>\frac13L$ by concavity. For $\frac13\le f\le.85$ we subtract $.095(1-f)$ and get the cubic polynomial
\[
 .298t-.095+.285f-.611f^2(1.363t+.55-.55f).
\]
It is affine in $t$, so we need only $t=.272$ and $t=\frac16$. These two polynomials are at least
\[
 -.0140+f(.285-.5626f+.336f^2),\qquad-.0454+f(.285-.4749f+.336f^2).
\]
In the first one the bracket is at least $.049$ and $f\ge\frac13$. The second polynomial increases in $f$, and it is positive at $f=\frac13$. For $f\ge.85$ we use $.439$ in place of $.611f^2$. The result is affine and increasing in $f$.

\subsection{The rank-one choice for \texorpdfstring{$.70\le\beta\le.75$}{.70 <= beta <= .75}}

Let $\alpha\ge.18$. Here $\mathsf a\ge1.19$ and $Q\le.434$. By \eqref{eq:cp-tilt}, $M\le3.4$, since $1+1.7^{.30}+.434(3.4)^{.75}<3.4$. So $g\ge3.4^{-.30}Q\ell\ge.68Q\ell$. Moreover $.27\le t\le\frac5{12}$, $.40\le\delta\le.57$, $\delta\bar\delta\ge.24$ and $1-\delta t\le.892$, so $d\ge.26t$.

We claim $\sigma\ge.32$ and $\Theta\le.77$. For $\delta\le.50$ we use again $\frac z{\bar\delta}\ge\frac{\delta(3+\delta)}{2(1+\delta)}$. This is increasing and gives $\sigma\ge\frac{17}{52}$. The second claim is $\frac z{\bar\delta}\ge\frac{\delta+.23}{1.77-\delta}$, and it follows from $2.85\delta-3.23\delta^2-\delta^3-.46>0$. For $\delta\ge.50$ we have $\sigma\ge\frac{7\delta}{12-5\delta}$, and $1+\delta-\frac{14\delta}{12-5\delta}$ decreases from a value less than $.77$.

Consequently $-.06<\gamma\le.65$ and $|\gamma_\alpha|\le.40$, where we use $2\gamma_\alpha\le1-\alpha-2d$. Moreover $H_\beta(\gamma)\le\frac{.405}{.94}+\frac{1.44-.405}{.97}<1.50$.

\emph{The channel $\alpha$.} We claim $\eta\ge.65$. Since $f\ge.68Q$ and $g\ge.68Q\ell$, we have $h\le(\Theta-n+nf-.68Q)_+$. For $\alpha\le.20$ we use $h\le.77$. In the other cases let $n\ge n_0$ and $\frac1\varpi\ge r$. Then $h\le.77-n_0+1.30n_0Q^r-.68Q$ where this is positive, and we maximize over $Q$:
\[
\begin{array}{c|cc|c}
 \alpha&n_0&r&h\le\\\hline
 [.20,.24]&.25&\frac4{15}&.65\\
 {[.24,.27]}&.25&.32&.62\\
 {[.27,.285]}&.27&.36&.592\\
 {[.285,.30]}&.285&.39&.57
\end{array}
\]
The right side of \eqref{eq:cp-eta} decreases in $\alpha$, and its value at the right end of each interval is at least $.65$. Hence $S\ge0$.

\emph{Conclusion.} We have $1.19-1.50Q>0$ and $\delta-\gamma\le d+.375(1-f)$. Put $r=\sqrt{Q/.434}$. The left side of \eqref{eq:cp-main} is at least
\[
 t(.3094-.60326r^2)+.595nf-.2442r^2(1-f).
\]
Put $l_0=.775+.46t$. Then $f\ge l_0r$ and $nl_0\ge.24$. Indeed $\frac1\varpi<\frac n\beta\le\frac12$, and the first claim follows from $1+\log1.30+\frac n\beta\log.434\ge l_0$. This expression is concave as a function of $t$, and so is $nl_0$ as a function of $\beta$. We check the ends $\beta=.70,.75$. So the left side is at least
\[
 t(.3094-.60326r^2)+.1428r-.2442r^2(1-l_0r).
\]
For $r\le\frac13$ we use $t\ge.27$ and omit the cubic term. The result exceeds $.064$ at both ends, and $\frac L3\le.064$. For $r\ge\frac13$ we subtract $.096(1-l_0r)$. The result is affine in $t$ apart from $l_0$, and as $l_0$ is affine in $t$ and occurs with the coefficient $.2442r^3+.096r$, it is affine in $t$. At $t=.27$ and $t=\frac5{12}$ it is at least
\[
 -.0125+r(.2291-.4071r+.2195r^2),\qquad.0329+r(.2356-.4956r+.2360r^2).
\]
The first bracket is at least $.040$, and $r\ge\frac13$. The second bracket is at least $-.025$. So both expressions are positive.

\subsection{The rank-one choice for \texorpdfstring{$.75\le\beta\le.80$}{.75 <= beta <= .80}}\label{subsec:c3c}

Let $\alpha\ge.14$ and put $\epsilon=.80-\beta$. Here $\mathsf a\ge1.145$, $Q\le.424$ and $M\le3.4$, so $M^n\le1.36$ and $R\ge Q/(1.36-Q)$. By the bounds in Appendix~\ref{app:coupled},
\[
 H_\beta(\gamma)\le1.20+1.30\epsilon+.262(.50-\gamma)_+\qquad(\gamma\ge0).
\]
We have $.36\le\sigma\le.50$ and $\Theta\le.80$. For $\delta\le.60$ we use $\frac z{\bar\delta}\ge\frac{\delta(3+\delta)}{2(1+\delta)}\ge\frac7{12}$. This is at least $\frac{\delta+.20}{1.80-\delta}$, because $-\delta^3-3.2\delta^2+3\delta-.4$ is concave and nonnegative at $.50$ and $.60$. For $\delta\ge.60$ we use $\sigma\ge\frac{.45\delta}{1-.55\delta}$. So $-.04<\gamma\le.625$, and $|\gamma_\alpha|\le.40$ since $2\gamma_\alpha\le2\sigma-\delta+n\le.75$.

\emph{The channel $\alpha$.} We have $f\ge\frac Q{1.36-Q}$, and hence $g+fw\ge\frac Q{1.36-Q}$. For $\alpha\le.22$ we use $h\le.80$, which gives the loss $1.54$. For $\alpha\ge.22$ we have $n\ge.22$ and $\frac1\varpi>\frac14$, hence $h\le(.80-.22+.286Q^{1/4}-.68Q)_+\le.69$, and the loss is at most $1.28$. In both cases $\eta\ge.65$ and $S\ge0$.

\emph{Bounds for $t$ and $d$.} We claim
\[
 .55-\tfrac83\epsilon\le t\le.55-2.5\epsilon,\qquad(.35-\epsilon)t\le d=\frac{t\delta\bar\delta}{1-\delta t}\le.20 .
\]
The bounds for $t$ are a chord and a tangent. The upper bound for $d$ is $t\delta(1.20-\delta)\le.55(.60)^2<.20$. For the lower bound we compare $\delta\bar\delta$ with $(.35-\epsilon)(1-\delta t)$ at the ends of $[.60-2\epsilon,.66]$. The difference is concave in $\delta$. At the left end we use $\delta\bar\delta\ge.24+.20\epsilon$ and $1-\delta t\le.67+2.70\epsilon$, and the difference is at least $.0055-.075\epsilon$. At the right end we use $1-\delta t\le.637+1.76\epsilon$, and it is at least $.00145+.021\epsilon$.

\emph{Conclusion.} We have $H_\beta(\sigma)\le1.24+1.30\epsilon$ and $H_\beta(\sigma-.40)\le\frac{1.396}{.96}<1.46$. By convexity $H_\beta(\gamma)\le(1.24+1.30\epsilon)f+1.46(1-f)$. We multiply by $\delta-\gamma\le d+.40(1-f)$ and get
\[
 (\delta-\gamma)H_\beta(\gamma)\le(1.24+1.30\epsilon)d+.64(1-f).
\]
Put $r=\sqrt{Q/.424}$. Then $f\ge(1-.50\epsilon)r$. Indeed $\frac1\varpi\le\frac n\beta\le\frac13$, and $\log1.30+\frac{.20+\epsilon}{.80-\epsilon}\log.424+.50\epsilon$ is concave in $\epsilon$ and positive at $0$ and $.05$. So the left side $N_3$ of \eqref{eq:cp-main} satisfies
\begin{align*}
 N_3&\ge1.145d-.424r^2\bigl[t+(1.24+1.30\epsilon)d\bigr]+.5725nf-.272r^2(1-f)\\
 &\ge1.145d(1-r^2)+\mathsf Br^2+.1145r(1-r)-.272r^2(1-r),
\end{align*}
where $\mathsf B=(.61924-.5512\epsilon)d-.424t+.1145+.364\epsilon$. Here $.5725n(1-.50\epsilon)\ge.1145+.50\epsilon$ was used. By the bounds for $d$ we have $1.145d\ge1.145(.30)\frac5{12}>.143$ and
\[
 \mathsf B\ge-.207266(.55-2.5\epsilon)-.81216(.55)\epsilon+.1145+.364\epsilon\ge.0005+.43\epsilon .
\]
Therefore
\[
 N_3\ge(1-r)(.143+.2575r-.272r^2)+(.0005+.43\epsilon)r^2\ge.128(1-r)+(.0005+.43\epsilon)r^2 .
\]
On the other hand \eqref{eq:cp-cost} with $\frac L3\le.078$ gives the bound $.117(1-f)\le.117(1-r)+.0585\epsilon r$ for the cost. The comparison is clear for $r\ge.14$. For $r\le.14$ we use $\epsilon\le.05$ and the excess $.011(1-r)$.

\subsection{The rank-one choice for \texorpdfstring{$.80\le\beta\le.85$}{.80 <= beta <= .85}}\label{subsec:c4}

Let $\alpha\ge.13$ and put $\epsilon=.85-\beta$. We have $-\nu\ge.0285+1.32(\alpha-.13)$, so $\sigma<.50$. Moreover
\begin{equation}\label{eq:c4-1}
 \sigma\ge.40,\quad\Theta\le.84,\quad.263-1.80\epsilon\le d\le.28,\quad.6735-2.50\epsilon\le t\le.674-2.38\epsilon .
\end{equation}
For fixed $\beta$ we have $\partial_\delta\sigma=c/(1-\delta t)^2>\frac12$. So the smallest $\sigma$ and the largest $\Theta$ occur at $\delta=2\beta-1$. There $\frac z{\bar\delta}=\frac{\delta(3+\delta)}{2(1+\delta)}$ increases from $.675$, and $\Theta=1+\delta-\frac{2\delta(3+\delta)}{2+5\delta+\delta^2}$ increases up to $\delta=.70$. The bounds for $t$ are a chord and a tangent. For the upper bound for $d$ we use $t\delta(1.28-\delta)\le.674(.64)^2<.28$. For the lower bound put $d_0=.263-1.80\epsilon$ and $t_0=.6735-2.50\epsilon$. The claim $d\ge d_0$ follows from $t_0\delta(1+d_0-\delta)-d_0\ge0$. This is concave in $\delta$. At $\delta=.70-2\epsilon$ it is at least $.0024+.15\epsilon$, and at $\delta=.72-\epsilon$ it is at least $.0003+.06\epsilon$.

The shifts satisfy $-.025\le\gamma\le.60$ and $-.42\le\gamma_\alpha\le.30$. We have
\begin{equation}\label{eq:c4-2}
 \mathsf a\ge1.096+.80\epsilon,\qquad H_\beta(\sigma)\le1.18+1.50\epsilon,\qquad H_\beta(-.025)\le1.40 .
\end{equation}
For the last bound we divide $1.262+1.50\epsilon$ by $.975$. For the second we subtract the first five terms at $.40$, which give more than $.085$. Since $h\le.84$, the loss is at most $1.64$ and $\eta\ge(1+.29\alpha)(1-\alpha^2-1.64\alpha)>.66$. So $S\ge0$. As before, convexity gives
\[
 (\delta-\gamma)H_\beta(\gamma)\le(1.18+1.50\epsilon)d+.66(1-f).
\]
The coefficient of $d$ in \eqref{eq:cp-main} is then positive, because $Q<.424$. So we may replace $d$ by $d_0$. Put
\[
 \mathsf Y=.98434-4.1095\epsilon-2.70\epsilon^2\ge t+(1.18+1.50\epsilon)d_0 .
\]

\emph{The range $Q\le q_c$.} From $4\le\varpi\le\frac{85}{13}$ we get $q_c<.351$ and $Q\le.351f^4$. Without the cost the difference in \eqref{eq:cp-main} is at least
\[
 1.096\Bigl[d_0+\frac{nf}2\Bigr]-.351f^4\bigl[\mathsf Y+.66(1-f)\bigr].
\]
This is concave in $f$, since $3\mathsf Y>1.32$. At $f=0$ it exceeds $.18$, and at $f=1$ it is at least $1.096(.338-1.30\epsilon)-.351\mathsf Y>.024$. The cost is at most $.075(1-f)$.

\emph{The range $Q\ge q_c$.} Here $f=\rho=1$, and there is no cost. It suffices to have
\begin{equation}\label{eq:c4-6}
 S+.18\epsilon\ge.90Q-.338\qquad(Q\ge.375).
\end{equation}
Indeed $(1.096+.80\epsilon)(.90Q-1.48\epsilon)-Q\mathsf Y>0$. As a polynomial in $\epsilon$ the left side has the constant term $.00206Q$, a linear coefficient above $.18$ and a quadratic coefficient of at least $-1.19$. For $Q\le.375$ we use $S\ge0$ and the same comparison at $.375$.

By Lemma~\ref{lem:cp-ceil} with $n_0=.15$, $Q\le.424(w/.15)^{.15}e^{.15-w}$ for $w\le.15$. Tangents at $.045$, $.068$ and $.075$ give
\begin{equation}\label{eq:c4-7}
 Q\le.394\bigl[1+\tfrac73(w-.045)\bigr],\qquad Q\le.3755+.494w,\qquad Q\le.412(1+w-.075),
\end{equation}
and these lines are above the ceiling for $w>.15$.

Let $Q\ge.375$. We use \eqref{eq:cp-tilt}, $\frac Pw\ge(\frac Qu)^{1/\varpi}$, $g+w=R+(1-R)w$ and $h\le(\Theta-g-w)_+$. Since $M\le3.4$ and $M^n<1.28$, we have $R>.414$ and $h<.426$. So
\begin{equation}\label{eq:c4-9}
 \eta\ge(1+.29\alpha)\bigl(1-\alpha^2-\alpha(.40+.97h)\bigr)>.843 .
\end{equation}
If $P\ge1.13w$, then $S>.445w$, and \eqref{eq:c4-6} follows from the second line of \eqref{eq:c4-7}. So let $P\le1.13w$.

Suppose that $w\ge.14$. Since $Q<.424$, it suffices to show $S\ge.0436$. The following table contains upper bounds for $M$ and $M^n$, and lower bounds otherwise.
\[
\begin{array}{c|cc|cc|ccc}
 w&M&M^n&R&g+w&\eta&P/w&S/w\\\hline
 [.14,.17]&1.087&1.017&.584&.642&.889&.922&.319\\
 {[.17,.30]}&1.496&1.085&.528&.608&.883&.877&.274\\
 {[.30,1)}&3.4&1.28&.414&.589&.878&.782&.186
\end{array}
\]
In the first row $1+PM^\alpha\le1+1.32(1.13)(.17)<1.254$, so $M<1.254-.414(.406)$. In the second row $1+PM^\alpha<1.448$, so $M<1.448+.048$. We insert $g+w$ at the left ends, and $\frac Pw\ge\min(1,(.375/[1-R(1-w)])^{1/4})$ at the right ends. In each row the last entry times the smallest $w$ exceeds $.0436$.

Suppose now that $w\le.14$. Then $1+PM^\alpha<1.209$ and $M<1.209-.414(.511)<1$, so $R\ge.60$. This gives $\eta>.881$, $u\le.484$, $\frac Pw>.937$ and $S>.325w$. For $Q\le.39$ this suffices by the first line of \eqref{eq:c4-7}: at $Q=.39$ it gives $w>.040$, and its slope times $.325$ is less than $.90$. For $Q\ge.39$ we have $R>.639$, and we get the following bounds on the ranges $0<w\le w_1$. They are upper bounds for $M,M^n,u$ and lower bounds otherwise.
\[
\begin{array}{c|cc|cc|ccc}
 w_1&M&M^n&R&u&\eta&P/w&S/w+1.1\epsilon\\\hline
 .14&.801&.968&.674&.421&.930-\epsilon&.980&.411\\
 .11&.707&.950&.696&.381&.935-\epsilon&1.003&.437\\
 .10&.675&.943&.705&.366&.936-\epsilon&1.009&.444
\end{array}
\]
For $M$ we use $M\le1+1.13w_1-.639[2(1-w_1)-1-1.13w_1]$, and then $R\ge.39/(M^n-.39)$. For $\eta$ we insert $h\le.84-R$ in \eqref{eq:c4-9} at $\alpha=.15$. This costs at most $\epsilon$, since $\alpha\le.15+\epsilon$. For $\frac Pw$ we use the exponent $\frac14$ for numbers less than $1$ and $.15$ otherwise. In the last row we repeat the estimate of $M$ with $R\ge.705$. This gives $M<.629$, $R>.718$, $u<.354$, $\frac Pw>1.014$ and $S/w+1.1\epsilon>.449$. Since $1.1w<.18$, this implies \eqref{eq:c4-6} for $w\le.10$, by the second line of \eqref{eq:c4-7}. For $.10\le w\le.11$ and $.11\le w\le.14$ we multiply the second and the first row by $.10$ and $.11$. In both cases $S+.18\epsilon>.0436$. This proves \eqref{eq:c4-6}.
\section{The second test for small \texorpdfstring{$\alpha$}{alpha} and for \texorpdfstring{$\beta\le.87$}{beta <= .87}}\label{app:coupled2}

We prove \eqref{eq:cp-main} for the last four rows of \eqref{eq:cp-table}. The notation is that of Appendix~\ref{app:coupled}. For small $\alpha$ and $\beta\ge.80$ the half shift alone is not sufficient, because the margin is small in the middle of the range of $P$. Here the function $\chi$ is used. It makes $\widetilde Q$ depend on $P$, and its derivative $\kappa$ gives a gain while $P$ increases.

For $\nu>0$ we use the half shift with
\begin{equation}\label{eq:c5-C}
\begin{gathered}
 v=\frac{\nu\bar\delta}{\bar\delta+z},\qquad l=\frac{\nu z}{\bar\delta+z},\qquad s_0=\bar\delta+v=z-l,\\
 \mathcal C(\rho)=2\rho\nu+C_2(1-\rho)^2,\qquad C_2=\frac{(\bar\delta+z)^2}{2\nu}.
\end{gathered}
\end{equation}
This follows from \eqref{eq:halfshift}, since
\[
 \frac{(\rho\bar\delta-v-s_0)^2}{2v}+\frac{(s_0-l-\rho z)^2}{2l}=2\rho\nu+\frac{(\rho\bar\delta+v-s_0)^2}{2v}+\frac{(s_0+l-\rho z)^2}{2l}.
\]
The cost at $\rho=1$ is minimal, and away from $\rho=1$ it is quadratic.

\subsection{The range \texorpdfstring{$.80\le\beta\le.82$, $\alpha\le.13$}{.80 <= beta <= .82, alpha <= .13}}\label{subsec:c5}

Put $\epsilon=.82-\beta$. We take $F=1.30$, $\sigma=\frac12$, $d=\delta-\frac12$ and
\[
 \chi(P)=\vartheta F_0,\qquad\vartheta=\Bigl(1-\frac\alpha{.08}\Bigr)_+,\qquad F_0=.16\max\bigl(-1,\min(1,\log(P/.08))\bigr).
\]
So $\kappa=.08\,\vartheta(g-\alpha)$ where $|\log(P/.08)|<1$, and $\kappa=0$ elsewhere. We have $2\kappa\le.16g$ and $2\kappa\ge-.16(.08)$. Hence $.01\le\gamma\le.61$ and $-.41\le\gamma_\alpha\le.28$. By Lemma~\ref{lem:cp-loss}, $\eta\ge(1+.29\alpha)(1-\alpha^2-1.64\alpha)>.66$, and $S\ge0$.

For $\alpha\ge.08$ we use \eqref{eq:halfshift} with $s_0=\bar\delta$, $v=.014$ and $l=.04$. For $\alpha\le.08$ we have $\nu>0$, and we use \eqref{eq:c5-C}.

\emph{Common bounds.} We use
\begin{equation}\label{eq:c5-in}
\begin{gathered}
 Q<.424,\qquad Q\le.410(.91+w),\qquad Q\le.394(.88+2w),\qquad Q\le.358(.85+5w),\\
 \mathsf a\ge1.125,\qquad H_\beta(0)\le1.331,\qquad H_\beta(.50)\le1.20,\\
 t\le.601-2.48\epsilon,\qquad\nu\le.1476+.64\epsilon-1.399\alpha .
\end{gathered}
\end{equation}
The lines for $Q$ are tangents at $w=.09,.06,.03$ of the bound in Lemma~\ref{lem:cp-ceil} with $n_0=.18$. The bound for $H_\beta(0)$ is the value of \eqref{eq:cp-H0} at $\beta=.80$. From there it decreases at a rate of at least $1.28$. By \eqref{eq:Ji}, the lower bounds in the third row of \eqref{eq:cp-J} decrease on $[.80,.82]$ at most at the rate $1.5$. So the partial sum that we subtract for $H_\beta(.50)$ decreases at most at the rate $.84$, and the bound $1.20$ persists. For $t$ we use the tangent at $.82$, and for $\nu$ we use $1+c\ge1.399$. It follows that
\begin{equation}\label{eq:c5-B}
 t+1.20d+2\nu\le1.281-3.99\alpha-2.40\epsilon .
\end{equation}

\emph{The case $\alpha\ge.08$.} Here $\chi=0$. The cost is at most $Q\,\mathcal C(1)+(Q_*-Q)\,\mathcal C(0)$ with
\[
 \mathcal C(0)=\frac{(\bar\delta+.014)^2}{.028}+\frac{(\bar\delta-.04)^2}{.08}<5.3,\qquad\mathcal C(1)=.007+\frac{(\nu+.04)^2}{.08}.
\]
We have $-.04<\nu\le.044$. Put $Y=t+1.20d+\mathcal C(1)$ and insert \eqref{eq:c5-in}. The result decreases in $\epsilon$ at a rate of at least $2$ and is convex in $\alpha$. So it is at most the chord with the values
\[
 Y\le.968-2\epsilon\quad(\alpha=.08),\qquad Y\le.837-2\epsilon\quad(\alpha=.13).
\]
If $Q\le q_c$, then $\varpi>6$, $Q\le.21f^6$ and $Q_*-Q\le.21/18$. By convexity $(\delta-\gamma)H_\beta(\gamma)\le1.20d+.62(1-f)$. So \eqref{eq:cp-main} follows from
\[
 1.125(.17+.09f)-.21f^6(.968+.62(1-f))>5.3\cdot\frac{.21}{18}.
\]
The left side is concave, and the inequality holds at $f=0$ and $f=1$.

If $Q\ge q_c$, we need $1.125(.41-\frac\epsilon2-\alpha+S)>QY$. For $Q\le.37$ we replace $Q$ by $.37$ and omit $S$. Since $2(.37)>1.125/2$, it suffices to take $\epsilon=0$, and we have $.37(.968)<1.125(.33)$ and $.37(.837)<1.125(.28)$. For $Q\ge.37$ we need a lower bound for $S$. Since $M\le3.4$, $R\ge.37/(1.28-.37)>.406$. So $h\le.414$ and $\eta>.91$. Moreover $\frac Pw\ge.37^{.1625}>.85$. Hence $S>.037$ for $w\ge.14$. For $w\le.14$ we claim $S>.38w$. This is clear for $P\ge1.13w$. Otherwise $M\le1.209-.406(.511)<1.002$. This gives $R>.586$, and the same estimate gives $M<1$. So $R>.587$, $u<.496$, $h<.233$, $\eta>.93$ and $\frac Pw\ge(.37/.496)^{.1625}>.95$. For $w\ge.14$ the inequality holds with $Q=.424$ and $S=.037$ at $\alpha=.08$ and $\alpha=.13$. For $w\le.14$ we use $Q\le.410(.91+w)$ and
\[
 1.125(.33+.38w)>.968(.410)(.91+w),\qquad1.125(.28+.38w)>.837(.410)(.91+w).
\]

\emph{The case $\alpha\le.08$: the cost.} Here $\nu\ge.1476-1.45\alpha\ge.0316$ and $\bar\delta+z\le.56+.55\alpha$. Therefore
\begin{equation}\label{eq:c5-6}
 C_2\le6,\qquad C_2\vartheta\le1.07,\qquad C_2(2\ch\chi-2)\le1.08\,\vartheta F_0^2 .
\end{equation}
The second bound is $(1-\frac\alpha{.08})(.56+.55\alpha)^2\le2.14(.1476-1.45\alpha)$. For the third we use $2\ch y-2\le1.003y^2$ for $|y|\le.16$.

\emph{The case $\alpha\le.08$, $Q\le q_c$.} Here $\varpi\ge10$ and $q_c<.073$. By \eqref{eq:cp-split} and \eqref{eq:cp-gap},
\[
 \widetilde Q(1-\rho)^2\le\frac{2.35(.073)}{30}+.052(.073)<.010 .
\]
Since $\nu\le\beta n\le.16$, \eqref{eq:cp-main} follows from $.073(.601+.82(1.331)+.32)+6(.010)<1.125(.22-.0064)$.

\emph{The case $\alpha\le.08$, $q_c\le Q\le.35$.} Now $\gamma=.50-\kappa$. We have
\[
 (\delta-\gamma)H_\beta(\gamma)\le1.20d+1.34\kappa_+ .
\]
Indeed on $[.42,.50]$ we have $0\le-H_\beta'\le.28(1.42^{-2}+1.92^{-1})<.285$, by $J_i\le J_1\le.28$ and the midpoint rule, and $\delta-\gamma\le.40$. Since $\mathsf a-1.34Q>0$, it suffices by \eqref{eq:c5-B} and \eqref{eq:c5-6} that
\[
 1.125\Bigl(.41-\frac\epsilon2-\alpha-.08\vartheta\alpha\Bigr)>.35\bigl(1.281-3.99\alpha-2.40\epsilon+1.08\,\vartheta(.16)^2\bigr).
\]
We replace $\vartheta\alpha$ by $\alpha$. The difference increases in $\epsilon$ and is affine in $\alpha$, and it is positive at $\epsilon=0$, $\alpha=0$ and $\alpha=.08$.

\emph{The case $\alpha\le.08$, $Q\ge.35$.} Here $f=1$. Let $\mathsf I=1$ if $|\log(P/.08)|<1$, and $\mathsf I=0$ otherwise. We have $R>.376$, so $h\le(.82-.84g-w)_+\le.505$, the loss is at most $.89$, and $\eta\ge1-.71\alpha$. Also $\frac Pw\ge.35^{\alpha/.80}\ge1-1.313\alpha$. Hence
\[
 S\ge(.50-2.04\alpha)w,\qquad.899w<P\le w(2w)^{-\alpha}.
\]
If $\mathsf I=1$, then $P<.218$ and $w<.243$, so $g>\alpha$ and $\kappa\ge0$. The gain from $\kappa$ is at least $(1.125-1.34Q)\kappa\ge.044\,\vartheta\,\mathsf I(g-\alpha)$. Since $2.40Q>1.125/2$, we may take $\epsilon=0$. So it suffices that
\[
 1.125\bigl(.41-\alpha+(.50-2.04\alpha)w\bigr)+.044\,\vartheta\,\mathsf Ig>Q\bigl[1.281-3.99\alpha+1.08\,\vartheta F_0^2\bigr]+.044\alpha .
\]
For fixed $Q,P,w,g$ this is affine in $\alpha$ on $[0,.08]$. So it suffices to check the two ends for the same values of $Q,P,w,g$. No profile with $\alpha=0$ is needed.

At $\alpha=.08$ we need $1.125(.33+.3368w)>.9618Q+.00352$. We use $Q\le.410(.91+w)$ for $w\le.14$ and $Q\le.424$ for $w\ge.14$. At $\alpha=0$ we need
\begin{equation}\label{eq:c5-7}
 B_1+.044\,\mathsf Ig>1.08QF_0^2,\qquad B_1=.46125+.5625w-1.281Q .
\end{equation}
The right side is less than $.0118$. For $w\le.033$ the last line for $Q$ in \eqref{eq:c5-in} gives $B_1>.014$. For $w\ge.168$ the ceiling gives $B_1>.012$. Let $.033\le w\le.168$. Then $.08/e<.899(.033)<P\le w(2w)^{-.08}<.184$, so $\mathsf I=1$. By \eqref{eq:cp-tilt}, $M<1.243-.376(1.664-1.243)<1.085$, hence $M^n<1.017$, $R>.524$ and $g>.435$. So $.044g>.0191$, and \eqref{eq:c5-7} follows from the table
\[
\begin{array}{c|c|c|c|c}
 w&Q\le&B_1\ge&|\log(P/.08)|\le&1.08QF_0^2\le\\\hline
 [.033,.05]&.394(.88+2w)&-.0054&1&.0118\\
 {[.05,.10]}&.410(.91+w)&-.0149&.58&.0040\\
 {[.10,.14]}&.410(.91+w)&-.0131&.67&.0053\\
 {[.14,.168]}&.424&-.0032&1&.0118
\end{array}
\]

\subsection{Bounds for \texorpdfstring{$.82\le\beta\le.85$, $\alpha\le.13$}{.82 <= beta <= .85, alpha <= .13}}\label{subsec:c6}

In this and the next two subsections $\epsilon=.85-\beta$ and $F=1.55$. We have $M\le3.4$, $M^n\le1.28$, $M^\alpha<1.32$ and
\begin{equation}\label{eq:c6-2}
 \mathsf a\ge1.096+.80\epsilon,\quad t\le.674-2.38\epsilon,\quad H_\beta(0)\le1.262+1.50\epsilon,\quad H_\beta(.50)\le1.154+1.50\epsilon .
\end{equation}
For the last bound we use \eqref{eq:cp-H0} with $S=1.41$. This is allowed, since $S_\beta\ge1.64-.18(1.23)$ by \eqref{eq:Szeta}. The value at $.85$ is less than $1.258$, and the derivative exceeds $-1.50$. The first six terms of the partial sum at $.50$, from the fourth row of \eqref{eq:cp-J}, are greater than $.104$. By Lemma~\ref{lem:cp-ceil}, $Q<.4204$ and $Q\le.4204(w/.15)^{.15}e^{.15-w}$ for $w\le.15$. Tangents at $.045$, $.065$ and $.08$ give
\begin{equation}\label{eq:c6-3}
 Q\le.390\Bigl(.895+\frac{7w}3\Bigr),\qquad Q\le.404\Bigl(.915+\frac{17w}{13}\Bigr),\qquad Q\le.411(.93+.875w),
\end{equation}
also for $w>.15$.

\begin{lemma}\label{lem:c6-slopes}
Let $.82\le\beta\le.85$, $\alpha\le.13$, $P\le1.10w$, $w\le w_1$ and $Q\ge q_0$. Then $R\ge R_0$ and $u\le u_1$ with the following values.
\[
\begin{array}{cc|cc}
 q_0&w_1&R_0&u_1\\\hline
 .37&.18&.570&.533\\
 .37&.13&.620&.461\\
 .39&.08&.744&.316\\
 .39&.095&.723&.346\\
 .39&.13&.680&.409\\
 .41&.11&.772&.314
\end{array}
\]
\end{lemma}

\begin{proof}
For $Q\ge.37$ we have $R>.406$. If $w\le.18$, then $1+PM^\alpha\le1.262$ and $M\le1.262-.406(.378)<1.109$. So $M^n<1.019$, $R>.57$ and $u<.533$. If $w\le.13$, then $M\le1.189-.406(.551)<1$, so $R>.587$ and $M^\alpha\le1$. A second step gives $M\le1.143-.587(.597)<.793$, $M^n<.966$, $R>.62$ and $u<.461$. For the other rows we have $M\le1$ and start with $R\ge r_0=.639$ for $q_0=.39$ and $r_0=.694$ for $q_0=.41$, by $R\ge q_0/(1-q_0)$. If $R\ge r$, then
\[
 M\le M_*(r)=1+1.10w_1-r(1-3.10w_1),\qquad R\ge\frac{q_0}{M_*(r)^{.15}-q_0} .
\]
For $w_1=.08$ and $w_1=.095$ we apply this twice, with the intermediate values $.723$ and $.709$, and otherwise once. Finally $u\le1-R(1-w_1)$.
\end{proof}

\subsection{The range \texorpdfstring{$.82\le\beta\le.85$, $.09\le\alpha\le.13$}{.82 <= beta <= .85, .09 <= alpha <= .13}}

Here $\chi=0$. If $\nu\ge-.002$, we take the half shift with
\[
 V=\max(\nu,.002),\qquad v=\frac{V\bar\delta}{\bar\delta+z},\quad l=\frac{Vz}{\bar\delta+z},\quad s_0=\bar\delta+\frac{\nu\bar\delta}{\bar\delta+z}.
\]
As in \eqref{eq:c5-C}, $\mathcal C(1)=2\nu+\frac{(V-\nu)^2}{2V}$ and $\mathcal C(0)\le\frac{(\bar\delta+z+V-\nu)^2}{2V}<90$, since $\bar\delta+z\le.586$ and $V-\nu\le.004$. If $\nu\le-.002$, we take the rank-one choice. Then $\mathcal C(1)=0$ and $\mathcal C(0)=(\bar\delta+z)^2/(-4\nu)<43$. In both cases
\[
 .45\le\sigma\le.50,\qquad\Theta\le.82,\qquad.19<d\le.31 .
\]
For the rank-one choice the extreme values of $\sigma$ and $\Theta$ at fixed $\beta$ occur at $\alpha=.13$, because $\partial_\delta\sigma>\frac12$. On this line $\frac z{\bar\delta}$ decreases in $\beta$, so $\sigma\ge.45$ by the value at $(.13,.85)$, and $\Theta\le1+.72-.90$. The shifts satisfy $\gamma\in[.025,.59]$ and $\gamma_\alpha\in[-.41,.245]$. By \eqref{eq:cp-eta}, $\eta>.79$, so $S\ge0$.

\emph{The range $Q\le q_c$.} We have $q_c<.064$ and $\varpi>6.30$. If the half shift is used, then $\alpha\le.11$, $q_c<.039$ and $\varpi>7.45$. Moreover $\mathcal C(1)\le.05$. It suffices that
\[
 1.096(.19+.075f)>q_cf^6\bigl[.724+1.31(.31+.425(1-f))\bigr]+\mathcal C(0)\frac{q_c}{3\varpi}.
\]
The difference is concave in $f$, and it is positive at $f=0$ and $f=1$ in both cases.

\emph{Reduction for $Q\ge q_c$.} We claim that it suffices to have
\begin{equation}\label{eq:c6-6}
 S\ge.90Q-.333\qquad(Q\ge.37).
\end{equation}
For $Q\le.37$ we replace $Q$ by $.37$ on the right side of \eqref{eq:cp-main} and use $S\ge0$. This is the same inequality, because $.90(.37)=.333$. So let $Q\ge.37$.

Suppose first that $\nu\ge0$. Then $\mathcal C(1)\le2\nu+.001$ and $\sigma=.50$. The right side of \eqref{eq:cp-main} divided by $Q$ is at most
\[
 .674-2.38\epsilon+(.35-\alpha-\epsilon)(1.154+1.50\epsilon)+.255+1.40\epsilon-2.652\alpha+.001 .
\]
Since $.37(1.154+2.652)>1.096$, the difference increases in $\alpha$. At $\alpha=.09$ we need $1.096(.002+.90Q-.50\epsilon)>Q(.99136-1.744\epsilon)$. This holds, as $.002192>.00496(.4204)$ and $1.744(.37)>.548$.

Suppose now that $\nu\le0$, and put $\Delta=.50-\sigma$. Then $\mathcal C(1)\le.001$ and
\[
 d\ge.2522-1.70\epsilon+.18\Delta,\qquad H_\beta(\sigma)\le1.154+1.50\epsilon+.26\Delta .
\]
For the half shift, $d=\frac{1+\nu}{1+c}-.50$ with $\nu\ge-.002$. At $\beta=.85$ this exceeds $.2522$, and its derivative in $\beta$ for fixed $\nu$ is less than $1.42$. For the rank-one choice,
\[
 d=\frac{t\sigma(1-\sigma)}{1-t(1-\sigma)} .
\]
This is concave in $\sigma$. At $t=.6735$ the chord on $[.45,.50]$ is above $.2537+.18\Delta$. Decreasing $t$ by at most $2.50\epsilon$ costs at most $1.70\epsilon$. For $H_\beta$ we use $J_i\le J_1\le.254$ and $.254(1.45^{-2}+1.95^{-1})<.26$. The coefficient of $d$ in the difference exceeds $.59$. So the term $.18\Delta$ covers $.26Qd\Delta$, and it suffices that
\[
 1.096(-.0058+.90Q-1.20\epsilon)>Q(.9661-3.96\epsilon).
\]
Here $.674+.001+.2522(1.154)<.9661$ and $2.38+1.70(1.154)-1.50(.2522)>3.96$. The constant and the linear terms in $\epsilon$ satisfy the inequality at $Q=.37$, and then for all larger $Q$.

\emph{Proof of \eqref{eq:c6-6}.} We have $R>.406$ and $h\le.82-.406$, so $\eta>.91$. If $P\ge1.10w$, then $S>.50w$, and the second line of \eqref{eq:c6-3} gives $.90Q-.333<.476w$. If $w\ge.18$, then $\frac Pw\ge.37^{.13/.82}>.85$ and $S>.27w>.04536\ge.90Q-.333$. So let $P\le1.10w$ and $w\le.18$. By Lemma~\ref{lem:c6-slopes}, $h\le.25$, $\eta>.93$ and $\frac Pw\ge(.37/.533)^{.13/.82}>.94$. So $S>.37w$, which suffices for $w\ge.13$. For $w\le.13$ we get $\eta>.939$, $\frac Pw>.965$ and $S>.40w$. By the first line of \eqref{eq:c6-3} this suffices for $Q\le.39$. It also suffices for $Q\le.41$ and $w\ge.095$. The remaining cases follow from the last four rows of Lemma~\ref{lem:c6-slopes}. They give the lower bounds
\[
\begin{array}{cc|ccc}
 q_0&w_1&\eta&P/w&S/w\\\hline
 .39&.080&.956&1.022&.477\\
 .39&.095&.953&1.012&.464\\
 .39&.130&.947&.990&.437\\
 .41&.110&.959&1.028&.485
\end{array}
\]
with $h\le(.82-R)_+$, and with the exponent $.09/.85$ for $q_0/u_1\ge1$ and $.13/.82$ otherwise. By the second line of \eqref{eq:c6-3} the first row suffices for $w\le.08$. By the third line $.90Q-.333\le.462w$ for $w\ge.08$, so the second row suffices for $w\le.095$. For $.095\le w\le.11$ we only need $Q\ge.41$ and use the fourth row. For $.11\le w\le.13$ we use the third row and $.90Q-.333\le.04536$.

\subsection{The range \texorpdfstring{$.82\le\beta\le.85$, $\alpha\le.09$}{.82 <= beta <= .85, alpha <= .09}}\label{subsec:c7}

Put $\vartheta=1-\alpha/.09$. We use \eqref{eq:c5-C} with $\sigma=\frac12$ and
\[
 \chi(P)=\frac{\vartheta\,\mathsf L(P)}{1+5\epsilon}.
\]
The function $\mathsf L$ is continuous and piecewise affine in $\log P$. On $.031\le P\le.285$ we put $\mathsf L=.24\log(P/.072)$. Its slope is $.20$ on $[.013,.031]$ and $.125$ on $[.006,.013]$. It is constant for $P\le.006$ and for $P\ge.285$. Let $r$ denote the slope. Then $0\le r\le.24$ and
\begin{equation}\label{eq:c7-L}
 -.474<\mathsf L\le.331,\qquad\mathsf L(.031)>-.203,\qquad\mathsf L(.013)>-.377,\qquad\kappa=\frac{\vartheta r(g-\alpha)}{2(1+5\epsilon)} .
\end{equation}
Since $2\kappa\le.24g$ and $2\kappa\ge-.0216$, the shifts satisfy $-.045\le\gamma\le.61$ and $-.425\le\gamma_\alpha\le.25$. By \eqref{eq:cp-eta}, $\eta>.84$ and $S\ge0$.

\emph{The cost.} We have
\begin{equation}\label{eq:c7-2}
\begin{gathered}
 \nu\ge.1275-1.327\alpha+.40\epsilon>0,\qquad\bar\delta+z\le.4275+.674\alpha+2.70\epsilon,\qquad C_2\le21,\\
 \vartheta C_2\le.79(1+5\epsilon)^2,\qquad t+(1.154+1.50\epsilon)d+2\nu\le1.333-3.806\alpha-1.609\epsilon .
\end{gathered}
\end{equation}
Here we use $\beta n=.1275+.70\epsilon-\epsilon^2$ and $1.326\le1+c\le1.327+2.49\epsilon$. Put $j_0=.1275-1.327\alpha\ge.00807$. For the fourth bound we note $1.58j_0-\vartheta(.4275+.674\alpha)^2\ge.0186-.643\alpha+5.94\alpha^2>0$, $(1+6.32\epsilon)^2\le(1+3.13\epsilon)(1+5\epsilon)^2$ and $.40/j_0>3.13$. Since $2\ch y-2\le1.020y^2$ for $|y|\le.48$, we get
\begin{equation}\label{eq:c7-3}
 C_2(2\ch\chi-2)\le.81\,\vartheta\,\mathsf L^2 .
\end{equation}

\emph{The range $Q\le.29$.} For $Q\le q_c$ we have $\varpi>9$ and $q_c<.019$. By \eqref{eq:cp-split} the term with $C_2$ is at most
\[
 2e^{.48}(21)\frac{.019}{27}+2(.019)(.81)(.48)^2<.056 ,
\]
and $H_\beta(\gamma)\le\frac{1.31}{.955}<1.38$. So \eqref{eq:cp-main} follows from $.019[.674+.90(1.38)+.30]+.056<1.096(.23-.0108)$. For $Q\ge q_c$ we have $\gamma=.50-\kappa$ and
\[
 (\delta-\gamma)H_\beta(\gamma)\le d(1.154+1.50\epsilon)+(1.29+1.50\epsilon)\kappa_+ .
\]
Indeed for $\gamma\ge.38$ we have $-H_\beta'(\gamma)\le.254(1.38^{-2}+1.88^{-1})<.27$, and $d+\kappa\le.47$. Since $\mathsf a-Q(1.29+1.50\epsilon)>0$, a positive $\kappa$ helps. For $q_c\le Q\le.29$ it suffices that
\[
 1.096\Bigl(.425-\alpha-\frac\epsilon2-.0108\Bigr)>.29\bigl[1.333-3.806\alpha-1.609\epsilon+.81\,\vartheta(.48)^2\bigr].
\]
The difference is affine, and it is positive at $\epsilon=.03$, $\alpha=0$ and $\alpha=.09$, where it is smallest.

\emph{Reduction to one inequality for $Q\ge.29$.} Here $f=1$. We first show
\begin{equation}\label{eq:c7-4}
 S\ge\frac{\vartheta w}2+(1-\vartheta)(.90Q-.333)_+ .
\end{equation}
Since $\log(.29)/.82>-1.52$, we have $\frac Pw\ge1-1.52\alpha$, and $\eta\ge1-1.52\alpha$. This gives $S\ge\vartheta w/2$, which is enough for $Q\le.37$. Let $Q\ge.37$. Then $R>.406$ and $h\le(.85-\alpha-.76R)_+<.542$, so the loss is less than $.93$ and $\eta\ge1-.76\alpha$. For $P\ge1.10w$ we have $S>.50w$, and \eqref{eq:c6-3} suffices. For $w\ge.18$ we have $\frac Pw\ge1-1.22\alpha$ and $S\ge(.50-1.98\alpha)w$, which suffices since $.90Q-.333\le.04536$. Let $P\le1.10w$ and $w\le.18$. Take a row of Lemma~\ref{lem:c6-slopes} and put $H_0=.85-.76R_0$. Then $.09<H_0<.54$ and $h\le H_0-\alpha$. So $\eta\ge(1+.29\alpha)[1-(.40+.97H_0)\alpha-.03\alpha^2]$, hence $\log\eta\ge-(.165+.97H_0)\alpha$, and
\[
 \frac Sw\ge.50-\mu_0\alpha,\qquad\mu_0=.165+.97H_0+\begin{cases}\frac1{.82}\log(u_1/q_0),&u_1\ge q_0,\\\frac1{.85}\log(u_1/q_0),&u_1<q_0.\end{cases}
\]
At $\alpha=.09$ the six rows give the lower bounds $.400$, $.420$, $.480$, $.470$, $.445$ and $.485$. These are at least the values that were used in the proof of \eqref{eq:c6-6} on the same ranges. So \eqref{eq:c7-4} holds at $\alpha=.09$, it holds at $\alpha=0$, and both sides of the last bound are affine in $\alpha$.

We claim that \eqref{eq:cp-main} follows for $Q\ge.29$ from
\begin{equation}\label{eq:c7-5}
 .4658+.548w-1.333Q+.275r(g-.09)>.81Q\,\mathsf L(P)^2 .
\end{equation}
If $r>0$, then $w<.33$, since $\frac Pw>.87$ and $P\le.285$. So $g\ge.67\frac{.29}{1.28-.29}>.09$. The gain from $\kappa$ is at least
\[
 \frac{\vartheta r(g-\alpha)}{2(1+5\epsilon)}\bigl[1.096+.80\epsilon-Q(1.29+1.50\epsilon)\bigr].
\]
For $Q\le.35$ this is at least $.275\vartheta r(g-\alpha)$. Otherwise it is at least $.275\vartheta r(g-\alpha)-.33\vartheta\epsilon$. By \eqref{eq:c7-2} the remaining difference, without the cost \eqref{eq:c7-3}, is at least
\[
 1.096(.425-\alpha+S)-Q(1.333-3.806\alpha)+\epsilon[1.609Q-.22-.80\alpha].
\]
The last bracket is positive for $Q\ge.29$ and at least $.33\vartheta$ for $Q\ge.35$. By \eqref{eq:c7-4} the first two terms are at least
\[
 \vartheta(.4658+.548w-1.333Q)+(1-\vartheta)\bigl[1.096(.335+(.90Q-.333)_+)-.99046Q\bigr].
\]
The second bracket is positive. At $Q\ge.37$ it equals $.002192-.00406Q$. This proves the claim. The inequality \eqref{eq:c7-5} does not contain $\alpha$ and $\beta$ explicitly.

\emph{A substitution.} Let $w\le w_1$, $P\le p_0\le.30$ and $C=1-2w_1-p_0>0$. For $x\ge0$ put
\[
 V(x)=1+p_0-Cx,\qquad N_*(y)=\begin{cases}y^{.15},&y\le1,\\1+.20(y-1),&y\ge1,\end{cases}\qquad U(x)=\frac{xN_*(V(x))}{1+x}.
\]
Then $Q\le U(R)$. Indeed $M\le V(R)+p_0(1+R)(M^\alpha-1)$ by \eqref{eq:cp-tilt}. For $M\le1$ this gives $M\le V(R)$. For $M>1$ it gives $M-1\le(V(R)-1)/(1-2p_0\alpha)$, and $M^n\le1+.20(V(R)-1)$, since $.18/(1-.60(.09))<.20$. We use $Q\le RM^n/(1+R)$.

On $0\le x\le R_0\le.84$ with $V(R_0)\ge.36$ the derivative of $U$ exceeds $.05$. So let $Z\ge U(R_0)$ be an upper bound for $Q$. Then in \eqref{eq:c7-5} we may insert
\begin{equation}\label{eq:c7-7}
 Q=Z,\qquad g=(1-w_1)R_0
\end{equation}
on the left side and $Q=Z$ on the right side. This is clear for $R\ge R_0$. If $R<R_0$, then $Q\le Z-.05(R_0-R)$, and $1.333(.05)>.275(.24)$ pays for the smaller $g$. The bounds for $P,\mathsf L,r$ are those of the given point. We may take every $p_0\ge w_1(2w_1)^{-.09}$.

\emph{The range $w\le.04$.} Let $Z(w)=.4204(w/.15)^{.15}e^{.15-w}$. For $w\le.007$ we use $Z(.007)<.307$, $|\mathsf L|\le.48$ and $Z'>6$. The inequality \eqref{eq:c7-5} with $r=0$ follows from $.4658+.548(.007)>.307(1.333+.81(.48)^2)$.

For $.007\le w\le.060$ we have $.006<.87w<P<.073$, so $r\ge.125$. Let $w\ge.011$ and $Q<.32$. Then $|\mathsf L|\le.417$ and $g>.27$, and
\[
 .4658+.548(.011)+.275(.125)(.27-.09)>.32(1.333+.81(.417)^2).
\]
Let $w\ge.011$ and $Q\ge.32$. Then $P\ge.945w$. Indeed $R>.33$, so $M\le1.097-.33(.783)<1$. Then $R\ge\frac{.32}{.68}$, $M<1.073-.47(.807)<.694$, $R>.51$, $u<.521$ and $\frac Pw\ge(.32/.521)^{.09/.82}>.945$.

For $v_0\le w\le w_1$ we use $P\ge c_0w$ with $c_0=.87$ in the first row below and $c_0=.945$ in the others. Here $P<.072$, so $|\mathsf L|$ is largest at $P=c_0w$. In the table $Z_-\le Z(v_0)$, $Z_+\ge Z(w_1)$, $U_+\ge U(R_0)$, $r_-\le r$ and $L_+\ge|\mathsf L(c_0w_1)|$.
\[
\begin{array}{cc|cc|ccc|cc}
 v_0&w_1&Z_-&Z_+&p_0&R_0&U_+&r_-&L_+\\\hline
 .007&.011&.306&.327&.016&.48&.298&.125&.416\\
 .011&.0138&.326&.337&.020&.55&.321&.125&.377\\
 .0138&.021&.336&.357&.029&.59&.334&.20&.293\\
 .021&.027&.355&.368&.036&.67&.354&.20&.243\\
 .027&.033&.367&.377&.043&.72&.366&.20&.203\\
 .033&.04&.376&.386&.051&.74&.373&.24&.156
\end{array}
\]
We have $V(R_0)>.40$ and $U_+<Z_-$, so \eqref{eq:c7-7} applies with $Z=Z(w)$. It suffices to insert $w=w_1$. To see this, put $y=\mathsf L(c_0w)$. The derivative of $Z(w)(1.333+.81y^2)-.548w$ with respect to $\log w$, divided by $Z(w)$, is at least
\[
 1.333(.15-w)-1.62|y|\,r(c_0w)-\frac{.548w}{Z(w)} .
\]
This is positive: for $w\le.021$ we use $|y|r\le.0754$ and $Z>.306$, for $w\le.033$ we use $|y|r\le.0586$ and $Z>.355$, and for $w\le.04$ we use $|y|r\le.0488$ and $Z>.376$. In each row
\[
 .4658+.548w_1+.275r_-[(1-w_1)R_0-.09]-Z_+(1.333+.81L_+^2)>.0007 .
\]

\emph{The range $.04\le w\le.14$.} For $.04\le w\le.26$ we have $.031<P<.277$, so $r=.24$. The case $w\le.06$, $Q<.32$ was treated above. So we may use $P\ge.945w$ for $w\le.06$ and $P\ge.87w$ for $w\ge.06$. We apply \eqref{eq:c7-7} with the affine bounds $Z=T(w)$ in the following table. The first four are tangents of $Z(w)$ at $.055,.07,.09,.11$, and the last is the ceiling.
\[
\begin{array}{cc|c|ccc}
 v_0&w_1&T(w)&p_0&R_0&U_+\\\hline
 .04&.06&.398(.905+\frac{19}{11}w)&.073&.74&.382\\
 .06&.08&.4064(.92+\frac87w)&.095&.79&.400\\
 .08&.10&.4136(.94+\frac23w)&.116&.80&.410\\
 .10&.12&.4178(.96+\frac4{11}w)&.137&.79&.415\\
 .12&.14&.4204&.158&.78&.419
\end{array}
\]
In every row $V(R_0)>.47$ and $U_+<T(v_0)$. For the cost we use $.81Q\le.341$. The number $\mathsf L^2$ is at most the larger of its values at $P=c_0w$ and $P=w(2w)^{-.09}$. Both are convex functions of $w$ on each interval. At the points $.04,.06,.08,.10,.12,.14$ we have $|\mathsf L|\le L_*$ with $L_*=.156$, $.078$, $.067$, $.115$, $.155$, $.190$. So it suffices to check
\[
 .4658+.548w+.066\bigl((1-w_1)R_0-.09\bigr)-1.333T(w)-.341L_*^2>0
\]
at $w=v_0$ and $w=w_1$. In the five rows the left side is greater than $.0012$, $.0016$, $.0015$, $.0008$ and $.0010$.

\emph{The range $w\ge.14$.} Up to $w=.26$ we use \eqref{eq:c7-7} with $Z=.4204$, and $(p_0,R_0,U_+)=(.20,.725,.414)$ for $w\le.18$ and $(.277,.65,.408)$ for $w\ge.18$. Here $V(R_0)>.88$ and $P\ge.87w>.072$. The cost is at most $.341(.24)^2\log^2(w(2w)^{-.09}/.072)$, and its derivative in $w$ is less than $.21$. So the difference in \eqref{eq:c7-5} increases on each of the two intervals. At $.14$ and $.18$ we have $|\mathsf L|\le.190$ and $.246$, and
\begin{align*}
 .4658+.548(.14)+.066(.82(.725)-.09)&>1.333(.4204)+.341(.190)^2,\\
 .4658+.548(.18)+.066(.74(.65)-.09)&>1.333(.4204)+.341(.246)^2 .
\end{align*}
For $w\ge.26$ we have $P>.072$ and $.4658+.548(.26)>1.333(.4204)+.341(.331)^2$. This proves \eqref{eq:c7-5} for all $s$. We did not use that $P$ is monotone.

\subsection{The range \texorpdfstring{$.85\le\beta\le.87$, $\alpha\ge.118$}{.85 <= beta <= .87, alpha >= .118}}\label{subsec:c8}

Put $\epsilon=n-.13\in[0,.02]$ and $\vartheta=1-20\epsilon$. We use the rank-one choice with $F=1.40$ and $\chi(P)=\vartheta\,\mathsf L(P)$. On $.036\le P\le.15$ let $\mathsf L=.14\log(P/.063)$. The slope of $\mathsf L$ in $\log P$ is $.095$ on $[.010,.036]$ and $.085$ on $[.15,.20]$. The function is continuous, and it is constant for $P\le.010$ and for $P\ge.20$. Let $r$ denote the slope. Then $0\le r\le.14$, $-.201<\mathsf L<.147$ and $\kappa=\frac12\vartheta r(g-\alpha)$. Write $C_2=\frac{(\bar\delta+z)^2}{-4\nu}$.

\emph{The constants.} We have
\begin{equation}\label{eq:c8-2}
\begin{gathered}
 -\nu\ge.0378-.45\epsilon,\quad.43\le\sigma<.50,\quad\Theta\le.856,\quad d_0:=.293-1.71\epsilon\le d\le.31,\\
 \vartheta C_2\le1.45,\qquad.72055-2.355\epsilon\le t\le.72058-2.32\epsilon .
\end{gathered}
\end{equation}
For fixed $\beta$, $-\nu$ is smallest at $\alpha=.118$. There its value at $\epsilon=0$ exceeds $.037872$, its derivative there exceeds $-.4662$, and its second derivative exceeds $2.35$. The bounds for $t$ are a chord and a tangent. As in Subsection~\ref{subsec:c4} the extreme values of $\sigma$ and $\Theta$ occur at $\delta=2\beta-1$, and they increase in $\delta$. The bound $d\ge d_0$ follows from $(.72055-2.355\epsilon)\delta(1+d_0-\delta)-d_0>0$. This is concave in $\delta$. At $\delta=.74-2\epsilon$ it is at least $.0018+.10\epsilon$, and at $\delta=.752-\epsilon$ it is at least $.000142-.02263\epsilon+3\epsilon^2$. The last polynomial has no real zero. For the upper bound we use $t\delta(1.31-\delta)\le.72058(.655)^2<.31$. For fixed $\beta$, $C_2$ decreases in $\alpha$. At $\alpha=.118$ we have $\bar\delta+z\le.459+2.60\epsilon$ and $(1-20\epsilon)(.459+2.60\epsilon)^2<5.8(.0378-.45\epsilon)$.

Since $2\kappa\le.14g$ and $2\kappa\ge-.021$, we have $-.086<\gamma<.60$ and $-.43\le\gamma_\alpha\le.30$. By \eqref{eq:cp-eta} with $.36$ in place of $.29$, $\eta>.74$, and $S\ge0$. Moreover
\begin{equation}\label{eq:c8-H}
 \mathsf a\ge1.080+.80\epsilon,\qquad H_\beta(0)\le1.226+1.60\epsilon,\qquad H_\beta(\sigma)\le1.146+1.60\epsilon .
\end{equation}
For $\mathsf a$ we use \eqref{eq:gamseries} at $n=.13$. Moreover $\psi(1+n)=\psi(1)+n\sum_{i\ge1}\frac1{i(i+n)}$, and the sum is at least $1.64-1.23n$ by \eqref{eq:Szeta}. So $\partial_n\log\mathsf a\ge\frac1{.87}-.578+1.64(.13)-1.23(.13)^2>.76$. By \eqref{eq:cp-H0} with $S=1.64-1.23n$, $H_\beta(0)$ is at most
\[
 \frac{1+n-4.28n^2+4.10n^3-1.23n^4}{1-n}.
\]
This is a concave function of $n$. At $n=.13$ it is less than $1.226$ and its derivative is less than $1.51$. The last row of \eqref{eq:cp-J} gives a partial sum above $.081$ at $.43$. Since $J_i\le J_1\le.21375$, we have $|H_\beta'(\gamma)|<.24$ for $\gamma\ge.34$.

\emph{The range $Q\le q_c$.} We have $\varpi\ge\frac{17}3$, $q_c<.150$ and $H_\beta(\gamma)\le\frac{1.258}{.914}<1.38$. By \eqref{eq:cp-split} and $2\ch y-2\le1.005y^2$ for $|y|\le.23$ the cost is at most
\[
 2e^{.23}\,\frac{1.45}{.60}\cdot\frac{.150}{17}+2(1.45)(.150)(1.005)(.23)^2<.078 .
\]
Here we used $C_2\le1.45/.60$, which follows from $\vartheta\ge.60$.
Moreover $\delta-\gamma\le.40+.425(1-f)$ and $Q\le.150f^5$. So the difference in \eqref{eq:cp-main} is at least
\[
 1.080(.2453+.065f)-.078-.150f^5\bigl[.721+1.38(.825-.425f)\bigr].
\]
This is concave, and at the ends it exceeds $.186$ and $.066$.

\emph{Reduction for $Q\ge q_c$.} Here $f=1$ and $\gamma=\sigma-\kappa\ge.34$. For $\kappa\ge0$,
\[
 (d+\kappa)H_\beta(\sigma-\kappa)\le d(1.146+1.60\epsilon)+1.274\kappa .
\]
For $\kappa<0$ the first term suffices. By Lemma~\ref{lem:cp-ceil}, $Q\le.423$. We divide \eqref{eq:cp-main} by $\mathsf a$. A positive $\kappa$ retains the coefficient $1-.423(1.274)/1.080>.49$, and the cost is less than $.575\vartheta\mathsf L^2$ if $\mathsf L\ne0$. The coefficient of $d$ is positive, so we replace $d$ by $d_0$. We have
\[
 .72058-2.32\epsilon+d_0(1.146+1.60\epsilon)\le(1.080+.80\epsilon)(.9783-4.10\epsilon)
\]
and $d_0+\frac n2=.358-1.21\epsilon$. So it suffices that
\begin{equation}\label{eq:c8-3}
 S+\min(\kappa,.49\kappa)>.9783Q-.358-(4.10Q-1.21)\epsilon+.575\vartheta\mathsf L^2 .
\end{equation}
For $Q\le.30$ we use $\kappa\ge-.0135$ and $S\ge0$ and check at $Q=.30$. Let $Q\ge.30$. If $P\le.20$, then $w\le1.24P$, $R\ge.30/(4^{.15}-.30)$ and $g>.23>\alpha$, so $\kappa\ge0$. For $P\ge.20$ we have $\kappa=0$. This proves \eqref{eq:c8-3} for $Q\le.34$, even with the cost $.575(.201)^2$. Let $Q\ge.34$. Since $\epsilon=(1-\vartheta)/20$, \eqref{eq:c8-3} is affine in $\vartheta\in[0,1]$ for fixed $S,Q,P,g$. So it suffices that
\begin{equation}\label{eq:c8-4}
 S>.7733Q-.2975,\qquad S+.245r(g-\alpha)>.9783Q-.358+.575\mathsf L^2 .
\end{equation}

\emph{Large $P$.} For $P\ge.30$ we have $w\le1.21P$ and $R>.38$, so $h\le.856-.38$, $\eta>.89$ and $S>.285P$. For $.20\le P\le.30$, $M\le1+1.232P+(3.652P-1)R<1.47$ gives $R>.47$ and $g>.299$, hence $w<1.14P$ and $\eta>.90$. This suffices for $Q\le.39$. For $Q\ge.39$ we have $R>.58$, $g>.36$, $w<1.10P$ and $\eta>.92$. Here the right sides in \eqref{eq:c8-4} are less than $.030$ and $.069$, and the second is less than $.036$ for $Q\le.39$.

\emph{Slopes for $P\le.20$.} We claim the following bounds. Each row holds for $Q\ge q_l$ and $P$ in the given interval.
\begin{equation}\label{eq:c8-table}
\begin{array}{c|c|cc|cc}
 P&q_l&R\ge&g\ge&w/P\le&S/P\ge\\\hline
 (0,.036]&.34&.580&.554&1.051&.385\\
 &.37&.690&.659&1&.429\\
 &.38&.720&.688&.977&.447\\\hline
 [.036,.075]&.34&.556&.505&1.07&.368\\
 &.38&.683&.620&1&.420\\
 &.39&.726&.660&.983&.435\\\hline
 [.075,.110]&.34&.534&.46&1.09&.350\\
 &.39&.695&.602&1.005&.417\\
 &.40&.730&.644&.986&.433\\\hline
 [.110,.15]&.34&.515&.420&1.10&.34\\
 &.39&.66&.540&1.03&.40\\
 &.410&.729&.615&1&.423\\\hline
 [.15,.20]&.34&.512&.398&1.11&.34\\
 &.39&.639&.500&1.05&.390
\end{array}
\end{equation}
We start with $w\le1.21P$ and $M^\alpha\le1.232$. Since $3.652P-1<0$, $M\le1.2464$ and $M^n,M^\alpha<1.034$. So $R>.34/.694>.489$, $g>.370$ and $\frac wP\le(.630/.34)^{3/17}<1.116$. Then $M\le1+1.034P+(3.266P-1)(.489)$, which is less than $1.039$ at $P=.20$ and less than $.906$ at $P=.15$.

For the last two rows we use $M^n,M^\alpha\le1.00585$, so $R>.51$ and $.63$, respectively, and $M\le1.202-.35R$. In the first of them $M^n\le1.0036$ gives $R>.512$, $g>.397$, $\frac wP<1.11$ and $g>.398$. In the second $M<1$ gives $R>.639$, $g>.496$, $\frac wP<1.05$ and $g>.500$.

Let $P\le.15$, and let $P_0$ be the right end of the interval for $P$. Then $M<1$, so $R>q_l/(1-q_l)$. From $R\ge R_i$ we get $M\le T_i=1+P_0-(1-3.24P_0)R_i$ and then $R\ge q_l/(T_i^{.13}-q_l)$. We carry this out with rounded numbers $s_i\ge T_i$ and $y_i\ge s_i^{.13}$:
\[
\begin{array}{cc|ccc|ccc|c}
P_0&q_l&R_0&s_0&y_0&R_1&s_1&y_1&R\ge\\\hline
.036&.34&.515&.582&.935&.570&.533&.925&.580\\
&.37&.587&.519&.922&.670&.445&.904&.690\\
&.38&.612&.496&.920&.700&.419&.900&.720\\
.075&.34&.515&.686&.954&.553&.657&.950&.556\\
&.38&.612&.612&.941&.676&.564&.932&.683\\
&.39&.639&.592&.937&.712&.537&.925&.726\\
.110&.34&.515&.779&.972&&&&.534\\
&.39&.639&.699&.956&.688&.668&.950&.695\\
&.40&\frac23&.682&.954&.722&.646&.947&.730\\
.150&.34&.515&&&&&&.515\\
&.39&.639&.822&.978&&&&.660\\
&.410&.694&.794&.972&&&&.729
\end{array}
\]

Since $2\kappa\le rg$ and $(1-r)g+w\ge(1-r)R$, we have $h\le(.856-(1-r)R)_+<.54$. The bound $(1+.36\alpha)[1-\alpha^2-\alpha(.40+.97h)]$ decreases in $\alpha$. At $\alpha=.15$ it gives
\begin{equation}\label{eq:c8-5}
 \eta\ge.835771+.153357(1-r)R,\qquad\frac SP\ge\eta-\frac w{2P}.
\end{equation}
The bounds for $\frac wP$ follow from $\frac wP\le(\frac{1-g}Q)^{\alpha/\beta}$, with the exponent $\frac3{17}$ if the base is at least $1$ and $\frac{.118}{.87}$ otherwise. For $g$ we use $g\ge(1-1.21P_0)R$. In the rows $(.110,.40)$ and $(.150,.410)$ we use $1-1.116P_0$, which gives $g>.640$ and $.606$, and after the bound for $\frac wP$ these improve to $.644$ and $.615$. Finally \eqref{eq:c8-5} with $r=.095,.14,.14,.14,.085$ in the five intervals, and $r=0$ for $P<.010$, gives the last column of \eqref{eq:c8-table}.

\emph{The first inequality in \eqref{eq:c8-4}.} Let $\mathsf q(w)=.423(\frac w{.13})^{.13}(\frac{1-w}{.87})^{.87}$ for $w\le.13$ and $\mathsf q(w)=.423$ for $w\ge.13$. By \eqref{eq:logistic} and the monotonicity in $n$ we have $Q\le\mathsf q(w)$. The function $\mathsf q$ is concave and nondecreasing. Its tangent at $.065$, multiplied by $.7733$, has a slope less than $.345$ and an intercept less than $.2975$. So $S\ge CP$ suffices if $C\ge.345c_*$, where $C$ and $c_*$ are the entries for $S/P$ and $w/P$ in \eqref{eq:c8-table}. For $P\le.110$ this holds in all rows except for the first rows of the second and third intervals. In these rows $Q\le.38$ and $Q\le.39$, and the right side is negative or at most $.7733(.39)-.2975<.350(.075)$. For $P\ge.110$ we use $.7733(.423)-.2975<.34(.110)$.

\emph{The second inequality in \eqref{eq:c8-4}.} Let $g_l$ be the entry for $g$ in \eqref{eq:c8-table}, and $q_h$ the next value of $q_l$ in the same interval, or $.423$ in the last row. It suffices that
\begin{equation}\label{eq:c8-6}
 .9783\min\bigl(q_h,\mathsf q(c_*P)\bigr)-.358+.575\mathsf L^2-CP-.245r(g_l-.15)<0 .
\end{equation}
For $P\le.010$ we use $c_*=1.051$ and $C=.385$. The tangent of $\mathsf q(1.051P)$ at $P=.010$ has a slope larger than $3$, and $\mathsf q(.01051)<.345$. So the left side is largest at $.010$, and there it is at most $.9783(.345)-.358+.575(.201)^2-.385(.010)<-.0011$. For $P\ge.110$ we replace the minimum by $q_h$. Since $1.15\mathsf Lr/P<.34$, the left side decreases in $P$ on each interval. With $.575\mathsf L^2<.003503$ at $.110$ and $<.00849$ at $.15$ we get the upper bounds $-.019,-.010,-.003$ on $[.110,.15]$ and $-.024,-.0014$ on $[.15,.20]$.

Let $.010\le P\le.110$. Here $\mathsf L^2$ is convex in $P$ on each piece, because its second derivative is $2r(r-\mathsf L)/P^2$. We replace $.575\mathsf L^2$ by the piecewise linear function with the following values.
\[
\begin{array}{c|ccccccccc}
 P&.010&.018&.026&.036&.050&.065&.075&.090&.110\\\hline
 &.02301&.01196&.00687&.00353&.00061&.000012&.000344&.001435&.003503
\end{array}
\]
On the eight intervals of this table we bound $.9783\,\mathsf q(w)$ by its tangents at $w=.014$, $.022$, $.031$, $.043$, $.056$, $.068$, $.081$, $.096$. They are at most $A_v+B_vw$ with
\[
\begin{array}{c|cccccccc}
 A_v&.30475&.32354&.33870&.35399&.36701&.37702&.38640&.39587\\
 B_v&2.903&1.826&1.244&.824&.558&.396&.269&.162
\end{array}
\]
So on each interval and in each of the three rows the left side of \eqref{eq:c8-6} is at most the minimum of two affine functions of $P$. The minimum is concave, and its maximum is attained at an end of the interval or at the point where the two functions are equal. Multiplied by $-10^5$, the values at the two ends are at least
\[
\begin{array}{c|ccc}
 P&\text{first row}&\text{second row}&\text{third row}\\\hline
 [.010,.018]&1297,\ 270&1734,\ 860&1883,\ 1075\\
 {[.018,.026]}&428,\ 857&920,\ 311&1091,\ 529\\
 {[.026,.036]}&857,\ 1576&308,\ 1000&494,\ 58\\
 {[.036,.050]}&814,\ 1621&417,\ 1297&447,\ 214\\
 {[.050,.065]}&1621,\ 2232&1297,\ 1987&219,\ 109\\
 {[.065,.075]}&2232,\ 2567&1987,\ 2373&143,\ 155\\
 {[.075,.090]}&1300,\ 1716&1311,\ 1827&78,\ 220\\
 {[.090,.110]}&1716,\ 2209&1827,\ 2455&223,\ 563
\end{array}
\]
The two functions are equal inside an interval only in two cases. In the first row on $[.018,.026]$ this happens at a point between $.0200$ and $.0201$, and the value there is less than $-.00244$. In the second row on $[.026,.036]$ it happens between $.0265$ and $.0267$, and the value is less than $-.00275$. This proves \eqref{eq:c8-6} and completes the proof of Proposition~\ref{prop:coupled}.
\section{The height \texorpdfstring{$P$}{P} along a profile for \texorpdfstring{$\beta\ge.85$}{beta >= .85}}\label{app:exc}

In the remaining region $n$ and $\alpha$ are at most $.15$. We use the third test, Proposition~\ref{prop:test3}. Its conditions \eqref{eq:test3before} and \eqref{eq:test3after} contain the product $kA$ with the unfavorable sign, or the square $A^2/\mathcal D$. They are easy when $P$ is not small compared with $n$. We have $P\to0$ as $s\to0$. As $s\to\infty$, $P$ stays away from zero, but in between it may increase and decrease repeatedly. So we must control $P$ after it has come down from its first rise. This is the purpose of this appendix. It contains four estimates for a single profile.
\begin{enumerate}
\item An upper bound for the height $Q$ when $P\ge.40$, and from this an upper bound $\mathsf M$ for $P$ (Subsection~\ref{subsec:ascent}).
\item An inequality along every part where $P$ decreases. It bounds $Q$ from below at the time when $P$ comes down to a level $p_*$ (Subsection~\ref{subsec:fall}).
\item A monotone quantity for $P\le.12$, built from both slopes. It carries the bound from that time to the whole component of $\{P<p_*\}$ (Subsection~\ref{subsec:compslope}).
\item A comparison of the heights at $s$ and $s/8$ (Subsection~\ref{subsec:scale}).
\end{enumerate}
No estimate assumes that $P$ or $Q$ is monotone. In this and the following appendices we put
\begin{equation}\label{eq:exc-not}
 r=\frac nm,\qquad W_P=P(2P)^{\alpha/m},\qquad\Psi_n(v)=n\log\frac nv+\beta\log\frac\beta{1-v},\qquad\mathsf F=Q\ell .
\end{equation}
By \eqref{eq:crossing} and \eqref{eq:jensen}, $W_P\le w\le P(u/Q)^{\alpha/\beta}\le PQ^{-\alpha/\beta}$. Since $e^y\ge1+y$ and $-v\log2v\le\frac1{2e}$, we have $w\ge P-\frac\alpha{2em}$. By \eqref{eq:tilt2} and $\dot Q/Q=n-w$,
\begin{equation}\label{eq:exc-F}
 \frac{\dot P}P=g-\alpha,\qquad\frac{\dot Q}Q=n-w,\qquad\frac{\dot{\mathsf F}}{\mathsf F}=n-J,\qquad J=PM_\alpha(1+R).
\end{equation}
For the mean $M$ we use \eqref{eq:tiltb2} in the form
\begin{equation}\label{eq:exc-M}
 M\le1+PM_\alpha+(PM_\alpha+2w-1)R,\qquad M_\alpha\le\Bigl(\frac{1+4^\alpha P}{1-Q}\Bigr)^\alpha .
\end{equation}
The second bound is $M_\alpha\le M^\alpha$ with $M\le1+PM^\alpha+QM$ for $M\ge1$ and $M\le4$. It also holds for $M\le1$.

\subsection{The coefficients of the third test}\label{subsec:exc-coeff}

\begin{lemma}\label{lem:exc-coeff}
Let $n\le.15$ and $0<\alpha<n$. Then
\begin{gather}
 1+.57n-.834n^2\le\frac1{\Gamma_\beta}\le1+.58n-.55n^2,\qquad\frac1{\Gamma_\beta}\le1+.578n-.575n^2,\label{eq:exc-g1}\\
 \begin{gathered}
 .42\alpha-.371\alpha^2\le-\log\Gamma_\alpha\le.423\alpha,\\
 1.97\,nQ\le A\le2.01\,nQ,\qquad A\le2nQ\ \ (n\ge.10),
 \end{gathered}\label{eq:exc-g2}\\
 \delta B\ge.721P,\qquad\mathsf K_\alpha(-\delta)\le3.60n-1.60n^2 .\label{eq:exc-g3}
\end{gather}
With $z=k/(2-k)$,
\begin{equation}\label{eq:exc-Kb}
 \mathsf K_\beta(k)\le2.070+(1-.85n)z ,\qquad\mathsf K_\beta(k)\le2.070+(1-1.20n)z\ \text{ if }Q\ge.37 .
\end{equation}
\end{lemma}

\begin{proof}
The bounds for $\Gamma_\beta$ and $\Gamma_\alpha$ are \eqref{eq:gamone} and \eqref{eq:gamtwo}. Since $A/(nQ)=(2-n)/\Gamma_\beta$, the bounds for $A$ follow. Moreover $B/P\ge(1-\alpha^2)(1+.36\alpha)\ge1+.20\alpha$ and $\delta(1+.20\alpha)\ge(1-2n)(1+.20n)\ge.721$.

For $\mathsf K_\alpha(-\delta)$ we separate the first term of the series and use $h_1(\alpha)\le(1-\frac\alpha2)\alpha$. The result increases in $\delta\ge.70$, and $\delta\le1-2\alpha$. This gives
\[
 \mathsf K_\alpha(-\delta)\le\frac\alpha{1-.423\alpha}\Bigl[\frac1{1.5-\alpha}+\frac{1-\alpha/2}{.5+\alpha}+\frac{.70+\alpha/2}{.75+\alpha/2}\Bigr]\le\alpha(3.60-1.60\alpha).
\]
The bracket is convex in $\alpha$, so the second inequality has to be checked only at the ends.

By \eqref{eq:H0}, $\Gamma_\beta\mathsf K_\beta(0)=\beta+\beta H_\beta(0)\le2-n^2[1+(2-n)(1.64-1.23n)]\le2-3.68n^2$. Multiplying by $1/\Gamma_\beta$ we get at most $2.070$. In $\mathsf K_\beta(k)$ the term of the past is $\frac\beta{\Gamma_\beta}(1+z)$. The first future term decreases by $\frac{\beta n(1+\beta/2)k}{(2+k)\Gamma_\beta}$. We use $\frac\beta{\Gamma_\beta}\le1-.42n$ and $\frac{2-k}{2+k}\ge\frac13$. If $Q\ge.37$, then $z\le1-1.8Q\le.334$ by Lemma~\ref{lem:kbound}, so $k\le.501$. This gives \eqref{eq:exc-Kb}.
\end{proof}

\subsection{An upper bound for \texorpdfstring{$Q$}{Q} in terms of \texorpdfstring{$P$}{P}}

\begin{lemma}\label{lem:exc-height}
Let $K$ be a constant with $Q\le K$ for all $s$. If $W_P\ge n$, then $Q\le Ke^{-\Psi_n(W_P)}$. The same holds if the bound $Q\le K$ is known only from the last point with $W_P=n$ on. The right side is a concave function of $W_P$, and for fixed $W_P>n$ it increases in $n$.
\end{lemma}

\begin{proof}
We have $(\log W_P)^{\cdot}=\frac{g-\alpha}m\le1-W_P$, because $g\le1-w\le1-W_P$. Since $W_P\to0$ as $s\to0$, there is a last point with $W_P=n$. From there the derivative of $\Psi_n(W_P)$ is at most $W_P-n\le w-n=-\dot Q/Q$. The function $f=e^{-\Psi_n(v)}$ satisfies $f'/f=\frac{n-v}{v(1-v)}$ and $f''/f=-\frac{n\beta}{v^2(1-v)^2}$. Finally $\partial_n\Psi_n(v)=\log\frac{n(1-v)}{v(1-n)}<0$ for $v>n$.
\end{proof}

\subsection{The compensated slope}\label{subsec:compslope}

Let $P\le.12$. We combine the two slopes in one quantity. Put
\begin{equation}\label{eq:cs-def}
\begin{gathered}
 C=2.2^n,\qquad\mathsf T=\frac Q{C-Q},\qquad\mathsf D=(1.35+.60\mathsf T)\mathsf T,\\
 \mathsf Z=P(u-\mathsf Dw),\qquad q_0=\frac{\alpha C}{\alpha+\beta} .
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:compslope}
Let $0<\alpha<n\le.15$. Where $P\le.12$,
\begin{equation}\label{eq:cs-1}
 \dot{\mathsf Z}\ge(-\alpha+\mathsf T\ell)\mathsf Z+.06\,\mathsf TPw .
\end{equation}
So $\mathsf Z$ stays positive once it is positive, and on every interval with $P\le.12$, $Q\ge q_0$ and $\mathsf Z>0$ the quantity $\mathsf Z^nQ^\alpha(1-Q/C)$ increases.
\end{lemma}

\begin{proof}
Let $V=M_2/M_1$. We first show $V<2.2$. By Lemma~\ref{lem:secondtilt},
\[
 V\le2+Q(V-3\ell)V^{-n}+P(V-3g)V^{-m}.
\]
If $Q\le.02$, we omit the negative terms, divide by $V$ and use $2+.02(2.2)+.12(2.2)^{.15}<2.2$. Otherwise $w\le PQ^{-\alpha/\beta}\le.12(50)^{3/17}<.24$. For $V\ge2.2$ the right side is then at most $2+.5(V-2.2)+.12V^{.15}<V$. By Jensen's inequality for the density with one more factor $v$, $CM_\beta\ge M_1$.

Put $Y=Pu$ and $h=g+\ell$. By \eqref{eq:tilt2} and \eqref{eq:tilt3},
\[
 hM_1=gw+\ell u+QhM_\beta+J\ell,\qquad\dot Y=-\alpha Y+PQhM_\beta,\qquad\dot w=\ell(J-w).
\]
Hence $\dot Y\ge(-\alpha+\mathsf T\ell)Y+\mathsf TP(gw+J\ell)$. We write $\mathsf D=\mathsf a_0\mathsf T$ with $\mathsf a_0=1.35+.60\mathsf T$. With $\dot{\mathsf T}=\mathsf T(1+\mathsf T)(n-w)$ and $\dot P=P(g-\alpha)$ we get
\[
 \dot{\mathsf Z}-(-\alpha+\mathsf T\ell)\mathsf Z\ge\mathsf TPw\Bigl[\beta\mathsf a_0(1+\mathsf T)+(1-\mathsf a_0)\Bigl(g+\frac{J\ell}w\Bigr)-.60\,\mathsf T(1+\mathsf T)(n-w)\Bigr].
\]
By \eqref{eq:tiltb1}, $J\ell/w\le(1+R)\ell=h$, and so $g+J\ell/w\le3$. The bracket is at least
\[
 .85(1.35+.60\mathsf T)(1+\mathsf T)-3(.35+.60\mathsf T)-.09\mathsf T(1+\mathsf T)=.0975-.2325\mathsf T+.42\mathsf T^2>.06 .
\]
This proves \eqref{eq:cs-1}. The logarithmic derivative of $\mathsf Z^nQ^\alpha(1-Q/C)$ is at least $n(-\alpha+\mathsf T\ell)+(\alpha-\mathsf T)(n-w)=w(\mathsf T\beta-\alpha)$, and $\mathsf T\beta\ge\alpha$ for $Q\ge q_0$.
\end{proof}

For $n\ge.07$ we need a larger growth when $Q$ rises above $.18$.

\begin{lemma}\label{lem:growth}
Let $.07\le n\le.15$, $\alpha\le.13$, $\alpha<n$, and let $p_*\le.108$ be such that $w<n$ whenever $P\le p_*$ and $Q\ge.18$. Put
\[
 V_0=\frac{2-2.67q}{1-.89q},\qquad E(q)=\frac{1.126}{(1.126-q)^2}\Bigl(\log\frac{2.2}{V_0}-\frac{.006}{2-2.67q}\Bigr).
\]
On an interval where $P\le p_*$, $\mathsf Z>0$ and $Q$ increases from $.18$ to $q\le.44$, $\mathsf Z^nQ^\alpha(1-Q/C)$ grows at least by the factor $\exp\bigl(n\int_{.18}^qE\bigr)$. The function $E$ is positive, increasing and convex on $[.18,.44]$.
\end{lemma}

\begin{proof}
The bound for $V$ in the last proof gives $V\le V_0+\frac{1.126P+2.67Qw}{1-.89Q}$, since $3(1-w)>2.2$. Here we first use $2.2^{-.15}>.888$, which gives $V<2.065$, since $w\le.108(.18)^{-.13/.85}<.141$. Then $2.065^{-.15}>.89$. Let $\bar V$ be the minimum of this bound and $2.2$. By \eqref{eq:crossing}, $P\le w(2w)^{-\alpha}\le1.46w+.005$. So
\[
 \log\frac{2.2}{\bar V}\ge\log\frac{2.2}{V_0}-\frac{.006+(1.65+2.67Q)w}{2-2.67Q}.
\]
In the lower bound for $\dot Y$ we gain $P\bigl(\frac Q{\bar V^n-Q}-\mathsf T\bigr)(\ell u+gw+J\ell)\ge\mathsf Z\ell\bigl(\frac Q{\bar V^n-Q}-\mathsf T\bigr)$. So in addition to the growth in Lemma~\ref{lem:compslope}, the derivative of $\log\mathsf Z$ with respect to $Q$ gains at least
\[
 \frac{w(\beta\mathsf T-\alpha)}{nQ(n-w)}+\frac C{(C-Q)^2}\log\frac{2.2}{\bar V}.
\]
Here we use $n\ell\ge n-w$, $C-\bar V^n\ge n\bar V^n\log\frac{2.2}{\bar V}$ and $\frac{\bar V^n}{\bar V^n-Q}\ge\frac C{C-Q}$. We replace $C$ by $1.126$ in the last factor. The first term pays for the term with $w$, because
\[
 \frac1{.15^2}\Bigl(\frac{.85}{1.126-Q}-\frac{.13}Q\Bigr)>\frac{1.126}{(1.126-Q)^2}\cdot\frac{1.65+2.67Q}{2-2.67Q}.
\]
The left side increases. We compare its values at $.18$ and $.26$ with the values of the right side at $.26$ and $.44$. The bracket in $E$ has the derivative
\[
 \frac{.89-.006(2.67)\frac{1-.89q}{2-2.67q}}{(1-.89q)(2-2.67q)},
\]
which is positive and increasing.
\end{proof}

\subsection{Parts where \texorpdfstring{$P$}{P} decreases}\label{subsec:fall}

\begin{lemma}\label{lem:fall}
Let $0<\alpha<n\le.15$, and let $P<\mathsf M$ for all $s$. Let $0<p_*<\mathsf M$ and $L>0$, let $V_+\ge n$ be a piecewise continuous function on $[p_*,\mathsf M]$, and put
\[
 \mathsf S(P)=\int_{p_*}^P\frac{V_+(v)-n}v\dd v,\qquad f=\frac{L\mathsf F}\alpha .
\]
Suppose that $g<\alpha$ whenever $P\ge p_*$ and $f<1$. Suppose further that
\begin{equation}\label{eq:fall-sign}
 (V_+-n)(g-L\mathsf F)+(\alpha-L\mathsf F)(J-V_+)\le0
\end{equation}
at all points with $P\ge p_*$, $f\le1$ and $\mathsf S(P)+\alpha(f-1-\log f)\ge\mathsf S(\mathsf M)$. If $P$ comes down to $p_*$ at a point with $f<1$, then at this point
\begin{equation}\label{eq:fall}
 -\alpha\log\mathsf F+L\mathsf F\le\mathsf S(\mathsf M)+\alpha\Bigl[1+\log\frac L\alpha\Bigr].
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:exc-F} the left side of \eqref{eq:fall-sign} is the derivative of $\mathsf S(P)-\alpha\log\mathsf F+L\mathsf F$, which equals $\mathsf S(P)+\alpha(f-\log f)+\alpha\log\frac L\alpha$. Starting from the point with $P=p_*$ we go back in $x$ as long as $f<1$. On this part $g<\alpha$, so $P$ increases as we go back. Since $P\to0$ as $x\to-\infty$, we reach a point with $f=1$. There $\mathsf S(P)+\alpha(f-1-\log f)=\mathsf S(P)\le\mathsf S(\mathsf M)$. By \eqref{eq:fall-sign} this function cannot exceed $\mathsf S(\mathsf M)$ afterwards.
\end{proof}

To verify \eqref{eq:fall-sign} we use the following remark. By \eqref{eq:tiltb4}, where the denominator is positive,
\begin{equation}\label{eq:fall-y}
 y:=\frac g{\mathsf F}=\frac RQ\le\frac1{P^r-(1-r)Q} .
\end{equation}

\begin{lemma}\label{lem:fallsign}
Suppose that on an interval for $P$ and for $0<f\le1$ we have
\[
 Q\le\alpha(j+sf),\quad y\le\frac1{U-Df},\quad M_\alpha\le1+\nu\alpha,\quad V_+=(1+\lambda\alpha)P,\quad z\le\frac{V_+-n}{\alpha P}
\]
with constants $j,s,U,D,\nu,\lambda,z\ge0$, $U-D>1/L$ and $\alpha\le\alpha_0$. Put $e=(\lambda-\nu)U-(1+\nu\alpha_0)j$ and $i=(\lambda-\nu)D+(1+\nu\alpha_0)s$. Then \eqref{eq:fall-sign} holds if
\begin{equation}\label{eq:fall-quad}
 zf\Bigl(U-Df-\frac1L\Bigr)\ge(1-f)(if-e)\qquad(0<f\le1).
\end{equation}
This is the case if $e>0$ and $i-zD<\bigl(\sqrt e+\sqrt{z(U-D-1/L)}\bigr)^2$.
\end{lemma}

\begin{proof}
We have $g-L\mathsf F=\mathsf F(y-L)\le-\mathsf FL\,\frac{U-Df-1/L}{U-Df}$ and
\[
 \frac{J-V_+}P=M_\alpha(1+yQ)-1-\lambda\alpha\le\alpha\,\frac{if-e}{U-Df}.
\]
We insert this in \eqref{eq:fall-sign}, divide by $\alpha^2P$, and use $L\mathsf F=\alpha f$. The difference of the two sides of \eqref{eq:fall-quad} is
\[
 e(1-f)^2+z\Bigl(U-D-\frac1L\Bigr)f^2+\Bigl[e+z\Bigl(U-\frac1L\Bigr)-i\Bigr]f(1-f),
\]
and the last condition makes this quadratic form in $(1-f,f)$ nonnegative.
\end{proof}

The estimate \eqref{eq:fall} holds at the point where $P$ comes down to $p_*$. For the component of $\{P<p_*\}$ that follows we use $\mathsf Z$.

\begin{lemma}\label{lem:barrier}
Let $c>0$ be a constant. Where $P\le.12$ and $0<\mathsf Z\le n/c$, put $z=c\mathsf Z/n$. Then
\begin{equation}\label{eq:barrier}
 \frac d{dx}\Bigl[n(z-1-\log z)-\alpha\log\mathsf F+\frac{\mathsf F}C\Bigr]\le-(n-c\mathsf Z)\frac{\mathsf F\,\mathsf T}C+\Bigl(\alpha-\frac{\mathsf F}C\Bigr)(J-c\mathsf Z).
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:compslope}, $\dot{\mathsf Z}/\mathsf Z\ge-\alpha+\mathsf T\ell=-\alpha+\frac{\mathsf F}{C-Q}$. We multiply by $c\mathsf Z-n\le0$, use \eqref{eq:exc-F} and $\frac1{C-Q}=\frac{1+\mathsf T}C$.
\end{proof}

\subsection{Two scales}\label{subsec:scale}

\begin{lemma}\label{lem:scale}
Let $L_8=2.270$, $2.320$, $2.343$ for $n$ in $[.07,.10]$, $[.10,.125]$, $[.125,.15]$, respectively. Then
\begin{equation}\label{eq:scale}
 P(s)\bigl(1-L_8Q(s)\bigr)\ge.90\cdot8^{-\alpha}P(s/8)\,u(s/8).
\end{equation}
Moreover, for $\theta\ge0$,
\begin{equation}\label{eq:scale-w}
 w(se^{-\theta})\ge\frac{w(s)e^{-\theta}}{1-(1-e^{-\theta})w(s)},\qquad Q(s/8)\ge\frac{8^{-n}Q(s)}{1-.875W_P(s)}.
\end{equation}
\end{lemma}

\begin{proof}
The second line follows by integration of $\dot w\le w(1-w)$ and $\dot Q/Q=n-w$. For \eqref{eq:scale} it suffices that for all $v>0$
\begin{equation}\label{eq:scale-k}
 v^\beta\bigl[1-e^{-v}-.90\,j(v/8)\bigr]\ge L_8\,j(v).
\end{equation}
Indeed we have
\[
 \int_0^\infty j(sx)\varphi\dd x=s^{\alpha+\beta}PQ,\qquad P=s^{-\alpha}\int_0^\infty(1-e^{-sx})x^\beta\varphi\dd x,\qquad Pu=s^{-\alpha}\int_0^\infty j(sx)x^\beta\varphi\dd x .
\]
We insert $v=sx$ in \eqref{eq:scale-k}, integrate against $\varphi$ and divide by $s^{\alpha+\beta}$.

Let $v\le3$. By the proof of Lemma~\ref{lem:Dbounds}, $\frac{v(1-e^{-v})}{j(v)}\ge2+\frac v3+\frac{v^2}{18}$. Moreover $j(v/8)\le\frac{v^2}{128}$. The function $\frac1{1-e^{-v}}-\frac1v$ increases and is at most $.60$ at $v=1$ and $.80$ at $v=3$. So the left side of \eqref{eq:scale-k} divided by $j(v)$ is at least
\[
 v^{-n}\Bigl(2+\frac v3+\frac{v^2}{18}\Bigr)\Bigl(1-\frac{.90v(1+c'v)}{128}\Bigr)
\]
with $c'=.60$ for $v\le1$ and $c'=.80$ for $v\le3$. For $v\le1$ this exceeds $v^{-n}(2+.319v+.042v^2)\ge v^{-n}(1.9858+.3677v)$. The minimum over $v>0$ of $v^{-n}(a+bv)$ is $\frac a{1-n}\bigl(\frac{(1-n)b}{na}\bigr)^n$, and it exceeds $L_8$ at the smallest $n$ of each interval. For $1\le v\le3$ we use $v^{-.15}(2+.319v+.030v^2)$. This is increasing and equal to $2.349$ at $v=1$.

For $v\ge3$ the bracket in \eqref{eq:scale-k} is positive, so we may take $\beta=.85$. On $[3,12]$ the derivative of the left side with respect to $\log v$, divided by $v^{.85}$, is at least
\[
 .085+.90e^{-y}[.85(1+y)-y^2]>.085-.90(.70)(.125)>0,\qquad y=\frac v8 .
\]
At $v=3$ the left side exceeds $2.54(.95-.90(.056))>2.343\,j(4)$, and at $v=4$ it exceeds $3.2(.98-.09)>2.343$. For $v\ge12$ we use the following lower bounds.
\[
\begin{array}{c|ccccc}
 v\in&[12,18]&[18,28]&[28,36]&[36,44]&[44,\infty)\\\hline
 v^{.85}\ge&8&11&16&20&24\\
 1-e^{-v}-.90j(v/8)\ge&.40&.22&.15&.12&.0999
\end{array}
\]
Each product exceeds $2.343$.
\end{proof}

\subsection{The maximum of \texorpdfstring{$P$}{P}}\label{subsec:ascent}

Let $[n_1,n_0]$ be one of the intervals in the following table, and let $\alpha\le\alpha_0$. We write
\[
 \epsilon=n_0-n\ge0,\qquad\zeta=\alpha_0-\alpha\ge0 .
\]
\begin{equation}\label{eq:ascent-table}
\setlength\arraycolsep{4pt}
\begin{array}{c|cc|c|ccc}
 \text{row}&n&\alpha_0&W_0&K&q_*&\mathsf M\\\hline
 1&[.125,.15]&.13&.20&.421+.14\epsilon&.354+.17\zeta-.53\epsilon&.516+1.60\zeta-.65\epsilon\\
 2&[.10,.125]&.125&.20&.4245+.18\epsilon&.333+.18\zeta-.58\epsilon&.490+1.73\zeta-1.27\epsilon\\
 3&[.07,.10]&.10&.20&.429+.42\epsilon&.304+.30\zeta-.60\epsilon&.479+1.89\zeta-1.14\epsilon\\
 4&[.06,.07]&.07&.19&.440+.40\epsilon&.282+.35\zeta-.45\epsilon&.487+1.96\zeta-.49\epsilon\\
 5&[.05,.06]&.06&0&.444+.45\epsilon&.270+.32\zeta-.45\epsilon&.614-2.20\alpha\\
 6&(0,.05]&.05&0&.4485+e_0&.258+.37\zeta-.45\epsilon&\mathsf M_6
\end{array}
\end{equation}
Here $e_0=\mathsf K(n)-\mathsf K(.05)$ and $\mathsf M_6=.606-1.63\alpha-\alpha\log\frac{.106}\alpha-.52\epsilon$. In rows 2 to 6 we have $\zeta\ge\epsilon$.

\begin{proposition}\label{prop:ascent}
Let $0<\alpha<n$, and let $(\alpha,n)$ belong to a row of \eqref{eq:ascent-table}. Then
\[
 Q\le q_*\quad\text{whenever }P\ge.40,\qquad\text{and}\qquad P<\mathsf M\quad\text{for all }s .
\]
\end{proposition}

The constants in the table are not natural. They were chosen so that the following two-step argument works. In the first step we follow the profile from $w\approx n$ to the level $P=.40$. While $P$ rises, $W_P$ rises and $Q$ must decrease. A comparison of the two rates gives the bound $q_*$. In the second step the smaller height limits the further increase of $P$. The number $K$ is an upper bound for $Q$. In rows 1 to 5 it follows from the convexity of $Z_\mu$ and from \eqref{eq:ceilings} at the two ends of the row. We insert the following values of $t$ and compare with the value of $K$ in the table.
\[
\begin{array}{c|cccccc}
 n&.15&.125&.10&.07&.06&.05\\\hline
 t&\frac45&\frac45&\frac12&0&0&0\\
 Z_\beta<&.4201&.4233&.4282&.4399&.4438&.4484\\
 K\ge&.421&.4245&.429&.440&.444&.4485
\end{array}
\]
In row 6 we have $Q\le\mathsf K(n)=\mathsf K(.05)+e_0<K$.

\begin{proof}[Proof of Proposition~\ref{prop:ascent}, first step]
\emph{A differential inequality.} Let $z_0=n(2n)^{-\alpha}$, so that $W_P=n$ for $P=z_0$. For $P\ge z_0$ put
\[
 \Phi_0=m\Psi_n(W_P),\qquad\Phi=\Bigl(1+\frac{4\alpha n}{3m}\Bigr)\Phi_0,\qquad\Delta=P^r-(1-r)Q .
\]
We claim
\begin{equation}\label{eq:as-a}
 P\,\frac{d\Phi}{dP}\le\frac{w-n}{1-w},\qquad R\le\frac Q\Delta .
\end{equation}
The second claim is \eqref{eq:tiltb4}. For the first we have $P\Phi_0'(P)=\frac{W_P-n}{1-W_P}$. By \eqref{eq:crossing}, $w\ge W_P+\frac{\alpha W_P^2}{3m}$. The derivative of $\frac{w-n}{1-w}$ is $\frac\beta{(1-w)^2}$, so $\frac{w-n}{1-w}$ is at least $\frac{W_P-n}{1-W_P}+\frac{\beta\alpha W_P^2}{3m(1-W_P)^2}$. The claim follows from $\beta W_P^2\ge4n(W_P-n)(1-W_P)$. This holds since $\beta^2W_P^2-4n(W_P-n)(1-W_P)=((1+n)W_P-2n)^2$.

Put
\[
 c=(1-1.5\alpha)^2,\qquad C=1-r+2.25\alpha(1-W_0).
\]
In all rows $\Delta>0$ and $P^r-(1-r+2.25\alpha(1-W_P))Q>0$ for $P\ge z_0$. We claim
\begin{equation}\label{eq:as-b}
 -c\,\dot Q\ge\bigl[P^r-CQ-2.25\alpha(W_0-W_P)Q\bigr]\dot\Phi .
\end{equation}
For $\dot P\le0$ the left side is nonnegative, since $w\ge W_P\ge n$, and the right side is not positive. For $\dot P>0$ we have $\dot\Phi\le(w-n)\bigl(\frac Q\Delta-\frac\alpha{1-W_P}\bigr)$ by \eqref{eq:as-a}. Now $-\dot Q=Q(w-n)$, and \eqref{eq:as-b} follows from the identity
\[
 cQ-\bigl(\Delta-2.25\alpha(1-W_P)Q\bigr)\Bigl(\frac Q\Delta-\frac\alpha{1-W_P}\Bigr)=\frac{\alpha\bigl(\Delta-1.5(1-W_P)Q\bigr)^2}{(1-W_P)\Delta}\ge0 .
\]
In rows 5 and 6 we use this with $W_0=0$ and may omit the term with $W_P$. For $\dot P\le0$ this requires $P^r\ge CQ$, which holds since $P^r\ge n^{n/(1-n)}>.835$ and $C\le1.072$.

\emph{Integration.} Consider a point with $P\ge.40$. Before it there is a last point with $P=z_0$, and after that a first point with $P=.40$. Between these two points $Q$ does not increase. Let $d=\Phi(.40)$ and $h=Cd/c$, and suppose that $Q\ge q_*$ at the second point. We multiply \eqref{eq:as-b} by $e^{-C\Phi/c}$ and integrate. In rows 1 to 4 the term with $W_0-W_P$ has the right sign after integration:
\begin{equation}\label{eq:as-c}
 \int(W_0-W_P)e^{-C\Phi/c}Q\,\dot\Phi\dd x\le0 .
\end{equation}
We show this below. Then
\[
 c\bigl(K-q_*e^{-h}\bigr)\ge\int_0^de^{-C\Phi/c}P^r\dd\Phi ,
\]
where $P$ is regarded as a function of $\Phi$. The function $\Phi_0$ vanishes to first order in $\log(P/z_0)$ at $0$, and its second derivative $\frac{\beta W_P}{m(1-W_P)^2}$ with respect to $\log P$ increases. So $\Phi/\log^2(P/z_0)$ is increasing, and with $\theta=\Phi/d$
\begin{equation}\label{eq:as-d}
 \log\frac P{z_0}\ge\sqrt\theta\,\log\frac{.40}{z_0},\qquad W_P\ge n\exp\Bigl(\sqrt\theta\,\log\frac{W_{.40}}n\Bigr).
\end{equation}
The mean of $\sqrt\theta$ on $[0,1]$ with the weight $e^{-h\theta}$ decreases in $h$. It is at least $\eta_0=.635$ for $h\le.44$ and at least $\eta_0=.62$ for $h\le.634$, by integration of Taylor polynomials. Jensen's inequality gives
\[
 \int_0^de^{-C\Phi/c}P^r\dd\Phi\ge A_*\int_0^de^{-C\Phi/c}\dd\Phi,\qquad A_*=\exp\bigl\{r[\eta_0\log.40+(1-\eta_0)\log z_0]\bigr\}.
\]
Since $\frac h2\coth\frac h2\le1+\frac{h^2}{12}$, we conclude
\begin{equation}\label{eq:as-e}
 d\Bigl[A_*-\frac C2(K+q_*)\Bigr]\le(K-q_*)\Bigl[c+\frac{C^2d^2}{12c}\Bigr].
\end{equation}
We show that this is false in every row.

\emph{Proof of \eqref{eq:as-c}.} Let $f=W_0-W_P$ as a function of $\Phi$, let $f_\pm\ge0$ be its positive and negative parts, and $\mathsf H(\Phi)=\int_0^\Phi fe^{-C\Phi'/c}\dd\Phi'$. An integration by parts against the nonincreasing function $Q$ bounds the integral by
\[
 K\int_0^df_+\dd\Phi-q_*e^{-h}\int_0^df_-\dd\Phi .
\]
In all four rows $Ke^h/q_*<2.5$. So it suffices that the second integral is at least $2.5$ times the first. Since $\int(f_--f_+)=\int(W_P-W_0)$, this holds if $\int_0^d(W_P-W_0)\dd\Phi\ge1.5\int_0^df_+\dd\Phi$. By \eqref{eq:as-d}, $W_P\ge n_1e^{l\sqrt\theta}$, where $l=\log(W_{.40}/n_1)$ and $W_{.40}$ may be replaced by a lower bound. We use $W_{.40}>.386$ in rows 1 and 2 and $W_{.40}>.39$ in rows 3 and 4. In row 1 we may use the lower bound with $n_1=.10$ as well. The two integrals over $\theta$ are elementary. For example $\int_0^1n_1e^{l\sqrt\theta}\dd\theta=\frac2{l^2}[W_{.40}(l-1)+n_1]$. We get the following bounds for the integrals divided by $d$.
\[
\begin{array}{c|cc}
 \text{row}&\int(W_P-W_0)>&\int f_+<\\\hline
 1,2&.035&.019\\
 3&.036&.022\\
 4&.037&.023
\end{array}
\]
This proves \eqref{eq:as-c}.

\emph{The bound for $h$.} In rows 1 to 4, $d$ is at most $.227$, $.227$, $.29$ and $.31$. In rows 5 and 6 it is at most $.334$ and $.511$. To see this we use $m(1+\frac{4\alpha n}{3m})\le1$ and $W_{.40}\le.40$, and we bound $\Psi_n(.40)$ by its value at the smallest $n$ of the row. We have $c\ge(1-1.5\alpha_0)^2$, which is at least $.648$, $.660$, $.7225$, $.801$, $.8281$ and $.8556$. With the bounds for $C$ below we get $h<.44$ in rows 1 to 5 and $h<.634$ in row 6.

\emph{The contradiction.} We insert the following bounds into \eqref{eq:as-e}.
\begin{equation}\label{eq:as-f}
\begin{array}{c|lll}
 \text{row}&d\ge d_*&A_*\ge&C\le\\\hline
 1&.1205+1.06\epsilon+.11\zeta&.810+.68\epsilon&1.062+1.15\epsilon-1.60\zeta\\
 2&.1515+1.24\epsilon+.11\zeta&.832+.68\epsilon&1.083+1.15\epsilon-1.63\zeta\\
 3&.1954+1.53\epsilon+.18\zeta&.859+.85\epsilon+.049\zeta&1.069+1.112\epsilon-1.676\zeta\\
 4&.258+1.60\epsilon+.16\zeta&.892&1.053+1.08\epsilon-1.74\zeta\\
 5&.282+1.22\epsilon+.18\zeta&.904+1.02\epsilon&1.072+1.07\epsilon-2.18\zeta\\
 6&.309+1.90e_0+1.24\epsilon+.18\zeta&.915+1.10\epsilon&1.060+1.06\epsilon-2.19\zeta
\end{array}
\end{equation}
The bounds for $C$ follow from $r\ge\frac{n_0}{1-\alpha_0}-\frac\epsilon{1-\alpha_0}-\frac{n_0\zeta}{(1-\alpha_0)^2}$.

For $A_*$ we compute the value at $\epsilon=\zeta=0$ and the derivatives
\begin{align*}
 \partial_\epsilon\log A_*&=\frac{-\eta_0\log.40-(1-\eta_0)(\log z_0+m)}m,\\
 \partial_\zeta\log A_*&=-\frac n{m^2}\bigl[\eta_0\log.40-(1-\eta_0)\log2\bigr]>0 .
\end{align*}
The first one is estimated from below with an upper bound for $z_0$. In row 3, for example, $z_0\le.10(.20)^{-.10}$ gives the lower bound $.99$.

For $d$ we start from
\[
 \Phi_0(.40)=m\beta\log\frac\beta{1-W_{.40}}-n\log\frac{.40}{z_0}
\]
at $\epsilon=\zeta=0$. Direct substitution gives the following values.
\[
\begin{array}{c|cccccc}
 \text{row}&1&2&3&4&5&6\\\hline
 W_{.40}>&.38687&.38744&.39019&.3933&.3943&.3953\\
 z_0>&.17540&.14864&.1174&.0803&.068&.056\\
 \Phi_0(.40)>&.1172&.1485&.1926&.2567&.281&.3084
\end{array}
\]
The derivative of $\Phi_0(.40)$ with respect to $\epsilon$ is $m\log\frac{\beta W_{.40}}{n(1-W_{.40})}$. It exceeds $1.10$, $1.28$, $1.57$ and $1.9$ in rows 1 to 4. In rows 5 and 6 we use the exact increment for fixed $\alpha$,
\[
 m\Bigl[\log\frac{\mathsf K(n)}{\mathsf K(n_0)}+\epsilon\log\frac{6W_{.40}}{1-W_{.40}}\Bigr].
\]
It is at least $1.26\epsilon$ in row 5 and at least $1.90e_0+1.28\epsilon$ in row 6, because $\mathsf K(n)\le\frac12$. The derivative with respect to $\zeta$ is
\[
 \int_{z_0}^{.40}\frac{\beta(2P)^{\alpha/m}}{m^2(1-W_P)^2}\log\frac1{2P}\dd P .
\]
For this we note that the integrand of $\Phi_0$ vanishes at $z_0$. We restrict the integral to $[.176,.40]$ in rows 1 and 2 and to $[.118,.40]$ in the other rows. There we use $(2P)^{\alpha/m}>.85$ and the tangent $(1-.85P)^{-2}\ge.85+2.97P$. The integrals of $\log\frac1{2P}$ and $P\log\frac1{2P}$ exceed $.129$ and $.0339$ in rows 1 and 2, and $.20$ and $.044$ in the other rows. So the derivative exceeds $.15$ in rows 1 and 2 and $.22$ otherwise. Finally we multiply by $1+\frac{4\alpha n}{3m}$. We keep this factor only on the values at $\epsilon=\zeta=0$, and there we subtract a linear bound for its decrease. In row 3 this bound is $\frac{4\alpha n}{3m}\ge.01481-.149\epsilon-.165\zeta$. In rows 1 and 2 the coefficients of $\epsilon$ and $\zeta$ are at most $.20$ and $.265$, in row 4 they are $.102$ and $.109$, and in rows 5 and 6 they are at most $.091$. This proves \eqref{eq:as-f}.

In \eqref{eq:as-e} we may replace $d$ by $d_*$, because the derivative of the left side exceeds that of the right side. Multiplication of the bounds in \eqref{eq:as-f}, the chord of $c$ and the chord of $d_*^2$ give the following bounds for the two brackets in \eqref{eq:as-e}.
\[
\begin{array}{c|lll}
 \text{row}&A_*-\frac C2(K+q_*)\ge&K-q_*=&c+\frac{C^2d_*^2}{12c}\le\\\hline
 1&.398+.43\epsilon+.51\zeta&.067+.67\epsilon-.17\zeta&.657+2.71\zeta\\
 2&.421+.45\epsilon+.50\zeta&.0915+.76\epsilon-.18\zeta&.669+2.72\zeta\\
 3&.467+.53\epsilon+.50\zeta&.125+1.02\epsilon-.30\zeta&.728+.10\epsilon+2.79\zeta\\
 4&.510-.37\epsilon+.44\zeta&.158+.85\epsilon-.35\zeta&.813+2.85\zeta\\
 5&.521+.63\epsilon+.59\zeta&.174+.90\epsilon-.32\zeta&.838+.10\epsilon+2.89\zeta\\
 6&.540+.94\epsilon+.56\zeta-.53e_0&.1905+e_0+.45\epsilon-.37\zeta&.8665+.12\epsilon+2.91\zeta+.17e_0
\end{array}
\]
We multiply out. In each row the product of $d_*$ and the first bracket is larger than the product of the other two.
\begin{itemize}
\item In row 1 the constant in the difference exceeds $.003$, and the linear part is nonnegative. In row 2 the constant exceeds $.0025$, and the linear part is at least $-.007\zeta$. In both rows the quadratic part is at least $.45\epsilon^2+.51\zeta^2-1.40\epsilon\zeta\ge-.52\epsilon^2$, and $\epsilon\le.025$.
\item In row 3 the constant is positive and the coefficients of $\epsilon$ and $\zeta$ exceed $.051$ and $.062$. The quadratic part is at least $.70\epsilon^2+.92\zeta^2-1.96\epsilon\zeta$.
\item In row 4 the constant exceeds $.003$, the linear coefficients are positive, and the negative quadratic terms are at most $1.78\epsilon\zeta+.60\epsilon^2<.0014$.
\item In row 5 the difference exceeds $.025\zeta+.03\epsilon-1.75\epsilon\zeta\ge0$, since $\epsilon\le.01$.
\item In row 6 we have $0\le e_0\le1.04\epsilon$ by convexity. The difference exceeds
\[
 .03\zeta+.53\epsilon-.04e_0-1.18e_0^2-1.90e_0\zeta-.42\epsilon\zeta\ge0 .
\]
\end{itemize}
This contradicts \eqref{eq:as-e}. So $Q<q_*$ at the first point with $P=.40$. Since $Q$ does not increase as long as $P\ge z_0$, the bound holds at the given point with $P\ge.40$ as well.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ascent}, second step]
Suppose that $P$ reaches $\mathsf M$. We consider the part from the last point with $P=.40$ before this to the first point with $P=\mathsf M$. There $Q\le q_*$.

\emph{A necessary inequality.} In rows 3 to 6 let $\kappa=1.65\alpha$, $e_1=.0045$ and $e_2=.0015$. In rows 1 and 2 let $\kappa=1.64\alpha$, $e_1=.006$ and $e_2=.002$. By \eqref{eq:crossing}, $w\ge W_P+\frac{\alpha W_P^2}{3m}$. At $P=.40$ the right side decreases in $\alpha$. So it is at least $.3905$ in rows 1 and 2 and at least $.3943$ in rows 3 to 6, and it increases in $P$. Therefore $\frac\alpha{1-w}\ge\kappa$. The proof of \eqref{eq:crossing} also gives
\[
 \frac wP\ge\Bigl(\frac{2P}{1-w/3}\Bigr)^{\alpha/m}.
\]
For $P\ge.44$ the base is at least $1$, and so $w\ge P$. For $.40\le P\le.44$ it is at least $\frac{.80}{1-.39/3}$, and so $w\ge P-e_1$.

Let $w_*=P-e_1$ for $P\le.44$ and $w_*=P$ for $P>.44$. We claim that
\[
 \frac{w_*-n}{1-w_*}\,\frac{\dot P}P\le(w-n)\Bigl(\frac Q{T-\rho Q}-\kappa\Bigr)_+ .
\]
Here $T\le P^r$ and $\rho\ge1-r$ are the constants in the table below, so that $R\le\frac Q{T-\rho Q}$ by \eqref{eq:tiltb4}. If $\dot P>0$, the left side is at most $\frac{w-n}{1-w}(g-\alpha)=(w-n)(R-\frac\alpha{1-w})$. If $\dot P\le0$, the left side is not positive.
\[
\begin{array}{c|cccccc}
 \text{row}&1&2&3&4&5&6\\\hline
 T&.853&.877&.903&.933&.943&.952\\
 \rho&.828&.858&\frac89&.925&.937&.948
\end{array}
\]
For these constants we use that $P^r-(1-r)Q$ decreases in $r$ in the range in question. So we can replace $r$ by its largest value $\frac{n_0}{1-\alpha_0}$, and then $P$ by $.40$. In rows 1 and 2 we first replace $P^r$ by $.40^r$.

We integrate. The left side depends only on $P$, and it does not matter whether $P$ is monotone. The replacement of $P$ by $P-e_1$ on $[.40,.44]$ costs at most $\frac{.04e_1}{.40(.56)^2}<e_2$. On the right side $w-n=-\dot Q/Q$. We obtain $L_1\le L_2$, where
\begin{equation}\label{eq:as-peak}
\begin{aligned}
 L_1&=(1-n)\log\frac{.60}{1-\mathsf M}-n\log\frac{\mathsf M}{.40}-e_2,\\
 L_2&=\int_0^{q_*}\Bigl(\frac q{T-\rho q}-\kappa\Bigr)_+\frac{\dd q}q=\frac1\rho\log\frac T{(1+\rho\kappa)(T-\rho q_*)}-\kappa\log\frac{q_*(1+\rho\kappa)}{\kappa T} .
\end{aligned}
\end{equation}
Here we used $q_*>\frac{\kappa T}{1+\rho\kappa}$. We show that $L_1>L_2$.

\emph{Convexity.} Let a prime denote the derivative along a line in the $(\zeta,\epsilon)$ plane. Then
\begin{align*}
 L_2''&=\frac{\kappa'^2}{\kappa(1+\rho\kappa)}-\frac{2\kappa'q_*'}{q_*}+q_*'^2\Bigl(\frac\rho{(T-\rho q_*)^2}+\frac\kappa{q_*^2}\Bigr),\\
 L_1''&=\mathsf M'^2\Bigl(\frac{1-n}{(1-\mathsf M)^2}+\frac n{\mathsf M^2}\Bigr)+\frac{2\epsilon'\mathsf M'}{\mathsf M(1-\mathsf M)} .
\end{align*}
In rows 1 to 5 the difference $L_2-L_1$ is convex in $\zeta$ for fixed $\epsilon$. To see this we multiply by $\alpha(1+\rho\kappa)$. The first term of $L_2''$ gives $1.65$ in rows 3 to 5 and $1.64$ in rows 1 and 2, and the second term is not negative. The bounds for the product with $L_1''$ increase in $\alpha$, and we may take $\alpha=\alpha_0$. In rows 3, 4 and 5 they are
\begin{gather*}
 1.89^2\alpha(1+1.65\rho\alpha)\Bigl(\frac{.93}{(.332+1.89\alpha)^2}+\frac{.10}{.479^2}\Bigr)<1.65,\\
 1.96^2\alpha(1+1.65\rho\alpha)\Bigl(\frac{.94}{(.3758+1.96\alpha)^2}+\frac{.07}{.487^2}\Bigr)<1.65,\\
 2.20^2\alpha(1+1.65\rho\alpha)\Bigl(\frac{.94}{(.386+2.20\alpha)^2}+\frac{.06}{.482^2}\Bigr)<1.65 .
\end{gather*}
In rows 1 and 2 let $\mathsf M_0=.724$ and $.70625$ be the values of $\mathsf M$ at $\alpha=\epsilon=0$, and let $s=1.60$ and $1.73$. Then
\[
 L_1''\le s^2\Bigl(\frac{1-n_0+.025}{(1-\mathsf M_0+s\alpha)^2}+\frac{n_0}{\mathsf M_{\min}^2}\Bigr),\qquad\mathsf M_{\min}=.499,\ .490 .
\]
The last term exceeds the second term of $L_2''$ by less than $.10$. The first term multiplied by $\alpha(1+\rho\kappa)$ increases in $\alpha$. With $.10\alpha(1+1.64\rho\alpha)$ added it is less than $1.64$ at $\alpha=\alpha_0$.

\emph{Rows 2 and 3.} Here $\epsilon\le\zeta\le\alpha_0$ and $\epsilon\le\epsilon_0$ with $\epsilon_0=.025$ and $.03$. The difference $L_2-L_1$ is also convex along the line $\zeta=\epsilon$. In row 2,
\[
 L_2''\ge\frac{1.64}{.125(1+.858(.205))}-\frac{3.28(.40)}{.323}>7,\qquad L_1''\le.46^2\Bigl(\frac{.90}{.498^2}+\frac{.125}{.49^2}\Bigr)+\frac{.92}{.49(.498)}<5 .
\]
In row 3, $L_2''>14-\frac{3.30(.30)}{.295}$ and $L_1''<.75^2(5.45)+\frac{1.50}{.479(.431)}$. On the line $\zeta=\alpha_0$, that is for $\alpha=0$, the difference $L_2-L_1$ increases in $\epsilon$. Indeed $L_2'=-\frac{.58}{T-\rho q_*}>-1.1$ in row 2 and $L_2'=-\frac{.60}{T-\rho q_*}>-1$ in row 3, whereas
\begin{align*}
 L_1'&\le\log\frac{.60(.70625)}{.40(.29375)}-1.27\Bigl(\frac{.875}{.3255}-\frac{.125}{.6745}\Bigr)<-1.1\quad\text{in row 2},\\
 L_1'&<1.11-1.14\Bigl(\frac{.90}{.3662}-\frac{.10}{.6338}\Bigr)<-1\quad\text{in row 3}.
\end{align*}
So we have to consider only the points $(\zeta,\epsilon)=(0,0)$, $(\epsilon_0,\epsilon_0)$ and $(\alpha_0,\epsilon_0)$.

\emph{Row 1.} On the lines $\zeta=0$ and $\zeta=\alpha_0$ the function $L_2$ is convex and $L_1$ is concave in $\epsilon$, because $.65^2\bigl(\frac{.875}{.276^2}+\frac{.15}{.499^2}\bigr)<\frac{1.30}{.25}$. So it suffices to consider the four corners of the rectangle.

\emph{Row 4.} On the lines $\zeta=\epsilon$ and $\zeta=.07$ the difference $L_2-L_1$ decreases in $\epsilon$. On the first line $\mathsf M=.487+1.47\epsilon$ and $q_*=.282-.10\epsilon$, and
\[
 L_2'\le1.65\log\frac{.282(1+.925(.099))}{.099(.933)}<2.1,\qquad L_1'\ge1.47\Bigl(\frac{.93}{.513}-\frac{.07}{.487}\Bigr)>2.4 .
\]
On the second line $L_2'=-\frac{.45}{T-\rho q_*}<-.65$ and $L_1'\ge\log\frac{.60(.6193)}{.40(.3807)}-.49\cdot\frac{.94}{.3758}>-.36$. So it suffices to consider $\epsilon=0$ and $\zeta=0,.07$.

\emph{Row 5.} For fixed $\alpha$, $q_*$ decreases in $\epsilon$ and $L_1$ increases. So it suffices to consider $\epsilon=0$ and $\zeta=0,.06$.

At these points we have the following values. For $\alpha=0$ we take the limits.
\begin{equation}\label{eq:as-peakvalues}
\begin{array}{c|cc|cc|cc}
 \text{row}&\zeta&\epsilon&\mathsf M&q_*&L_1>&L_2<\\\hline
 1&0&0&.516&.354&.141&.139\\
 1&0&.025&.49975&.34075&.128&.124\\
 1&.13&0&.724&.3761&.568&.555\\
 1&.13&.025&.70775&.36285&.555&.532\\
 2&0&0&.490&.333&.114&.113\\
 2&.025&.025&.5015&.323&.140&.138\\
 2&.125&.025&.6745&.341&.492&.478\\
 3&0&0&.479&.304&.107&.1068\\
 3&.03&.03&.5015&.295&.154&.150\\
 3&.10&.03&.6338&.316&.422&.421\\
 4&0&0&.487&.282&.130&.125\\
 4&.07&0&.6242&.3065&.402&.395\\
 5&0&0&.482&.270&.1253&.125\\
 5&.06&0&.614&.2892&.38&.37
\end{array}
\end{equation}
This proves $L_1>L_2$ in rows 1 to 5.

\emph{Row 6.} Put $l_0=\log\frac{.106}\alpha$. First we note $.48<\mathsf M\le.606-2.38\alpha$. For the lower bound we have $\partial_\alpha\mathsf M=-.63-l_0<0$ for fixed $n$. So we may take $\alpha=n$, where the derivative in $n$ is $-.11-\log\frac{.106}n<0$, and finally $n=.05$. The upper bound holds since $l_0\ge\log\frac{.106}{.05}>.75$. Moreover $q_*=.2765-.37\alpha-.45\epsilon\ge.254$. We have
\begin{align*}
 L_2&=\frac1\rho\log\frac T{T-\rho q_*}-\Bigl(\frac1\rho+\kappa\Bigr)\log(1+\rho\kappa)-\kappa\log\frac{q_*}{\kappa T}\\
 &\le.340-.519\alpha-.632\epsilon-1.65\alpha-.69\alpha-1.65\alpha l_0 .
\end{align*}
In the first term we use the value at $q_*=.2765$ and the derivative at $.254$. In the second one we use $(1+y)\log(1+y)\ge y$, and in the third one $1.65\log\frac{.254}{.106(1.65)T}>.69$. For $L_1$ we take the tangent in $\mathsf M$ at $.50$ with $n=.05$. The decrease of $n$ adds $\epsilon\log\frac{.60\,\mathsf M}{.40(1-\mathsf M)}\ge.32\epsilon$. So
\begin{align*}
 L_1&\ge.95\log1.2-.05\log1.25-.0015+1.80(\mathsf M-.50)+.32\epsilon\\
 &>.3513-2.934\alpha-1.80\alpha l_0-.616\epsilon .
\end{align*}
Hence $L_2-L_1<-.0113+.075\alpha+.15\alpha l_0<0$, because $\alpha\le.05$ and $\alpha l_0\le\frac{.106}e$. This completes the proof.
\end{proof}

\section{The range \texorpdfstring{$.85\le\beta\le.90$}{.85 <= beta <= .90} with small \texorpdfstring{$\alpha$}{alpha}}\label{app:s15}

\begin{proposition}\label{prop:s15}
Let $.10\le n\le.15$, $0<\alpha<n$ and $\alpha\le.13$. For $n>.13$ let $\alpha\le.118$. Then $(\alpha,\beta)$ is nondegenerate.
\end{proposition}

We apply Proposition~\ref{prop:test3} with a single jump. It takes place when $P$ comes down to the level
\[
 p_*=.72\,n .
\]
The proof has the following steps. First we verify the condition \eqref{eq:test3before} before the jump. Then we follow a decreasing part of $P$ with Lemma~\ref{lem:fall}. At the time when $P$ reaches $p_*$ this bounds $Q$ from below, and Lemma~\ref{lem:barrier} turns the bound into a lower bound for the compensated slope $\mathsf Z$ on the whole component of $\{P<p_*\}$ that follows. Since $\mathsf Z\le P$, we obtain a lower bound for $P$ that grows quickly with $Q$. It gives a bound for $Q$ by the comparison of two scales, and it gives the condition \eqref{eq:test3after} for $P<p_*$. For $P\ge p_*$ this condition is verified directly.

Most of the numerical work comes from the fact that the margins are small near $n=.15$. We often have to use constants that are constant only on short intervals. We call the range $n\le.125$ band A and the range $n\ge.125$ band B. At $n=.125$ one of them is fixed throughout. Pairs of constants are in the order A, B. The data $\alpha_0$, $K$, $q_*$, $\mathsf M$ for the two bands are those of rows 2 and 1 in \eqref{eq:ascent-table}.

\subsection{The jump and the coefficients}

We dilate the profile so that $p(0)=1$. By Lemma~\ref{lem:start} and $6^{1/m}<8$ we have $P\ge\frac14k_0(2)>.108\ge p_*$ at $s=.25$. Let $x_0$ be the first point after $s=.25$ with $P=p_*$. If there is none, let $x_0=\infty$. We put $h=\theta=0$ before $x_0$ and $h=\theta=1$ from $x_0$ on. Before $x_0$ we take
\begin{equation}\label{eq:s15-v0}
 v=0\quad\text{for }P<.14,\qquad v=-.12\quad\text{for }P\ge.14 .
\end{equation}
Since $P\to0$ at $-\infty$, $v$ vanishes on a left half-line. After $x_0$ the values of $v$ are given in the next table. The first applicable line is used.
\begin{equation}\label{eq:s15-v}
\begin{array}{l|l}
 \text{range after }x_0&v\\\hline
 .15\le P\le.34,\ Q\ge.37&-.12\\
 P>.602&A\\
 P\ge p_*&A\text{ for }Q\le.30,\quad0\text{ for }Q>.30\\
 P<p_*,\ Q\le.28&A\\
 P<p_*,\ Q>.28&\sigma A\text{ with }\sigma\text{ from }\eqref{eq:s15-rows}
\end{array}
\end{equation}
In particular $v\in[-.12,.15]$.

\begin{lemma}\label{lem:s15-coeff}
Under the assumptions of Proposition~\ref{prop:s15}, $A\le2nQ$, $(1+.22\alpha)P\le B\le1.042P$ and $\delta\ge.732$. For $0\le y\le1.05$
\begin{equation}\label{eq:s15-Kb}
 \mathsf K_\beta(y)\le2.066+(1-e_0n)\frac y{2-y},\qquad e_0=\begin{cases}1.55&(y\le.40),\\1.45&(y\le.50),\\1.30&(y\le.66),\\.80&(y\le1.05),\end{cases}
\end{equation}
and $\mathsf K_\beta(y)\le2.066$ for $-.12\le y\le0$. For $0\le y\le.66$ we also have
\begin{equation}\label{eq:s15-Kb2}
 \mathsf K_\beta(y)\le H_0+(1-D_0n)\frac y{2-y},\qquad H_0=2.066,\ 2.064,\qquad D_0=\begin{cases}1.74&(y\le.40),\\1.62&(y\le.50),\\1.46&(y\le.66).\end{cases}
\end{equation}
Moreover $\mathsf K_\alpha(v-\delta)$ is bounded as follows.
\begin{equation}\label{eq:s15-Ka}
\begin{array}{c|ccc}
 \alpha\le&.118&.125&.13\\\hline
 v\ge0&.385&.406&.422\\
 v\ge-.12&.405&.427&.442
\end{array}
\end{equation}
\end{lemma}

\begin{proof}
The bound for $A$ is part of Lemma~\ref{lem:exc-coeff}. By \eqref{eq:exc-g2}, $(1-\alpha^2)(1+.37\alpha)\ge1+.22\alpha$ and $(1-\alpha^2)e^{.423\alpha}\le1.042$ for $\alpha\le.13$. The bound for $\delta=1-n-\alpha$ is clear.

As in the proof of Lemma~\ref{lem:exc-coeff},
\[
 \mathsf K_\beta(0)\le(1+.578n-.575n^2)\bigl(2-n^2[1+(2-n)(1.64-1.23n)]\bigr)\le2+1.156n-5.10n^2<2.066 .
\]
In band B the product decreases in $n$ and is at most $2.064$. The term of the past contributes $\frac\beta{\Gamma_\beta}\bigl(1+\frac y{2-y}\bigr)$ with $\frac\beta{\Gamma_\beta}\le1-.42n-1.06n^2$. The first three future terms reduce the coefficient of $\frac y{2-y}$ by at least
\[
 n(2-y)\Bigl[\frac{1.21}{2+y}+\frac1{2(4+y)}+\frac{.87}{3(6+y)}\Bigr].
\]
This gives \eqref{eq:s15-Kb}. For $y\in[-.12,0]$ the term of the past increases in $y$ with the rate at least $\frac12\cdot\frac\beta{1.06^2}/\Gamma_\beta$, and the sum of the future terms decreases at most with the rate $\frac1{2\Gamma_\beta}\sum_i\frac{h_i(\beta)}{(i-.06)^2}$. Here $\frac\beta{1.06^2}>.75$ and the sum is at most $h_1(\beta)\bigl(\frac1{.94^2}+\frac1{1.44}\bigr)<.35$.

For \eqref{eq:s15-Kb2} we use more terms. We have $1/\Gamma_\beta>1.048$. The product formula for $h_i(\beta)$ shows that $h_i(\beta)/(n\Gamma_\beta)$ exceeds $1.269$, $1.05$, $.94$ for $i=1,2,3$ and $.71$ for $4\le i\le10$. Hence $D_0$ can be taken as
\[
 .526+(2-y)\Bigl[\frac{1.269}{2+y}+\frac{1.05}{2(4+y)}+\frac{.94}{3(6+y)}+.71\sum_{i=4}^{10}\frac1{i(2i+y)}\Bigr],
\]
where the last sum times $.71$ exceeds $.088$. Substitution of $y=.66$, $.50$, $.40$ gives the values in \eqref{eq:s15-Kb2}.

For $\mathsf K_\alpha$ we use $\sum_{i\ge1}\frac1{i(i+1-\alpha)}\ge1+.355\alpha+.151\alpha^2$. By \eqref{eq:H0}, $\Gamma_\alpha\mathsf K_\alpha(0)/\alpha\le2.645+.204\alpha-.494\alpha^2-.204\alpha^3-.151\alpha^4<2.664$. Put $t=\frac{\delta-v}2$. We write the first three terms of the series separately, use $h_2(\alpha)\le.52\alpha$ for the third one, and bound the remaining ones by the sum. With $1/\Gamma_\alpha\le1+.423\alpha$ we get
\[
 \mathsf K_\alpha(v-\delta)\le\alpha(1+.423\alpha)\Bigl[\frac1{1+t}+\frac{1-\alpha/2}{1-t}+\frac{.26}{1-t/2}+\frac{.404+\alpha/2}{1-t/3}\Bigr].
\]
The right side increases in $t$ and in $\alpha$. We insert $t=.50-\alpha$ for $v\ge0$ and $t=.56-\alpha$ for $v\ge-.12$, and then the largest $\alpha$.
\end{proof}

\subsection{Before the jump}\label{subsec:s15-before}

\begin{lemma}\label{lem:s15-before}
For $x<x_0$ and with $v$ from \eqref{eq:s15-v0}, \eqref{eq:test3before} holds and $\mathcal D>0$.
\end{lemma}

\begin{proof}
\emph{The sign of $R_0$.} We have $Q\le.429$ and $A<.130$. By Lemma~\ref{lem:kbound}, $k\le\frac{2^n-2Q}{2^n-Q}$. Since $\max_y\frac{y(1-2y)}{1-y}=3-2\sqrt2$, this gives $Qk\le2^n(3-2\sqrt2)$ and $kA<.384n$. For $P\ge.14$ the left side of \eqref{eq:test3before} is at least
\[
 \bigl(.732-.12(1.042)\bigr)(.14)-.384(.15)-.12(.130)-.0072>0 .
\]
For $P<.14$ we have $v=0$. After $s=.25$ we have $P\ge p_*$, so $\delta B\ge.732(.72)n>kA$. Before $s=.25$, Lemma~\ref{lem:start} gives $k\le2(6^{1/m}s)^\alpha P<2.19P$, and $kA<2.19(.130)P<\delta B$.

\emph{The condition $\mathcal D>0$.} We need $Q\,\mathsf K_\beta(k+v)+P\,\mathsf K_\alpha(v-\delta)<1$. By \eqref{eq:s15-Kb}, $\mathsf K_\beta(y)\le2.066+E\bigl(\frac y{2-y}\bigr)_+$ with $E=.92$ in general, $E=.855$ for $y\le.50$ and $E=.845$ for $y\le.40$. For $v=-.12$ let $\Lambda=.442$ if $n\le.13$ and $\Lambda=.405$ if $n>.13$. We use
\begin{equation}\label{eq:s15-two}
 M\le1+w+(3w-1)R,\qquad Q\le\tfrac12(6w)^n(1-w)^\beta\quad(w\ge n).
\end{equation}
These are \eqref{eq:exc-M} with $PM_\alpha\le w$, and \eqref{eq:logistic} with $Z=\mathsf K(n)$. If $N\ge M^n$ and $j=1-\frac{2Q}N$, then $I\ge\frac QN$ and Lemma~\ref{lem:kbound} give
\begin{equation}\label{eq:s15-k}
 k\le\frac{2(1-w)j}{1+j},\qquad\Bigl(\frac{k-.12}{2.12-k}\Bigr)_+\le\frac{[(.94-w)j-.06]_+}{1.06}.
\end{equation}

\emph{Small $P$ or $w$.} Let $P<.14$ or $w<.15$. Then $P<.178$, since $w\ge P-.028$. Let $Q\ge.36$. We have $w<.165$, because $w\le PQ^{-\alpha/\beta}$ in the case $P<.14$. By \eqref{eq:s15-two} with $R\ge\frac{.36}{1.232-.36}$, $M\le1$. So $I\ge Q$ and $k\le.4375$. For $P<.14$ and for $v=-.12$ we get the respective upper bounds
\begin{gather*}
 .429\bigl[2.066+.855(1-2(.429))\bigr]+.422(.14)<1,\\
 .429\bigl[2.066+.80\bigl(.94(1-2(.429))-.06\bigr)\bigr]+.442(.178)<1 .
\end{gather*}
Here the quadratic polynomials in $Q$ increase up to $Q=.429$. For $Q\le.36$ we use in the same way $.36\bigl(2.066+.92(1-1.8(.36))\bigr)+.442(.178)<1$.

\emph{Large $w$.} Now let $P\ge.14$ and $w\ge.15$. Let first $w\ge.5$. Then $P\le w$ and $k\le.5$, and the tangent at $w=.5$ to the height bound in \eqref{eq:s15-two} with $n=.15$ gives $Q\le.329-.45(w-.5)$. So $\mathsf K_\beta\le2.066+.92(.235)$, and the left side decreases in $w$. At $w=.5$ it is less than $1$.

\emph{Intermediate $w$.} Let $.15\le w\le.5$. Then $P\le2^{-.13}w^{.87}\le.953w+.036$. If $w\le\frac13$ and $Q\le.36$, we use \eqref{eq:s15-k} with $j=1-1.8Q$. This is possible since $M\le2$. The left side is at most
\[
 .36\Bigl[2.066+\frac{.92}{1.06}\bigl(.79(1-1.8(.36))-.06\bigr)\Bigr]+.442\Bigl(\frac{.953}3+.036\Bigr)<1 .
\]
If $w\ge\frac13$ and $Q\le.28$, we use $k\le\frac23$ and $P\le.5$.

In the remaining cases let
\[
 N=\max\bigl\{1+.25(w-.2),\ 1+.375(w-.2),\ 1+.60(w-.25)\bigr\}.
\]
We claim $M^n\le N$. For $w\le\frac13$ we have $M\le\frac43$, hence $R\ge\frac{.36}{(4/3)^{.15}-.36}>.5$ and $M\le.5+2.5w$. For $w\ge\frac13$ we have $M\le4w$. The claim follows from the tangents of the powers at $1$. Moreover $k\le.425$ in the first case. In the second case $R\ge\frac{.28}{2^{.15}-.28}$ and $k<.46$. So \eqref{eq:s15-k} applies, with $E/1.06<.80$.

Put $y=w-.25$. The height bound in \eqref{eq:s15-two} is concave in $w$ and increases in $n$. Its tangents at $w=.25$ for $n=.13$ and $n=.15$ give
\[
 Q\le\bar Q=q_0-ty,\qquad(q_0,t)=(.4106,.262)\ \text{ or }\ (.4163,.222)
\]
for $n\le.13$ and $n>.13$, respectively. Where the positive part in \eqref{eq:s15-k} vanishes, we have $2.066\bar Q+\Lambda(.953w+.036)<1$ at both ends. Otherwise we use $Q\bigl(1-\frac{2Q}N\bigr)\le.32N-.6Q$, which is the nonnegativity of a square. The remaining coefficient of $Q$ is positive. So it suffices that
\[
 \bigl[2.066-.80\bigl(.06+.60(.94-w)\bigr)\bigr]\bar Q+.256(.94-w)N+\Lambda(.953w+.036)<1 .
\]
We consider each of the three affine functions $N=N_0+jy$ separately. The left side is $a_0+a_1y-a_2y^2$ with
\begin{gather*}
 a_0=1.6868q_0+.17664N_0+.27425\Lambda,\qquad a_2=.48t+.256j,\\
 a_1=.48q_0-1.6868t+.256(.69j-N_0)+.953\Lambda .
\end{gather*}
In all six cases $a_2>0$ and $4a_2(1-a_0)>a_1^2$.
\end{proof}

At the point $x_0$ we have $\dot P\le0$, so $g\le\alpha$. Moreover $Q<.16$ there. Otherwise $w\le p_*(.16)^{-.13/.85}<.144$ and $M\le1+1.232p_*+(1.232p_*+2w-1)R<1.14$. Then $g\ge\frac{.856(.16)}{1.14^{.15}-.16}>.13$, a contradiction.

\subsection{The parts where \texorpdfstring{$P$}{P} decreases}\label{subsec:s15-fall}

Let $L_0=1.66$ in band A and $L_0=1.78$ in band B. We apply Lemma~\ref{lem:fall} with $L=L_0$ and
\begin{equation}\label{eq:s15-Vplus}
 V_+(P)=\max\bigl(n,(1+\lambda\alpha)P\bigr),
\end{equation}
where $\lambda$ is piecewise constant. Its values are in the following table. The intervals for $P$ are given by their endpoints, and the last one ends at $\mathsf M$.
\begin{equation}\label{eq:s15-falltable}
\begin{array}{c|ll|cc|cc|cc}
 &\text{from}&\text{to}&j&s&U&D&\nu&\lambda\\\hline
 \text{A}&p_*&.15&.016&.755&.707&.086&.20&.50\\
 &.15&.22&.026&.856&.759&.097&.28&.50\\
 &.22&.30&.042&1.009&.800&.114&.38&.56\\
 &.30&.40&.071&1.300&.833&.147&.57&.71\\
 &.40&.46&.099&1.572&.866&.177&.66&.85\\
 &.46&\mathsf M&.250&2.06&.878&.176&.74&1.17\\\hline
 \text{B}&p_*&.16&.018&.721&.678&.083&.22&.50\\
 &.16&.24&.031&.839&.724&.096&.31&.50\\
 &.24&.32&.050&1.003&.776&.115&.38&.56\\
 &.32&.40&.077&1.244&.812&.142&.58&.74\\
 &.40&.48&.121&1.650&.839&.188&.68&.96\\
 &.48&\mathsf M&.447&2.04&.855&.162&.78&1.45
\end{array}
\end{equation}

\begin{lemma}\label{lem:s15-fall}
On each interval and for $0<f\le1$, where $f=L_0\mathsf F/\alpha$,
\[
 Q\le\alpha(j+sf),\qquad y=\frac g{\mathsf F}\le\frac1{U-Df},\qquad M_\alpha\le1+\nu\alpha .
\]
In the third interval of each band the last bound is claimed only for $f\le.20$. The assumptions of Lemma~\ref{lem:fall} are satisfied.
\end{lemma}

\begin{proof}
\emph{The bounds for $Q$ and $y$, intervals 1 to 5.} From $w\le PQ^{-\alpha/\beta}$ we get $Q\le\mathsf F+PQ^{1-\alpha/\beta}$. The tangent of $Q^{1-\alpha/\beta}$ at $.045$ gives
\[
 Q\le\frac{\mathsf F+c_1\alpha P}{1-c_2P},\qquad(c_1,c_2)=(.082,1.34),\ (.086,1.37).
\]
We insert $\mathsf F=\alpha f/L_0$ and the right end of the interval. The bound for $y$ is \eqref{eq:fall-y}. There we use $P^r\ge l^{\,n_0/(1-\alpha_0)}$ at the left end $l$, with $l=.72n_0$ in the first interval, and $1-r\le.90$, $.875$.

\emph{The bound for $M_\alpha$, intervals 1 to 5.} We start from $M\le\frac{1+PM_\alpha}{1-Q}$ with $M_\alpha\le1.20$ and repeat this once. Then we take the chord in $\alpha\le\alpha_0$ of $M^\alpha$. In the first two intervals and for $Q\ge.03$ we use in addition $w\le P(.03)^{-.13/.85}$ and \eqref{eq:exc-M}. In band A for $.40\le P\le.46$ we have $Q<.20$, since otherwise $w\le.46(5)^{1/7}<.580$ and $\mathsf F>.20(.420)>.125/1.66$. In band B we use the sharper form of \eqref{eq:exc-M}
\begin{equation}\label{eq:s15-Mfall}
 M\le a+y(aQ-2\mathsf F),\qquad a=1+PM_\alpha .
\end{equation}
With $a_0=1+1.20v$, where $v$ is the right end of the interval, it gives
\[
 M\le a_0+\frac{.13\bigl[a_0j+(a_0s-2/1.78)_+\bigr]}{U-D}.
\]
This is less than $1.197$, $1.297$, $1.451$, $1.642$ and $1.910$ in the five intervals.

\emph{The last interval.} Here we claim also $Q\le j_*+s_*f$ with $(j_*,s_*)=(.018,.205)$ and $(.031,.195)$. The tangent of $Q^{1-\alpha/\beta}$ at $.06$ and $.10$, respectively, gives
\[
 Q\le\alpha\,\frac{c_1P_0+f/L_0}{1-(1+c_2\alpha)P_0},\qquad(c_1,c_2,P_0)=\begin{cases}(.103,2.27,.70625-1.73\alpha),\\(.17,1.61,.724-1.60\alpha).\end{cases}
\]
Here $P_0\ge\mathsf M$. The denominator increases in $\alpha$. With $\alpha=0$ in the fraction we get $j$ and $s$. The function $\alpha P_0/(1-(1+c_2\alpha)P_0)$ increases up to $\alpha_0$, and its value there gives $j_*$ and $s_*$. For $U$ and $D$ we take $P=.46$, $.48$ and then $r=\frac{n_0}{1-\alpha_0}$ in \eqref{eq:fall-y}. For $M_\alpha$ let $a_0=1.707-.75\alpha$ and $1.724-.59\alpha$. These numbers are upper bounds for $1+PM_\alpha$. By \eqref{eq:s15-Mfall},
\[
 M\le a_0+\frac{\bigl[a_0\min\{\alpha(j+s),j_*+s_*\}-2\alpha/L_0\bigr]_+}{U-D},
\]
because both upper bounds for $a_0Q-2\mathsf F$ increase in $f$. The right side is largest at $\alpha=\frac{j_*+s_*}{j+s}$. The maxima are below $2$ and $2.08$. The chords of the powers $M^\alpha$ give $\nu$.

\emph{The condition $g<\alpha$.} In all intervals $U-D>1/L_0$. So $y<L_0$ for $f\le1$, and $g<L_0\mathsf F\le\alpha$.

\emph{The condition \eqref{eq:fall-sign}, intervals 1 to 3.} We need it only where $\mathsf S(P)+\alpha(f-1-\log f)\ge\mathsf S(\mathsf M)$. Let $v$ be the right end of the interval. Since $V_+(P)\ge P$ and $\mathsf M\ge.490$, $.503$, this implies
\[
 f-1-\log f\ge\frac{\mathsf M-v-n_0\log(\mathsf M/v)}{\alpha_0}.
\]
It follows that $f<.10$, $.12$, $.19$ in band A and $f<.12$, $.14$, $.20$ in band B. In the first two intervals the tangent at $.012$ gives $Q\le\frac{\mathsf F+.028\alpha P}{1-1.68P}$, and so $Q<.100\alpha$ and $Q<.144\alpha$. We have $y\le1.54$ and $y\le1.42$ there, because $P^r>.68$ and $P^r>.728$. With $M\le\frac{1+1.20P}{1-Q}$ we get $M_\alpha\le1+.20\alpha$ and $M_\alpha\le1+.28\alpha$. Hence $J/P=M_\alpha(1+yQ)\le1+.50\alpha$. So $J\le V_+$, and both terms in \eqref{eq:fall-sign} are not positive.

In the third interval $Q\le\alpha(.050+1.009(.20))$, which gives $M_\alpha\le1+.38\alpha$. With the notation of Lemma~\ref{lem:fallsign} we have $e>.087$, $i<1.082$, $z>3.44$ and $U-Df-1/L_0>.170$. For $f\le.20$,
\[
 \frac{(1-f)(if-e)}f\le(1-f)\Bigl(1.082-\frac{.087}f\Bigr)\le.80\Bigl(1.082-\frac{.087}{.20}\Bigr)<3.44(.170),
\]
since the middle expression increases. This is \eqref{eq:fall-quad}.

\emph{Intervals 4 to 6.} Here Lemma~\ref{lem:fallsign} applies for all $f\le1$. We take $z=\lambda+\frac{1-n_0/l}{\alpha_0}$, where $l$ is the left end of the interval. In the last interval this gives $z\ge6.99$ and $6.73$. Substitution of the constants shows $e>0$ and $i-zD<\bigl(\sqrt e+\sqrt{z(U-D-1/L_0)}\bigr)^2$. In the last interval, for example, we have in the two bands
\[
 e>.10,\ .08,\qquad z\Bigl(U-D-\frac1{L_0}\Bigr)>.69,\ .87,\qquad i-zD<1.11,\ 1.28 .\qedhere
\]
\end{proof}

We compute $\mathsf S(\mathsf M)$. The function $V_+$ equals $n$ up to $P=\frac n{1+.50\alpha}$. Integration of \eqref{eq:s15-Vplus} gives
\begin{equation}\label{eq:s15-X}
 \mathsf S(\mathsf M)=X-n-n\log\frac Yn,\qquad X=(1+\lambda\alpha)\mathsf M-\varrho\alpha+n\log\frac Y{(1+.50\alpha)\mathsf M},
\end{equation}
where now $\lambda=1.17$, $1.45$ is the last value in the table and $\varrho=.2614$, $.3952$. The number $Y$ can be chosen freely. We take $Y=.575$, $.595$. Lemma~\ref{lem:fall} yields at every point after $x_0$ where $P$ comes down to $p_*$ with $f<1$
\begin{equation}\label{eq:s15-fall}
 -\alpha\log\mathsf F+L_0\mathsf F\le\mathsf S(\mathsf M)+\alpha\Bigl[1+\log\frac{L_0}\alpha\Bigr].
\end{equation}

\subsection{The transfer to the component of \texorpdfstring{$\{P<p_*\}$}{P<p*}}\label{subsec:s15-transfer}

Let $C$, $\mathsf T$, $\mathsf D$, $\mathsf Z$ and $q_0$ be as in \eqref{eq:cs-def}. We consider a component of $\{P<p_*\}$ after $x_0$ and its left endpoint. We call this point the arrival. There $P=p_*$ and $g\le\alpha$.

\begin{lemma}\label{lem:s15-transfer}
On the whole component
\begin{equation}\label{eq:s15-Z}
 \mathsf Z\ge\frac{Ye^{-.024}}{1.135}\exp\Bigl(-\frac{X+\alpha\log(L_0C)}n\Bigr).
\end{equation}
At arrival $Q<q_0$. If $Q\ge q_0$ at some point of the component, then $Q$ increases from the point with $Q=q_0$ to this point, and the right side can be multiplied by $\bigl(\frac{q_0}Q\bigr)^{\alpha/n}\bigl(\frac{C-q_0}{C-Q}\bigr)^{1/n}$.
\end{lemma}

\begin{proof}
\emph{The position of $q_0$.} If $P\le p_*$ and $Q\ge q_0$, then $w\le.72n\,\alpha^{-\alpha/\beta}<n$, because $\alpha^{-\alpha/\beta}\le.13^{-.13/.85}<\frac1{.72}$. By \eqref{eq:exc-M}, $M\le1+1.20P+(1.20P+2w-1)R<2.2$. So $g\ge\frac{\ell Q}{C-Q}>\alpha$. This proves the statements on $q_0$, and the last factor follows from Lemma~\ref{lem:compslope}.

\emph{Bounds up to $q_0$.} We have $q_0\le.150$. For $P\le p_*$ and $Q\le q_0$,
\[
 M_\alpha\le\Bigl(\frac{1+1.20p_*}{1-.150}\Bigr)^\alpha<1.038,\quad\mathsf D\le1.45\,\mathsf T\le1.57Q,\quad\mathsf Dw\le1.57p_*(.150)^{1-.13/.85}<.035 .
\]
Moreover $J<n$. If $R\le.32$, this follows from $J/n\le.72(1.038)(1.32)$. Otherwise $I>\frac{.32}{1.32}$, and we use $P\le(1-I)(Q/I)^{m/n}$ from \eqref{eq:tiltb3}.

Put $c=1.135$, $z=c\mathsf Z/n$ and $H_z=n(z-1-\log z)$. We claim that up to $q_0$ or the end of the component
\begin{equation}\label{eq:s15-bar}
 H_z-\alpha\log\mathsf F+\frac{\mathsf F}C\le\mathsf S(\mathsf M)+.024n+\alpha\Bigl[1+\log\frac{L_0}\alpha\Bigr]\qquad\text{as long as }\mathsf F\le\alpha C .
\end{equation}

\emph{The claim at arrival.} At arrival $z=.72c(u-\mathsf Dw)\ge.72c(1-\alpha-\mathsf Dw)$. Let first $\mathsf F\le.009$. Then $Q<.0116$, since $w\le p_*Q^{-.13/.85}$. With $p_*^r>.68$ we get $g\le\frac{\mathsf F}{.68-Q}<.0135$ and $\mathsf Dw<.004$. So $z>.802$ and $H_z<.024n$. Here $f<1$ or $f\ge1$. In the first case the claim follows from \eqref{eq:s15-fall}. If $f\ge1$, then $-\alpha\log\mathsf F+\mathsf F/C$ is at most its value at $\mathsf F=\alpha/L_0$, and $\mathsf S(\mathsf M)\ge0$.

Let $.009\le\mathsf F\le\alpha C$. When we replace $L_0\mathsf F$ in \eqref{eq:s15-fall} by $\mathsf F/C$, we gain at least $(L_0-\frac1C)\min(.009,\frac\alpha{L_0})$. This holds also for $f\ge1$ by the same monotonicity. If $\frac\alpha{L_0}\ge.009$, the gain exceeds $.0066$. Here $z>.72c(.835)>.682$ and $H_z<.066n$, and $.042n<.0066$. If $\frac\alpha{L_0}<.009$, then $.009/1.126\le\alpha<.017$. The gain exceeds $.003$, $z\ge.72c(1-.017-.035)>.774$ and $H_z<.031n$.

If $\mathsf F\ge\alpha C$ at arrival, then $z>.682$. As long as $\mathsf F\ge\alpha C$ and $Q\le q_0$, $\mathsf Z$ increases, because $\mathsf T\ell=\frac{\mathsf F}{C-Q}>\alpha$.

\emph{The size of $z$ at equality.} Suppose that equality holds in \eqref{eq:s15-bar} at some later point with $\mathsf F\le\alpha C$. Then $z<1$ and
\begin{equation}\label{eq:s15-ze}
 ze^{-z}=\frac Yne^{-.024-X/n}\exp\frac{\alpha\bigl(\log\frac\alpha{L_0\mathsf F}-1\bigr)+\mathsf F/C}n .
\end{equation}
In Subsection~\ref{subsec:s15-price} we show $X/n\ge3.80$ and $Y\le1.12X$. So the factor in front is at most $1.12(3.8)e^{-3.824}<.095$. The exponent decreases in $\mathsf F$. For $\mathsf F\ge F_*$ with $F_*=.81(.026)$, $.93(.032)$, $.93(.040)$ it is at most $.52$, $.24$, $.03$, respectively. Indeed for the first value $\log\frac\alpha{L_0F_*}-1<.315$, $\alpha\le n$ and $\frac{F_*}{nC}<.195$. For the other two we use the convexity in $\alpha$ on $[F_*/C,.13]$. At the left end the exponent is negative, and at the right end we insert $n=.10$. So $z<.20$, $.145$, $.118$, respectively.

\emph{The derivative at equality.} By Lemma~\ref{lem:barrier} it suffices that
\begin{equation}\label{eq:s15-der}
 \frac1n\Bigl(\alpha-\frac{\mathsf F}C\Bigr)(J-c\mathsf Z)<(1-z)\frac{\mathsf F\,\mathsf T}C .
\end{equation}
Then the difference of the two sides of \eqref{eq:s15-bar} cannot change its sign. We have $\mathsf F\mathsf T/C\ge\ell Q^2/C^2$. Put $j=\max(R,\mathsf D)$. Since $\mathsf Z/P=1-\ell R-w\mathsf D\ge1-j$,
\begin{equation}\label{eq:s15-J}
 J-c\mathsf Z\le P\bigl[M_\alpha(1+j)-c(1-j)\bigr].
\end{equation}
We also use $\frac Pn\le\frac{1-I}n\bigl(\frac QI\bigr)^{m/n}$. Where $.87\log\frac IQ>.15$, this bound with $m=.87$ increases in $n$, and we may insert $n=.15$ and the exponent $5.8$.

\emph{The range $Q\le.026$.} Here $M_\alpha\le1.018$. To see this we use \eqref{eq:exc-M} and $w<.253$ for $Q\ge.004$, and $M\le\frac{1+1.038P}{1-Q}$ for smaller $Q$. So $\frac{J-c\mathsf Z}n\le2.153\,\frac Pn(j-.054)$. If this is positive, then $j=R$. With $h=\frac j{.054}$,
\[
 \frac Pn\le.14\,h^{-2.9}\Bigl(\frac Q{.026}\Bigr)^{5.8},
\]
since $\bigl(\frac{.026(1.054)}{.054}\bigr)^{5.8}<.021$. Hence $w<.037$ and $z<.16$, and $(h-1)h^{-2.9}<.16$ gives $\frac{J-c\mathsf Z}n<.0027\bigl(\frac Q{.026}\bigr)^{5.8}$. This implies \eqref{eq:s15-der}.

\emph{The range $Q\ge.026$, $j\le2.22Q$.} We have $\mathsf F\ge.81Q$, so $z<.20$. Then $\frac Pn\le\frac{.20}{c(1-2.22Q)}<.265$, $w<.07$, $\mathsf F>.93Q$ and $M_\alpha<1.007$. Hence $\frac{J-c\mathsf Z}n\le2.142\,\frac Pn(j-.059)$. For $Q\ge.032$ and $Q\ge.040$ we even have $z<.145$ and $z<.118$. On $[.026,.032]$, $[.032,.040]$, $[.040,.15]$ let $z_*=.20$, $.145$, $.118$. It suffices that
\[
 \frac{2.142z_*}c\cdot\frac{.13-.825Q}{1-2.22Q}\cdot\frac{2.22Q-.059}{Q^2}<\frac{.93(1-z_*)}{1.126^2}.
\]
We take the second factor at the left end of the interval. The third one is taken at the right end, and in the last interval we use its maximum $\frac{2.22^2}{4(.059)}$.

\emph{The range $Q\ge.026$, $j>2.22Q$.} Now $j=R$. With $h=\frac j{2.22Q}$ the bound for $I$ gives
\[
 \frac Pn\le\frac{(1+R)^{4.8}}{.15}\Bigl(\frac QR\Bigr)^{5.8}\le.066(1+2.22Q)^{4.8}h^{-3.4}.
\]
For $Q\le.09$ this yields $\frac Pn<.16$, $w<.043$, $z<.182$ and $M_\alpha<1.007$. It suffices that
\[
 .066(2.142)(2.22)\,\frac{.13-.84Q}Q(1+2.22Q)^{4.8}\Bigl(h-\frac{.059}{2.22Q}\Bigr)h^{-3.4}<\frac{.957(.818)}{1.126^2}.
\]
The part before the last two factors decreases in $Q$. On each of the intervals with the endpoints $.026$, $.032$, $.040$, $.050$, $.060$, $.075$, $.090$ we take it at the left end, and the remaining factors at the right end and at $h=\max\bigl(1,\frac{3.4}{2.4}\cdot\frac{.059}{2.22Q}\bigr)$. The inequality holds in all six cases. For $Q\ge.09$ we use $z<.118$, $M_\alpha\le1.038$ and $\mathsf F>.81Q$ and omit the subtraction from $j$. Then it suffices that
\[
 .066(2.173)(2.22)\,\frac{.13-.719Q}Q(1+2.22Q)^{4.8}<\frac{.81(.882)}{1.126^2}.
\]
This holds at $Q=.09$, and the left side decreases. So \eqref{eq:s15-der} and \eqref{eq:s15-bar} are proved.

\emph{Conclusion.} The function $-\alpha\log\mathsf F+\mathsf F/C$ is at least $\alpha-\alpha\log(\alpha C)$. So \eqref{eq:s15-bar} gives $H_z\le\mathsf S(\mathsf M)+.024n+\alpha\log(L_0C)$. With $H_z\ge-n-n\log z$ and \eqref{eq:s15-X} we obtain \eqref{eq:s15-Z}. This bound persists while $\mathsf F\ge\alpha C$, where $\mathsf Z$ increases. If $\mathsf F\ge\alpha C$ at arrival, then $z>.682$ is larger than the value required by \eqref{eq:s15-Z}, which is less than $.095$. From $Q=q_0$ on we use the last factor.
\end{proof}

\subsection{An explicit lower bound for \texorpdfstring{$\mathsf Z$}{Z}}\label{subsec:s15-price}

We insert $q_0=\frac{\alpha C}{\alpha+\beta}$ in the last factor of Lemma~\ref{lem:s15-transfer}. By Lemma~\ref{lem:growth} we gain the further factor $e^{G(Q)}$ with
\[
 G(Q)=\int_{.18}^{\max(.18,Q)}E(q)\dd q ,
\]
since $q_0<.18$. We put $Q'=\max(.25,Q)$. On the component, both for $Q\le q_0$ and for $Q\ge q_0$,
\begin{equation}\label{eq:s15-Z2}
\begin{gathered}
 \mathsf Z\ge\frac{Ye^{-.024}}{1.135}\exp\Bigl(G(Q)-\frac{\mathcal X+\log(1-Q/C)}n\Bigr),\\
 \mathcal X=X+\alpha\log\frac{L_0(\alpha+\beta)Q'}\alpha+\log\Bigl(1+\frac\alpha\beta\Bigr).
\end{gathered}
\end{equation}
The next lemma removes $\alpha$.

\begin{lemma}\label{lem:s15-X}
We have $X/n\ge3.80$ and $Y\le1.12X$. On every component of $\{P<p_*\}$ after $x_0$, $\mathsf Z\ge\mathsf Z_*(Q)$ with
\begin{equation}\label{eq:s15-Zstar}
 \mathsf Z_*(Q)=1.038(1.063)\,S\exp\Bigl[\eta_n+G(Q)-\frac1n\Bigl(H_n+n_1\log\frac{Q'}{.40}+\log\Bigl(1-\frac QC\Bigr)\Bigr)\Bigr]
\end{equation}
and the following data.
\[
\begin{array}{c|ccll}
 &S&n_1&H_n&\eta_n\\\hline
 \text{A}&.447&n&.5513+n\log\frac{.664}n+1.069n&.045+\frac{.0034}n\\[1.5mm]
 \text{B}&.463&.13&.589+.13\log\frac{1.78(1.005)(.40)}{.13}+.1392-.77(.15-n)&\frac{.01304+.04(n-.125)}n
\end{array}
\]
\end{lemma}

\begin{proof}
\emph{Monotonicity in $\alpha$.} We fix $n$ and write $s_M=1.73$, $1.60$ for $-\partial_\alpha\mathsf M$. Then
\begin{align*}
 \partial_\alpha X&=\lambda\mathsf M-s_M(1+\lambda\alpha)-\varrho+n\Bigl[\frac{s_M}{\mathsf M}-\frac{.50}{1+.50\alpha}\Bigr],\\
 \partial_\alpha\mathcal X&=\partial_\alpha X+\log\frac{L_0(\alpha+\beta)Q'}\alpha+\frac n{\alpha+\beta}.
\end{align*}
The first derivative is negative, since $.49\le\mathsf M\le.724$. In the second one $\lambda\mathsf M+ns_M/\mathsf M$ increases in $\mathsf M$. We insert the lower bounds $.49$ and $.499$ for $\mathsf M$ and use $n\ge\alpha$ in band A and $n\ge.96\alpha$ in band B. The second derivative is at least
\[
 -1.419+1.99\alpha+\log\frac{.415(.875+\alpha)}\alpha,\qquad-1.272+1.22\alpha+\log\frac{.445(.85+\alpha)}\alpha .
\]
These functions decrease and are positive at $\alpha=.125$ and $\alpha=.13$. So $\mathcal X$ is largest and $X$ is smallest for $\alpha=n$ in band A and for $\alpha=.13$ in band B. Here and below the formulas are also used at these limiting values of $\alpha$.

\emph{The values of $X$ on these two edges.} There $\mathsf M=.5475-.46n$ and $\mathsf M=.516-.65(.15-n)$. Let $X_0=(1+\lambda\alpha)\mathsf M-\varrho\alpha$ and $\Delta_0=\log\frac Y{(1+.50\alpha)\mathsf M}$, so that $X=X_0+n\Delta_0$.
\[
\begin{array}{c|cc|ccc}
 &n&\alpha&X_0&\Delta_0\in&X\in\\\hline
 \text{A}&.10&.10&.5340355&(.0878,.0881)&(.5428,.5429)\\
 \text{A}&.125&.125&.5289875&(.0992,.0995)&(.5413,.5415)\\
 \text{B}&.125&.13&.542576875&(.1113,.1117)&(.5564,.5566)\\
 \text{B}&.15&.13&.56189&(.0793,.0797)&(.5737,.5739)
\end{array}
\]
In band A the derivative of $X$ along the edge is at most
\[
 1.17(.5015)-.46(1.117)-.2614+.100+.125\Bigl[\frac{.46}{.49}-\frac{.50}{1.0625}\Bigr]<-.029 .
\]
In band B it is $.65(1.1885)+\Delta_0-\frac{.65n}{\mathsf M}$. It decreases in $n$ and lies between $.66$ and $.73$. Since $.15(.73)<.556$, $X/n$ decreases. So $X/n\ge3.80$ and $Y\le1.12X$ in both bands. Moreover
\begin{equation}\label{eq:s15-Xup}
 X\le.5429-.029(n-.10)\ \ \text{(A)},\qquad X\le.5566+.73(n-.125)\ \ \text{(B)}.
\end{equation}

\emph{The logarithms.} In band A, $\alpha+\beta=1$ on the edge, and $-\log(1-n)\le1.069n$. So $\mathcal X\le X+n\log\frac{1.66Q'}n+1.069n$. In band B
\[
 .13\log\frac{1.13-n}{1.005}+\log\Bigl(1+\frac{.13}{1-n}\Bigr)
\]
increases in $n$ and is less than $.1424-.13(.0248)<.1392$ at $n=.15$. We compare with $H_n$. By \eqref{eq:s15-Xup}, $.5513-X\ge.045n+.0034$ in band A, and $.589-.77(.15-n)-X\ge.01304+.04(n-.125)$ in band B. Hence
\[
 \mathcal X\le H_n+n_1\log\frac{Q'}{.40}-n\eta_n .
\]
Finally $\frac{Ye^{-.024}}{1.135}$ exceeds $.494$ and $.511$, and $1.038(1.063)S$ is less than $.4933$ and $.5109$.
\end{proof}

We need numerical values of $\mathsf Z_*$. For $Q\ge.28$ and fixed $Q$ the function $n^2/\mathsf Z_*(Q)$ is log-convex in $\frac1n$ on each band. Indeed with $y=\frac1n$ the terms $2\log n$ and $yH_n$ have together a second derivative of at least $y^{-2}$. The term $y\log(1-Q2.2^{-1/y})$ costs at most $.15(.79)^2\frac{.40}{.60^2}y^{-2}$. The other terms are affine in $y$. So the maximum over a band is attained at an endpoint. At the four endpoints $n=.10,.125$ and $n=.125,.15$ we have
\begin{equation}\label{eq:s15-nL}
 \frac{n^2}{\mathsf Z_*(Q)}\le\frac{A_n\,(4Q)^{n_1/n}(1-Q/C)^{1/n}}{1.063\exp[.00875+d_n+(Q-.18)E(\frac{Q+.18}2)]},\qquad A_n=62.4,\ 26,\ 32.5,\ 16.9 ,
\end{equation}
where $d_n\ge.0272$ in band A and $d_n\ge.0433$ in band B. Here the convexity of $E$ was used. Let
\[
 \mathsf Y(Q)=e^{.013}\,\frac{n^2Q^2}{\mathsf Z_*(Q)} .
\]
With $E(.23)>.31$, $E(.25)>.35$ and $E(.275)>.410$ we get the upper bounds
\begin{equation}\label{eq:s15-Y}
\begin{array}{c|ccc}
 Q&.28&.32&.37\\\hline
 \text{A}&.248&.221&.176\\
 \text{B}&.245&.240&.214
\end{array}
\end{equation}
In band B, for example, we omit the factor $(4Q)^{-2/15}$ and use
\[
 \mathsf Y\le\frac{4Q^3\max\bigl\{32.5(4Q)^{.04}(1-\frac Q{1.1036})^8,\ 16.9(1-\frac Q{1.1257})^{20/3}\bigr\}}{1.063(1+k_1+\frac12k_1^2)}
\]
with $k_1=.0433-.00425+(Q-.18)E$. The numerators are less than $.2766$, $.2784$, $.2552$ and the denominators exceed $1.1400$, $1.1606$, $1.1945$. In the same way we get the lower bounds
\begin{equation}\label{eq:s15-Lprice}
\begin{array}{c|cc}
 \mathsf Z_*(Q)/n^2\ge&Q=.37&Q=.395\\\hline
 \text{A}&.766&.950\\
 \text{B}&.640&.795
\end{array}
\end{equation}
and, for the formula \eqref{eq:s15-Zstar} at $Q=.414$ in band A and $Q=.413$ in band B, the lower bounds $1.17176$ and $.937$.

\subsection{A smaller bound for \texorpdfstring{$Q$}{Q} after the jump}\label{subsec:s15-ceiling}

\begin{lemma}\label{lem:s15-ceiling}
For $x\ge x_0$ we have $Q<.411$.
\end{lemma}

\begin{proof}
Suppose that $s$ is the first point after $x_0$ with $Q=Q_1$, where $Q_1=.411$. At $x_0$ we have $Q<.16$. At $s$ we have $w\le n$, so
\[
 P(s)\le P_1:=n(2n)^{-\alpha}\le n(2n)^{-n}<1.199n .
\]

\emph{The point $s/8$.} For $0\le\theta\le\log8$, \eqref{eq:scale-w} and $w(s)\le n$ give $Q(se^{-\theta})\ge Q_1e^{-n\theta}/(1-(1-e^{-\theta})w(s))\ge.411(.732)>.3008$. In particular $s/8$ lies after $x_0$. Where $P\le P_1$ on this interval, we have $w\le1.203P$ and
\[
 M\le1.216-\bigl(1-3.606(.18)\bigr)\frac{.3008}{.932}<1.11,\qquad g>\frac{.783(.3008)}{1.016-.3008}>.329 .
\]
So $P$ decreases when we go back from $s$. If $P(s)\le1.08n$, then $P(s/8)<p_*$, since $8^{.199}>1.5$. Otherwise $w(s)\ge1.08n(2.16n)^{.13/.87}$, and the bound for $Q$ improves to $\frac{.411(.732)}{1-.875(.162)(.84)}>.337$ on the interval. Then $g>\frac{.783(.337)}{1.016-.337}>.388$ and $8^{.258}>\frac{1.199}{.72}$. So $P(s/8)<p_*$ in both cases.

\emph{The inequality to be excluded.} We apply Lemma~\ref{lem:scale}. Since $P(s/8)u(s/8)\ge\mathsf Z(s/8)\ge\mathsf Z_*(Q(s/8))$,
\[
 P(s)(1-L_8Q_1)\ge.90\cdot8^{-\alpha}\mathsf Z_*(Q(s/8)),\qquad Q(s/8)\ge q_L:=\frac{8^{-n}Q_1}{1-.875W_{P(s)}} .
\]
In $\mathsf Z_*$ we replace $e^G$ by $1.025$, which is possible because $E(.18)>.22$ and $q_L>.3008$. We call the result $\mathsf Z_1$. It increases in $Q$. The quotient $\mathsf Z_1(q_L)/P(s)$ decreases in $P(s)$, because the logarithmic derivative of the numerator with respect to $\log P$ is at most
\[
 \frac{.370}{1.082-.370}\cdot\frac{.875}{.87(1-.875(.15))}<1 .
\]
So we may insert $P(s)=P_1$, where $W_P=n$. Put $l=\frac{8^{-n}Q_1}{1-.875n}\le.370$. With $8^\alpha P_1=n\bigl(\frac4n\bigr)^\alpha\le n\bigl(\frac4n\bigr)^n$ we obtain
\begin{equation}\label{eq:s15-ceil}
 .90\,\mathsf Z_1(l)\le n\Bigl(\frac4n\Bigr)^n(1-L_8Q_1).
\end{equation}

\emph{Reduction to the endpoints.} We consider the logarithm of the quotient of the right and the left side as a function of $y=\frac1n$. The term $y\log(1-l/C)$ is the perspective of $\log\bigl(1-\frac{Q_1e^{-cn}}{1-.875n}\bigr)$ with $c=\log17.6$. Since $l/C<.4$, and since $\log(l/C)$ has first and second derivatives in $n$ of absolute value at most $2$ and $1.02$, its second derivative in $y$ is at least $-5.125n^3$. In band A, $\log n$ cancels. The terms $n\log\frac4n+\log l$ contribute at least $n^3[2\log\frac4{.125}-3-2(\log8-.875)]>1.5n^3$. In band B the other terms are $\log n+n\log\frac4n+.13y\log l$, and they contribute at least $n^2$. So the function is convex in band B, and in band A its second derivative is at least $-.008$. Hence it suffices to exclude \eqref{eq:s15-ceil} at the endpoints of the bands, where in band A we add $.008\cdot\frac{(10-8)^2}8=.004$.

\emph{The endpoints.} We first compute with the larger values $Q_1=.414$ in band A and $Q_1=.413$ in band B and without the factors $1.038(1.063)e^{\eta_n}$. Let
\[
 \Delta_1=\frac1n\Bigl[H_n+n_1\log\frac l{.40}+\log\Bigl(1-\frac lC\Bigr)\Bigr],\qquad\Delta_2=\log\frac{.90(1.025)S}{n(1-L_8Q_1)}-n\log\frac4n .
\]
Then \eqref{eq:s15-ceil} says $\Delta_1\ge\Delta_2$. Here $l_1$ and $C_1$ are bounds for $l$ and $C$, and $r_1\le l_1/C_1$.
\[
\begin{array}{cc|ccc|cc}
 Q_1&n&l_1&C_1&r_1&\Delta_1<&\Delta_2>\\\hline
 .414&.10&.3685&1.0821&.3405&4.232&4.270\\
 .414&.125&.3584&1.1036&.3247&3.901&3.980\\
 .413&.125&.3575&1.1036&.3239&4.200&4.220\\
 .413&.15&.3479&1.1257&.3090&3.750&3.980
\end{array}
\]
For $\Delta_1$ we use in band A
\[
 \Delta_1\le\frac{.5513}n+1.069+\log\frac{.664\,l_1}{.40n}+\frac{\log(1-r_1)}n .
\]
The two logarithms are less than $1.812$, $-.4162$ at $n=.10$ and $1.561$, $-.3925$ at $n=.125$. In band B
\[
 n\Delta_1\le.7282-.77(.15-n)+.13\log\frac{1.78(1.005)l_1}{.13}+\log(1-r_1),
\]
with logarithms less than $1.594$, $-.3913$ and $1.567$, $-.3695$. For $\Delta_2$ the quotients in the first logarithm exceed $104$, $83$, $105.5$ and $88$.

Now we pass to $Q_1=.411$. This increases $\Delta_1$ by less than $\frac{(.003)(.90)(10)}{.712}<.038$ in band A and $\frac{(.002)(.90)(8)}{.712}<.021$ in band B. It decreases $\Delta_2$ by less than
\[
 \log\frac{1-2.320(.411)}{1-2.320(.414)}<.163,\qquad\log\frac{1-2.343(.411)}{1-2.343(.413)}<.138 .
\]
The factors $1.038(1.063)e^{\eta_n}$ increase $\Delta_2$ by more than $.1682$ and $.189$. So $\Delta_1-\Delta_2$ is less than
\[
 -.038+.004+.038+.163-.1682<0,\qquad-.020+.021+.138-.189<0 .
\]
This contradicts \eqref{eq:s15-ceil}.
\end{proof}

\subsection{The condition after the jump}\label{subsec:s15-after}

For $x\ge x_0$ let
\begin{equation}\label{eq:s15-N}
 \mathsf N_v(\delta,B)=2(\delta-v)B+(A+2B)^2-\frac{(A+2(1-\delta)B-v)^2}{n+g+v}
\end{equation}
be the left side of \eqref{eq:test3after}. We have to show
\begin{equation}\label{eq:s15-goal}
 Q\,\mathsf K_\beta(k+v)+P\,\mathsf K_\alpha(v-\delta)+\frac{A^2}{\mathsf N_v(\delta,B)}<1,\qquad\mathsf N_v(\delta,B)>0 .
\end{equation}
The condition $\mathcal J=n+g+v>0$ will be clear in each case. If $\alpha\ge.07$, then $B\ge1.015P$. For smaller $\alpha$ we use the following remark, which allows us to work with the same constants.

\begin{lemma}\label{lem:s15-smallb}
Let $P\le.34$, $-.12\le v\le A$ and $B_*=1.015P$. Let $\delta_0=.76$ for $n\le.125$, $\delta_0=.74$ for $n\le.13$ and $\delta_0=.732$ for $n>.13$. Then for $\alpha\le.07$ there is $B'\ge B_*$ with $\mathsf N_v(\delta,B)\ge\mathsf N_v(\delta_0,B')$. For $\alpha\ge.07$ we have $B\ge B_*$ and $\delta\ge.75$, $.74$, $.732$ in the three cases.
\end{lemma}

\begin{proof}
The second statement is clear from $1+.22(.07)>1.015$ and the bounds for $\alpha$. Let $\alpha\le.07$. Then $\delta\ge\delta_0+.04$. If $B\ge B_*$, we take $B'=B$, because $\mathsf N_v$ increases in $\delta$. Let $P\le B<B_*$. We compare with $\mathsf N_v(\delta_0,B_*)$. The square with the negative sign is smaller for $(\delta,B)$, since $A-v\ge0$. The first term is larger by at least $2P[.04-.015(.76+.12)]$. The positive square is smaller by at most $4(.015)P(.125+2.015(.34))$, and this is less.
\end{proof}

\subsubsection*{The range $.15\le P\le.34$, $Q\ge.37$.} Here $v=-.12$. Let $[l,n_2]$ be $[.10,.13]$ or $[.13,.15]$. We write $E=1-1.55l$, and $\Lambda=.442$ or $.405$. We first collect bounds for the profile. We have $w\ge W_0$ with $W_0=P-.028$ or $P-.025$, and $w\le1.11P$. For the upper bound we note that $w\le1.166P$ and $M\le1+1.20P+(3.532P-1)R<1.61$. So $R>.52$, $g>.313$ and $w\le P(u/Q)^{\alpha/\beta}\le1.11P$. The following numbers $N$ are upper bounds for $M^n$.
\[
\begin{array}{c|cc}
 &n\le.13&n>.13\\\hline
 .15\le P\le.30&.945+.320P&.936+.375P\\
 .30\le P\le.34&1.041+.50(P-.30)&1.049+.56(P-.30)
\end{array}
\]
For $P\ge.30$ this follows from $M\le\max(1+1.07P,4.36P)$ and the tangent of the power at $1.31$. For $P\le.30$ we get successively $M\le1.321$, $R>.54$, $M_\alpha<1.04$ and $M\le.46+2.801P$, and we use the tangents at $1$ and $1.18$. We have the following bounds $\bar Q$ for $Q$.
\begin{equation}\label{eq:s15-turnQ}
\begin{array}{c|cc}
 &n\le.13&n>.13\\\hline
 .15\le P\le.18&.414&.413\\
 .18\le P\le.23&.410-.140(P-.21)&\min\{.413,\ .4115-.105(P-.21)\}\\
 .23\le P\le.30&.400-.246(P-.26)&.404-.204(P-.26)\\
 .30\le P\le.34&.380-.344(P-.33)&.387-.312(P-.33)
\end{array}
\end{equation}
They follow from Lemmas~\ref{lem:exc-height} and~\ref{lem:s15-ceiling}. We take the constant $.414$, $.413$ from the last point with $W_P=n$ on, and $n=n_2$ and the largest $\alpha$. The result is a concave function of $P$, and the table contains its tangents at $.21$, $.26$ and $.33$. If $W_P\le n_2$ after the increase of the parameters, the constant itself is the bound.

We compare separately for $Q\in[.37,.39]$ and $Q\ge.39$. Let $q_1=.37$ or $.39$ be the lower end, and in the first case replace $\bar Q$ by $\min(.39,\bar Q)$. On each interval for $P$ put
\[
 \mathsf G=l-.12+\frac{(1-1.11P)q_1}{N-q_1},\quad a_*=2.01n_2\bar Q,\quad j=1-\frac{2\bar Q}N,\quad z_*=\frac{(.94-W_0)j-.06}{1.06+(.06+W_0)j}.
\]
Then $n+g+v\ge\mathsf G>.28$ and $k\le.48$. The number $z_*$ is the value of $\frac{k+v}{2-k-v}$ for $I=\bar Q/N$ and $w=W_0$. The derivative of this fraction with respect to $j$ is less than $1$. So $Q\,\mathsf K_\beta(k+v)\le\bar Q(2.066+Ez_*)$ for all $Q$ in the interval. The quotient $\mathsf N_v/A^2$ increases in $B$. At $B=B_*$ the function $\mathsf N_v$ is concave in $A$ and positive at $A=0$, so the quotient decreases in $A$. Hence \eqref{eq:s15-goal} follows from
\begin{equation}\label{eq:s15-turn}
 \bar Q(2.066+Ez_*)+\Lambda P+\frac{a_*^2}{2(\delta_0+.12)B_*+(a_*+2B_*)^2-\frac{(a_*+.12+2(1-\delta_0)B_*)^2}{\mathsf G}}<1,
\end{equation}
where $\delta_0=.740$ or $.732$. We verify this on the intervals with the endpoints $.15$, $.18$, $.21$, $.23$, $.26$, $.28$, $.30$, $.32$, $.34$ and the points where $\bar Q$ changes its formula or reaches $.39$. On each of them we replace the numerator of $z_*$ by its tangent at the midpoint and the denominator by its value at the left end. The product with $\bar Q$ is then replaced by its tangent at the midpoint, and so is the positive square in the last denominator. The term with $\mathsf G$ is convex, as $1/\mathsf G$ is positive, increasing and convex. So the last denominator is concave, and the whole expression is convex in $P$. At both ends of each interval the denominator exceeds $.235$. We insert the ends of the intervals in the expression with these replacements and get values less than the following numbers.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{n\le.13}&\multicolumn{2}{c}{n>.13}\\
 P&Q\le.39&Q\ge.39&Q\le.39&Q\ge.39\\\hline
 .15&.9509&.9930&.9577&.9995\\
 .18&.9536&.9961&.9561&.9979\\
 .1957&&&.9571&.9989\\
 .21&.9597&.9950&.9590&.9981\\
 .23&.9648&.9954&.9626&.9992\\
 .26&.9737&.9913&.9694&.9949\\
 .28&.9799&.9885&.9744&.9922\\
 .30&.9865&.9860&.9799&.9909\\
 .3009&.9867&.9857&&\\
 .32&.9815&&.9862&.9855\\
 .3204&&&.9861&.9850\\
 .34&.9756&&.9807&
\end{array}
\]
Where two intervals meet, the larger of the two values is given. The points $.1957$, $.3009$ and $.3204$ are rounded. The first one is the point where the minimum in \eqref{eq:s15-turnQ} changes, and at the other two $\bar Q=.39$.

\subsubsection*{The range $P\ge.15$ outside the last one, $Q\le.30$.} Here $v=A\le.091$ and $k+v\le1$. By expansion $\mathsf N_v\ge2\delta B$, because $(1-\delta)^2<n$. Let $z=\frac k{2-k}$. Then
\[
 \frac{k+v}{2-k-v}=\frac{z+\frac12(1+z)v}{1-\frac12(1+z)v}=:z_v .
\]
We have $z\le1-1.80Q$, and for $P\ge.48$ also $z\le.548\bigl(1-\frac{2Q}{1.232}\bigr)$, because $w\ge P-.028$. With these bounds and $v=.091$, $Q(2.066+.92z_v)$ increases in $Q$ up to $.30$. So for $P\le.602$ it suffices that
\begin{equation}\label{eq:s15-low30}
 .30(2.066+.92z_v)+.422P+\frac{(.091)^2}{1.46P}<1 .
\end{equation}
The left side is convex in $P$. We check $P=.15$ and $.48$ with the first bound for $z$ and $P=.48$ and $.602$ with the second one.

For $P\ge.602$, Lemma~\ref{lem:exc-height} with $W_P\ge P$ gives $Q\le.429\bigl(\frac{.60}{.15}\bigr)^{.15}\bigl(\frac{.40}{.85}\bigr)^{.85}<.28$. By Proposition~\ref{prop:ascent}, $P\le.727$. With $z=.548\bigl(1-\frac{.56}{1.232}\bigr)$ we have $z_v<.382$, and
\[
 .28\bigl(2.066+.92(.382)\bigr)+.422(.727)+\frac{(.091)^2}{1.46(.602)}<1 .
\]

\subsubsection*{The range $.15\le P\le.602$, $Q\ge.30$, outside the first one.} Here $v=0$. Let $\Lambda=.422$ or $.385$ and $n_2=.13$ or $.15$. We show first
\begin{equation}\label{eq:s15-N0}
 \mathsf N_0\ge1.46P+1.40P^2 .
\end{equation}
We have $w\le1.203P$ and so $n+g\ge.10+\frac{.30(1-1.203P)}{.932}$. On $P\le.30$, $[.30,.46]$ and $[.46,.602]$ this is at least $.305$, $.243$ and $.188$. Moreover $1-\delta\le.268$ and $A\le.125$. So \eqref{eq:s15-N0} follows from
\[
 \Bigl(4-\frac{.536^2}{n+g}-1.40\Bigr)B^2+\Bigl(4-\frac{1.072}{n+g}\Bigr)AB-\Bigl(\frac1{n+g}-1\Bigr)A^2>0 .
\]
Here we replace the middle coefficient by its minimum with zero and insert the left end for $B$. Hence it suffices that
\begin{equation}\label{eq:s15-large}
\begin{gathered}
 \bar Q(2.066+Ez_*)+\Lambda P+\frac{(2.01n_2\bar Q)^2}{1.46P+1.40P^2}<1,\\
 z_*=\frac{(1-W_0)j}{1+W_0j},\qquad j=1-\frac{2\bar Q}N,\qquad W_0=P-.028,
\end{gathered}
\end{equation}
where $\bar Q\ge Q$, $N\ge M^n$, and $E\ge1-e_0n$ with the constant $e_0$ that belongs to the range of $k$.

For $P\le.34$ we have $Q\le.37$ here. We take $\bar Q=.37$, $E=.92$, $N=1.08$, $n_2=.15$ and $\Lambda=.422$. Indeed $M\le1+1.20P+(3.606P-1)R\le1.635$. The left side of \eqref{eq:s15-large} is convex in $P$. At $P=.15$ and $P=.34$ it is less than $.9681$ and $.9940$.

For $P\ge.34$ we use the following bounds $\bar Q$. They are obtained as in \eqref{eq:s15-turnQ}, with the tangents at $.34$ and $.45$, and with $W_P\ge P$ and the tangent at $.50$ for $P\ge.50$.
\[
\begin{array}{c|cc}
 &n\le.13&n>.13\\\hline
 .34\le P\le.45&.376-.350(P-.34)&.383-.319(P-.34)\\
 .45\le P\le.602&.330-.44(P-.45)&.341-.435(P-.45)
\end{array}
\]
For $Q\ge.30$ we can take $N=1.082+.50(P-.34)$, since $M\le4.806P$. For $Q\ge.35$, which implies $P\le.45$, we can take $N=1.069+.48(P-.34)$. Indeed $w<1.175P$ and $M\le4.75P<2.14$ give $M_\alpha\le1.105$ and $w\le1.145P$, and so $M\le4.50P$. For $.30\le Q\le.35$ we take $E=.92$ and $\min(.35,\bar Q)$ in place of $\bar Q$. For $Q\ge.35$ we have $k\le.40$ and take $E=.845$ or $.799$. We check \eqref{eq:s15-large} on the intervals with the endpoints $.34$, $.36$, $.39$, $.42$, $.45$, $.50$, $.55$, $.602$ and the points where $\bar Q=.35$. On each interval we use tangents at the midpoint as for \eqref{eq:s15-turn}. If the product with $\bar Q$ is convex, we use it directly. The last term is convex. We insert the ends of the intervals in the left side of \eqref{eq:s15-large} with these replacements and get values less than the following numbers. Where two intervals meet, the larger value is given.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{n\le.13}&\multicolumn{2}{c}{n>.13}\\
 P&Q\le.35&Q\ge.35&Q\le.35&Q\ge.35\\\hline
 .34&.9498&.9944&.9414&.9973\\
 .36&.9565&.9877&.9471&.9907\\
 .39&.9659&.9768&.9550&.9801\\
 .4143&.9732&.9670&&\\
 .42&.9704&&.9628&.9689\\
 .4434&&&.9687&.9597\\
 .45&.9590&&.9657&\\
 .50&.9133&&.9207&\\
 .55&.8811&&.8870&\\
 .602&.8472&&.8516&
\end{array}
\]
The points $.4143$ and $.4434$ are the rounded points where $\bar Q=.35$.

\subsubsection*{The range $p_*\le P\le.15$.} For $Q\le.30$ the estimate \eqref{eq:s15-low30} applies with $P=.072$ in place of $.15$ as the left end. Let $Q\ge.30$, so $v=0$. We have $M\le1$, because \eqref{eq:exc-M} with $R\ge\frac{.30}{1.232-.30}$ gives first $M<1.033$, and then $R\ge\frac{.30}{1.005-.30}$ gives the claim. We use the following bounds $N\ge M^n$ and $\mathsf G\le n+g$, where pairs are for $n\le.13$ and $n>.13$.
\[
\begin{array}{c|c|c|c}
 Q\in&N&\mathsf G&E\\\hline
 [.30,.38]&1,\ 1&.45,\ .48&.92,\ .92\\
 {}[.38,.40]&.986,\ .982&.60,\ .63&.845,\ .799\\
 {}[.40,.408]&.978,\ .971&.66,\ .69&.845,\ .799\\
 {}[.408,.414]&.960+.46(P-.12),\ .948+.591(P-.12)&.71,\ .74&.845,\ .799
\end{array}
\]
To prove these bounds we use $M\le1+P+(P+2w-1)R$ with $w\le1.203P$ and $1.16P$ in the first two rows. From $Q=.38$ on we have $k<.40$. For $Q\ge.40$ we first use $R\ge\frac23$ and $w\le1.151P$ and get $M\le.815$. Then $R\ge\frac{.40}{.980-.40}$, $u\le1-.689(.827)<.431$ and $w<1.012P$, and so $M\le1.15-.546(.689)<.775$. For $Q\ge.408$ this gives $R\ge\frac{.408}{.975-.408}>.719$ and $w\le P$. Hence $M\le.281+3.157P$, and we use the tangent at $P=.12$.

Let $\bar Q$ be the upper end of the interval for $Q$, in the last row $.414$ or $.413$. Let $j$, $W_0$ and $z_*$ be as in \eqref{eq:s15-large}, and put $\epsilon_1=.260$, $.268$ and
\[
 a_*=2.01\bar Q\min\Bigl(\frac P{.72},n_2\Bigr),\qquad B_*=1.015P .
\]
By Lemma~\ref{lem:s15-smallb} we have $1-\delta\le\epsilon_1$ and $2\delta B\ge1.50P$ for the numbers used in $\mathsf N_0$. Since $\frac{2\epsilon_1}{\mathsf G}<2$, the two squares together increase in $B$. So it suffices that
\begin{equation}\label{eq:s15-contact}
 \bar Q(2.066+Ez_*)+\Lambda P+\frac{a_*^2}{1.50P+(a_*+2B_*)^2-(a_*+2\epsilon_1B_*)^2/\mathsf G}<1 .
\end{equation}
For $P\le.72n_2$ the last term is a constant times $P$ divided by an affine function of $P$, and it increases. The first two terms together increase too, since $j\le.24$ and $\Lambda>.38$. For $P\ge.72n_2$ we consider the intervals $[.72n_2,.12]$ and $[.12,.15]$ and use tangents at the midpoints as for \eqref{eq:s15-turn}. At the endpoints the last denominator exceeds $.174$. We insert $P=.72n_2$, $.12$ and $.15$ in the left side of \eqref{eq:s15-contact} with these tangents and get values less than the following numbers. The rows are those of the last table. At $P=.12$ the larger of the two values is given.
\[
\begin{array}{c|ccc|ccc}
 &\multicolumn{3}{c|}{n\le.13}&\multicolumn{3}{c}{n>.13}\\
 \text{row}&.0936&.12&.15&.108&.12&.15\\\hline
 1&.9584&.9522&.9517&.9647&.9606&.9560\\
 2&.9832&.9774&.9774&.9860&.9821&.9781\\
 3&.9948&.9889&.9890&.9973&.9935&.9895\\
 4&.9963&.9941&.9981&.9977&.9960&.9968
\end{array}
\]
The tangents only increase the left side. So the values at $P=.72n_2$ also settle the range $P\le.72n_2$, and \eqref{eq:s15-contact} holds.

\subsection{The component \texorpdfstring{$\{P<p_*\}$}{P<p*} for \texorpdfstring{$Q\le.28$}{Q<=.28}}\label{subsec:s15-low}

Let $P<p_*$ and $Q\le.28$, and take $v=A$. Put $\mathsf q=nQ$ and $a_1=.381$ in band A, $a_1=.371$ in band B. As before $\mathsf N_v\ge A^2+2(\delta+A)B$. Since $A\le2.01\mathsf q$ and $2\delta B\ge(2.01)^2a_1P$ for the numbers allowed by Lemma~\ref{lem:s15-smallb}, \eqref{eq:s15-goal} follows from
\begin{equation}\label{eq:s15-low}
 F>0,\qquad\Bigl(\frac1F-1\Bigr)\mathsf q^2<(a_1+\mathsf q)P,\qquad\text{where }F\le\mathcal D .
\end{equation}

\emph{Direct estimates.} For $Q\ge.20$ we have $M\le1$. Indeed $w\le1.28P$ and $M\le1+1.20P+(3.76P-1)R$. We first use $R\ge\frac{.20}{1.232-.20}$, and then $M<1.016$. Let $P\ge.012$. We take $z=1-2Q$ for $Q\ge.20$ and $z=1-1.8Q$ for $Q<.20$, compute $z_v$ with $v=.085$ and put
\[
 F=1-.422P-Q(2.066+.92z_v).
\]
We take $n=.15$ and $a_1=.371$. Since $F$ decreases in $Q$ and $\frac{\mathsf q^2}{a_1+\mathsf q}$ increases, we check only $Q=.20$ and $Q=.28$. For fixed $Q$ we multiply \eqref{eq:s15-low} by $F$. It is then concave in $P$, and we check $P=.012$ and $P=.108$.

\emph{Small $P$.} Let $P\le.012$. We use $\mathsf Z\ge\mathsf Z_*(Q)$. Put
\[
 K=\frac{N-2Q}{N-Q},\qquad F=.9949-2.986Q+e\,Q^2
\]
with the following constants.
\[
\begin{array}{c|cccc}
 Q\in&(0,.20]&[.20,.24]&[.24,.26]&[.26,.28]\\\hline
 N&1.04&.976&.966&.961\\
 e&1.17&1.49&1.56&1.59
\end{array}
\]
We claim $M^n\le N$, $\mathsf Z\le KP$ and $F\le\mathcal D$. In the first column $M\le\frac{1+1.20(.012)}{.80}$ if $M\ge1$. In the other columns we use Lemma~\ref{lem:s15-mean} below with $p_1=.012$. Since $\mathsf D\ge\frac Q{N-Q}$ and $R\ge\frac Q{N-Q}$, we have $\frac{\mathsf Z}P=1-\ell R-w\mathsf D\le K$. For $F$ we use $z\le1-\frac{2Q}N$ and $z_v=z+\frac{v(1+z)^2}{2-v(1+z)}$. This allows all $e$ up to
\[
 \frac{1.84}N-\frac{.92(4.02)(.15)(1-q_1/N)^2}{1-.085(1-q_1/N)},
\]
where $q_1$ is the left end, and $.061$ replaces $.085$ in the first column.

Since $P\ge\mathsf Z_*/K$, \eqref{eq:s15-low} follows from
\begin{equation}\label{eq:s15-low2}
 \frac{n^2Q^2K(1-F)}{\mathsf Z_*(Q)\,F\,(a_1+\mathsf q)}<1 .
\end{equation}
For $Q\le.20$ we replace $a_1+\mathsf q$ by $.371$ and omit $G$. Then $Q^2/\mathsf Z_*$ is largest at $Q=\min\bigl(.20,\frac{2nC}{1+2n}\bigr)$, and $\frac{K(1-F)}F$ is largest at $Q=.20$. By log-convexity in $\frac1n$ we only have to insert the endpoints of the bands. This gives values less than $.757$ and $.487$ at $n=.10$, $.125$ in band A and less than $.600$ and $.419$ at $n=.125$, $.15$ in band B.

For $Q\ge.20$ the left side is log-convex in $y=\frac1n$ for fixed $Q$. Indeed $2\log n$ and $yH_n$ contribute at least $y^{-2}$. The term $y\log(1-Q/C)$ costs at most $.15(.79)^2\frac{.26}{.74^2}y^{-2}$, and $-\log(a_1+\frac Qy)$ costs at most $\frac{2(.15)(.28)}{.371}y^{-2}$. For fixed $n$ the second derivative of the logarithm in $Q$ is at least $-175$. Here $\log(Q^2/\mathsf Z_*)$ costs at most $\frac{3.04}{.20^2}+\frac{10}{(1.082-.28)^2}+5$, $\log K$ costs at most $\frac4{(.961-.56)^2}$, and for $F$ we use its log-concavity, $1-F>.54$, $|F'|\le2.4$ and $F''<3.2$. So on an interval of length at most $.02$ the logarithm exceeds its chord by at most $\frac{175(.02)^2}8$. We divide $[.20,.28]$ at $.22$, $.24$, $.25$, $.26$. We insert these points and both ends of each band in the left side of \eqref{eq:s15-low2}, multiplied by $\exp\frac{175(.02)^2}8$. Here we use $G(Q)\ge(Q-.18)E\bigl(\frac{Q+.18}2\bigr)$ and $C\le1.0821$, $1.1036$, $1.1257$ for $n=.10$, $.125$, $.15$. The values are less than the following numbers, where at $Q=.24$ and $Q=.26$ the larger of the two values is given.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{\text{A}}&\multicolumn{2}{c}{\text{B}}\\
 Q&n=.10&n=.125&n=.125&n=.15\\\hline
 .20&.6415&.4127&.5219&.3595\\
 .22&.7069&.4777&.6040&.4297\\
 .24&.7592&.5395&.6821&.5016\\
 .25&.7598&.5540&.7004&.5239\\
 .26&.8062&.6034&.7639&.5773\\
 .28&.8775&.6927&.8794&.6795
\end{array}
\]
So \eqref{eq:s15-low2} holds.

\begin{lemma}\label{lem:s15-mean}
Let $q_1\le Q$, $w\le\rho P$, $P\le.72n$ and $M\le1$, and let $N>q_1$.
\begin{enumerate}
\item Let $P\le tn^2$ on $[l,n_2]$, and put $\mathsf m(n)=1+tn^2-[1-(1+2\rho)tn^2]\frac{q_1}{N-q_1}$. If $\mathsf m(n)^n<N$ at $n=l$ and $n=n_2$, and $N\ge.90$, $q_1\le.408$, then $M^n<N$ for $n\in[l,n_2]$.
\item Let $P\le p_1$. If $N^{1/l}>1+p_1-(1-(1+2\rho)p_1)\frac{q_1}{N-q_1}$, then $M^n<N$ for $n\ge l$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mu=M^n$. We have $M_\alpha\le1$ and $R\ge\frac Q{\mu-Q}$. So \eqref{eq:exc-M} gives $\mu^{1/n}\le1+P-(1-P-2w)\frac{q_1}{\mu-q_1}$. In (1) we compare $\mu^{1/n}$ with the right side as functions of $\mu\ge N$. The derivative of the left side is at least $\frac{20}3(.90)^9>2.5$, and that of the right side is at most $\frac{.408}{(.90-.408)^2}<1.7$. So $\mu<N$ if $\mathsf m(n)^n<N$. The function $n\log(c+dn^2)$ with $c,d>0$ is convex. So the last inequality holds on $[l,n_2]$ if it holds at the ends. In (2) we use $M^{n/l}\le M$ and the same comparison.
\end{proof}

In the application to small $P$ above we have $\rho=1.28$, $l=.10$ and $1-(1+2\rho)p_1\ge.957$.

\subsection{The component \texorpdfstring{$\{P<p_*\}$}{P<p*} for \texorpdfstring{$Q\ge.28$}{Q>=.28}}\label{subsec:s15-high}

Now let $P<p_*$ and $.28\le Q<.411$, and $v=\sigma A$. In band A we have $[l,n_2]=[.10,.125]$ and in band B $[l,n_2]=[.125,.15]$. Put
\[
 (a_1,\epsilon_1,\Lambda)=(.385,.250,.406)\ \text{ in band A},\qquad(.375,.268,.422)\ \text{ in band B}.
\]
If $\mathsf G\le n+g+v$, we write
\begin{equation}\label{eq:s15-c}
 c_0=1-\frac{(1-\sigma)^2}{\mathsf G},\qquad c_1=2-\sigma-\frac{2\epsilon_1(1-\sigma)}{\mathsf G},\qquad c_2=1-\frac{\epsilon_1^2}{\mathsf G}.
\end{equation}
We expand $\mathsf N_v$, divide by $A^2$ and use $A\le2nQ$. For the numbers allowed by Lemma~\ref{lem:s15-smallb} we have $1-\delta\le\epsilon_1$ and $2\delta B\ge4a_1P$. Indeed $.75(1+.22(.125))>.770$, and $.74(1+.22(.13))$, $.732(1+.22(.118))$, $.74(1.015)$ exceed $.750$. So if $c_1,c_2>0$ and $0<F\le\mathcal D$, then \eqref{eq:s15-goal} follows from
\begin{equation}\label{eq:s15-rise}
 F\Bigl[c_0+(a_1+c_1nQ+c_2P)\frac P{(nQ)^2}\Bigr]>1 .
\end{equation}
We use four intervals $[q_1,q_2]$ for $Q$. On each of them we distinguish $P\ge Tn^2$ and $P\le Tn^2$. The value of $\sigma$ depends only on the interval.
\begin{equation}\label{eq:s15-rows}
\begin{array}{c|cc|ccccc|cc}
 \text{row}&q_1&q_2&T&\sigma&\rho&R_*&\omega&D_0&D_0'\\\hline
 1&.28&.32&1.06&.65&1.22&.398&.50&.80&1.46\\
 2&.32&.37&2.05&.55&1.22&.487&.50&1.46&1.57\\
 3&.37&.395&3.12&0&1.05&.630&.60&1.74&1.74\\
 4&.395&.411&4.55&0&1.02&.715&.69&1.74&1.74
\end{array}
\end{equation}
Here $D_0$ is used for $P\ge Tn^2$ and $D_0'$ for $P\le Tn^2$.

\emph{Bounds for the slopes.} We have $w\le\rho P$. In rows 1 and 2 this is $w/P\le Q^{-\alpha/\beta}$. In rows 3 and 4 we have $w\le1.165P$ and $M\le1.108-(1-3.33(.108))\frac{q_1}{1-q_1}$, so $M^n\le.970$. Then $u\le1-(1-1.165(.108))\frac{q_1}{.970-q_1}$, and $w\le P(u/Q)^{\alpha/\beta}$ gives the claim. Further $w\ge P(2P)^{.15}\ge\omega P$ for $P\ge Tn^2$.

\subsubsection*{The case $P\ge Tn^2$.} Let $p_1=.72n_2$. We have $R\ge R_*$. This follows from part (2) of Lemma~\ref{lem:s15-mean} with $N=q_1+\frac{q_1}{R_*}$, since
\[
 1+p_1-\bigl(1-(1+2\rho)p_1\bigr)R_*<\Bigl(q_1+\frac{q_1}{R_*}\Bigr)^{1/l}.
\]
For $q_1=.395$ the right side contains $q_1+\frac{q_1}{.715}>.947$. Put
\begin{gather*}
 P_0=Tn_2^2,\quad W=\omega Tl^2,\quad\mathsf G=l+(1-\rho p_1)R_*+1.97\sigma lq_1,\quad E=1-lD_0,\quad V=2.01\sigma n_2q_2,\\
 N(P)=\bigl[1+P-(1-(1+2\rho)P)R_*\bigr]^l,\qquad z(P)=(1-W)\Bigl(1-\frac{2q_2}{N(P)}\Bigr),\\
 F(P)=1-\Lambda P-q_2\Bigl[H_0+E\,\frac{z+\frac12(1+z)V}{1-\frac12(1+z)V}\Bigr],
\end{gather*}
with $H_0=2.066$ in both bands in row 1, where \eqref{eq:s15-Kb} is used, and $H_0$ from \eqref{eq:s15-Kb2} otherwise. The constant $D_0$ is admissible because $k+v\le1-R_*+V$. Then $F(P)\le\mathcal D$ for $Q\in[q_1,q_2]$, since the bound for $Q\,\mathsf K_\beta$ increases in $Q$. The fraction in $F$ is an increasing concave function of $N$. So $F$ decreases and is convex in $P$, and it is at least its tangent $F_*(P)=F(P_0)+(P-P_0)F'(P_0)$.

For $Tn^2\le P\le P_0$ the bracket in \eqref{eq:s15-rise} decreases in $nQ$. We insert $Q=q_2$ and $n=\sqrt{P/T}$. The bracket becomes $c_0+\bigl(a_1+c_1q_2\sqrt{P/T}+c_2P\bigr)\frac T{q_2^2}$, which is positive, increasing and concave in $P$. Its product with the positive decreasing affine function $F_*$ is concave. For $P_0\le P\le p_1$ we insert $n=n_2$, $Q=q_2$, and $P=P_0$ in the term $c_2P$. The product is concave again. So it suffices to check the endpoints, that is,
\begin{equation}\label{eq:s15-direct}
\begin{gathered}
 F_*(Tn^2)\Bigl[c_0+(a_1+c_1nq_2+c_2Tn^2)\frac T{q_2^2}\Bigr]>1\qquad(n=l,\,n_2),\\
 F_*(p_1)\Bigl[c_0+(a_1+c_1n_2q_2+c_2P_0)\frac{p_1}{(n_2q_2)^2}\Bigr]>1 .
\end{gathered}
\end{equation}
All factors are positive. We insert the constants of \eqref{eq:s15-rows} in the three left sides. They exceed the following numbers.
\[
\begin{array}{c|ccc|ccc}
 &\multicolumn{3}{c|}{\text{A}}&\multicolumn{3}{c}{\text{B}}\\
 \text{row}&n=l&n=n_2&p_1&n=l&n=n_2&p_1\\\hline
 1&1.1561&1.1713&4.7253&1.1599&1.1725&3.7846\\
 2&1.0686&1.0672&2.2263&1.0818&1.0694&1.7908\\
 3&1.0881&1.0664&1.6079&1.1064&1.0602&1.3220\\
 4&1.2288&1.1217&1.2353&1.1813&1.0117&1.0174
\end{array}
\]
At $n=l$ one may replace $F_*(Tl^2)$ by the smaller number $F(P_0)+\Lambda T(n_2^2-l^2)$. The values are then still larger than $1.058$.

\subsubsection*{The case $P\le Tn^2$.} Now $P$ may be very small, and we use $\mathsf Z\ge\mathsf Z_*$. We take $\mathsf G=l+(1-\rho Tn_2^2)\frac{q_1}{N_0-q_1}+1.97\sigma lq_1$ and
\[
 N=N_0-s(Q-q_1),\qquad K=\frac{N-2Q}{N-Q},\qquad W=2q_1t\,l^2
\]
with the following constants.
\begin{equation}\label{eq:s15-rows2}
\begin{array}{c|cc|cc|cc}
 \text{row}&N_0\text{ (A)}&N_0\text{ (B)}&s\text{ (A)}&s\text{ (B)}&t&\delta_1\\\hline
 1&.954&.942&.28&.38&.50&0\\
 2&.945&.932&.32&.49&.85&0\\
 3&.922&.911&0&0&2&.10\\
 4&.922&.924&0&0&3.10&.15
\end{array}
\end{equation}

\emph{The mean.} We have $M^n<N$. At $Q=q_1$ this is part (1) of Lemma~\ref{lem:s15-mean} with $t$ replaced by $T$. In rows 1 and 2 we also need $Q>q_1$. At $n=l,n_2$ we have
\[
 N_0^{1/n}>1+Tn^2-(1-3.44Tn^2)\frac{q_1}{N_0-q_1},\qquad\frac snN_0^{1/n-1}<(1-3.44Tn^2)\frac{N_0+sq_1}{(N_0-q_1)^2}.
\]
As functions of $Q$ the left side of the first inequality, with $N$ in place of $N_0$, is convex, and the right side, with $Q$ and $N$, is concave. So the first inequality extends to all $Q$ in the interval.

\emph{The lower bound for $P$.} We have $R\ge\frac Q{N-Q}$. Moreover $\mathsf D\ge\frac Q{N-Q}+\delta_1$. In rows 1 and 2 this follows from $1.35+.60\,\frac{.28}{.846}>\frac{.756}{.533}$. In rows 3 and 4 we check $Q=q_1$ with $C=1.126$ and note that the derivative of $\mathsf D$ is larger than $\frac N{(N-q_2)^2}$. Hence $\frac{\mathsf Z}P\le K-\delta_1w\le K$, and $P\ge\mathsf Z_*(Q)/K$. By \eqref{eq:s15-Y} and \eqref{eq:s15-Lprice}, $tK(q_1)<\mathsf Z_*(q_1)/n^2$. Since $K$ decreases and $\mathsf Z_*$ increases, $P\ge tn^2$. By \eqref{eq:tilt1}, $QM_{-n}=I\le\frac12$. So $M_\alpha\ge(2Q)^{\alpha/n}$, and $w\ge PM_\alpha\ge W$. Therefore
\begin{equation}\label{eq:s15-Plow}
 P\ge\frac{\mathsf Z_*(Q)}{K-\delta_1W}.
\end{equation}

\emph{The inequality.} Let $E=1-lD_0'$, and let $H_0$ be the number in \eqref{eq:s15-Kb2} in all rows. In the four rows we use the following lower bounds $F$ for $\mathcal D$ and $J_1$ for $a_1+c_1nQ+c_2P$. In row 1
\[
 F=1-\Lambda Tn_2^2-(H_0+E)Q+EQ^2\Bigl(\frac2N-C_*\Bigr),\qquad J_1=a_1+c_1lq_1+c_2tl^2,
\]
where $C_*=\frac{4.02\,\sigma n_2(1-q_1/N_0)^2}{1-2.01\,\sigma n_2q_2(1-q_1/N_0)}$. In row 2, with $C_*'=C_*/n_2$,
\[
 F=1-\Lambda Tn^2-H_0Q-(1-D_0'n)Q\Bigl(1-\frac{2Q}N+C_*'nQ\Bigr),\qquad J_1=a_1+c_1nq_1+c_2t(2ln-l^2).
\]
In rows 3 and 4
\[
 F=1-\Lambda Tn^2-Q\Bigl[H_0+(1-1.74n)(1-W)\Bigl(1-\frac{2Q}N\Bigr)\Bigr],\qquad J_1=a_1+c_1nq_1+c_2tn^2 .
\]
The values of $D_0'$ are admissible, because $K+2.01\sigma n_2Q$ decreases in $Q$ and its value at $q_1$ is at most $.66$ in row 1 and less than $.54$ in row 2, and $k\le K<.40$ in rows 3 and 4. By \eqref{eq:s15-Plow}, \eqref{eq:s15-rise} follows from
\begin{equation}\label{eq:s15-price}
 \frac{n^2}{\mathsf Z_*(Q)}\,Q^2(K-\delta_1W)\Bigl(\frac1F-c_0\Bigr)<J_1 .
\end{equation}

\emph{Reduction to the endpoints in $n$.} The factor $n^2/\mathsf Z_*$ has its maximum at an endpoint of the band. We estimate it separately from the remaining factor $\frac{J_1F}{1-c_0F}$, which has its minimum at an endpoint. In row 1 the latter does not depend on $n$. In row 2 put $a_0=1-\frac{2Q}N$. Then
\[
 \partial_nF=-2(\Lambda T-D_0'C_*'Q^2)n+D_0'Qa_0-C_*'Q^2 .
\]
With $.98<C_*'<1.03$ and $.18<a_0<.33$ we get $-.41<\partial_nF<0$ and $\partial_n^2F<-1.20$. Moreover $0<F<.25$ and $0<c_0<.70$. So $\frac F{1-c_0F}$ is decreasing and concave, and its product with the positive increasing affine function $J_1$ is concave. In rows 3 and 4 let $\gamma_1=-c_0>0$. Here $\partial_nF<0$, since $1.74Q(1-\frac{2Q}N)<2\Lambda Tl$. Two differentiations show that $\frac{J_1F}{1+\gamma_1F}$ is concave if $c_2tF(1+\gamma_1F)<\Lambda TJ_1$. This is true, as $F<.19$, $\gamma_1<.36$, $\frac tT<.69$, $J_1>.44$ and $c_2<.93$.

\emph{Reduction to the endpoints in $Q$.} We fix $n$ at an endpoint and take the logarithm of the left side of \eqref{eq:s15-price}. We bound how much it can exceed its chord on $[q_1,q_2]$. The numerator $\mathsf b(Q)=N(1-\delta_1W)-(2-\delta_1W)Q$ of $K-\delta_1W$ is positive and affine. So $\log\mathsf b$ exceeds its chord by at most $\frac18\log^2\frac{\mathsf b(q_1)}{\mathsf b(q_2)}$. This follows from the fact that $\log(1-y+ye^\xi)-y\xi$ vanishes together with its $\xi$-derivative at $\xi=0$ and has a second derivative of at most $\frac14$. The term $-\log(N-Q)$ is convex. The second derivatives of the other terms are bounded below as follows. The price $\log(Q^2/\mathsf Z_*)$ costs at most $\frac{3.04}{q_1^2}+\frac{10}{(1.082-q_2)^2}+10$, where the last number bounds $E'$. In row 1 we have $0<F''<6$, $0<F<.32$ and $1.25<|F'|<2.25$. With $z_1=\frac1{F(1-c_0F)}$,
\[
 \frac{d^2}{dQ^2}\log\Bigl(\frac1F-c_0\Bigr)=(1-2c_0F)(F')^2z_1^2-F''z_1\ge.36(1.25)^2z_1^2-6z_1\ge-16 .
\]
In row 2 we have in the same way $F''<5.5$ and $|F'|>1.2$, and the cost is less than $9$. In rows 3 and 4, $F$ is log-concave, and $\log(\frac1F+\gamma_1)$ is convex. Altogether the second derivative of the remaining terms is at least $-86$, $-72$, $-56$, $-56$ in the four rows. The four numbers $\log\frac{\mathsf b(q_1)}{\mathsf b(q_2)}$ are less than $.29$, $.56$, $.36$, $.36$. In row 4 we use here the scalar formulas up to $q_2=.414$, $.413$. So the logarithm exceeds its chord by at most
\[
 .033,\qquad.0617,\qquad\log1.028,\qquad\log1.025 .
\]

\emph{The values at the endpoints.} It remains to verify \eqref{eq:s15-price} at $Q=q_1,q_2$ and $n=l,n_2$, with the left side multiplied by the exponentials of these numbers. In row 1 we use $\mathsf Y$ from \eqref{eq:s15-Y} and have to show $e^{.033-.013}\,\mathsf YK(\frac1F-c_0)<J_1$. Here $c_0>.774$, $.788$ and $J_1>.418$, $.4177$ in the two bands, and
\[
\begin{array}{c|cc|cc}
 Q&F\text{ (A)}>&F\text{ (B)}>&K\text{ (A)}<&K\text{ (B)}<\\\hline
 .28&.3045&.3061&.5846&.5771\\
 .32&.2294&.2314&.4863&.4727
\end{array}
\]
In row 2 we have to show $1.050\,\mathsf YK(\frac1F-c_0)<J_1$ with $\mathsf Y$ from \eqref{eq:s15-Y} at $Q=.32$ and $Q=.37$. In rows 3 and 4 we use the lower bounds for $\mathsf Z_*/n^2$ in \eqref{eq:s15-Lprice} and, at the right end of row 4, the bounds $1.17176$ and $.937$ for $Q=.414$ and $.413$. We insert these numbers and the constants of \eqref{eq:s15-rows} and \eqref{eq:s15-rows2}. The left sides, with the exponential factors, are less than the numbers in the columns $q_1$ and $q_2$, and $J_1$ exceeds the number in the last column of each band.
\[
\begin{array}{cc|ccc|ccc}
 &&\multicolumn{3}{c|}{\text{A}}&\multicolumn{3}{c}{\text{B}}\\
 \text{row}&n&q_1&q_2&J_1&q_1&q_2&J_1\\\hline
 1&\text{all}&.3713&.3931&.4182&.3576&.4090&.4177\\\hline
 2&l&.4056&.3681&.4275&.4278&.4054&.4302\\
 2&n_2&.4103&.3791&.4401&.4354&.4212&.4436\\\hline
 3&l&.3906&.3508&.4521&.4462&.3926&.4631\\
 3&n_2&.3998&.3639&.4746&.4627&.4146&.4875\\\hline
 4&l&.3573&.3020&.4677&.4592&.4194&.4844\\
 4&n_2&.3820&.3323&.4973&.5070&.4831&.5169
\end{array}
\]
In row 4 the column $q_2$ is for $Q=.414$ and $Q=.413$. In every line both left sides are smaller than $J_1$, which is \eqref{eq:s15-price}. This completes the verification of \eqref{eq:s15-goal}, and Proposition~\ref{prop:s15} follows from Proposition~\ref{prop:test3}.\qed

\section{The range \texorpdfstring{$.90\le\beta\le.93$}{.90 <= beta <= .93}}\label{app:s10}

\begin{proposition}\label{prop:s10}
Let $.07\le n\le.10$ and $0<\alpha<n$. Then $(\alpha,\beta)$ is nondegenerate.
\end{proposition}

The plan is the same as in Appendix~\ref{app:s15}, with
\[
 p_*=\frac n{1.30},\qquad h=1.12,\qquad\theta=1 .
\]
The margins are larger here, and fewer cases are needed. From Proposition~\ref{prop:ascent} we use $\mathsf M=.479+1.89\zeta-1.14\epsilon$ with $\zeta=.10-\alpha$ and $\epsilon=.10-n$.

\subsection{The lower bound for \texorpdfstring{$\mathsf Z$}{Z}}\label{subsec:s10-entry}

Let $C$, $\mathsf T$, $\mathsf D$, $\mathsf Z$, $q_0$ be as in \eqref{eq:cs-def}. Here $1.056<C<1.083$ and $\alpha<q_0\le nC<.109$.

\begin{lemma}\label{lem:s10-entry}
Consider a component of $\{P<p_*\}$ at whose left endpoint $P$ comes down to $p_*$. On it, as long as $Q\le.44$, we have $\mathsf Z\ge\mathsf Z_*(Q)$ with
\begin{equation}\label{eq:s10-Zstar}
\begin{gathered}
 \mathsf Z_*(Q)=.429\exp\Bigl[G(Q)-\frac1n\Bigl(H_n+n\log\frac{Q'}{.430}+\log\Bigl(1-\frac QC\Bigr)\Bigr)\Bigr],\\
 Q'=\max(.24,Q),\qquad H_n=.784+1.66(n-.085),
\end{gathered}
\end{equation}
where $G(Q)=0$ for $Q\le.18$ and $G(Q)=.23(Q-.18)+.60(Q-.18)^2$ for $Q\ge.18$. Moreover $Q<q_0$ at the left endpoint.
\end{lemma}

\begin{proof}
\emph{Step 1: the part where $P$ decreases.} We apply Lemma~\ref{lem:fall} with $L=1.56$, $f=L\mathsf F/\alpha$ and $V_+(P)=\max(n,(1+\lambda\alpha)P)$, where
\[
 \lambda=.36\ \ (P\le.22),\qquad\lambda=.55\ \ (.22\le P\le.30),\qquad\lambda=.99\ \ (P\ge.30).
\]
The tangent of $Q^{1-\alpha/\beta}$ at $.05$ gives
\[
 Q\le\mathsf F+PQ^{1-\alpha/\beta}\quad\Longrightarrow\quad Q\le\frac{\mathsf F+.080\alpha P}{1-(1+2.45\alpha)P},\qquad1+2.45\alpha\le1.245 .
\]
Here we used the convexity of $(1-\gamma)20^\gamma$ in $\gamma=\frac\alpha\beta\le\frac19$.

Let $P\ge.30$. Since $P\le\mathsf M\le.668-1.89\alpha$, the denominator is at least $.332+.2534\alpha+4.6305\alpha^2$. So
\[
 Q\le\alpha(.162+1.94f),\qquad Q\le.0134+.159f .
\]
With $P=.30$ and $r=\frac19$ in \eqref{eq:fall-y} we get $y\le\frac1{U-Df}$, where $U=.862$ and $D=.142$. The tangent at zero of the concave function $4^\alpha(.668-1.89\alpha)$ gives $4^\alpha\mathsf M\le.668-.96\alpha$. So for $M\ge1$
\[
 M\le\frac{1+4^\alpha\mathsf M}{1-Q}\le\frac{1.668-.96\alpha}{1-\min(2.11\alpha,.173)}<1.925 .
\]
The maximum is at $\alpha=\frac{.173}{2.11}$. The chord of $1.925^\alpha$ gives $M_\alpha\le1+.68\alpha$. We apply Lemma~\ref{lem:fallsign} with $(j,s)=(.162,1.94)$, $\nu=.68$, $\lambda=.99$ and $z=7.65$. Then $e>.09$, $z(U-D-\frac1L)>.60$ and $i-zD<1.04<(\sqrt{.09}+\sqrt{.60})^2$.

Let $P\le.30$. We have $p_*^r\ge13^{-1/9}>.751$ and $Q/\alpha\le\frac{1/1.56+.024}{.6265}$, hence $Q<.107$ and $y<L$. We need \eqref{eq:fall-sign} only where $\mathsf S(P)+\alpha(f-1-\log f)\ge\mathsf S(\mathsf M)$. With $v=.22$ and $v=.30$, respectively, this implies
\[
 f-1-\log f\ge\frac{.479-v-.10\log(.479/v)}{.10},\qquad f<.067,\ .115 .
\]
So on $[p_*,.22]$ and $[.22,.30]$
\[
 \frac Q\alpha<.086,\ .157,\qquad y<1.35,\ 1.21,\qquad M_\alpha\le1+.24\alpha,\ 1+.32\alpha .
\]
Here we used $M_\alpha\le\bigl(\frac{1+1.15P}{1-Q}\bigr)^\alpha$ and $.22^{1/9}>.845$. It follows that $J/P=M_\alpha(1+yQ)\le1+\lambda\alpha$, so $J\le V_+$, and \eqref{eq:fall-sign} holds. In all cases $y<L$ gives $g<\alpha$ for $f<1$.

Since $p_*(1+.36\alpha)<n$, integration gives
\begin{equation}\label{eq:s10-X}
 \mathsf S(\mathsf M)\le X-n-n\log\frac Yn,\qquad X=(1+\alpha)\mathsf M-.17\alpha,\quad Y=(1+.36\alpha)\mathsf M .
\end{equation}
For this we note $.36(.22)+.55(.08)+.99(\mathsf M-.30)=.99\mathsf M-.1738$.

\emph{Step 2: the transfer.} We show that on the component
\begin{equation}\label{eq:s10-Z}
 \mathsf Z\ge\frac Yc\exp\Bigl(-.012-\frac{X+\alpha\log(LC)}n\Bigr),\qquad c=1.14,
\end{equation}
and that for $Q\ge q_0$ the right side can be multiplied by $\bigl(\frac{q_0}Q\bigr)^{\alpha/n}\bigl(\frac{C-q_0}{C-Q}\bigr)^{1/n}$.

We have $Y\le1.036\mathsf M\le1.04X$. For fixed $n$, $X$ decreases in $\alpha$. At $\alpha=n$ we have $\mathsf M=.554-.75n$ and $\frac Xn=\frac{\mathsf M}n+\mathsf M-.17\ge5.099$. So $\frac Xn\ge5.09$.

If $P\le p_*$ and $Q\ge q_0$, then $w\le p_*\alpha^{-\alpha/\beta}\le10^{1/9}p_*<n$ and $M<2.2$ by \eqref{eq:exc-M}. So $g\ge\ell\,\mathsf T>\beta\mathsf T\ge\alpha$. Hence $Q<q_0$ at the left endpoint, and $Q$ increases through $q_0$ at most once. The last factor follows from Lemma~\ref{lem:compslope}. Below $q_0$ we have $\mathsf T\le\frac\alpha\beta\le\frac19$, $\mathsf D\le1.42\,\mathsf T<.158$ and $M_\alpha\le\bigl(\frac{1+1.15/13}{.891}\bigr)^{.10}<1.021$. Moreover $J<n$. For $R\le.24$ we use $J/P\le1.021(1.24)<1.30$. Otherwise $P\le\bigl(\frac{.109(1.24)}{.24}\bigr)^9<.006$ by \eqref{eq:tiltb3}, and $J\le2(1.021)P$. So $\mathsf F$ increases below $q_0$.

Put $z=c\mathsf Z/n$, $a(z)=z-1-\log z$ and $\phi(\mathsf F)=-\alpha\log\mathsf F+\mathsf F/C$. We have $0<z<1$. We claim
\begin{equation}\label{eq:s10-bar}
 n\,a(z)+\phi(\mathsf F)<\mathsf S(\mathsf M)+.012n+\alpha\Bigl[1+\log\frac L\alpha\Bigr]\qquad(\mathsf F\le\alpha C,\ Q\le q_0).
\end{equation}

At the left endpoint $u\ge1-\alpha$ and $\mathsf Dw<.017$. So $\mathsf Z/p_*>.881$, $z>.772$ and $a(z)<.035$. If $\mathsf F\le.009$, then $Q<.0116$, $g<\frac{.009}{.751-.0116}<.0122$ and $\mathsf Dw<.0022$. In this case $z>.864$ and $a(z)<.012$. For $\mathsf F<\frac\alpha L$ we use Lemma~\ref{lem:fall}, and for $\frac\alpha L\le\mathsf F\le\alpha C$ the monotonicity of $\phi$ and $\mathsf S(\mathsf M)\ge0$. If $.009\le\mathsf F\le\alpha C$, these arguments leave a gain of at least
\[
 \Bigl(L-\frac1C\Bigr)\min\Bigl(.009,\frac\alpha L\Bigr)\ge\frac{.56(.009)}{1.083(1.61)}>.023n .
\]
This proves \eqref{eq:s10-bar} at the left endpoint.

Suppose that equality holds at a first later point. By Lemma~\ref{lem:barrier} the derivative of the left side, divided by $n$, is at most
\begin{equation}\label{eq:s10-der}
 -(1-z)\frac{\mathsf F\,\mathsf T}C+\Bigl(\alpha-\frac{\mathsf F}C\Bigr)\frac{J-c\mathsf Z}n .
\end{equation}
We show that this is negative, which is a contradiction. Here $\alpha\le n\le.10$, and we use $\alpha-\mathsf F/C\le.10$ only where it is needed.
\begin{itemize}
\item Let $R\le.050$. Then $M\le(1+\frac{1.15}{13})(1.05)<1.15$ and $Q\le1.015\frac R{1+R}<.05$, so $\mathsf Dw<.008$. We get $J/P\le1.07205<1.14(1-.050-.008)\le c\mathsf Z/P$.
\item Let $R>.050$ and $Q\le.030$. Put $h=\frac R{.050}$ and $v=\frac Q{.030}$. Since $R\le1$, $I\ge\frac{.050}{1.05}\sqrt h$. Hence $P\le(.63v)^9h^{-4.5}$, $w<.028$ and $\frac Pn\le.224v^9h^{-4.5}$, so $z<.256$. Since $\mathsf D<R$, $\mathsf Z/P\ge1-R$. The maximum of $(h-1)h^{-4.5}$ is less than $.10$. Therefore $\frac{J-c\mathsf Z}n\le.224(2.161)(.050)(.10)v^9<.0026v^9$. The first term in \eqref{eq:s10-der} has the absolute value at least $\frac{.744(.972)(.030)^2v^2}{1.083^2}>.00026v^2$.
\item Let $Q\ge.030$. Then $w\le\frac{1.48}{13}<.115$ and $\mathsf F\ge.02655$. Equality in \eqref{eq:s10-bar} means
\[
 ze^{-z}=\frac Yne^{-.012-X/n}\exp\Bigl[\frac\alpha n\Bigl(\log\frac\alpha{L\mathsf F}-1\Bigr)+\frac{\mathsf F}{nC}\Bigr].
\]
The first factor is less than $1.04(5.09)e^{-5.09}<.033$. The exponent decreases in $\mathsf F$, and $\frac{.10}{1.56(.02655)}<e$. So $ze^{-z}<.033e^{.02655/.07}$ and $z<.052$. We have $\mathsf D<3Q$. If $R\le3Q$, then $\mathsf Z/P\ge1-3Q$, and the coefficient of $3Q-.050$ in the bound for $\frac{J-c\mathsf Z}n$ is at most $\frac{.052(2.161)}{1.14(.673)}<.147$. Moreover $.147(3Q-.050)<7Q^2$. If $R>3Q$ and $h=\frac R{3Q}$, then $\frac Pn\le\frac{.443^9h^{-4.5}}{.07}<.010h^{-4.5}$ and $\frac{J-c\mathsf Z}n\le.010(2.161)(3Q)<7Q^2$. In both cases \eqref{eq:s10-der} is negative, because $\frac{.948(.885)}{1.083^2}>.70$.
\end{itemize}
So \eqref{eq:s10-bar} holds. Since $\phi\ge\alpha-\alpha\log(\alpha C)$ and $a(z)>-1-\log z$, we obtain \eqref{eq:s10-Z} as long as $\mathsf F\le\alpha C$. If $\mathsf F>\alpha C$ at the left endpoint, the right side of \eqref{eq:s10-Z} is less than $.033\frac nc$, and this is less than $\mathsf Z$. For $\mathsf F\ge\alpha C$ and $Q\le q_0$, $\mathsf Z$ increases, because $\mathsf T\ell=\frac{\mathsf F}{C-Q}>\alpha$.

\emph{Step 3: removing $\alpha$.} Since $\frac{.496e^{-.012}}{1.14}>.429$, the bound \eqref{eq:s10-Zstar} without $G$ follows from
\[
 X+\alpha\log\frac{L(\alpha+\beta)Q'}\alpha+\log\Bigl(1+\frac\alpha\beta\Bigr)-n\log\frac Y{.496}-n\log\frac{Q'}{.430}\le H_n .
\]
Since $\alpha\le n$, the worst case is $Q'=.24$. The derivative of the left side in $\alpha$ is
\[
 \mathsf M-1.89(1+\alpha)-.17+\log\frac{.3744(\alpha+\beta)}\alpha+\frac n{\alpha+\beta}+n\Bigl(\frac{1.89}{\mathsf M}-\frac{.36}{1+.36\alpha}\Bigr).
\]
With $n\ge\alpha$, $.90+\alpha\le\alpha+\beta\le1$ and the monotonicity of $\mathsf M+\frac{1.89\alpha}{\mathsf M}$ for $\mathsf M\ge.479$ this is at least
\[
 -1.581+\log\frac{.3744(.90+\alpha)}\alpha+2.69\alpha .
\]
This function decreases and exceeds $.007$ at $\alpha=.10$. So we may take the limit $\alpha=n$. Then $\mathsf M=.554-.75n$ and $Y\ge.496$. It remains to show
\[
 (.554-.75n)(1+n)-.17n+n\log\frac{.6708}n-\log(1-n)\le H_n .
\]
The left side is concave in $n$. At $n=.085$ it is less than $.783$, and its derivative there is between $1.65$ and $1.68$. So its tangent is at most $H_n$ on $[.07,.10]$.

Finally Lemma~\ref{lem:growth} gives the factor $\exp\int_{.18}^QE$ before $Q$ is replaced by $Q'$. We have $E(.18)>.23$ and $E'(.18)>1.20$, and $E$ is convex. This gives $G$.
\end{proof}

\subsection{The controls and a bound for \texorpdfstring{$Q$}{Q}}

We dilate the profile so that $p(0)=1$. Since $6^{1/.90}<7.33$, Lemma~\ref{lem:start} gives $P>.13$ at $s=.44$ and $k\le2.25P$ for $s\le.44$. Let $x_0$ be the first point after $s=.44$ where $P=p_*$, and $x_0=\infty$ if there is none. Before $x_0$ we have $h=\theta=0$, and from $x_0$ on $h=1.12$ and $\theta=1$. We take
\begin{equation}\label{eq:s10-v}
 v=\begin{cases}
 -.12&\text{before }x_0\text{ if }P\ge.13,\\
 .60A&\text{after }x_0\text{ if }P<p_*\text{ and }(Q\le.30\text{ or }P\le.040),\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}

\begin{lemma}\label{lem:s10-ceiling}
We have $Q\le.442$ for all $s$ and $Q<.418$ for $x\ge x_0$.
\end{lemma}

\begin{proof}
The first claim is \eqref{eq:Qchord}. At $x_0$, $Q<q_0<.109$. Suppose that $s$ is the first later point with $Q=Q_1=.418$. Then $w\le n$ and $P(s)\le P_1:=n(2n)^{-\alpha}$, where $\frac{P_1}n\le5^{.10}<1.175$ and $P_1<.118$. On the preceding interval of length $\log8$ we have $Q\ge.418\cdot8^{-.10}>.339$, so it lies after $x_0$. Where $P\le P_1$ on it, $w\le.118(.339)^{-1/9}<.134$ and $g\ge\frac{\ell Q}{4^n-Q}>\frac{.866(.339)}{.811}>.36$. So $P$ decreases when we go back, and $8^{.26}>1.195(1.30)$ gives $P(s/8)<p_*$.

By Lemma~\ref{lem:scale} with $L_8=2.270$, $1-L_8Q_1=.05114$ and Lemma~\ref{lem:s10-entry},
\[
 P(s)(1-L_8Q_1)\ge.90\cdot8^{-\alpha}\mathsf Z_*(q_L),\qquad q_L=\frac{8^{-n}Q_1}{1-.875W_{P(s)}},
\]
where we omit $G$ in $\mathsf Z_*$. The logarithmic derivative of $\mathsf Z_*$ in $Q$ is positive at these values. The logarithmic derivative of $\mathsf Z_*(q_L)$ in $P(s)$ is less than $\frac{.39}{.666}\cdot\frac{.875}{.90(.9125)}<.625$. So we may replace $P(s)$ by $P_1$, where $W_P=n$. With $l=\frac{8^{-n}Q_1}{1-.875n}$ and $8^\alpha P_1=n(\frac4n)^\alpha$ we obtain
\begin{equation}\label{eq:s10-ceil}
 .90\,\mathsf Z_*(l)\le n\Bigl(\frac4n\Bigr)^n(1-L_8Q_1).
\end{equation}

The logarithm of the quotient of the right and the left side is convex in $y=\frac1n$. To see this put $r_1=\frac lC$ and $D_1=\frac{.875}{1-.875n}$. The term $y\log(1-r_1)$ has the second derivative
\[
 n^3\Bigl[-\frac{r_1D_1^2}{1-r_1}-\frac{r_1(\log17.6-D_1)^2}{(1-r_1)^2}\Bigr]>-5.125n^3,
\]
since $r_1<.4$, $D_1^2<1.02$ and $|\log17.6-D_1|<2$. The term $\log n$ contributes $n^2$, and $n\log\frac4n+\log l$ contributes at least $n^3(2\log5-1.25)>0$. The other terms are affine.

So it suffices to exclude \eqref{eq:s10-ceil} at $n=.07$ and $n=.10$. There $l>.384$ and $l>.371$, and $C<1.0568$ and $C<1.0821$. For the exponent in $\mathsf Z_*$ we get
\begin{align*}
 \frac1n\Bigl[H_n+n\log\frac l{.430}+\log\Bigl(1-\frac lC\Bigr)\Bigr]&<\frac{.7591-.07(.112)-.451}{.07}<4.29<\log74&&(n=.07),\\
 &<\frac{.8089-.10(.147)-.419}{.10}<3.753<\log44&&(n=.10).
\end{align*}
The left side of \eqref{eq:s10-ceil} is therefore larger than $\frac{.3861}{74}>.0052$ and $\frac{.3861}{44}>.0086$. The right side is less than $.07(.05114)(1.34)<.0048$ and $.10(.05114)(1.46)<.0075$. This is a contradiction.
\end{proof}

We use the following bounds for the coefficients.
\begin{equation}\label{eq:s10-coeff}
\begin{gathered}
 1.97nQ\le A\le2.01nQ,\qquad P\le B\le1.042P,\qquad\delta B\ge.822P,\qquad1-\delta\le.20,\\
 \mathsf K_\alpha(v-\delta)\le.329\ \ (0\le v\le.15),\qquad\mathsf K_\alpha(-.12-\delta)\le.347,\\
 \mathsf K_\beta(y)\le2.067+.941\Bigl(\frac y{2-y}\Bigr)_+\ \ (-.12\le y\le1),\\
 \mathsf K_\beta(k)\le2.067+.916\,\frac k{2-k}\ \ (Q\ge.37).
\end{gathered}
\end{equation}
They are proved as in Lemmas~\ref{lem:exc-coeff} and~\ref{lem:s15-coeff}. For $\delta B$ we use $(.90-\alpha)(1-\alpha^2)(1+.38\alpha)\ge.822$. For $\mathsf K_\alpha$ we insert $\alpha=.10$ and $t=.40$, $.46$ in the last display of the proof of Lemma~\ref{lem:s15-coeff}. For $\mathsf K_\beta(0)$ we note that $2+1.16n-4.78n^2-1.82n^3$ increases up to $n=.10$, where it is less than $2.067$.

\subsection{Before \texorpdfstring{$x_0$}{x0} and for \texorpdfstring{$P\ge p_*$}{P>=p*}}\label{subsec:s10-turn}

\emph{The condition \eqref{eq:test3before}.} For $s\le.44$ and $P<.13$ we have $kA\le2.25P(2.01)(.10)(.442)<\delta B$. After that $P\ge p_*$, and $kA\le\frac{2.01n\,2^n}4<.54n<.822p_*$, where we used $Qk\le2^n(3-2\sqrt2)<\frac{2^n}4$. For $P\ge.13$ and $v=-.12$ the left side is at least $.822P-.054-.12(.090+1.042P)-.0072>0$. The condition $\mathcal D>0$ requires
\begin{equation}\label{eq:s10-short}
 Q(2.067+.941z_v)+\Lambda P<1,\qquad z_v=\Bigl(\frac{k+v}{2-k-v}\Bigr)_+,
\end{equation}
with $\Lambda=.329$ for $v=0$ and $\Lambda=.347$ for $v=-.12$.

\emph{The condition \eqref{eq:test3} for $x\ge x_0$, $P\ge p_*$.} Here $v=0$, and the left side is
\[
 2\delta B+.24kA+(.88A+2B)^2-\frac{(.88A+2(1-\delta)B)^2}{n+g} .
\]
We claim that it is at least $1.644P$, and at least $1.644P(1+2.1P)$ if $Q\ge.35$ and $P\le.40$. Put $y=\frac AB$.

Let first $Q\ge.35$ and $P\le.40$. Then $y\le2.01(1.30)(.418)<1.093$, and by the bounds for $M$ below $n+g\ge.07+\frac{.35(1-1.125P)}{1.079-.35}$. This is at least $.44$ for $P\le.20$. For $P\ge.20$ it is at least $.334$, and $y\le.421$. The concave quadratic polynomial $(2+.88y)^2-\frac{(.40+.88y)^2}{n+g}$ exceeds $3.46>1.644(2.1)$ at the ends of the range of $y$.

In the remaining cases we show that the two squares together are not negative. We have $y\le2.613Q$. For $Q\le.10$ we use $\frac{.40+.88y}{2+.88y}$ with $2(1-\delta)\le4n$, which gives at most $\frac{4n+.230}{2.230}<\sqrt n$. For $P\ge.40$ we have $y\le.176$, and $\frac{.40+.155}{2.155}<\sqrt{.07}$. For $.10\le Q\le.35$ and $P\le.40$ we have $w\le10^{1/9}P<.518$ and $g\ge\frac{.482Q}{1.15}$, and
\[
 \Bigl(\frac{.40+2.30Q}{2+2.30Q}\Bigr)^2\le.04+.46Q<n+g .
\]
Since $1.12^2(2.01)^2<3.09(1.644)$, \eqref{eq:test3} and $\mathcal D>0$ follow from
\begin{equation}\label{eq:s10-long}
 Q(2.067+Ez_0)+.329P+\frac{3.09n^2Q^2}{P(1+2.1P)}<1,
\end{equation}
where $E=.941$, or $E=.916$ for $Q\ge.37$. The factor $1+2.1P$ is omitted unless $Q\ge.35$ and $P\le.40$.

\emph{Bounds for the profile.} By Proposition~\ref{prop:ascent}, $P\le.668$, and $Q\le.334$ for $P\ge.40$. Since $w\ge P-.021$, Lemma~\ref{lem:exc-height} with $n=.10$, $W_P\ge.50$ and $K=.442$ gives $Q\le.307$ for $P\ge.50$. We have $z_v\le1-1.80Q$. Moreover, for $N\ge M^n$ and $j=1-\frac{2Q}N$,
\begin{equation}\label{eq:s10-z}
 z_0\le(1.021-P)j,\qquad z_{-.12}\le\frac{[(.961-P)j-.06]_+}{1.06} .
\end{equation}
We can always take $N=1.15$. For $Q\ge.35$ we have $w\le1.125P$ and $M\le1+1.15P+(3.40P-1)R$. So $N=1.079$, $1.033$, $1$ can be taken for $P\le.40$, $.30$, $.16$, respectively. The left sides of \eqref{eq:s10-short} and \eqref{eq:s10-long} increase in $Q$ after insertion of these bounds.

\emph{The range $Q\le.35$.} For $P\le.40$ both inequalities follow from
\[
 .35\bigl(2.067+.941(1-1.80(.35))\bigr)+.347P+3.09(.35)^2\min\Bigl(1.30^2P,\frac{.10^2}P\Bigr)<1 .
\]
Here $\frac{n^2}P\le\min(1.30^2P,\frac{.10^2}P)$ for $P\ge p_*$. The left side is convex on both sides of $P=\frac{.10}{1.30}$, and it is less than $1$ at $0$, $\frac{.10}{1.30}$ and $.40$. On $[.40,.50]$ and $[.50,.675]$ we use $Q\le.347$ and $Q\le.307$, \eqref{eq:s10-z} with $N=1.15$, the right end for $.347P$ and the left end for the other terms. The bounds are less than $.982$ and $.946$.

\emph{The range $Q\ge.35$, upper bounds for $Q$.} For $.13\le P\le.40$ Lemma~\ref{lem:exc-height} gives
\[
 Q\le.432-.23(P-.20)\ \text{ before }x_0,\qquad Q\le.408-.222(P-.20)\ \text{ after }x_0 .
\]
We use it with $K=.442$ and, from the last point with $W_P=n$ on, with $K=.418$. We take $n=.10$ and $W_P=P(2P)^{1/9}$. The result is concave in $P$. At $P=.20$ the factor $e^{-\Psi_n}$ is between $.974$ and $.975313$, and its logarithmic derivative is between $-.548$ and $-.546$. So the values are less than $.43109$ and $.40770$, and the slopes lie in $(-.2363,-.235)$ and $(-.2235,-.2222)$. We compare the tangents with the claimed bounds at the ends.

\emph{The range $Q\ge.35$ before $x_0$.} For $P\le.13$ we insert $Q=.442$, $N=1$, $v=0$ and $P=.13$ in \eqref{eq:s10-short}. The left side is less than $.9999$. For $.13\le P\le.30$ we insert the affine bound for $Q$ and $N=1.033$. The tangent at $P=.13$ gives $z_{-.12}\le.048+.23(P-.13)$. The resulting quadratic polynomial decreases from a value less than $1$. For $.30\le P\le.40$ we use $N=1.079$. With $t=P-.30$ the bound for $z_{-.12}$ is $\frac{[.107781+.04306t-.46t^2]_+}{1.14374}\le.097+.050t$. The resulting bound decreases from a value less than $.987$.

\emph{The range $Q\ge.35$ after $x_0$, $P\ge p_*$, $P\le.16$ or $Q\le.39$.} We insert constants $\bar Q\ge Q$, $N$ and $E$ in \eqref{eq:s10-long} and get
\[
 \bar Q\Bigl[2.067+E(1.021-P)\Bigl(1-\frac{2\bar Q}N\Bigr)\Bigr]+.329P+\frac{3.09\bar Q^2}{1+2.1P}\min\Bigl(1.69P,\frac{.01}P\Bigr).
\]
The affine part increases. The last term increases up to $P_2=\frac{.10}{1.30}$ and is convex after that. So we only have to compute the values at the ends.
\[
\begin{array}{c|c|c}
 \bar Q,\ N,\ E&P&\text{values less than}\\\hline
 .40,\ 1,\ .941&0,\ P_2,\ .16&.904,\ .979,\ .968\\
 .418,\ 1,\ .916&.11,\ .16&.998,\ .997\\
 .39,\ 1.033,\ .941&.16,\ .30&.959,\ .980
\end{array}
\]
The first row is for $Q\le.40$ and the last one for $Q\le.39$. It remains to consider $P\le.11$ with $Q\ge.40$, and $P\ge.16$ with $Q\ge.39$.

Let $P\le.11$ and $Q\ge.40$. Then $w\le1.11P$, $M_\alpha\le1$ and $R\ge\frac23$, so $M\le1.11-.6458(\frac23)<.68$. With $N=.68^n$ and $\bar Q=.418$ we have $1-\frac{2\bar Q}N\le.164-.32n$, since $-.836\log.68>.32$. We keep the factor $\frac{n^2}P$ in the last term. The expression then increases in $n$, because the derivative of the last term exceeds $\frac{2(3.09)(.418)^2(.07)}{.11(1.231)}>.55$ and the loss is at most $.382888(1.021)(.32)<.126$. So we take $n=\min(1.30P,.10)$. For $P\le P_2$ the expression increases in $P$, since $.382888(.164+.416(1.021))<.329$. For $P\ge P_2$ it is convex. The values of
\[
 .864006+.382888(.132)(1.021-P)+.329P+\frac{.0053989716}{P(1+2.1P)}
\]
at $P_2$ and $.11$ are less than $.998$ and $.987$.

Let $.16\le P\le.30$ and $Q\ge.39$. We can take $N=.945+.305P$. To see this for $P\le\frac1{3.40}$ we put $T_1=1+1.15P+(3.40P-1)\frac{.39}{.643}\ge M$. The larger of $1+\nu(T_1-1)$ for $\nu=.07$ and $\nu=.10$ is less than $.9936$ at $P=.16$ and $1.0339$ at $P=\frac1{3.40}$, and $N$ is larger than $.9937$ and $1.0347$ there. For larger $P$ we use the bound $1.033$. Now $\bar Q=.41688-.222(P-.16)$, and $j=1-\frac{2\bar Q}N$ is increasing and concave. So $(1.021-P)j$ is concave. Its value at $.16$ is less than $.139$ and its slope there is less than $.46$. We take $E=.916$ and the last term in \eqref{eq:s10-long} at $P=.16$. The result is bounded by a concave quadratic polynomial with the initial value less than $.994$ and the initial derivative less than
\[
 .329-.222\bigl(2.067+.916(.139)\bigr)+.41688(.916)(.46)<.020 .
\]
So it is less than $.994+.020(.14)<1$. For $.30\le P\le.40$ we use $\bar Q(.30)=.3858$ and $N=1.079$. The corresponding value and slope are less than $.207$ and $.02$. With $E=.941$ and the last term at $P=.30$ the quadratic polynomial starts below $.982$ and decreases.

\subsection{The components of \texorpdfstring{$\{P<p_*\}$}{P<p*} after \texorpdfstring{$x_0$}{x0}}\label{subsec:s10-rise}

Now $P<p_*$, $Q<.418$ and $v=\sigma A$ with $\sigma=.60$ or $\sigma=0$. So $v<.051$. Put $\mathsf q=nQ$ and $\mathsf x=\mathsf Z/P=u-\mathsf Dw$. By Lemma~\ref{lem:s10-entry}, $P\mathsf x\ge\mathsf Z_*(Q)$. If $0\le i\le Q/M^n$ and $\mathsf D\ge\frac i{1-i}$, then $R\ge\frac i{1-i}$ and
\begin{equation}\label{eq:s10-K}
 k\ge\mathsf x-(1-\mathsf D)_+w,\qquad k\le K,\qquad\mathsf x\le K,\qquad K=\frac{1-2i}{1-i} .
\end{equation}

\emph{Reduction.} Let $0<F\le\mathcal D$. Then \eqref{eq:test3} follows from
\begin{equation}\label{eq:s10-rise}
 a_1P+.12\,\mathsf q\,\mathsf x+j_1\mathsf q^2>\frac{1.261\,\mathsf q^2}F
\end{equation}
with the constants in the following table.
\begin{equation}\label{eq:s10-rows}
\begin{array}{c|cc|rr|l}
 \text{row}&Q&P&a_1&j_1&F\\\hline
 1&(0,.22]&\text{all}&.395&-.23&.974-3.008Q+1.59Q^2\\
 2&[.22,.30]&\text{all}&.408&.65&.974-3.008Q+1.59Q^2\\
 3&[.30,.418]&P\le.04&.426&.74&.9868-3.076Q+2.068Q^2\\
 4&[.38,.418]&P>.04&.474&-.47&.9746-2.956Q+1.840Q^2
\end{array}
\end{equation}
The remaining case $.30<Q\le.38$, $P>.04$ is treated directly. To prove the reduction we divide \eqref{eq:test3} by $\frac{2A}{\mathsf q}$ and use $\frac{1.12^2(2.01)}2<1.261$. With $\mathsf G=n+g+v$ and $y=.88-\sigma$, the left side becomes at least
\begin{multline}\label{eq:s10-exp}
 .4089P+.12\,\mathsf qk+\Bigl(\sigma-\frac{\sigma^2}2\Bigr)A\mathsf q+\Bigl[\sigma+2y\Bigl(1-\frac{.20}{\mathsf G}\Bigr)\Bigr]\mathsf qB\\
 -\frac{y^2}2\Bigl(\frac1{\mathsf G}-1\Bigr)_+A\mathsf q+\frac{2\mathsf q}A\Bigl(1-\frac{.04}{\mathsf G}\Bigr)B^2 .
\end{multline}

\emph{Bounds for $M$.} We have $P<\frac1{13}<.077$ and $w\le PQ^{-1/9}$. So $M^n\le1.016$. For $Q\ge.30$ we first get $M\le1+1.15P+(3.44P-1)R<1$, and then
\[
 M\le1+P+(3.29P-1)R,\qquad R\ge\frac Q{1-Q},\qquad w\le1.144P\le.088 .
\]
This gives $M^n\le.986$ for $Q\ge.30$. For $Q\ge.38$ it gives $M^n\le.968$ and, by repetition, $M^n\le.966$. For $P\le.04$ and $Q\ge.30$ we can take
\[
 i=1.12Q-.030 .
\]
Indeed $M\le1.04-\frac{.868Q}{1-Q}=:T_1$ and $Q/M^n\ge Q(1-.07\log T_1)$. The right side is convex. At $Q=.35$ its value exceeds $.3634$ and its slope lies in $(1.124,1.129)$. We compare its tangent with $i$ at the ends. The condition $\mathsf D\ge\frac i{1-i}$ holds for this $i$, for $i=\frac Q{.966}$ with $Q\ge.38$, and for $i=\frac Q{1.016}$.

\emph{The constants $a_1$ and $j_1$.} We use $1.97\mathsf q\le A\le2.01\mathsf q$, $P\le B\le1.042P$ and \eqref{eq:s10-K} in \eqref{eq:s10-exp}.
\begin{itemize}
\item Row 1: $\mathsf G\ge.07$, and the bracket at $\mathsf qB$ is at least $-.44$. So $a_1$ can be any number up to $.4089-.44(1.042)(.022)-.012(.22)^{8/9}>.395$.
\item Row 2: $\mathsf G\ge.07+\frac{.22(1-1.19(.077))}{1.016-.22}>.32$. The bracket is positive and covers the loss from $k\ge\mathsf x-w$.
\item Row 3: $\mathsf G\ge.07+\frac{.954(.30)}{.70}>.478$ and $\mathsf D\ge.60$. We have $.4089+\bigl[.60+.56(1-\frac{.20}{.478})-.12(.40)(1.144)\bigr](.021)>.426$ and $.42(1.97)-.28^2(1.005)(\frac1{.478}-1)>.74$.
\item Row 4: $\mathsf G\ge.07+\frac{.912(.38)}{.62}>.628$ and $\mathsf D>.80$. The last term in \eqref{eq:s10-exp} is at least $.90P^2$. So $.4089+.90(.04)+\bigl[1.76(1-\frac{.20}{.628})-.12(.20)(1.144)\bigr](.0266)>.474$ and $.88^2(1.005)(\frac1{.628}-1)<.47$.
\end{itemize}

\emph{The functions $F$.} We take $i=\frac Q{1.016}$ in rows 1 and 2 and $i=1.12Q-.030$ in row 3. Then $k+v\le K+.1206Q<1$ and
\[
 \frac{k+v}{2-k-v}\le1-2i+\frac{2v(1-i)^2}{1-v(1-i)} .
\]
In rows 1 and 2 the last term costs at most $.26Q^2$ in $Q\,\mathsf K_\beta$. Since $\frac{2(.941)}{1.016}-.26>1.59$ and $\mathsf K_\alpha(v-\delta)\le.329$, this gives $F$. In row 3, $K<.5592$ and $k+v\le.610$. By the argument for \eqref{eq:s15-Kb} we can use the coefficient $.91$ in $\mathsf K_\beta$, because
\[
 .42+1.06(.07)+1.39\Bigl(\frac{1.21}{2.61}+\frac{.50}{4.61}+\frac{.29}{6.61}\Bigr)>\frac{.09}{.07}.
\]
The last term costs at most $.23Q^2(1-i)^2$. The function $.23Q(1.030-1.12Q)^2$ is at most $.0444-.0296Q$, by its tangent at $.37$. Since $1-.329(.04)\ge.9868$, we get $F$. In row 4 we have $w>.03$, so $.916z_0\le.889(1-\frac{2Q}{.966})$. All functions $F$ are positive and decreasing.

\emph{The case $.30<Q\le.38$, $P>.04$.} With $v=0$ we get in the same way
\[
 \mathcal D\ge.9746-Q\Bigl[2.067+.913\Bigl(1-\frac{2Q}{.986}\Bigr)\Bigr]>.108 .
\]
In \eqref{eq:s10-exp} $\mathsf G\ge.07+\frac{.912(.30)}{.70}>.46$. We omit $.12\mathsf qk$. The expression is at least $\bigl[.4089+1.76(1-\frac{.20}{.46})(.021)+.90(.04)\bigr]P-.92\mathsf q^2$. So it suffices that $.465(.04)>\bigl(\frac{1.261}{.108}+.92\bigr)(.038)^2$, which is true.

\emph{Elimination of $P$.} We use $P\mathsf x\ge\mathsf Z_*(Q)$ in \eqref{eq:s10-rise}. For $Q\le.33$ the inequality between the arithmetic and the geometric mean shows that it is enough to have
\begin{equation}\label{eq:s10-am}
 \frac{\mathsf q^3(1.261-j_1F)^2}{.48a_1F^2\,\mathsf Z_*(Q)}<1 .
\end{equation}
In row 1 we replace $1.261-j_1F$ by $1.491$. For $Q\ge.33$ in row 3 and in row 4 we multiply \eqref{eq:s10-rise} by $\mathsf x$. The function $(\frac{1.261}F-j_1)\mathsf q^2\mathsf x-.12\mathsf q\mathsf x^2$ increases for $\mathsf x\le K$, since $.24KF<(1.261-j_1F)\mathsf q$ at $Q=.33$ and $Q=.38$ and $KF$ decreases. So it is enough to have
\begin{equation}\label{eq:s10-quot}
 \frac{1.261\,\mathsf q^2K}{a_1F\,\mathsf Z_*(Q)}\,J_1<1,\qquad J_1=1-\frac{j_1F}{1.261}-.095\,\frac{KF}{\mathsf q} .
\end{equation}

\emph{Reduction to $n=.07$ and $n=.10$.} Both left sides are log-convex in $y=\frac1n$. Indeed the logarithm of $\mathsf q^r/\mathsf Z_*$ has the second derivative
\[
 \frac r{y^2}-\frac{(\log2.2)^2Q/C}{y^3(1-Q/C)^2},
\]
and the negative term is less than $\frac{.08}{y^2}$. In \eqref{eq:s10-quot} the last term of $J_1$ is linear in $y$ and smaller than half of the other terms. So $\log J_1$ costs at most $\frac1{y^2}$.

\emph{Monotonicity and curvature in $Q$.} For $Q\le.30$ the logarithmic derivative of the left side of \eqref{eq:s10-am} is at least
\[
 \frac3Q+\frac{4.10}{.974-2.53Q}-\frac1{.07(1.056-.30)}-.42>0,
\]
because $F\le.974-2.53Q$, $-2F'\ge4.10$, and the first two terms are at least $\frac{(\sqrt{3(2.53)}+\sqrt{4.10})^2}{.974}$. In row 3 for $.30\le Q\le.33$ they are at least $\frac3{.33}+\frac{3.42}{.251}$, and the third term contains $.33$ in place of $.30$. So the left side of \eqref{eq:s10-am} increases in each row.

For \eqref{eq:s10-quot} we show that the second derivative in $Q$ of the logarithm of the left side is at least $-1000$. The function $F$ is log-concave, and $(\log K)''\ge-\frac{4i'^2}{(1-2i)^2}>-330$. The quotient $\mathsf q^2/\mathsf Z_*$ contributes at least $-\frac3{.33^2}-\frac1{.07(1.056-.418)^2}-1.20>-65$. In both ranges $F\le.197$, $|F'|\le1.712$, $F''\le4.136$, $K\le.486$, $|K'|\le3.56$ and $K''\le0$. It follows that $J_1>.48$, $|J_1'|<8.6$ and $J_1''>-110$. For $J_1''$ we use
\[
 .588(4.136)+\frac{.095}{.07}\Bigl(\frac{14.21}{.33}+\frac{2(1.536)}{.33^2}+\frac{2(.096)}{.33^3}\Bigr)<110 .
\]

\emph{The values.} For $n=.07$ and $n=.10$, with $C=1.0568$ and $C=1.0821$ in $\mathsf Z_*$, direct substitution gives the following upper bounds.
\[
\begin{array}{c|c|c|c}
 \text{row}&\text{left side of}&Q&\text{less than}\\\hline
 1&\eqref{eq:s10-am}&.22&.95\\
 2&\eqref{eq:s10-am}&.30&.95\\
 3&\eqref{eq:s10-am}&.33&.95\\
 3&\eqref{eq:s10-quot}&.330,\ .352,\ .374,\ .396,\ .418&.94\\
 4&\eqref{eq:s10-quot}&.380,\ .399,\ .418&.95
\end{array}
\]
Between two values of $Q$ at the distance $t$ the logarithm exceeds its chord by at most $\frac{1000t^2}8$. Since $.94\exp\frac{1000(.022)^2}8<1$ and $.95\exp\frac{1000(.019)^2}8<1$, \eqref{eq:s10-am} and \eqref{eq:s10-quot} hold in all rows. So \eqref{eq:test3} holds for all $x$, and Proposition~\ref{prop:s10} follows from Proposition~\ref{prop:test3}.\qed

\section{The range \texorpdfstring{$\beta\ge.93$}{beta >= .93}}\label{app:last}

In this appendix $n\le.07$. We always take $v=0$ and $\theta=0$ in Proposition~\ref{prop:test3}. The function $h$ jumps from $0$ to a constant when $P$ comes down to a level $p_*$ for the first time after a fixed point $s_0$. So \eqref{eq:test3} means
\begin{equation}\label{eq:s95-test}
\begin{aligned}
 &\mathcal D>0,\quad\delta B>kA&&\text{before the jump},\\
 &\mathcal D>0,\quad2\mathcal D\bigl[\delta B+(h-1)kA\bigr]>h^2A^2&&\text{after it},
\end{aligned}
\end{equation}
with $\mathcal D=1-Q\,\mathsf K_\beta(k)-P\,\mathsf K_\alpha(-\delta)$. We use the following data.
\[
\begin{array}{c|ccc}
 n&s_0&p_*&h\\\hline
 [.06,.07]&.44&n/1.23&1.24\\
 {[.05,.06]}&.07&.80n&4/3\\
 (0,.05]&.07&n/1.17&7/5
\end{array}
\]

\begin{proposition}\label{prop:s95}
Let $0<\alpha<n\le.07$. Then $(\alpha,\beta)$ is nondegenerate.
\end{proposition}

We prove the three cases in the next three subsections. Two remarks are used in all of them.

\emph{Comparison of $w$ and $P$.} Let $\vartheta\ge1$ and suppose that
\begin{equation}\label{eq:s95-past}
 \Bigl(1-\frac\alpha{1-\vartheta\mathsf M}\Bigr)\Bigl(1-\frac\alpha2\Bigr)>\frac1\vartheta .
\end{equation}
Then $w\le\vartheta P$ for all $s$. Indeed let $s$ be the first point with $w=\vartheta\mathsf M$. Since $\Gamma_\alpha\ge1-\frac\alpha2$, Lemma~\ref{lem:past} gives $w<\vartheta P<\vartheta\mathsf M$ at $s$. So there is no such point, and Lemma~\ref{lem:past} applies for all $s$.

\emph{The sign condition \eqref{eq:fall-sign}.} Suppose that $\frac{J-V_+}P\le s_1\mathsf F-e_1$ with $s_1,e_1>0$ and $y=\frac g{\mathsf F}<L$. For $L\mathsf F\le\alpha$ the inequality between the arithmetic and the geometric mean gives
\[
 \frac{(\alpha-L\mathsf F)(s_1\mathsf F-e_1)}{\mathsf F}\le\bigl(\sqrt{\alpha s_1}-\sqrt{Le_1}\bigr)^2 .
\]
So \eqref{eq:fall-sign} holds if
\begin{equation}\label{eq:s95-sign}
 \bigl(\sqrt{\alpha s_1}-\sqrt{Le_1}\bigr)^2\le\frac{V_+-n}P(L-y).
\end{equation}

\subsection{The case \texorpdfstring{$.06\le n\le.07$}{.06 <= n <= .07}}\label{subsec:s07}

Let $\epsilon=.07-n$. By Proposition~\ref{prop:ascent}, $\mathsf M=.487+1.96(.07-\alpha)-.49\epsilon\le.6242-1.96\alpha$. We have \eqref{eq:s95-past} with $\vartheta=1.29$, where the worst case is $\alpha=.07$. So $w\le1.29P$.

\begin{lemma}\label{lem:s07-entry}
Let $C$, $\mathsf T$, $\mathsf D$, $\mathsf Z$, $q_0$ be as in \eqref{eq:cs-def} and $L=1.46$. On a component of $\{P<p_*\}$ at whose left endpoint $P$ comes down to $p_*$,
\begin{equation}\label{eq:s07-Z}
\begin{gathered}
 \mathsf Z\ge\frac Y{1.28}\exp\Bigl(-.003-\frac{X+\alpha\log(LC)}n\Bigr),\\
 X=(1+.72\alpha)\mathsf M+.0722\alpha,\qquad Y=(1+1.43\alpha)\mathsf M .
\end{gathered}
\end{equation}
For $Q\ge q_0$ the right side can be multiplied by $\bigl(\frac{q_0}Q\bigr)^{\alpha/n}\bigl(\frac{C-q_0}{C-Q}\bigr)^{1/n}$. At the left endpoint $Q<q_0\le.074$. For $Q\le.430$ it follows that $\mathsf Z\ge\mathsf Z_*(Q)$ with
\begin{equation}\label{eq:s07-Zstar}
 \mathsf Z_*(Q)=.416\exp\Bigl[-\frac1n\Bigl(.744-\epsilon+n\log\frac{\max(Q,.30)}{.430}+\log\Bigl(1-\frac QC\Bigr)\Bigr)\Bigr].
\end{equation}
\end{lemma}

\begin{proof}
\emph{The part where $P$ decreases.} We apply Lemma~\ref{lem:fall} with
\[
 V_+=\max\bigl(n,(1+1.43\alpha)P\bigr)\ (P\le.14),\quad(1+.55\alpha)P\ (.14\le P\le.30),\quad(1+.72\alpha)P\ (P\ge.30).
\]
Let $\mathsf F\le\frac\alpha L$. Then $Q\le\frac{\mathsf F}{1-1.29P}$, $y\le\frac1{P^r-Q}$ and $M_\alpha\le\bigl(\frac{1+4^\alpha P}{1-Q}\bigr)^\alpha$ with $4^\alpha\le1.103$. This gives the following bounds.
\[
\begin{array}{c|ccc}
 P\in&Q<&y<&M_\alpha\le\\\hline
 [p_*,.14]&.059&1.36&1+.21\alpha\\
 {}[.14,.30]&.079&1.28&1+.38\alpha\\
 {}[.30,.40]&.100&1.23&1+.49\alpha\\
 {}[.40,\mathsf M]&.130&1.25&1+.61\alpha
\end{array}
\]
In the first row $p_*^r\ge(.07/1.23)^{7/93}>.805$. In the last row put $u_0=1-1.29(.6242)=.194782$ and $v_0=1.29(1.96)=2.5284$. Then $1-1.29\mathsf M\ge u_0+v_0\alpha$ and
\[
 Q\le q_\alpha:=\frac\alpha{1.46(u_0+v_0\alpha)}\le\frac{.07}{1.46(.37177)}<.130,\qquad\frac{dq_\alpha}{d\alpha}>.96 .
\]
The function $4^\alpha(.6242-1.96\alpha)$ is concave, and its slope at zero is less than $-1.09$. So $4^\alpha\mathsf M\le.6242-1.09\alpha$. The function $\frac{1.6242-1.09\alpha}{1-q_\alpha}$ increases, because $-1.09+1.5479(.96)>0$. At $\alpha=.07$ it is less than $1.78$. The chord of $1.78^\alpha$ gives the last entry. Finally $.40^{7/93}-.130>.80$.

In the first row $Q\le\frac\alpha{L(1-1.29(.14))}$ gives $J/P\le1+1.43\alpha$, so $J\le V_+$. In the other rows we use \eqref{eq:s95-sign} with
\[
 s_1=\frac{1.315}{1-1.29P},\ \frac{1.28}{1-1.29P},\ \frac{1.305}{1-1.29P},\qquad e_1=.17\alpha,\ .23\alpha,\ .11\alpha .
\]
The left side of \eqref{eq:s95-sign} is less than $.5(.18)$ in the second row and less than $(1-\frac{.07}{.30})(.23)$ in the third. In the last row it is largest for $P=\mathsf M$ and $\alpha=.07$, where $\mathsf M=.487$. This follows from
\[
 \sqrt{1.305}\,\frac{u_0}{(u_0+v_0\alpha)^{3/2}}>\sqrt{1.46(.11)} .
\]
There it is less than $(1-\frac{.07}{.40})(.21)$. So \eqref{eq:fall-sign} holds, and $g<\alpha$ for $\mathsf F<\frac\alpha L$. By integration $\mathsf S(\mathsf M)=X-n-n\log\frac Yn$.

\emph{The transfer.} We have $q_0\le nC\le.074$. If $P\le p_*$ and $Q\ge q_0$, then $w\le p_*\alpha^{-\alpha/\beta}<n$, since $.07^{-.07/.93}<1.23$, and $M<2.2$. So $g>\alpha$, and $Q$ increases. Hence $Q<q_0$ at the left endpoint.

Let $Q\le q_0$ and $P\le p_*$. Then $M_\alpha<1.011$, $\mathsf D\le1.40\cdot\frac{.07}{.93}<.106$ and $w<.074$. Put $c=1.28$, $z=c\mathsf Z/n$ and $H_z=n(z-1-\log z)$. At the left endpoint $\mathsf Z/p_*\ge1-\alpha-\mathsf Dw>.922$, so $z>.95$ and $H_z<.003n$ if $z<1$. We show $J<n$ and, for $z\le1$ and $\mathsf F\le\alpha C$,
\begin{equation}\label{eq:s07-der}
 \frac d{dx}\Bigl[H_z-\alpha\log\mathsf F+\frac{\mathsf F}C\Bigr]\le-(n-c\mathsf Z)\frac{\mathsf F\,\mathsf T}C+\Bigl(\alpha-\frac{\mathsf F}C\Bigr)(J-c\mathsf Z)\le0 .
\end{equation}
The first inequality is Lemma~\ref{lem:barrier}. If $R\le.115$, then $\mathsf Z/P\ge1-.115$ and $J/P\le1.011(1.115)<1.28(1-.115)$. If $R>.115$, put $y_1=\frac Q{nC}\le1$, $h_1=\frac R{.115}$ and $i=\frac{.115}{1.115}$. Since $I\ge i\sqrt{h_1}$ and $\frac mn\ge\frac{93}7$, \eqref{eq:tiltb3} gives
\[
 \frac Pn\le\frac{1-i}n\Bigl(\frac{nC}i\Bigr)^{m/n}y_1^{13}h_1^{-6.5}<.19\,y_1^{13}h_1^{-6.5}.
\]
So $\frac Jn<.22$, $z<.25$ and $\mathsf D<R$. With the maximum of $(h_1-1)h_1^{-6.5}$ at $\frac{13}{11}$ we get
\[
 \frac{J-c\mathsf Z}n\le.19(1.011+1.28)(.115)y_1^{13}(h_1-1)h_1^{-6.5}<.004\,y_1^{13}.
\]
On the other hand $\mathsf F\mathsf T/C\ge.926n^2y_1^2$. This proves \eqref{eq:s07-der}.

At the left endpoint Lemma~\ref{lem:fall} gives $-\alpha\log\mathsf F+\mathsf F/C\le\mathsf S(\mathsf M)+\alpha(1+\log\frac L\alpha)$ if $\mathsf F<\frac\alpha L$. If $\frac\alpha L\le\mathsf F\le\alpha C$, we use that the left side decreases in $\mathsf F$. Since $\mathsf F$ increases below $q_0$, this bound persists up to $\mathsf F=\alpha C$. Where $z<1$ we apply \eqref{eq:s07-der} from the last point with $z=1$, or from the left endpoint. The minimum of $-\alpha\log\mathsf F+\mathsf F/C$ is $\alpha-\alpha\log(\alpha C)$. So $H_z\le\mathsf S(\mathsf M)+.003n+\alpha\log(LC)$, and \eqref{eq:s07-Z} follows. If $z\ge1$, it is trivial, because $\mathsf S(\mathsf M)\ge0$. For $\mathsf F\ge\alpha C$ and $Q\le q_0$, $\mathsf Z$ increases. Above $q_0$ we use Lemma~\ref{lem:compslope}.

\emph{The explicit bound.} For fixed $n$, $Y$ decreases in $\alpha$. At $\alpha=n$ the product $(1+1.43n)(.487+1.47\epsilon)$ increases in $\epsilon$. So $Y\ge.487(1+1.43(.07))$, and $\frac{Ye^{-.003}}{1.28}>.416$. With $Q'=\max(Q,.30)$ it remains to bound
\[
 X+\alpha\log\frac{L(\alpha+\beta)Q'}\alpha+\log\Bigl(1+\frac\alpha\beta\Bigr).
\]
It increases in $\alpha$, since $\partial_\alpha X>-1.64$, $\log\frac{L(\alpha+\beta)Q'}\alpha>1.83$ and the other terms contribute $-1+\frac{1+\alpha}{\alpha+\beta}>0$. So we take $\alpha=n$. For $Q'=.430$ we get
\[
 (1+.72n)(.487+1.47\epsilon)+.0722n+n\log\frac{.430L}n-\log(1-n).
\]
At $n=.07$ this is less than $.744$, and its derivative in $n$ is greater than $1$. So it is at most $.744-\epsilon$. For other $Q'$ the expression changes by $n\log\frac{Q'}{.430}$.
\end{proof}

For later use we note that $n^j/\mathsf Z_*(Q)$ is log-convex in $y=\frac1n$ for $j=1,2,3$. Indeed the second derivative of the logarithm, multiplied by $y^2$, is at least $j-\frac{(\log2.2)^2Q/C}{y(1-Q/C)^2}>j-.06$. At the ends of the interval for $n$ we have the following values, where $1.0484<2.2^{.06}<1.0485$ and $2.2^{.07}<1.0568$ were used.
\begin{equation}\label{eq:s07-values}
\begin{array}{c|ccccccc}
 Q&.35&.37&.38&.39&.40&.415&.43\\\hline
 .416/\mathsf Z_*(Q)<\ (n=.06)&193&127&101&81&65&45&31.2\\
 .416/\mathsf Z_*(Q)<\ (n=.07)&108&76&64&53&44&33&24
\end{array}
\end{equation}

\emph{The coefficients.} As in Lemma~\ref{lem:exc-coeff} we have $A<2.01nQ$, $Q\le.444$, $\mathsf K_\alpha(-\delta)<.245$, $\delta B\ge.872P$ and
\[
 \mathsf K_\beta(k)\le2.058+c_1\frac k{2-k},\qquad c_1=.949,\quad\text{and }c_1=.928\text{ for }Q\ge.37 .
\]

\emph{A bound for $Q$ after the jump.} We claim $Q<.430$ after the jump. At the jump $Q<q_0$. Suppose that $s$ is the first later point with $Q=.430$. Then $w\le n$ and $P\le P_1:=n(2n)^{-\alpha}\le1.149n<.081$. Consider the part from the last earlier point with $Q=.25$ to $s$. Where $P\le P_1$ on it, $w\le1.29(.081)<.105$ and $g\ge\frac{.895(.25)}{1.103-.25}>.26$. So $\dot P/P>.19$, and $P\le P_1$ holds on the whole part. Its length is at least $\frac1{.07}\log\frac{.43}{.25}$. Hence at its beginning $P\le1.149n\bigl(\frac{.25}{.43}\bigr)^{.19/.07}<p_*$. There we have \eqref{eq:s07-Z} with the additional factor. By Lemma~\ref{lem:compslope} it persists up to $s$, where we get $\mathsf Z\ge\mathsf Z_*(.430)$.

On the other hand, at $s$ we have $w\le.07$ and $P<.081$. By \eqref{eq:exc-M}, $M\le1.090-.770R<1$ with $R\ge\frac{.43}{1.103-.43}$. So $R\ge\frac{.43}{.57}$, $u\le1-.93R<.43$ and $w\le P(u/Q)^{\alpha/\beta}\le P$. Then $M_\alpha\le1$ and $M\le1.081-.757R<.511$, so $M^n<.961$. With $R\ge\frac{.43}{.531}$ we get $M<.47$ and $M^n<N:=.956$. Since $C+.35Q<1.35N$, $\mathsf D\ge\frac{1.35Q}{C-Q}\ge\frac Q{N-Q}$. The same bound holds for $R$. So
\[
 \frac{\mathsf Z}P=1-\ell R-w\mathsf D\le\frac{N-2Q}{N-Q}=\frac{.096}{.526},\qquad\frac{\mathsf Z_*(.430)}n\le1.149\cdot\frac{.096}{.526}<.210 .
\]
By \eqref{eq:s07-values} and log-convexity, $\mathsf Z_*(.430)/n>.222$. This is a contradiction.

\emph{After the jump, $P\le p_*$.} For $N\ge M^n$ we put
\[
 K=\frac{N-2Q}{N-Q},\qquad F=f_0-3.007Q+\frac{1.898}NQ^2 .
\]
If $\mathsf D\ge\frac Q{N-Q}$ and $.245P\le1-f_0$, then $\mathcal D\ge F$ and $\mathsf Z/P\le K$. We use the following rows.
\begin{equation}\label{eq:s07-rows}
\begin{array}{c|cc|cc}
 \text{row}&Q&P&N&f_0\\\hline
 1&(0,.35]&\le p_*&1.01&.986\\
 2&[.35,.39]&[.03,p_*]&1&.986\\
 3&[.35,.39]&\le.03&.967&.992\\
 4&[.39,.43]&\le p_*&.964&.986
\end{array}
\end{equation}
In row 1, $M\le1+1.103P$ since $w\le1.29P$. In the other rows $w\le1.083P$, and $M\le1+1.103P+(3.27P-1)R<1$ since $R\ge\frac{.35}{1.01-.35}$. In row 3 it follows that $M\le1.034-.901\cdot\frac{.35}{.65}<.550$. In row 4 we have $M\le1.063-.813R$. We insert $R\ge\frac{.39}{.61}$, get $M^n<.970$, and insert $R\ge\frac{.39}{.58}$.

In all rows $F>0$. We have $\frac{.872}{2.01}-.24(1.29)(.07)(.43)>.424$ and $\frac{1.24^2(2.01)}2<1.546$. Since $k\ge\frac{\mathsf Z}P-w$, \eqref{eq:s95-test} follows from
\begin{equation}\label{eq:s07-main}
 \frac{.424P}{nQ}+.24\,\frac{\mathsf Z}P>\frac{1.546\,nQ}F .
\end{equation}
In row 2, $F\ge F(.39)>.1019$, and $.424(.03)F(.39)>1.546\bigl(.07(.39)\bigr)^2$.

In row 1, and in row 3 for $Q\le.37$, we use $P\cdot\frac{\mathsf Z}P\ge\mathsf Z_*(Q)$ and the inequality between the arithmetic and the geometric mean. Since $5.88>\frac{1.546^2}{4(.424)(.24)}$, it suffices that
\[
 \frac{5.88(nQ)^3}{\mathsf Z_*(Q)F^2}<1 .
\]
The left side increases in $Q$. For this we use $C\ge1.048$, $\frac1n\le\frac{50}3$ and $\frac{1.898}N\le1.964$. The logarithmic derivative is at least
\[
 \frac3Q-\frac{50}{3(1.048-Q)}+2\,\frac{3.007-2(1.964)Q}{f_0-3.007Q+1.964Q^2}.
\]
After clearing denominators this has the sign of
\[
 3.144f_0-\Bigl(3.151336+\frac{59f_0}3\Bigr)Q+\Bigl(\frac{159.371}3-2.058272\Bigr)Q^2-\frac{92.308}3Q^3 .
\]
On $[0,.37]$ this cubic polynomial is convex. At $Q=.30$ its values for $f_0=.986$ and $.992$ exceed $.102$ and $.085$, and its derivatives lie in $(-.212,-.211)$ and $(-.330,-.329)$. So its tangents exceed $.061$ on $[0,.37]$. It remains to consider $Q=.35$ in row 1, where $F>.163$, and $Q=.37$ in row 3, where $F>.148$. By \eqref{eq:s07-values}, $\frac{5.88(nQ)^3}{\mathsf Z_*}$ is at most $.0254$ and $.0198$ there for both values of $n$. This is less than $F^2$.

Now let $Q\ge.37$ in row 3 or row 4. If \eqref{eq:s07-main} fails, then $\mathsf x=\mathsf Z/P$ satisfies $\frac{.424\,\mathsf Z_*}{nQ}\le\mathsf x\bigl(\frac{1.546nQ}F-.24\mathsf x\bigr)$. The right side increases for $\mathsf x\le K$, since $.48KF<.028<1.546(.06)(.37)$ at $Q=.37$, and $K$ and $F$ decrease. So it suffices that
\begin{equation}\label{eq:s07-quot}
 \frac{3.65\,n^2Q^2}{\mathsf Z_*(Q)}\cdot\frac KF\Bigl(1-\frac{.155KF}{nQ}\Bigr)<1 .
\end{equation}
The reciprocal of $\frac KF$ is
\[
 \Bigl(1-\frac QN\Bigr)\Bigl[f_0-.949Q-\Bigl(2.058-\frac{2f_0}N\Bigr)\frac Q{1-2Q/N}\Bigr].
\]
Here $2.058N>2f_0$. Both factors are positive, decreasing and concave. So $\frac KF$ is log-convex in $Q$. The last factor in \eqref{eq:s07-quot} increases in $Q$. On an interval $[q_1,q_2]$ we replace it by its value $1-\frac cn$ at $q_2$, where $c=\frac{.155K(q_2)F(q_2)}{q_2}$ and $\frac cn<.35$. Then the left side is still log-convex in $\frac1n$, because the loss is at most $\bigl(\frac{.35}{.65}\bigr)^2n^2<.30n^2$. In $Q$ the second derivative of its logarithm is at least $-\frac3{.37^2}-\frac1{.06(.618)^2}>-67$. So the left side exceeds the geometric interpolation of its values at the ends at most by the factor $1.001$ for intervals of length $.010$ and $1.002$ for the length $.015$. The next table contains bounds for $\frac{3.65n^2Q^2K}{\mathsf Z_*F}$.
\[
\begin{array}{c|c|c|c|cc}
 N&Q&F\in&K/F<&n=.06&n=.07\\\hline
 .967&.370&(.1481,.1482)&2.57&1.413&1.151\\
 &.380&(.1327,.1328)&2.66&1.227&1.058\\
 &.390&(.1178,.1179)&2.76&1.076&.958\\\hline
 .964&.390&(.1127,.1128)&2.85&1.111&.990\\
 &.400&(.0982,.0983)&2.97&.977&.901\\
 &.415&(.0771,.0772)&3.17&.778&.776\\
 &.430&(.0570,.0571)&3.42&.625&.654
\end{array}
\]
The last table contains bounds for the last factor and for the products, including the factor $1.001$ or $1.002$ and the larger of the two values at the ends.
\[
\begin{array}{c|cc|cc}
 [q_1,q_2]&1-\frac c{.06}<&1-\frac c{.07}<&\text{product},\ n=.06&\text{product},\ n=.07\\\hline
 [.37,.38]&.683&.729&.967&.841\\
 {}[.38,.39]&.749&.785&.921&.832\\
 {}[.39,.40]&.817&.844&.910&.838\\
 {}[.40,.415]&.884&.901&.866&.815\\
 {}[.415,.43]&.935&.944&.730&.736
\end{array}
\]
All products are less than $1$. This proves \eqref{eq:s07-main}.

\emph{Before the jump and for $P\ge p_*$: reduction.} We show that $\mathcal D>0$ before the jump and
\begin{equation}\label{eq:s07-long}
 1-\mathcal D+\frac{3.57n^2Q^2}P<1\qquad\text{after the jump for }P\ge p_* .
\end{equation}
The second condition is sufficient since $1.24^2(2.01)^2<3.57(1.744)$ and $k\ge0$. We use $w\ge P-.014$ and $\frac k{2-k}\le1-1.80Q$ or $\frac k{2-k}\le(1.014-P)(1-\frac{2Q}N)$ with $N\ge M^n$. After these replacements the upper bounds for $Q\,\mathsf K_\beta$ increase in $Q$, since $2.058-.949(1.014)>0$.

\emph{The range $Q\le.37$.} Here $1-\mathcal D\le.87873742+.245P$. This is less than $.977$ for $P\le.40$. After the jump $n\le\min(1.23P,.07)$. So the additional term is at most $.488733\min\bigl(1.23^2P,\frac{.0049}P\bigr)$. The sum is affine up to $P_2=\frac{.07}{1.23}$ and convex after that. At $0$, $P_2$ and $.40$ it is less than $.880$, $.936$ and $.984$.

\emph{The range $Q\ge.37$, $.20\le P\le.30$.} We have $w\le PQ^{-\alpha/\beta}<1.079P$ and $M\le1+1.103P+(3.27P-1)R<1.331$, so $M^n\le N=1.021$. Let $f(v)=.444e^{-\Psi_{.07}(v)}$ and $W(P)=P(2P)^{7/93}$. By Lemma~\ref{lem:exc-height}, $Q\le f(W(P))$, and this is a concave function of $P$. At $P=.20$ we have $W>.1866$ and $W'>1$. Moreover $-.085<-\Psi_{.07}(.1866)<-.0543$, so $.40<f(.1866)<.421$, and the slope is less than $-\frac{.40(.1166)}{.1866(.8134)}<-.30$. Hence $Q\le.481-.30P$. With this value, $\frac k{2-k}\le\frac{(1.014-P)(.059+.60P)}{1.021}<.170$. The last expression increases up to $P=.30$. The resulting bound for \eqref{eq:s07-long} is convex in $P$, and its values at $.20$ and $.30$ are
\[
 2.21576(.421)+.049+\frac{.017493(.421)^2}{.20}<.998,\qquad2.21576(.391)+.0735+\frac{.017493(.391)^2}{.30}<.950 .
\]

\emph{The range $Q\ge.37$, $P\le.20$.} The same estimate gives $M\le1.221-.346R$ and $M^n\le1.015$. For $Q\ge.42$ we have $R\ge\frac{.42}{1.015-.42}>.70$ and $M<1$. So $M_\alpha\le1$, $w\le1.07P$ and $M\le1+P+(3.14P-1)\frac{21}{29}$. This gives the following bounds.
\[
\begin{array}{c|cccc}
 P\le&.065&.10&.16&.20\\\hline
 M<&.489&.604&.800&.931\\
 M^n<&.959&.971&.990&.996
\end{array}
\]
Put $b_1=.928\bar Q(1-\frac{2\bar Q}N)$. The bound for $1-\mathcal D$ is $2.058\bar Q+b_1(1.014-P)+.245P$. Before the jump we take $\bar Q=.42$, $N=1.015$ for $Q\le.42$, with $b_1=.0672$, and $\bar Q=.444$, $N=.996$ for $Q\ge.42$, with $b_1<.0447$. The values at $P=0$ and $P=.20$ are less than $.934$, $.969$ in the first case. In the second case they are less than $.960$ and $.9992$. The last one is $.913752+.0447(.814)+.049$.

After the jump we add $3.57\bar Q^2\min\bigl(1.23^2P,\frac{.0049}P\bigr)$, where $3.57\bar Q^2<.630$ for $\bar Q=.42$ and $3.57\bar Q^2<.661$ for $\bar Q=.43$. The following table contains upper bounds at the ends of each interval and at $P_2$.
\[
\begin{array}{cccc|ccc}
 \bar Q&P\in&N&b_1\le&\text{left}&P_2&\text{right}\\\hline
 .42&[0,.20]&1.015&.0672&.934&.998&.985\\
 .43&[0,.065]&.959&.0412&.928&.997&.991\\
 .43&[.065,.10]&.971&.0457&.996&&.985\\
 .43&[.10,.16]&.990&.0525&.991&&.991\\
 .43&[.16,.20]&.996&.0545&.992&&.996
\end{array}
\]

\emph{The range $P\ge.30$.} At $P=.30$ we have $Q\le.391$. Since $w\ge P-.014>n$, this persists for $P\ge.30$. For $P\le.40$ we use $M^n\le4^{.07}<1.103$, and for $P\ge.40$ Proposition~\ref{prop:ascent}, which gives $P<.64$ and $Q<.322$. Then
\begin{gather*}
 .391\Bigl[2.058+.949(.714)\Bigl(1-\frac{.782}{1.103}\Bigr)\Bigr]+.245(.40)+\frac{3.57(.07)^2(.391)^2}{.30}<1,\\
 .322\bigl[2.058+.949(1-1.80(.322))\bigr]+.245(.64)+\frac{3.57(.07)^2(.322)^2}{.40}<1 .
\end{gather*}

\emph{The sign of $\delta B-kA$.} We dilate the profile so that $p(0)=1$. Since $6^{1/.93}<6.88$, Lemma~\ref{lem:start} gives $P\ge\frac{1-e^{-3.0272}}{6.88}>.13>p_*$ at $s=.44$ and $k\le2.17P$ for $s\le.44$. So $kA\le2.17(2.01)(.07)(.444)P<.872P\le\delta B$ there. From $s=.44$ up to the jump $P\ge p_*$. By Lemma~\ref{lem:kbound}, $k\le1-\frac Q{2^n}$, and $kA\le\frac{2.01n2^n}4<.872p_*\le\delta B$. This completes the case $.06\le n\le.07$.

\subsection{The case \texorpdfstring{$.05\le n\le.06$}{.05 <= n <= .06}}\label{subsec:s06}

Here $\mathsf M=.614-2.20\alpha$ by Proposition~\ref{prop:ascent}, and $Q\le\mathsf K(n)<.444+.45(.06-n)<.4485$. The condition \eqref{eq:s95-past} holds with $\vartheta=1.25$, so $w\le1.25P$. Put
\[
 p_*=.80n,\qquad\varrho=\frac{.06}n .
\]

\begin{lemma}\label{lem:s06-entry}
On a component of $\{P<p_*\}$ at whose left endpoint $P$ comes down to $p_*$, we have for $Q\ge.063$
\begin{equation}\label{eq:s06-V}
 \varrho^3Pu\ge.357\,\varrho^3\exp\Bigl[\frac1n\Bigl(\log\frac{.982}{1.045-Q}-.6371\Bigr)\Bigr]\min\Bigl(1,\frac{.37}Q\Bigr).
\end{equation}
For $Q\le.063$ the same bound holds with $.063$ in place of $Q$ on the right side. At the left endpoint $Q<.063$, and $Q$ increases on the component up to the first point where $w=n$.
\end{lemma}

\begin{proof}
\emph{The part where $P$ decreases.} We apply Lemma~\ref{lem:fall} with $L=1.43$ and
\[
 V_+=\max(n,1.08P)\ (P\le.12),\qquad1.028P\ (.12\le P\le.30),\qquad(1+.70\alpha)P\ (P\ge.30).
\]
Let $\mathsf F\le\frac\alpha L<.042$. We have $Q\le\frac{\mathsf F}{1-1.25P}$, $y\le\frac1{P^r-Q}$ and $M_\alpha\le\bigl(\frac{1+1.087P}{1-Q}\bigr)^{.06}$. With $p_*^r\ge.048^{3/47}$ we get the following bounds.
\[
\begin{array}{c|ccc|c}
 P\in&Q<&y<&M_\alpha<&J/P\le\\\hline
 [p_*,.12]&.050&1.295&1.011&1.08\\
 {}[.12,.30]&.0672&1.244&1.022&1.022+2.04\mathsf F
\end{array}
\]
In the first row $J\le V_+$. In the second row \eqref{eq:s95-sign} holds since $\bigl(\sqrt{.06(2.04)}-\sqrt{.006L}\bigr)^2<.528(1.43-1.244)$ and $\frac{V_+-n}P\ge.528$. For $P\ge.30$ let $c_2=1-1.25\mathsf M=.2325+2.75\alpha$. Then $Q\le\frac\alpha{Lc_2}<.107$, $y<1.225$ and $M_\alpha\le1+.65\alpha$. So $J/P\le1+.65\alpha+\frac{1.28\mathsf F}{c_2}$, and
\[
 \Bigl(\sqrt{\frac{1.28\alpha}{c_2}}-\sqrt{.05\alpha L}\Bigr)^2<.15<.80(1.43-1.225).
\]
The expression on the left increases in $\alpha$, since $\frac{\sqrt{1.28}(.2325)}{(.3975)^{3/2}}>\sqrt{.05L}$. So Lemma~\ref{lem:fall} applies, and
\begin{equation}\label{eq:s06-S}
 \mathsf S(\mathsf M)=.31464+(1+.70\alpha)(\mathsf M-.30)-n-n\log\frac{1.08\mathsf M}n .
\end{equation}

\emph{A lower bound for $P$.} Let $N=1.004$, $j=.936$ and $q_1=\frac{\alpha N}{\alpha+\beta}<.063$. For $P\le p_*$ we have $w\le1.25P\le n$ and
\[
 M\le1+1.087P+R(1+1.087P-2\ell)\le1.0522-.8278R,\qquad M^n<N .
\]
Hence $g\ge\frac{\beta Q}{N-Q}>jQ$. So $Q<q_1$ at the left endpoint, where $g\le\alpha$. For $Q\ge q_1$ we have $g\ge\alpha$, and $P$ increases as long as $P\le p_*$. At the left endpoint we claim
\[
 -\alpha\log Q+jQ\le\mathsf S(\mathsf M)+\alpha\Bigl[1+\log\frac L\alpha\Bigr].
\]
If $\mathsf F<\frac\alpha L$, this is \eqref{eq:fall}, because $jQ\le L\mathsf F$ and $\mathsf F\le Q$. Otherwise we use that $-\alpha\log Q+jQ$ decreases for $\frac\alpha L\le Q\le q_1$, since $jq_1<\alpha$. Up to $Q=q_1$ we have on the component
\begin{equation}\label{eq:s06-mono}
 \frac d{dx}\bigl[1.25P-n\log P-\alpha\log Q+jQ\bigr]=(1.25P-n)(g-jQ)+(\alpha-jQ)(w-1.25P)\le0 .
\end{equation}
The minimum of $-\alpha\log Q+jQ$ is $\alpha(1+\log\frac j\alpha)$. Since $1.25p_*=n$,
\[
 n\Bigl(\frac P{p_*}-1-\log\frac P{p_*}\Bigr)\le\mathsf S(\mathsf M)+\alpha\log\frac Lj<\mathsf S(\mathsf M)+.425\alpha .
\]
For $Q\ge q_1$ this persists, as $P$ increases. With \eqref{eq:s06-S} we get on the whole component
\[
 P\ge.864\,\mathsf Me^{-d_1/n},\qquad d_1=.31464+(1+.70\alpha)(\mathsf M-.30)+.425\alpha\le.62864 .
\]
So $P^r\ge\exp\frac{.06\log(.864(.482))-.629}{.94}>.474$, and $R\le\frac Q{P^r-Q}$ gives $u>.845$ for $Q\le.063$.

\emph{The growth of $Pu$.} Let $Q\ge.063$ and $V=M_2/M_1$. If $V\ge1$, Lemma~\ref{lem:secondtilt} gives $V\le2+Q(V-2.82)V^{-n}+.048V^{.06}$. For $V\ge2.82$ the right side is less than $V$. So $V<2.82$, and then $V\le2+.048(2.82)^{.06}<2.06$. Hence $V^n<C_1:=1.045$, and $M_1\le C_1M_\beta$. Let $Y=Pu$ and $T_1=\frac Q{C_1-Q}$. As in the proof of Lemma~\ref{lem:compslope},
\[
 \frac{\dot Y}Y=-\alpha+\frac{Q(g+\ell)M_\beta}u\ge-\alpha+T_1\Bigl(\ell+\frac{gw+J\ell}u\Bigr).
\]
With $\dot Q/Q=n-w$ we obtain
\[
 \frac d{dx}\Bigl[\log Y-\frac1n\Bigl(\log\frac{.982}{1.045-Q}-\alpha\log\frac Q{.063}\Bigr)\Bigr]\ge\frac{(\beta T_1-\alpha)w}n+\frac{T_1(gw+J\ell)}u\ge0,
\]
because $.94(.063)>.06(.982)$. We start at $Q=.063$, where $Y\ge.845P$. So
\[
 Pu\ge.845(.864)\mathsf M\exp\Bigl[\frac1n\Bigl(\log\frac{.982}{1.045-Q}-\alpha\log\frac Q{.063}-d_1\Bigr)\Bigr].
\]

\emph{Removing $\alpha$.} We compare with $Q=.37$. Let
\[
 d_2=d_1-n\log\frac{\mathsf M}{.49}+\alpha\log\frac{.37}{.063}.
\]
Its derivative in $\alpha$ is $-2.20(1+.70\alpha)+.70(\mathsf M-.30)+.425+\frac{2.20n}{\mathsf M}+\log\frac{.37}{.063}>0$. So
\[
 d_2\le.31464+1.042(.182)+.425(.06)+.06\Bigl[\log\frac{.49}{.482}+1.771\Bigr]<.6371 .
\]
Since $.845(.864)(.49)>.357$ and $\frac\alpha n\le1$, \eqref{eq:s06-V} follows.
\end{proof}

\emph{The coefficients.} We have $\Gamma_\beta>.968$ and $\varrho A<.12025Q$, since $\log\frac{1-n/2}{\Gamma_\beta}\le.08n-.89n^2<.00181$. Moreover $B\ge P$ and $\delta\ge.88$. For $\mathsf K_\alpha$ we use $h_1(\alpha)\le\alpha$ and $\sum_i\frac{h_i(\alpha)}i\le1.70\alpha$. This gives
\[
 \mathsf K_\alpha(-\delta)\le\frac\alpha{.974}\Bigl(\frac1{1.44}+\frac1{.525+\alpha/2}+\frac{.70}{.7625+\alpha/4}\Bigr)<.21 .
\]
For $\mathsf K_\beta$ we have $\Gamma_\beta\mathsf K_\beta(k)\le2-3.9n^2+c_1\frac k{2-k}$ with $c_1=.927$ in general, $.909$ for $k\le.51$ and $.903$ for $k\le.39$. Indeed $1+(1+\beta)(1.64-1.23n)>3.9$, and the first future term gives the coefficient $.95-.069825\frac{2-k}{2+k}$.

We write \eqref{eq:s95-test} with $h=\frac43$ in the form
\begin{equation}\label{eq:s06-test}
 S_1>0,\qquad S_1\,\varrho\Bigl(\frac{\delta B}A+\frac k3\Bigr)>\frac{16}9,\qquad S_1=\frac{2\mathcal D}{\varrho A}.
\end{equation}

\subsubsection*{After the jump, $P\le p_*$.} From the bounds above
\begin{equation}\label{eq:s06-S1}
 S_1\ge\frac{16.45}Q-34.13-c_2\frac k{2-k},\qquad c_2=15.94,\ 15.62,\ 15.52
\end{equation}
in the three ranges for $k$. We also have
\[
 R\ge\frac Q{M^n-Q},\qquad\frac k{2-k}\le1-\frac{2Q}{M^n},\qquad M\le1.0522-.8278R,\qquad M^n<1.004 .
\]
Let $\mathsf V(Q)$ be the right side of \eqref{eq:s06-V} for $n=.05$ and $.063\le Q\le.428$. The logarithm of this right side is concave in $\frac1n$, and its smaller value at the ends is the one at $n=.05$, because $3\log1.2<(.6371-.466)(20-\frac1{.06})$. So $\varrho^3Pu\ge\mathsf V(Q)$. For $Q\ge.428$ we have $\varrho^3\frac{Pu}Q\ge\frac{\mathsf V(.428)}{.428}$, since $\frac1{n(1.045-Q)}-\frac2Q>0$. We need the following lower bounds.
\begin{equation}\label{eq:s06-table}
\begin{array}{c|ccccc}
 Q&.20&.325&.37&.40&.428\\\hline
 \bigl(\frac{.982}{1.045-Q}\bigr)^{20}>&20.08&490&1700&4460&10400\\
 \mathsf V(Q)/Q>&.0001808&.002678&.008&.01854&.03708
\end{array}
\end{equation}
They follow from $.357(1.2)^3e^{-12.742}>1.8025\cdot10^{-6}$ and the logarithmic series. Put $\mathsf X=\varrho^2P$. Since $.88/.12025-\frac{1.25(.4485)}3>7.1$, $k=u-w$ and $w\le1.25P$,
\begin{equation}\label{eq:s06-two}
 \varrho\Bigl(\frac{\delta B}A+\frac k3\Bigr)\ge\frac{7.1\mathsf X}Q+\frac{\mathsf V}{3\mathsf X}\ge2\sqrt{\frac{7.1\mathsf V}{3Q}}.
\end{equation}
So it suffices that $S_1>0$ and $S_1^2\,\mathsf V/Q>.335$.

\emph{The range $Q\le.40$.} For $Q\le.07$ we have $S_1>184$ by \eqref{eq:s06-S1} with $k\le1$, and $\mathsf V>1.8\cdot10^{-6}$. For $Q\ge.07$ we have $M<1$. On $[.07,.325]$, $S_1\ge\frac{16.45}Q-50.07+31.88Q>10.90$. If \eqref{eq:s06-test} fails, then $k<\frac{16}{3S_1}<.49$. This gives $S_1>11.40$ and $k<.47$. So we have the following lower bounds, the first one under the assumption that \eqref{eq:s06-test} fails.
\[
 S_1\ge\frac{16.45}Q-b_1+c_3Q,\qquad
\begin{array}{c|cc}
 Q\in&b_1&c_3\\\hline
 [.07,.325]&39&0\\
 {}[.325,.37]&49.75&31.87\\
 {}[.37,.40]&49.65&32
\end{array}
\]
For $Q\ge.325$ we use $R\ge\frac{.325}{.675}$, hence $M^n<.98$ and $k\le1-R<.51$. For $Q\ge.37$ we use $R\ge\frac{.37}{.61}$, then $M^n<.971$, $R\ge\frac{.37}{.601}$, $M^n<.970$ and $k<.39$.

Let $H_1=16.45-b_1Q+c_3Q^2$. In each row $\frac{H_1}Q$ is positive and decreasing. The logarithmic derivative of $\frac{H_1}Q\sqrt{\frac{\mathsf V}Q}$ is $\frac{J_1}{Q(1.045-Q)H_1}$ with
\[
 J_1=(QH_1'-\iota H_1)(1.045-Q)+10QH_1,\qquad\iota=\tfrac32,\ \tfrac32,\ 2 .
\]
On the three intervals $J_1$ is concave. In the first row $J_1$ increases on $[.20,.207]$ and $-.26<J_1(.20)<0<J_1(.207)<.06$. So the minimum is attained on this short interval or at $.325$. On the short interval $Q(1.045-Q)H_1>1.3$, and the square of the product exceeds $e^{-.003}(43.25)^2(.0001808)>.335$. In the second row $J_1(.325)>0$, and it suffices to take both ends. In the third row $J_1(.37)<0$ and $J_1'(.37)<0$, and we take $Q=.40$. At $.325$ both bounds for $S_1$ exceed $11.22$, at $.37$ the second one exceeds $6.49$, and at $.40$ the third one is $4.275$. By \eqref{eq:s06-table} all squares times $\mathsf V/Q$ exceed $.335$.

\emph{The range $Q\ge.40$.} Here $R\ge\frac{.40}{.57}$, $u\le1-.94R<Q$ and $w\le P(u/Q)^{\alpha/\beta}\le P$. So $M\le1.048-.856R$, $M^n<.961$ and $u\le1-.952\,\frac{.40}{.561}<.33$. For $Q\ge.428$ we get $M^n<.951$ and $u<.222$ in the same way. This is impossible, because $\varrho^3\frac{Pu}Q\le\frac{1.20^2(.048)(.222)}{.428}<.03708$. So $Q<.428$ on all these components. For $.40\le Q\le.428$, \eqref{eq:s06-S1} gives
\[
 S_1\ge S_2(Q)=\frac{16.45}Q-49.65+32.29Q .
\]
Moreover $\mathsf X\ge\frac{\mathsf V}{.33\varrho}\ge\frac{\mathsf V}{.396}$. The middle expression in \eqref{eq:s06-two} increases in $\mathsf X$ there. Hence
\[
 \varrho\Bigl(\frac{\delta B}A+\frac k3\Bigr)\ge\frac{7.1\mathsf V}{.396Q}+.132\ge.46e^{18(Q-.40)}.
\]
For the last step we note that the first term exceeds $.332$ at $.40$ and has the logarithmic derivative $\frac{20}{1.045-Q}-\frac2Q>26$, and $\frac{26(.332)}{.464}>18$. The function $S_2$ is log-concave, since $0<S_2<4.4$, $S_2''<515$ and $S_2'<-57$. So it suffices to check $.46S_2e^{18(Q-.40)}>\frac{16}9$ at the ends. There $S_2>4.38$ and $S_2>2.59$, and $e^{.504}>1.6$.

\subsubsection*{Before the jump and for $P\ge p_*$.} We dilate so that $p(0)=1$. Since $6^{1/m}<7$, Lemma~\ref{lem:start} gives $P>.048$ at $s=.07$ and $k\le2P$ for $s\le.07$. So $kA<\delta B$ up to $s=.07$. For $P\ge p_*$ we have $kA\le.12025Q\bigl(1-\frac Q{1.043}\bigr)\le\frac{.12025(1.043)}4<.88(.04)\le\delta B$. It remains to show
\begin{equation}\label{eq:s06-long}
 \mathcal D>0\ \text{ before the jump},\qquad1-\mathcal D+\frac{.0147Q^2}{\varrho^2P}<1\ \text{ after it for }P\ge p_* .
\end{equation}
The second condition implies \eqref{eq:s06-test}, since $\varrho A<.12025Q$, $\delta B\ge.88P$ and $k\ge0$.

\emph{A bound for $Q$ after the jump.} We claim $Q<.432$. Otherwise consider the part from the last point with $Q=.428$ to the first point with $Q=.432$. On it $P>p_*$. At its end $w\le n$, so $P\le P_1=n(2n)^{-\alpha}<.069$. Where $P\le P_1$, $g\ge\frac{(1-1.25(.069))(.428)}{1.087-.428}>.58$. So $P\le P_1$ on the whole part, and $\dot P/P>.52$. We integrate $\dot Q/Q\le n-W_P$. With $j=\frac{W_{p_*}}n\ge.8(.08)^{3/47}>.68$,
\[
 \log\frac{.432}{.428}\le\frac1{.52}\int_{p_*}^{P_1}(n-W_P)\frac{\dd P}P=\frac{mn}{.52}\Bigl(\log\frac1j-1+j\Bigr)\le\frac{.06}{.52}\Bigl(\log\frac1{.68}-.32\Bigr)<.008 .
\]
This is a contradiction.

\emph{The general bound.} For $N\ge M^n$, and also for $N=1.043$, put
\[
 \Phi_N(q)=\frac q{.968}\Bigl[1.991+c_1\Bigl(1-\frac{2q}N\Bigr)\Bigr].
\]
Then $1-\mathcal D\le\Phi_N(Q)+.21P$. For $Q\le.35$ we use $c_1=.927$ and $\Phi_{1.043}(.35)<.832$. Then \eqref{eq:s06-long} follows by convexity in $P$ from the values at $p_*$ and $.614$.

For $Q\ge.35$ we can take $c_1=.909$, because $\frac k{2-k}\le1-\frac{2Q}{1.043}$ implies $k<.51$. We keep a part of the dependence on $w$. Let $t_0=\frac Q{1.043}$. By \eqref{eq:tiltb1}, $M(g+\ell)\le2$, and so $I\ge\frac Q{M^n}\ge t_0\ell^n$. Lemma~\ref{lem:kbound} gives
\[
 \frac k{2-k}\le\ell(1-2I)\le\ell(1-2t_0\ell^n)\le1-2t_0-[1-2(1+n)t_0]w\le1-2t_0-.088w .
\]
So $1-\mathcal D\le\Phi_{1.043}(Q)+.21P-.028w$.

Let $Z=.4485$ before the jump and $Z=.432$ after it. By $\dot w\le w(1-w)$, $w(x-y)\ge w(x)e^{-y}$ for $y\ge0$. We integrate $\dot Q/Q=n-w$ over an interval of length $\log\frac wn$. This gives $Q\le Ze^{-d_3(P)}$, where $d_3=0$ for $P\le.072$ and
\[
 d_3(P)=z_1-.06-.06\log\frac{z_1}{.06},\qquad z_1=P-.012,
\]
for larger $P$. After the jump the interval lies to the right of the jump, because its length is at most $\log\frac1{.05}<\frac1{.06}\log\frac{.35}{.063}$. We have $\Phi_{1.043}'\ge1.36$, $d_3<.45$ and $1-e^{-d_3}\ge.80d_3$. Therefore
\[
 1-\mathcal D\le\Phi_{1.043}(Z)+.182P+.000336-.46d_3(P)<\Phi_{1.043}(Z)+.017 .
\]
The maximum is at $z_1=\frac{.06(.46)}{.46-.182}$. Since $\Phi_{1.043}(.4485)<.982$ and $\Phi_{1.043}(.432)<.960$, this proves the first part of \eqref{eq:s06-long}, and the second part for $P\ge.18$.

\emph{The range $p_*\le P\le.18$, $Q\ge.35$ after the jump.} For $Q\le.40$ we use $\Phi_{1.043}(.40)<.912$. For $Q\ge.40$ we have $R\ge\frac{.40}{1.087-.40}$ and $M\le1.19566-.35434R<1$. On $[.07,.18]$ we use $\Phi_1(.432)<.944$. For $P\le.07$ we have $R\ge\frac{.40}{.60}$, $u<.40$, $w\le P$ and $M\le1.07-.79R$. So $M^n<.971$, $R>.70$ and $M^n<.968$, and we use $\Phi_{.968}(.432)<.9325$. We add $.21P+\frac{.0147Q^2}{\varrho^2P}$. The sum is convex in $P$. At $P=p_*=\frac{.048}\varrho$ both terms are largest for $\varrho=1$. The following table contains upper bounds at the two ends.
\[
\begin{array}{c|c|cc}
 Q\in&P\in&\text{left end}&\text{right end}\\\hline
 (0,.35]&[p_*,.614]&.880&.964\\
 {}[.35,.40]&[p_*,.18]&.972&.963\\
 {}[.40,.432]&[.07,.18]&.998&.998\\
 {}[.40,.432]&[p_*,.07]&.99974&.987
\end{array}
\]
The largest entry is $.9325+.01008+.0571536=.9997336$. Before the jump we have for $Q\le.35$ the bound $.832+.21(.614)<1$, which also covers $P<p_*$. This completes the case $.05\le n\le.06$.

\subsection{The case \texorpdfstring{$n\le.05$}{n <= .05}}\label{subsec:s05}

Here
\[
 \mathsf M=.606-1.63\alpha-\alpha\log\frac{.106}\alpha-.52(.05-n),\qquad.48<\mathsf M\le.606-2.38\alpha,
\]
by Proposition~\ref{prop:ascent} and its proof. The condition \eqref{eq:s95-past} holds with $\vartheta=1.17$, so $w\le1.17P$. Let $p_*=\frac n{1.17}$.

\begin{lemma}\label{lem:s05-entry}
On a component of $\{P<p_*\}$ at whose left endpoint $P$ comes down to $p_*$, including this endpoint, $I<.425$ for $Q\le.30$. For $Q\ge.30$
\begin{equation}\label{eq:s05-two}
 P\ge\frac1{40Q}\exp\Bigl(-\frac{.581+\log(1-Q)}n\Bigr),\qquad Q\le I\le e^{.581}10^nQ(1-Q).
\end{equation}
For $.06\le Q\le.30$ the first bound holds with $40Q$ replaced by $12$. Moreover $P^r>.38$, and $Q<.06$ at the left endpoint.
\end{lemma}

\begin{proof}
\emph{The part where $P$ decreases.} We apply Lemma~\ref{lem:fall} with $L=1.36$ and
\[
 V_+=\max\bigl(n,(1+1.21\alpha)P\bigr)\ (P\le.10),\qquad(1+.54\alpha)P\ (P>.10).
\]
Let $\mathsf F\le\frac\alpha L$. We use $y\le\frac1{P^r-Q}$ and $M_\alpha\le\bigl(\frac{1+1.072P}{1-Q}\bigr)^\alpha$.

For $P\le.10$ we have $Q\le\frac{\mathsf F}{.883}<.042$, $P^r\ge(.05/1.17)^{1/19}>.847$, $y<1.245$ and $M_\alpha\le1+.15\alpha$. So $\frac JP\le1+.15\alpha+\frac{1.008(1.245)\alpha}{1.36(.883)}<1+1.21\alpha$ and $J\le V_+$.

For $.10<P\le.30$ we have $Q\le\frac{\mathsf F}{.649}<.057$, $P^r>.885$, $y<1.21$ and $M_\alpha\le1+.36\alpha$. So $\frac JP\le1+.36\alpha+1.91\mathsf F$, and \eqref{eq:s95-sign} holds because $\alpha\bigl(\sqrt{1.91}-\sqrt{.18L}\bigr)^2<.5(1.36-1.21)$.

For $P>.30$ let $c_2=.29098+2.7846\alpha\le1-1.17\mathsf M$. Then $Q\le\frac{\mathsf F}{c_2}\le\frac\alpha{1.36c_2}<.086$, $P^r>.938$ and $y<1.175$. Moreover $\frac{1+1.072(.606-2.38\alpha)}{1-\alpha/(1.36c_2)}<1.68$, so $M_\alpha\le1+.54\alpha$ and $\frac JP\le1+.54\alpha+\frac{1.21\mathsf F}{c_2}$. In \eqref{eq:fall-sign} the second term divided by $P\mathsf F$ is at most $\frac{1.21\alpha}{c_2}<.141<\bigl(1-\frac{.05}{.30}\bigr)(1.36-1.175)$.

\emph{Below $p_*$.} Let $P\le p_*$. Then $w\le n$ and $M\le1+1.072P+(1.072P+2w-1)R\le1.046-.854R$, so $M^n<N:=1.003$. For $Q\ge.06$ this gives $R\ge\frac{.06}{1.003-.06}$ and $M\le1$. Put $j=\frac\beta N$ and $q_1=\frac{\alpha N}{\alpha+\beta}<.06$. At the left endpoint $g\le\alpha$, and so $Q\le q_1$. As in the proof of Lemma~\ref{lem:s06-entry} we get there
\[
 -\alpha\log Q+jQ\le\mathsf S(\mathsf M)+\alpha\Bigl[1+\log\frac L\alpha\Bigr],
\]
and \eqref{eq:s06-mono} with $1.17$ in place of $1.25$ holds up to $Q=q_1$. We compute $\mathsf S(\mathsf M)$ and obtain
\begin{equation}\label{eq:s05-Hstar}
\begin{gathered}
 1.17P-n\log P-\alpha\log Q+jQ\le d_*,\\
 d_*=\mathsf M(1+.54\alpha)+.067\alpha-n\log\mathsf M+n\log\frac{1.17}{1+1.21\alpha}+\alpha\Bigl[1+\log\frac L\alpha\Bigr].
\end{gathered}
\end{equation}
We have $d_*<.90$. So $P^r>.38$ up to $Q=q_1$. After that $g\ge\frac{\beta Q}{N-Q}\ge\alpha$, and $P$ increases. In particular $I<.16$ for $Q\le.06$.

From $Q=q_1$ on,
\[
 \frac d{dx}\log\Bigl[P^nQ^\alpha\Bigl(1-\frac QN\Bigr)\Bigr]\ge w\Bigl[\frac{\beta Q}{N-Q}-\alpha\Bigr]\ge0 .
\]
For $Q\ge.06$ this holds with $N=1$ too. So for $Q\ge.06$
\begin{equation}\label{eq:s05-P}
 -n\log P\le d_*+\alpha\log Q+\log\Bigl(1+\frac\alpha\beta\Bigr)-jq_1+\log\frac{1-.06/1.003}{1-.06}+\log(1-Q).
\end{equation}

\emph{Removing $\alpha$.} The fifth term on the right side is less than $.001$. Since $\log(1+\frac\alpha\beta)\le\frac\alpha\beta-\frac{\alpha^2}2$ and $jq_1=\frac{\alpha\beta}{\alpha+\beta}$, we have $\log(1+\frac\alpha\beta)-jq_1\le.081\alpha$. Let $Q'=\max(Q,.30)$. We claim
\begin{equation}\label{eq:s05-claim}
 d_*+\alpha\log Q'+.081\alpha\le.58+n\log(40Q') .
\end{equation}
For fixed $n$ the left side increases in $\alpha$. Indeed $\partial_\alpha\mathsf M=-.63-\log\frac{.106}\alpha<0$ has the coefficient $1+.54\alpha-\frac n{\mathsf M}\le1$, and the derivative is at least
\[
 -.63+\log\frac{1.36Q'}{.106}+.54\mathsf M+.067-1.21n+.081>0 .
\]
So we take $\alpha=n$ and $\mathsf M=\mathsf M_n=.58-1.11n-n\log\frac{.106}n$. We subtract $.58$ and divide by $n$. Then \eqref{eq:s05-claim} becomes
\[
 -1.11+.54\mathsf M_n+.067+\log\frac{1.17}{(1+1.21n)\mathsf M_n}+1.081<\log\frac{40(.106)}{1.36}.
\]
The left side increases in $n$. To see this we note $\mathsf M_n\le.58-1.86n=:u_1$ and $-\mathsf M_n'\ge1.86-20n$, by the tangent of the logarithm at $.05$. So $(\frac1{\mathsf M_n}-.54)(-\mathsf M_n')\ge(\frac1{u_1}-.54)(1.86-20n)>1.21$. The last product decreases, and we insert $n=.05$. At $n=.05$ we have $.486<\mathsf M_n<.487$, and the logarithm on the left is at most $.821$. This proves \eqref{eq:s05-claim}. Together with \eqref{eq:s05-P} we obtain for $Q\ge.06$
\begin{equation}\label{eq:s05-P2}
 P\ge\frac1{40Q'}\exp\Bigl(-\frac{.581+\log(1-Q)}n\Bigr).
\end{equation}

\emph{The bound for $I$.} For $Q\ge.06$ we have $M\le1$, so $I\ge Q$. We raise $I\le Q\bigl(\frac{1-I}P\bigr)^{n/m}$ to the power $m$ and insert \eqref{eq:s05-P2}. The exponentials cancel, and
\[
 I\le Qe^{.581}(1-Q)\Bigl(\frac IQ\Bigr)^\alpha[40Q'(1-I)]^n\le Qe^{.581}(1-Q)\Bigl[\frac{10Q'}Q\Bigr]^n,
\]
since $\alpha\le n$ and $I(1-I)\le\frac14$. For $Q\le.30$ the right side increases in $Q$, and at $.30$ it is at most $.21e^{.581}10^{.05}<.425$.
\end{proof}

\emph{The coefficients.} As in the last case $B\ge P$, $A<2.004nQ$ and
\[
 \mathsf K_\alpha(-\delta)\le\frac\alpha{.979}\Bigl[\frac1{1.45}+\frac1{.50+\alpha}+\frac{.70}{.75+\alpha/2}\Bigr]<.18,\qquad\mathsf K_\alpha(-\delta)<3.71n .
\]
Moreover $1/\Gamma_\beta\le1+.58n-.60n^2$ and
\[
 \Gamma_\beta\mathsf K_\beta(k)\le2-3.9n^2+\Bigl[\beta-1.47\beta n\frac{2-k}{2+k}\Bigr]\frac k{2-k}.
\]
So the constant part of $\mathsf K_\beta$ is at most $2+1.16n-5n^2$, and the coefficient of $\frac k{2-k}$ is at most $1$.

\subsubsection*{Before the jump.} We dilate so that $p(0)=1$. As in the last case $P>.048$ at $s=.07$ and $k\le2P$ before. So $\delta B>kA$ up to $s=.07$. For $P\ge p_*$ we have $kA\le\frac{2.004n(1.036)}4<\frac{.90n}{1.17}\le\delta B$. It remains to show $\mathcal D>0$.

Let $N=2^n$ or $N\ge M^n$. Since $Q\le\mathsf K(n)\le.5-1.03n$, we have
\begin{equation}\label{eq:s05-f}
 1-\mathcal D\le f_N(Q)+3.71nP,\qquad f_N(q)=q\Bigl[3+1.16n-5n^2-\frac{2q}N\Bigr].
\end{equation}
For $N=2^n$ this is the first inequality in Lemma~\ref{lem:kbound}. We claim $f_{2^n}(\mathsf K(n))<1-.32n$. Since $\mathsf K''\ge\frac{\mathsf K}{n(1-n)}>8.8$, the chord gives $\mathsf K(n)\le.5-1.03n-4.4n(.05-n)$. By expansion, with $2^{-n}\ge1-.694n$,
\[
 f_{2^n}(.5-1.03n)\le1-.103n-7.24n^2+6.63n^3 .
\]
Since $f_{2^n}'\ge1$ up to $.5$, we can subtract $4.4n(.05-n)$, and the claim follows.

Let $z_1=P-.20n$. We put $d_3=0$ for $z_1\le n$ and $d_3=z_1-n-n\log\frac{z_1}n$ otherwise. Since $w\ge P-\frac\alpha{2em}\ge z_1$, the argument in the last case gives $Q\le\mathsf K(n)e^{-d_3}$. With $1-e^{-d_3}\ge.74d_3$ we get
\[
 1-\mathcal D<1-.32n+3.71nP-.33d_3<1 .
\]
Indeed with $c=3.71n\le.1855$ the maximum over $P$ of the last two terms is $n\bigl[.20c+.33\log\frac{.33}{.33-c}\bigr]<.312n$.

\subsubsection*{A bound for $Q$ after the jump.} On the components of $\{P\le p_*\}$ after the jump we have $Q<q_2:=.442-.16n$. Otherwise we consider the first point with $Q=q_2$. By \eqref{eq:s05-P2} and $P\le\frac n{1.17}$,
\[
 .581+\log(1-q_2)\ge-n\log\frac{40q_2n}{1.17}.
\]
The left side is less than $.287n$, and the right side exceeds $.29n$, since $nq_2\le.05(.434)$.

For all points after the jump we have $Q<Z:=.442-.12n$. Otherwise consider the part from the last point with $Q=q_2$ to the first point with $Q=Z$. There $P>p_*$, and at the end $P\le P_1=n(2n)^{-\alpha}<.057$. Where $P\le P_1$, $g\ge\frac{(1-1.17(.057))(.434)}{1.072-.434}>.63$ and $\dot P/P>.58$. So $P\le P_1$ on the whole part. With $j=\frac{W_{p_*}}n\ge\frac1{1.17}\bigl(\frac{.10}{1.17}\bigr)^{1/19}>.74$ we get as in the last case
\[
 \frac{.04n}{.442}\le\log\frac Z{q_2}\le\frac{mn}{.58}\Bigl[\log\frac1j-1+j\Bigr]<.072n ,
\]
a contradiction.

\subsubsection*{After the jump, $P\ge p_*$.} Since $\frac{1.96(2.004)^2}{2(.90)}<4.38$ and $k\ge0$, it suffices that
\begin{equation}\label{eq:s05-long}
 1-\mathcal D+\frac{4.38n^2Q^2}P<1 .
\end{equation}
We have
\[
 f_{2^n}(Z)<.962,\qquad f_1(Z)<.949,\qquad f_{.611^n}(Z)<.940 .
\]
To see this we replace $\frac1N$ by $1+s_1n$ with $s_1=-.694$, $0$, $.49$. In the first two cases the resulting polynomial $Z[3+1.16n-5n^2-2Z(1+s_1n)]$ increases up to $n=.05$. In the last case it is at most $.9353+.174n-2.23n^2<.940$.

For $Q\le.35$ we have $.831+.1855(.606)+4.38(.05)(1.17)(.35)^2<1$. Let $Q\ge.35$. We repeat the estimate $Q\le Ze^{-d_3}$ with the smaller function $d_3$ that belongs to $z_1=P-.01$ and $n=.05$. The interval of integration has the length at most $\log\frac1n<\frac1n\log\frac{.35}{.06}$, so it lies to the right of the jump. Here $d_3<.45$, $1-e^{-d_3}\ge.80d_3$ and $f_{2^n}'\ge1.23$. So
\[
 1-\mathcal D\le.962+.1855P-.42d_3<.962+.015 .
\]
For $P\ge.10$ this is sufficient, because $\frac{4.38(.05)^2(.442)^2}{.10}<.022$.

Let $P\le.10$. For $Q\le.40$ we use $.911+.01855+4.38(.0585)(.40)^2<1$. For $Q\ge.40$ we have $R\ge\frac{.40}{1.072-.40}$ and $M\le1+1.072P+(3.412P-1)R<1$. So $R\ge\frac23$, and for $P\le.066$ we get $M\le1.071-.774R<.611$. We use the bounds $.949$ for $P\in[.066,.10]$ and $.940$ for $P\in[p_*,.066]$ and add $.1855P+\frac{4.38n^2(.442)^2}P$. This is convex in $P$. At the ends $.066$ and $.10$ we take $n=.05$. At $p_*$ it is at most $\frac{.1855(.05)}{1.17}+4.38(.05)(1.17)(.442)^2<.059$. In all cases the sum is less than $1$.

\subsubsection*{After the jump, $P\le p_*$: reduction.} Put
\[
 y=\frac{.05}n\ge1,\qquad\lambda(Q)=20[.581+\log(1-Q)] .
\]
Here $Q<.442$. By Lemma~\ref{lem:s05-entry}, $I<.425$ for $Q\le.30$. For $Q\ge.30$
\[
 P\ge\frac{e^{-y\lambda}}{40Q},\qquad Q\le I\le\Bigl(1.788+\frac{.219}y\Bigr)Q(1-Q).
\]
For the second bound we use the chord of $e^{.581}10^n$ on $[0,.05]$. We claim
\[
 \mathcal D\ge F(I),\quad F(i)=.992-Q[2.046+c_1(1-2i)],\qquad c_1=1\ (Q<.30),\quad c_1=.97\ (Q\ge.30).
\]
We have $P\,\mathsf K_\alpha(-\delta)\le\frac{.18(.05)}{1.17}<.008$ and $\frac k{2-k}\le1-2I$. For $Q\ge.30$ we have $k\le\frac47$, and the coefficient of $\frac k{2-k}$ is at most $1-1.19n$. The excess over $.97$ costs at most $.4(.03-1.19n)_+$. Added to $2+1.16n-5n^2$ this is less than $2.046$.

Since $k=\ell\,\frac{1-2I}{1-I}$, $A<2.004nQ$, $\delta B\ge.90P$ and $w\le1.17P$,
\[
 \frac{\delta B}A+.4k\ge\frac{.44P}{nQ}+.4\,\frac{1-2I}{1-I}.
\]
So \eqref{eq:s95-test} with $h=\frac75$ follows from $F(I)>0$ and
\begin{equation}\label{eq:s05-main}
 y\,c(I)+\frac{.44yP}{nQ}>d(I),\qquad c(i)=\frac{.4(1-2i)}{1-i},\quad d(i)=\frac{.0982Q}{F(i)} .
\end{equation}
The function $c$ is concave, and $d$ is convex where $F>0$. For $Q<.30$ we have $0\le I\le.425$. At $Q=.30$ the products $c(i)F(i)$ at $i=0$ and $i=.425$ are $.4(.0782)$ and $\frac{.4(.15)}{.575}(.3332)$, and both exceed $.0982(.30)$. They increase when $Q$ decreases. So $c>d$ at both ends, and \eqref{eq:s05-main} holds.

For $Q\ge.30$ let
\[
 i_1=\Bigl(1.788+\frac{.219}{\min(y,2)}\Bigr)Q(1-Q)<.5 .
\]
Then $F(i)\ge F(Q)>.037$ on $[Q,i_1]$. By concavity it suffices to show
\begin{equation}\label{eq:s05-ends}
 y\,c(i)+\frac{.22y^2}{Q^2}e^{-y\lambda}>d(i)\qquad\text{for }i=Q\text{ and }i=i_1 .
\end{equation}

\subsubsection*{The lower end $i=Q$.} Write $F=.992-3.016Q+1.94Q^2$, $c=\frac{.4(1-2Q)}{1-Q}$ and $d=\frac{.0982Q}F$.

\emph{Two comparisons.} For a constant $a$ the inequality $ad\le c$ means $.0982aQ(1-Q)\le.4(1-2Q)F$. We expand the difference of the two sides in powers of $q_1-Q$. For
\[
 (a,q_1)=(1,.34),\ (.21,.40),\ (.18,.42),\ (\tfrac1{15},.442)
\]
all four coefficients are nonnegative and the constant one is positive. So $ad<c$ for $Q\le q_1$. The first pair proves \eqref{eq:s05-ends} for $Q\le.34$. Next we show $\lambda d\le4.4c$. By the tangent of the logarithm at $.6$, $\lambda\le14.737-33.3333Q$. With $t=Q-.4$,
\[
 .4(1-2Q)F-\frac5{22}\lambda(.0982)Q(1-Q)\ge.00015-.0217t+1.5065t^2-2.296t^3 .
\]
Since $t\le.042$, the last two terms are at least $1.41t^2$, and $.0217^2<4(1.41)(.00015)$.

Suppose that \eqref{eq:s05-ends} fails for some $Q\ge.34$. Then $x:=\frac{yc}d<1$ and $y\lambda\le4.4x$. Dividing by $yc=xd$ and using $y\ge1$ we get
\begin{equation}\label{eq:s05-fail}
 \frac{.22}{Q^2c}\le\frac{(1-x)e^{4.4x}}x .
\end{equation}

\emph{The case $x\ge.20$.} The right side of \eqref{eq:s05-fail} is at most $9.68$. To see this we replace $e^{4.4x}$ by its chords on the intervals with the endpoints $.20$, $.25$, $.35$, $.50$, $.60$, $.65$, $.70$, $.80$, $1$. This leaves a quadratic inequality on each interval. But $9.68Q^2c<.22$, since
\[
 .22(1-Q)-3.872Q^2(1-2Q)\ge(Q-.3596)^2[7.744(Q-.34)+4.33]+.0002 .
\]

\emph{The case $x<.20$.} Then $c<.21d$ and so $Q>.40$. If $Q\le.42$, then $x\ge\frac cd\ge.18$, and the chord on $[.18,.20]$ bounds the right side of \eqref{eq:s05-fail} by $10.1$. But $10.1Q^2c<.22$, because $.22(1-Q)-4.04Q^2(1-2Q)$ has positive coefficients in powers of $Q-.40$. Let $Q\ge.42$. Since $\frac d{15}\le c$ and $yc\le.2d$, we have $y\le3$. The tangent of the logarithm at $.569$ gives $\lambda\le\mu:=.3429-35.149(Q-.431)$, and $-.044\le\mu\le.73$. The chord of $e^{.73t}$ on $[0,2]$ gives
\[
 e^{(y-1)\lambda}\le1+1.675(y-1)\le y^2 .
\]
So $y^2e^{-y\lambda}\ge e^{-\lambda}$. If \eqref{eq:s05-ends} fails, then $\frac{.22}{Q^2}e^{-\lambda}\le d-c\le\frac{14}{15}d$, which means
\[
 .22F\le\tfrac{14}{15}(.0982)Q^3e^\mu .
\]
We replace $e^\mu$ by its chord on $[-.044,.73]$, whose values at the ends are at most $.958$ and $2.0755$. The resulting polynomial inequality is false on $[.42,.442]$.

\subsubsection*{The upper end $i=i_1$ for $y\ge2$.} Here $i_1=1.8975Q(1-Q)$. Let $F$, $c$, $d$ denote the values at $i_1$. We have $i_1<.468$, $F>.060$ and $c>.048$. As $c$ decreases and $d$ increases in $Q$, the values at $Q=.36$ show $2c>d$ for $Q\le.36$. This proves \eqref{eq:s05-ends}. On $[.36,.442]$ we claim
\[
 G_1:=Fc-\frac{.0982Q\lambda}{6.2}>0 .
\]
We have $G_1''>1$, since $c''>0$, $F''>-2.5$, $c<.091$, $-F'>1.7$, $-c'>.26$ and $-(Q\lambda)''\ge\frac{40}{1-Q}$. At $Q=.40$ we have $i_1=.4554$, $i_1'=.3795$, $F=.1389904$ and $1.403<\lambda<1.404$. So $G_1(.40)>.00019$ and $|G_1'(.40)|<.006$, and the claim follows from Taylor's formula.

Let $x=\frac{yc}d$. For $x\ge1$ there is nothing to prove. For $x<1$ we have $y\lambda<6.2x$, and $x>\frac18$ since $\frac dc<16$. So it suffices that
\[
 \frac{.44}{Q^2c}>\Bigl(\frac1x-1\Bigr)e^{6.2x}.
\]
By convexity $c\le.091-.48(Q-.36)$, and hence $Q^2c<.012$. The right side is largest at $x=\frac18$ or at the larger root of $6.2x(1-x)=1$, which lies between $.797$ and $.798$. There it is less than $7e^{.775}<16$ and $\frac{.203}{.797}(142)$, respectively. Both numbers are less than $\frac{.44}{.012}$.

\subsubsection*{The upper end $i=i_1$ for $1\le y\le2$.} Now $i_1=(1.788+\frac{.219}y)Q(1-Q)$ and
\[
 F=f_1+\frac{\delta_1}y,\qquad f_1=.992-3.016Q+1.94(1.788)Q^2(1-Q),\qquad\delta_1=1.94(.219)Q^2(1-Q).
\]
We multiply \eqref{eq:s05-ends} by $F$ and put $T_1=yFc$ and $H_1=\frac{.22y^2Fe^{-y\lambda}}{Q^2}$. Since $H_1\ge.017(1+\log\frac{H_1}{.017})$, it suffices that
\[
 B_1:=T_1+.017\Bigl(1+\log\frac{H_1}{.017}\Bigr)-.0982Q>0 .
\]
We have $f_1>0$. So $\log H_1$ is concave in $y$. Also $T_1$ is concave in $y$. Indeed with $1-i_1=u_1-\frac{v_1}y$ the subtracted term in $T_1$ is $\frac{.4y(f_1y+\delta_1)}{u_1y-v_1}$, which has a positive remainder on division. So it suffices to consider $y=1$ and $y=2$, where $i_1=jQ(1-Q)$ with $j=2.007$ and $j=1.8975$.

In both cases $T_1''>0$ as a function of $Q$, because $F''>-2.55$, $c<.14$, $-F'>1.71$, $-c'>.24$ and $c''>0$.

\emph{The range $Q\le.39$.} Here $F>.156$, $-F'<1.83$, $F''>-1.33$ and $-c'>.55$. So $T_1''>1.69$ and
\[
 .017(\log H_1)''>.017\Bigl[53-\frac{1.33}{.156}-\Bigl(\frac{1.83}{.156}\Bigr)^2\Bigr]>-1.59 .
\]
Hence $B_1$ is convex. We use its tangent at $Q=.37$ for $y=1$ and at $Q=.34$ for $y=2$. At these points $F>.2118$, $.2474$, $c>.0483$, $.1033$ and $y\lambda<2.38$, $6.62$. So the values of $B_1$ exceed $.0013$ and $.002$. Its slopes lie in $(-.032,0)$, where we use $-c'\in(.736,.738)$ and $-F'\in(1.733,1.734)$, $(1.789,1.790)$, respectively. On $[.30,.39]$ the tangents decrease by at most $.02(.032)$ and $.05(.032)$ to the right of these points.

\emph{The range $Q\ge.39$.} We replace $T_1$ and $-y\lambda-2\log Q$ by their tangents at $.40$. The result is concave, since $F''<0$. With $t=Q-.40$ it is at least
\[
 T_1(.40)+tT_1'(.40)-.0982Q+.017\Bigl[1+\log\frac{.22y^2F(Q)}{.017(.16)}-1.404y+\Bigl(\frac{100y}3-5\Bigr)t\Bigr].
\]
We use the following values at $.40$ and at the ends $.39$ and $.442$. The last two columns bound the logarithm from below.
\[
\begin{array}{c|cc|cc|cc}
 y&T_1(.40)>&-T_1'(.40)\in&F(.39)>&F(.442)>&\log\ (.39)>&\log\ (.442)>\\\hline
 1&.0045&(.144,.146)&.177&.083&2.65&1.90\\
 2&.0182&(.38,.385)&.157&.060&3.92&2.96
\end{array}
\]
All four lower bounds for $B_1$ exceed $.0006$. This completes the proof of \eqref{eq:s05-ends} and of Proposition~\ref{prop:s95}.\qed

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}